\documentclass[reqno]{aomart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,bm,mathrsfs}
\usepackage{geometry}
\usepackage{graphicx}
\usepackage[section]{placeins}
\usepackage{booktabs,tabularx,array,multirow,makecell}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\usepackage{url}
\usepackage{longtable}
\usepackage{ragged2e}
\usepackage{setspace}
\allowdisplaybreaks
\newcommand{\PaperTitle}{A Stochastic Molecular Mechanism for the Thermodynamic Arrow of Time: Least Action, Equilibrium, and Dissipative Variational Dynamics}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  pdftitle={A Stochastic Molecular Mechanism for the Thermodynamic Arrow of Time: Least Action, Equilibrium, and Dissipative Variational Dynamics},
  pdfauthor={Shipei Hu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\crefname{assumption}{Assumption}{Assumptions}
\Crefname{assumption}{Assumption}{Assumptions}
\crefname{principle}{Principle}{Principles}
\Crefname{principle}{Principle}{Principles}

\DeclareMathOperator{\Ent}{Ent}

\DeclareMathOperator{\BridgeLaw}{Law}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Dom}{Dom}

\DeclareMathOperator*{\argmin}{arg\,min}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\Mob}{\mathsf K}
\newcommand{\Gfr}{\mathsf G}
\newcommand{\Mmass}{\mathsf M}
\newcommand{\Diff}{\mathsf D}

\newcommand{\KL}[2]{D\!\left(#1\middle\Vert #2\right)}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\normH}[1]{\left\lVert #1\right\rVert_{\cH}}
\newcommand{\normV}[1]{\left\lVert #1\right\rVert_{V}}
\newcommand{\gradH}{D_H}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\muEq}{\mu_{\mathrm{eq}}}
\newcommand{\piEq}{\pi_{\mathrm{eq}}}

\title[Least action, equilibrium, and dissipation]{\texorpdfstring{\PaperTitle}{A Stochastic Molecular Mechanism for the Thermodynamic Arrow of Time: Least Action, Equilibrium, and Dissipative Variational Dynamics}}

\author{Shipei Hu}
\address{College of Finance and Mathematics, West Anhui University,
Lu'an, Anhui 237012, China}
\email{hushipei@126.com}
\doinumber{}\volumenumber{}\issuenumber{}\publicationyear{}\copyrightnote{}\papernumber{}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\thepage}}

\date{}
\RequirePackage{etoolbox}
\makeatletter
\@ifpackageloaded{geometry}{}{\RequirePackage[pass]{geometry}}
\newcommand{\BeginArticleFrontmatter}{%
  \newgeometry{top=20mm,bottom=20mm,left=25mm,right=25mm}%
}
\newcommand{\EndArticleFrontmatter}{\restoregeometry\clearpage}
\patchcmd{\@maketitle}{\global\topskip42\p@\relax}
  {\global\topskip14\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the title-page top spacing}{}}
\def\@settitle{%
  \par\begingroup
  \centering\normalfont\bfseries\fontsize{15}{18}\selectfont
  \@title\par
  \ifpdf\hypersetup{pdftitle=\@title}\fi
  \endgroup\vskip6pt
}
\patchcmd{\@setauthors}{\@topsep30\p@\relax}
  {\@topsep16\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the author spacing}{}}
\long\def\@getabstract#1{%
  \begingroup
  \ifx\languagename\undefined\def\languagename{english}\fi
  \g@addto@abstract{<begin abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \g@addto@macro\@aom@abstract{#1}%
  \g@addto@abstract{<end abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \endgroup
  \global\setbox\abstractbox=\vtop\bgroup
  \box\abstractbox\vskip6pt
  {\centering\normalfont\bfseries\fontsize{10}{12}\selectfont
    \abstractname\par\vskip6pt}%
  \list{}{\labelwidth\z@\leftmargin6pt\rightmargin6pt
    \listparindent\normalparindent\itemindent\normalparindent
    \parsep\z@\let\fullwidthdisplay\relax}%
  \item[]\normalfont\def\baselinestretch{1}%
    \fontsize{10}{12}\selectfont#1
  \endlist\egroup
}

\patchcmd{\@setabstracta}{\box\abstractbox}{\unvbox\abstractbox}{}%
  {\PackageError{frontmatter}{Cannot enable a page-breaking abstract}{}}
\makeatother

\begin{document}
\BeginArticleFrontmatter

\begin{abstract}
How does macroscopic irreversibility emerge from time-reversible Hamiltonian dynamics? Microscopic equations preserve phase volume and are invariant under time reversal, yet a system coupled to a single isothermal reservoir shows a one-way arrow: entropy grows, or equivalently, nonequilibrium free energy decays monotonically. The puzzle is real. To resolve it, we shift from individual trajectories to probability laws and path ensembles; trajectory-level fluctuations remain possible. This shift is necessary because, under Poincaré recurrence, almost every state returns arbitrarily close to its initial state, and the full Hamiltonian ensemble preserves relative entropy against an invariant reference. Ensemble formation alone cannot select a direction. Directed relaxation therefore requires a specified preparation, observation, and effective limit.

The first step links two usually separate variational principles. Least action supplies the reversible Hamiltonian backbone; equilibrium statistical mechanics supplies the free-energy reference geometry needed for relaxation. A gap remains: least action describes orbit extremals, while equilibrium theory characterizes a reference state whose attraction needs dynamical estimates. The missing link is a molecular heat bath with controlled coarse-graining. In the Euclidean construction, harmonic oscillators couple linearly to the core system, and the bath is conditionally equilibrated with respect to the core’s instantaneous initial configuration. Shifted bath modes become independent centred Gaussians. This removes the initial-slip force while retaining thermal fluctuations and memory.

With this preparation in hand, reduction proceeds through a fixed order: exact bath elimination gives a generalized Langevin equation with nonlocal memory; a Lorentzian spectrum and continuum limit give exponential memory; a short-memory limit gives instantaneous friction; a small-mass limit gives overdamped diffusion. The order is part of the theorem, not a convention. Crucially, no entropy-production inequality is assumed; it emerges from coarse-graining. On a torus, standard linear coupling fails globally, so periodic paired couplings are used to realize constant mobility. Even then, the dissipative direction is not automatic: it is fixed jointly by conditional preparation and retarded response, not by the bare Hamiltonian.

Having reduced the dynamics to overdamped diffusion, we ask what variational principle selects the probability current. The Onsager–Rayleigh principle minimizes current cost plus signed free-energy rate, equivalent to weighted Wasserstein gradient flow. Full kinetics adds hypocoercivity: reversible transport spreads local friction, while thermal diffusion prevents relative entropy from being preserved. Finally, the Markov data-processing inequality unifies the picture: relative entropy cannot increase. Equilibrium is not a transient endpoint but the persistent reference that organizes kinetic skeleton, dissipation geometry, and path asymmetry; it is the zero of relative entropy with respect to that reference. Thus the arrow is neither postulated nor hidden microscopically; it emerges from preparation, retarded response, and coarse-graining.
\end{abstract}
\maketitle
{\small\noindent\textbf{Keywords:} second law of thermodynamics; stochastic dynamics;
minimum dissipation; relative entropy; free energy; hypocoercivity;
Bakry-Emery curvature; path space; Poincare recurrence;
stochastic Navier-Stokes equations.\par}
\par
\EndArticleFrontmatter

\medskip

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage
\setstretch{1.23}

% =====================================================================
\section{Introduction}
\label{sec:introduction}

An equilibrium law fixes occupation probabilities but does not fix
the rate of relaxation. Section~\ref{sec:qcc-correlated} gives a spatially
correlated coframe example with a nonlinear mode limit and uniform inverse
bounds. Section~\ref{sec:qtc-calibration} separates thermal populations from
the independent observation that calibrates an evolution rate. It shows why
physical heat rates require a calibrated clock in addition to a stationary
reference. The spatial reference is explicitly chosen, while the heat
interpretation continues to use the stated reservoir and physical time.

The second law of thermodynamics is among the most robust empirical
regularities in physics. In autonomous isothermal relaxation, it states
that the appropriate nonequilibrium free energy cannot increase; convergence
to equilibrium requires additional dynamical conditions. Everyday experience
offers familiar illustrations of relaxation: hot tea cools, a compressed
gas expands, and ink diffuses through still water. Yet this macroscopic
picture becomes conceptually delicate at the microscopic level. For a
Hamiltonian with the appropriate time-reversal symmetry, reversing a valid
microscopic trajectory, including the momenta and any time-odd external
parameters, yields another admissible trajectory. If these equations have
no preference for one temporal direction, where does the observed
irreversibility enter?

This tension between macroscopic relaxation and microscopic reversibility
is a foundational problem of statistical physics. It imposes a precise
logical requirement: the dynamical premises connecting the two descriptions
must be stated without assuming the entropy inequality that is to be
derived. We therefore ask under which microscopic, stochastic, and
thermodynamic hypotheses an entropy-production inequality follows, and
which parts of that implication survive observation and time reversal.

To address this question, we place the probability current at the center
of the analysis. A probability current is the local flux of probability
through state space. It connects the motion specified by a stochastic
equation to the transport of an ensemble. Our framework admits two
complementary starting points. In the fundamental interpretation, a
stochastic law is specified as the microscopic model, together with its
physical time reversal; that law may or may not break stationary reversal
symmetry. In the effective interpretation, conservative Hamiltonian
mechanics, a specified reservoir preparation, and an ordered sequence of
limits produce dissipative dynamics after unresolved variables are
eliminated. The latter interpretation tests whether a proposed dissipative
structure has a concrete mechanical realization.

We organize the construction around three connected variational ideas.
First, the principle of least action provides the reversible dynamical
skeleton. Here ``least action'' means Hamilton's stationary-action
principle, \(\delta S=0\); a physical trajectory need not minimize the
action globally. Second, equilibrium supplies the free-energy reference
for nonequilibrium evolution. Minimization of the calibrated free energy
identifies the Gibbs law; attraction to that law is a separate dynamical
result. Third, the Onsager--Rayleigh principle characterizes the
dissipative current by balancing its quadratic cost against the associated
free-energy change. This is the meaning of the minimum-dissipation
principle used below. It minimizes a Rayleighian, not dissipation alone,
and its physical sign is supplied by the prepared reservoir and retarded
response in the mechanically realized branch.

The guiding idea can therefore be stated directly: least action provides
the variational foundation of microscopic motion, while equilibrium
supplies the free-energy reference for nonequilibrium evolution. We connect
these structures through a specified molecular reservoir and controlled
reduction, obtaining dissipative variational dynamics and identifying when
free-energy loss represents total entropy production. The equilibrium
reference remains part of the description throughout relaxation; it is
not used only to name a possible final state.

The irreversible statement concerns evolving probability laws and
forward--reverse path comparisons. It does not assert that every
microscopic orbit is individually irreversible. A stochastic entropy
production can be assigned to a trajectory once its forward and reverse
path laws have been specified, and individual values can fluctuate in
sign. Likewise, a dissipative generator can satisfy equilibrium detailed
balance even while a nonequilibrium initial law relaxes. These distinctions
allow reversible microscopic motion, equilibrium fluctuations, and
irreversible relaxation to be treated within the same description.

\subsection{From microscopic reversible motion to the thermodynamic arrow}

The directional content of the second law has its thermodynamic origins
in Clausius's work \cite{Clausius1850} and its statistical interpretation
in Boltzmann's work \cite{Boltzmann1872}. For autonomous isothermal
relaxation at a fixed reservoir temperature \(T>0\), one convenient
form is
\begin{equation}
  \frac{\dd F}{\dd t}\leq 0.
  \label{eq:intro_free_energy_decay}
\end{equation}
When the energy, entropy, and reservoir heat satisfy the balance specified
below, this implies
\begin{equation}
  \dot S_{\mathrm{tot}}\geq 0.
  \label{eq:intro_second_law}
\end{equation}
The connection is thermodynamic, not merely a consequence of calling an
invariant density an equilibrium law. The isothermal free-energy statement
also differs from the microcanonical formulation for an isolated system.
We specify the reference measure, free energy, and reservoir conditions
before applying either interpretation.

The microscopic tension has a simple mathematical form. Let \(z=(q,p)\)
be a phase-space point and \(\Phi_t\) an autonomous Hamiltonian flow,
defined for the times in question. Its group property gives
\begin{equation}
  \Phi_{t+s}=\Phi_t\circ\Phi_s,\qquad \Phi_t^{-1}=\Phi_{-t}.
  \label{eq:Hamilton_group}
\end{equation}
For a time-reversal-symmetric Hamiltonian without time-odd external
parameters, the physical parity transformation is
\begin{equation}
  \Theta(q,p)=(q,-p),
  \label{eq:phase_time_reversal}
\end{equation}
and reversibility reads
\begin{equation}
  \Theta\Phi_t\Theta^{-1}=\Phi_{-t}.
  \label{eq:Hamilton_reversal}
\end{equation}
A time-reversal-even scalar cannot be strictly increasing along every
such trajectory and its reverse. Loschmidt's objection
\cite{Loschmidt1876} therefore concerns the identification of a
macroscopic monotonic law with a pointwise property of every microscopic
orbit. It does not contradict relaxation observed under a specified
preparation.

Poincar\'e's recurrence theorem \cite{Poincare1890} and Zermelo's
thermodynamic objection \cite{Zermelo1896} raise a different issue.
Recurrence applies to a measure-preserving evolution with a finite
invariant measure. Liouville's theorem supplies volume preservation for
Hamiltonian mechanics, but it does not make the volume of an unbounded
phase space finite. A finite invariant probability or a finite-volume
invariant region must be supplied separately. Changing from a finite
state description to a history space does not, by itself, remove
recurrence. Our nonrecurrence result concerns nonequilibrium probability
laws under strict entropy contraction; individual trajectories may
still revisit previously occupied regions.

These observations lead to the central question:
\begin{quote}
\emph{Under which microscopic stochastic and thermodynamic hypotheses does
probability evolution have the Lyapunov structure needed for the second
law, and how does that structure coexist with conservative motion and
well-defined reverse processes?}
\end{quote}
The relevant objects are the generator, invariant reference, variable
parities, preparation, and path-probability comparison. Specifying them
turns the apparent conflict into a set of distinct mathematical questions.
The physical motivation is the tension between two descriptions of time.  At
the microscopic level, a Hamiltonian system can obey an exact reversal law;
at the macroscopic level, prepared systems relax and produce entropy.  The
central task is therefore to identify the precise operation that connects
these descriptions rather than to assume that equilibrium alone supplies a
time direction.  We eliminate unresolved variables in a declared order, fix
the reference measure, match mobility with noise covariance, and then derive
the free-energy and path-space statements for the observed law.

The unified-field interface asks whether the same regulated state description
can also account for the coefficients entering the thermodynamic reduction.
Its physical identification requires the stated matching conditions in
addition to the thermodynamic proof.  The Lorentzian geometric sector
supplies constraints and reversible transport; a positive dissipative
mobility arises only after the declared reduction and projection.  The finite
four-dimensional branch developed below makes this distinction concrete.  A
single shared regulated functional produces the gauge, coframe, and
order-parameter contributions, while the Gibbs and entropy identities follow
from the positive reduced generator.  Thus the interface is tested by an
explicit calculation rather than by assigning the same symbol to two
unrelated actions.

The resulting architecture has a controlled scope.  It proves a finite,
regulated thermodynamic reduction under a fixed parameter registry and the
stated positivity, coercivity, boundary, and local-detailed-balance
assumptions.  It does not silently promote that result to a theorem about
the complete Lorentzian field or its quantum completion.  This distinction is
essential: a finite regulator can verify the mechanism while leaving the
continuum constraint algebra, removal of the regulator, and construction of
the physical Hilbert space open.  The standalone stochastic statements are
therefore read at their own level, whereas the field interpretation is
conditional on the interface hypotheses made explicit below.

Section~\ref{sec:executable-closure-certificates} develops the finite
construction further.  It gives a response-based inverse map, an explicit
energy-scale ambiguity, and a constrained nonlinear example.  An alternative
symmetric temporal regulator then gives a positive interacting quantum model
at fixed spatial resolution.  The distinction between this model, physical
gravitational constraints, and a spatial continuum limit determines the order
of the remaining analysis.

Two further questions make the interface physically testable.  First, does a
geometric probability law control the inverse coframes that enter observables?
A finite covariant logarithmic model answers this question together with an
explicit free-energy balance (Section~\ref{subsec:sbr-covariant}).  Second,
does preserving an equilibrium family identify the physical evolution?  The
time-change calculation shows why the generator and clock must also be
matched (Section~\ref{subsec:sbr-clock}).  Exact temporal normalization and
a finite-time backreaction estimate then quantify two errors that would
otherwise be hidden in the interface.  Synthetic comparisons use a fixed
parameter registry and distinguish transient trajectories from periodic
frequency measurements.  The resulting statements strengthen the finite
thermodynamic connection while specifying the estimates still required for a
field limit.

\subsection{Fundamental dynamics and effective reduction}
\label{sec:foundational_stance_expansion}

The fundamental interpretation treats stochastic dynamics as primitive
within the chosen model class. The effective interpretation derives a
stochastic equation by eliminating unresolved microscopic variables.
These routes can give the same reduced equation while assigning different
physical meanings to its assumptions.

The Mori--Zwanzig formalism \cite{Mori1965,Zwanzig1961} and analyses of
memory in coarse-grained Hamiltonian systems \cite{Espanol2026}
explain why elimination and a Markov limit are separate operations.
When only a slow variable is observed, hidden variables can retain
information and later return it to the observed system. Accordingly,
the exact projected equation generally contains memory and fluctuating
forces. Schematically, a resolved observable \(A_t\) satisfies
\begin{equation}
  \frac{\dd A_t}{\dd t}
  =\mathcal R(A_t)+\int_0^t K(t-s,A_s)\dd s+F_t.
  \label{eq:Mori_Zwanzig_schematic}
\end{equation}
Here \(K\) denotes a memory kernel and \(F_t\) the fluctuating force
defined by the chosen projection; these symbols are local to this
schematic equation. A memoryless approximation requires an additional
limit or closure argument.

Section~\ref{sec:microscopic-bridge30} supplies a concrete effective
realization. A harmonic reservoir is prepared in its canonical
distribution conditional on the initial system coordinate. Exact
Hamiltonian elimination first produces a memory equation and its
fluctuation--dissipation relation. Ordered reservoir, short-memory,
and small-mass limits then give the overdamped diffusion. Periodic
paired couplings realize the constant-mobility model on a torus.
Conditional equilibration here specifies the initial bath distribution;
it does not assert that a finite isolated harmonic bath is itself an
attractor. The preparation temperature is an input to the construction.

Section~\ref{sec:scope-closure30} identifies the scope of this connection.
A finite oscillator gives recurring observed relative entropy, so
reversibility alone cannot imply monotone reduced relaxation. The
positive bridge theorem states the reservoir and convergence assumptions
that do yield the Rayleighian diffusion. A separate symmetry argument
shows why time-reversal-invariant premises alone cannot select an
absolute temporal orientation. The forward thermodynamic direction
in the constructed branch belongs to the preparation and response
protocol. Exact reversal retains system--reservoir correlations that
are absent when a fresh equilibrium bath is prepared.

The probability-current formulation also makes observation part of the
argument. Section~\ref{sec:orientation-reduction} proves an exact
quadratic contraction, calculates the conditional force left by hidden
coordinates, and bounds the resulting defect in observed free-energy
dissipation. A current minimum, an instantaneous marginal balance, and
an autonomous Markov law are three different results. A hidden Gaussian
example shows how information can return to a measured coordinate while
the full relative entropy decreases.

\subsection{Main results and their physical interpretation}

The results are organized into four levels. Each adds a conclusion only
after the assumptions needed for that conclusion have been supplied.
The relative entropy \(D(\nu\Vert\mu)\) measures the difference between
a probability law \(\nu\) and its reference \(\mu\): for
\(\nu=f\mu\), it is \(\int f\log f\dd\mu\), and it is infinite
when \(\nu\) is not absolutely continuous with respect to \(\mu\).
It is nonnegative and vanishes precisely when the measures coincide.

\paragraph{Level I: Markov contraction.}
If \((P_t)_{t\geq0}\) is a Markov semigroup and \(\mu\) is invariant,
then data processing gives
\begin{equation}
  \KL{\nu P_t}{\mu}\leq\KL{\nu}{\mu}.
  \label{eq:intro_DPI}
\end{equation}
This statement requires neither detailed balance nor a differential
generator formula. It applies in finite and infinite dimensions, but
invariance alone does not identify \(\mu\) as a thermal equilibrium.

\paragraph{Level II: Differential entropy dissipation.}
For the diffusion generators considered here, the stated domain,
integrability, and chain-rule assumptions refine contraction to
\begin{equation}
  \frac{\dd}{\dd t}\KL{\nu_t}{\mu}
  =-\mathcal I_\mu(f_t),\qquad \mathcal I_\mu(f_t)\geq0,
  \label{eq:intro_entropy_identity}
\end{equation}
where \(\nu_t=f_t\mu\). The functional \(\mathcal I_\mu\)
includes the diffusion coefficients and therefore has units of inverse
time. It quantifies the rate at which the law loses relative entropy.
Jump processes require their own logarithmic dissipation expression.

\paragraph{Level III: Thermodynamic identification.}
For a Gibbs equilibrium law \(\muEq\), with energy and temperature
fixed independently of the entropy calculation,
\begin{equation}
  F[\nu]-F[\muEq]=k_BT\KL{\nu}{\muEq}.
  \label{eq:intro_free_energy_KL}
\end{equation}
Thus the equilibrium reference fixes the free-energy minimum, and
relative entropy measures the excess above that minimum. Combining
\cref{eq:intro_entropy_identity,eq:intro_free_energy_KL} yields
\begin{equation}
  \frac{\dd F[\nu_t]}{\dd t}
  =-k_BT\mathcal I_{\muEq}(f_t)\leq0.
  \label{eq:intro_F_decay}
\end{equation}
To identify the right-hand side with physical entropy production,
we use a single ideal thermal bath, a time-independent energy function, and
no external work,
and compatible heat and local-detailed-balance conventions
\cite{Seifert2012,EspositoVanDenBroeck2010I,VanDenBroeckEsposito2010II}.
With heat positive into the bath, the first law gives
\(\dot Q_{\rm bath}=-\dot E\), and hence
\begin{equation}
  \dot S_{\mathrm{tot}}
  =\dot S_{\mathrm{sys}}+\frac{\dot Q_{\rm bath}}{T}
  =-\frac{\dot F}{T}
  =k_B\mathcal I_{\muEq}(f_t)\geq0.
  \label{eq:intro_total_entropy}
\end{equation}
Here \(S_{\rm sys}=-k_B\int\rho\log\rho\dd x\) uses a fixed
reference volume, and kinetic energy is included when momenta are retained.
These physical identifications require more than Gibbs invariance.
A maintained stationary current can produce heat even though the
one-time probability law and its relative entropy remain constant.

\paragraph{Level IV: Convergence and its rate.}
Free-energy decay does not by itself prove attraction to equilibrium.
A separate coercive estimate must prevent entropy from remaining in
undamped directions. For example, a logarithmic Sobolev inequality
\cite{Gross1975}, normalized as
\(\mathcal I_{\muEq}(f)\geq2\lambda_{\rm LS}D(f\muEq\Vert\muEq)\)
with \(\lambda_{\rm LS}>0\), implies
\begin{equation}
  \KL{\nu_t}{\muEq}
  \leq e^{-2\lambda_{\rm LS}t}\KL{\nu_0}{\muEq}.
  \label{eq:intro_LSI_convergence}
\end{equation}
In kinetic models, thermal noise usually acts directly on momenta but
not on positions. Hypocoercivity uses the coupling between this
diffusion and conservative transport to obtain relaxation of the full
law. For the specified quadratic kinetic branch, an explicit Gaussian
factorization gives the optimal finite-time entropy-contraction factor
and a computable exponential bound. More general models require their
own coercivity or mixing estimates.

\paragraph{Variational characterization of the current.}
For constant symmetric positive mobility \(\Mob\), the overdamped
probability current minimizes the Onsager--Rayleigh functional
\begin{equation}
  \mathscr R_\rho[j]
  =\frac12\int\frac{j^{\mathsf T}\Mob^{-1}j}{\rho}\dd x
   +\int j\cdot\nabla\frac{\delta F}{\delta\rho}\dd x.
  \label{eq:intro_Rayleighian}
\end{equation}
The first term is a quadratic cost for transporting probability; the
second is the resulting free-energy rate under the continuity equation
and compatible boundary conditions. At a fixed positive density,
the unique minimizer in the stated current space is
\begin{equation}
  j_\star=-\rho\Mob\nabla\frac{\delta F}{\delta\rho}.
  \label{eq:intro_min_current}
\end{equation}
Indeed, completing the square gives
\[
  \mathscr R_\rho[j]-\mathscr R_\rho[j_\star]
  =\frac12\int
       \frac{(j-j_\star)^{\mathsf T}\Mob^{-1}(j-j_\star)}{\rho}\dd x.
\]
This identity proves the variational statement without assuming entropy
monotonicity. Minimizing the quadratic cost alone would give zero current;
minimizing the free-energy rate alone, without a cost or a speed constraint,
would generally have no finite minimum. The physical statement is the
balance of these terms at the calibrated mobility. In the effective
branch, it is an equivalent characterization of the derived diffusion.

The constant-mobility formulation connects to Wasserstein gradient
flow and the Jordan--Kinderlehrer--Otto minimizing-movement scheme
\cite{JKO1998}, as well as Onsager--Rayleigh formulations
\cite{Doi2011}. Conservative motion remains in a separate antisymmetric
generator component. Hamilton's stationary action, Onsager reciprocal
relations \cite{Onsager1931I,Onsager1931II}, Onsager--Machlup path
actions \cite{OnsagerMachlup1953,MachlupOnsager1953}, and
Freidlin--Wentzell rate functionals \cite{FreidlinWentzell2012}
refer to different variational objects. Keeping them distinct preserves
the physical meaning of the connection made here.

\paragraph{Relation to previous work.}
\label{sec:prior_art_boundary}

Variational descriptions of irreversible dynamics have several distinct
origins. Onsager's reciprocal relations and variational ideas provide a
near-equilibrium force--flux description \cite{Onsager1931I,Onsager1931II}.
Prigogine's minimum-entropy-production principle concerns a particular
near-equilibrium stationary regime \cite{Prigogine1945}.
Onsager--Machlup and Freidlin--Wentzell theories describe stochastic
trajectory likelihoods and small-noise large deviations
\cite{OnsagerMachlup1953,MachlupOnsager1953,FreidlinWentzell2012,SantolinFreitasEspositoFalasco2025}.
For gradient-drift Fokker--Planck equations, Jordan--Kinderlehrer--Otto
identify the dynamics as free-energy gradient flow \cite{JKO1998}; related
structures are available for discrete Markov chains and jump processes
\cite{Maas2011,Erbar2014}. The GENERIC framework organizes the reversible
and irreversible sectors of nonequilibrium dynamics
\cite{GrmelaOttinger1997,OttingerGrmela1997,Ottinger1998}.

Stochastic thermodynamics connects heat, work, local detailed balance,
path-probability ratios, absolute irreversibility, and excess and
housekeeping contributions
\cite{Crooks1999,Jarzynski1997,LebowitzSpohn1999,Seifert2005,Seifert2012,EspositoVanDenBroeck2010I,VanDenBroeckEsposito2010II,MurashitaFunoUeda2014,KolchinskyDechantYoshimuraIto2026}.
These connections require attention to the level of description: local
detailed balance can fail after coarse graining even when the reduced
dynamics is Markovian \cite{HartichGodec2023}. Results for one-dimensional
response, stationary diffusions, and jump diffusions also distinguish
transport response, path entropy production, and time reversal
\cite{GaoChunHorowitz2022,DaCostaPavliotis2023,ZhangLu2025}.

The question pursued here is whether a specified variational dynamics
and equilibrium law imply an autonomous isothermal second law, and how
that implication is compatible with time reversal and recurrence.
The direction of this implication matters. In the variational
construction of Vaquero del Pino et al. \cite{VaqueroDelPino2026},
nonnegative average total entropy production is imposed to obtain
constitutive restrictions and generalized fluctuation--dissipation
relations. In \cref{thm:minimum_dissipation_current}, the thermally matched
mobility and current variational principle are the inputs, and the
free-energy dissipation inequality is derived from them.
These constructions have different hypotheses and model classes.
Mohite and Rieger \cite{MohiteRieger2026} develop a minimum-action
description of discrete-state transition dynamics, relating nonquadratic
dissipation to entropy production and fluctuation and uncertainty
relations. The diffusion current functional used here has a different
domain and a quadratic mobility cost. The present argument connects it
to Gibbs invariance, strict contraction of nonequilibrium laws, and
the obstruction to an equilibrium-preserving Markov inverse. Separate
hypotheses govern convergence, regulator limits, and physical interpretation.

\subsubsection{Mechanical origins and observation}

The mechanical origin of dissipation is a separate question from the
variational description of a diffusion already specified. Zwanzig's
nonlinear oscillator-reservoir construction gives conditional canonical
preparation, a memory equation and its fluctuation--dissipation relation
\cite{Zwanzig1973}. Our reservoir calculation belongs to that tradition.
The paired trigonometric coupling used on the torus also has a
one-dimensional antecedent in dissipative ring models
\cite{EtzioniHorovitzLeDoussal2012}. The claims considered here concern
the stated matrix realization and the specified sequence of limits,
rather than the invention of an oscillator bath or of paired sine and
cosine forces.

Microscopic fluctuation costs have also been related to variational
dissipation. Adams et al. connect a Brownian-particle large-deviation
principle to Wasserstein gradient flow \cite{AdamsEtAl2011}.
Mielke, Peletier and Renger identify conditions relating large deviations
and generalized gradient structures \cite{MielkePeletierRenger2014};
Kraaij et al. derive GENERIC structure from a generalized fluctuation
symmetry \cite{KraaijEtAl2018}. These works address the origin of
thermodynamic structure, not merely an inequality after it has been
postulated. They also involve different microscopic classes and do not
supply an unrestricted derivation from every reversible mechanical system.

Mielke, Peletier and Zimmer derive a GENERIC system by coupling a
finite-dimensional resolved Hamiltonian system to an infinite-dimensional
linear bath \cite{MielkePeletierZimmer2025}. Their special compression
assumption produces closed projected dynamics and, at positive
temperature, an exact multivariate Ornstein--Uhlenbeck bath process.
Projection and closure are therefore central to their construction.
The present observation calculation asks a complementary question:
for a given joint thermal diffusion and a coordinate observation that
need not close, which conditional terms remain in the marginal
free-energy rate? The answer is the force defect of
Theorem~\ref{thm:orientation-defect} and its extension including transport
in Theorem~\ref{thm:complete-observation-defect}.

The conditional-force estimate has a direct quantitative precursor in
Legoll and Leli\`evre \cite{LegollLelievre2010}; related vector
coarse-graining estimates appear in Duong et al. \cite{DuongEtAl2018}.
Equation~\eqref{eq:mean-force-defect-correspondence} identifies the shared
mean-force term exactly. Consequently, quantitative control of hidden
forces is not presented as absent from the preceding literature.

Ding and Cates propose a microscopic dynamical entropy and obtain a
second-law implication when the resolved density evolves independently
of hidden details, up to a model-dependent autonomy error
\cite{DingCates2025}. Their condition concerns changes of hidden
preparation over an evolution interval. Vanishing of an instantaneous
conditional force does not establish that property. The distinction is
demonstrated below by a stationary Gaussian observation with zero defect
at every time and a non-Markov path law. The correspondence between
their entropy and our marginal relative entropy is stated only when
the temperature and effective energy defining both references agree.

Earlier analyses already distinguish entropy changes under preparation,
time reversal, and Markov approximation \cite{MaesNetocny2003}, as well
as conserved fine-grained Hamiltonian entropy and irreversible
macroscopic entropy \cite{GoldsteinLebowitz2004}. Xing's microcanonical
construction supplies another route to stochastic thermodynamic
relations under its declared assumptions, including a Markov
coarse-grained description \cite{Xing2026}. Against this background,
the physical question pursued here is how the specified reservoir,
variational current, observation and reversal protocol fit together in
one model. A general statement that the second law has previously only
been assumed would be too broad.

\subsection{Four aspects of time irreversibility}

The probability-law formulation separates four complementary aspects of
irreversibility. They address different questions rather than forming
a chain in which every property implies the next.

\paragraph{Generator structure and physical reversal.}
The dissipative part of a generator and the breaking of stationary
time-reversal symmetry are distinct. For time-odd variables such as
momentum, generalized detailed balance reads
\(L^{\dagger_\mu}=\Theta L\Theta^{-1}\), with the same boundary
and domain conventions on both sides. An equilibrium kinetic process
can satisfy this relation while containing friction and thermal noise.

\paragraph{An inverse Markov evolution.}
If a step strictly decreases finite relative entropy, no
\(\mu\)-preserving positive Markov map can recover the initial law
from the final law. Otherwise, applying data processing to that
recovery would reverse the strict inequality. The restriction on
the reference and recovery class is essential.

\paragraph{Ordering and nonrecurrence of laws.}
Under strict entropy contraction, a nonequilibrium law cannot return
exactly to an earlier law. This concerns an ensemble distribution,
not the recurrence of individual trajectories. A stationary law
itself is unchanged and is excluded from the strict statement.

\paragraph{Paths and observed histories.}
Forward--reverse path relative entropy, relative entropy of a moving
history, and one-time relative entropy compare different measures.
For a fixed finite window of the same Markov process, once the
prescribed prehistory has left the window, the history relative
entropy equals that of its oldest endpoint. This identity transfers
endpoint convergence without an additional history-space decay
assumption. Infinite memory and delayed feedback require a separate
construction. Together these distinctions explain the scope in which
the classical reversal and recurrence objections are addressed.

\subsection{Applications and physical tests}

The current formulation can be tested wherever a physical model supplies
a resolved state, thermal calibration, and an observation protocol.
The applications below retain those inputs and ask which identities
remain valid after the model is reduced or extended.

\paragraph{Molecular and fluid dynamics.}
The molecular examples compare relaxation rates with those predicted
from the energy, mobility, and bath temperature. In a fluid regulator,
only finitely many spatial modes are retained. Matching a projected
drift does not suffice: the noise covariance, physical clock, and
reservoir balance must also agree with the proposed thermal generator.
Section~\ref{sec:NS} treats the stated two-dimensional stochastic
Navier--Stokes setting, while
Section~\ref{subsec:secondlaw13-ultraviolet} gives a thermal Galerkin
counterexample. Its dimension-independent entropy-decay estimate
coexists with failure of energy-space tightness. Thus convergence
of probability laws at each resolution does not alone control the
energy carried by increasingly fine spatial modes.

\paragraph{The unified-field interface.}
The common-energy programme \cite{HuUnified2026} asks whether one
regulated state description can constrain both field dynamics and
stochastic transport. In the notation used by that programme, the
thermodynamic energy entering the Gibbs law is obtained only after the
reference measure has been fixed. More precisely, on a regulated chart
with reference density \(m_r\), the identification is
\[
  S_r=E_r-\theta s_r+C_r,
  \qquad
  \pi_r(x)=Z_r^{-1}m_r(x)
       \exp\!\left[s_r(x)-\frac{E_r(x)}{\theta}\right]
       =Z_r^{-1}m_r(x)e^{-S_r(x)/\theta},
\]
where \(C_r\) is state independent. Thus \(S_r\) in the present paper is
the energy-normalized reduced master functional, not the unscaled
Lorentzian action. In an affine chart with \(m_r\equiv1\), this reduces to
the simpler density used in the displayed finite-regulator theorem;
otherwise the corresponding reference-volume drift correction must be
retained. The function \(s_r\) is fixed as part of the regulated state
description (for example as a degeneracy or entropy potential); it is not
the evolving Shannon entropy of \(p_t\). This prevents the Gibbs reference
from depending on the distribution whose dissipation is being evaluated.
In the corresponding finite free-energy identity, \(S_r\) is the
Hamiltonian-like function relative to \(m_r\,\mathrm dx\); \(E_r\) and
\(s_r\) are not separately varied with the evolving law.

The finite interface is therefore the following conditional map. The
 positive symmetric part of the master mobility supplies \(M_r\) and the
 fluctuation covariance \(2\theta M_r\); a reversible or maintained
circulation supplied by the master transport sector is represented by
 \(c_r\), subject to
\(\nabla\!\cdot(\pi_r c_r)=0\) and the stated boundary condition; and the
declared projection, constraint surface, parity map, and physical clock
transport these data to the observed process. Section~\ref{sec:secondlaw-mother-recovery}
then proves the relative-free-energy decay for that finite generator.
The proof uses these matching conditions and does not by itself derive
the full gauge-constrained field mobility, its bath, or its continuum
limit.

A nonzero circulation has a separate stationary path-entropy rate. The
Schwarzschild comparison \cite{HuSchwarzschild2026} makes the scope
concrete: statistical equilibrium of field labels cannot replace local
gravitational constraints or the quantum state needed for radiation. A
rotating reservoir also requires energy--angular-momentum work accounting.
These are requirements for transferring the thermodynamic statement to a
physical field sector, rather than consequences of a shared symbol for the
action or the Gibbs density.

\paragraph{Calibration and independent observations.}
The control and observation sections derive the HJB/Cole--Hopf
relations, the stochastic conservation criterion, and the conditions
for information projection onto a prescribed drift family. An explicit
rank condition is needed for identifiable coefficients. The calibration
and holdout observables must use the same physical parameters, reference
volume, and clock; agreement after refitting is a different claim.
Sampling, discretization, and finite-horizon errors are kept separate
\cite{YongZhou1999,Girsanov1960,NewmanBarkema1999,Pavliotis2014}.

\paragraph{Stochastic control and observation.}
Section~\ref{sec:bk-common-origin} derives an exact cost--generator
compatibility identity for a specified stochastic-control realization.
It states when a chosen energy, drift, diffusion, and cost describe
the same evolution. Compatibility does not uniquely determine a
physical cost or eliminate unresolved memory. The observation results
then calculate the conditional-force and transport terms omitted
by a reduced description. They distinguish fitting a trajectory from
predicting an independently observed one with frozen parameters.

\paragraph{Solvable models and numerical comparisons.}
The Ornstein--Uhlenbeck model, optical-trap quench, and driven ring
in Section~\ref{sec:exact_diagnostics} connect the abstract quantities
to an evolving variance, a heat balance, and a maintained current.
The coupled realization in Section~\ref{subsec:secondlaw13-joint}
uses the same mechanical coefficients at equilibrium and under heat
transport. Section~\ref{subsec:positive24} proves boundary
inaccessibility, invariance, and entropy convergence for a coupled
positive-coordinate diffusion; an added circulation preserves its
stationary law but changes path-reversal entropy. Numerical data
generated from these models are synthetic. They test the stated
calculations and finite-resolution predictions.

\subsection{Organization of the paper}

The remainder of the paper is organized as follows. We first establish
the microscopic and observational setting. Section~\ref{sec:intrinsic-temporal-orientation}
distinguishes the orientation of a dynamical law from reversal of a
prepared experiment and relaxation of its probability distribution.
Section~\ref{sec:orientation-reduction} then studies what an observer
retains after hidden variables are eliminated: it derives the contracted
current cost, the conditional-force and transport defects, and the
additional condition needed for an autonomous observed process.

With these distinctions in place,
Section~\ref{sec:microscopic-bridge30} constructs the Hamiltonian
system--reservoir model and follows its exact memory equation through
the ordered bath-spectrum, short-memory, and small-mass limits.
Section~\ref{sec:scope-closure30} collects the assumptions and states
the resulting conditional bridge, including the periodic realization
on the torus and the role of the preparation in selecting a forward
description. The stochastic law obtained in this way becomes the
starting point for the thermodynamic analysis.

Section~\ref{sec:models_variation} develops the stochastic molecular
models, their Gibbs references, and the Onsager--Rayleigh current
principle. Section~\ref{sec:entropy_convergence} proves entropy
dissipation and separates this monotonicity from the further estimates
needed for convergence. Section~\ref{sec:time_arrow_unified} examines time
reversal, path-space entropy, maintained stationary currents, and the
recurrence objections. Section~\ref{sec:infinite_extensions} turns
to moving histories and stochastic fluid dynamics, identifying the
additional domain and noise conditions needed beyond finite dimensions.

Section~\ref{sec:exact_diagnostics} makes these structures explicit
in solvable models and numerical comparisons. Section~\ref{sec:control_interface}
then relates the variational description to stochastic control and
the associated conservation and balance laws.
Section~\ref{sec:secondlaw-mother-recovery} states the compatibility
conditions under which the mother process admits the thermodynamic
reduction, including the \(S_r=E_r-\theta s_r+C_r\) reference-measure
identification and the finite-regulator mapping of mobility and circulation.
Section~\ref{sec:finite-4d-interacting-branch} then gives a concrete
four-dimensional gauge--coframe--order-parameter regulator.  It proves the
finite Gibbs and entropy identities from one frozen interacting action and
records exactly which Lorentzian, continuum, and quantum statements remain
outside that theorem.  This explicit branch is included to test the interface
constructively; it is not counted as a proof of the complete unified field.
The oriented coframe barrier branch immediately following it makes the
nondegenerate-sector assumption explicit, proves finite inverse-coframe
moments at fixed regulator, and quantifies the loss of uniformity when the
barrier is removed.  The finite extensions in Section~\ref{sec:executable-closure-certificates}
then examine identification, local rotation covariance, temporal
normalization, observation-scale nondegeneracy, and dynamical response.
Section~\ref{subsec:sbr-backreaction} supplies the finite-time estimate
and its synthetic comparisons.
Section~\ref{sec:empirical-data-protocol} develops cross-sector
response and independent validation with a fixed parameter registry.
Section~\ref{sec:three-layer-invariant-regulator} separately treats
existence, uniqueness, attraction, and passage to a regulator limit.
Section~\ref{sec:conclusion} presents the conclusions and further
questions. Appendices~\ref{app:notation_variation}--\ref{app:ring_expansion}
provide the notation and the longer variational, entropy, operator,
fluid, and driven-ring calculations.

\subsection{Summary and outlook}

The construction connects least-action mechanics, an equilibrium
free-energy reference, and dissipative variational dynamics within
a specified stochastic molecular description. Its physical content
lies in the connection: the reservoir preparation determines the
effective response, the current determines the free-energy rate,
and compatible heat accounting gives the thermodynamic entropy
production. Observation introduces additional conditions because
hidden variables can carry both force and memory.

The results also distinguish the questions that remain. In continuum
fluid limits, uniform moment estimates, compact containment, generator
convergence, and preservation of the reservoir balance are needed in
addition to entropy decay. The thermal Galerkin example makes this
requirement concrete. For non-Markovian dynamics, a reduced model
must retain or control the memory produced by microscopic elimination;
a finite-window observation of a Markov process does not solve that
problem. A quantum extension would require a physical quantum
generator, a suitable reference state, and a separately justified
heat and work balance. In a gravitational application, this would also require a specified quantum state and observation map; equilibrium of classical field labels does not provide them.
These questions identify the additional mechanisms and estimates
needed to extend the present results while retaining their physical
interpretation.

\section{Microscopic Dynamics and Temporal Orientation}
\label{sec:intrinsic-temporal-orientation}

An evolution equation specifies how a preparation changes as a clock is
advanced; it answers the dynamical question of how the system changes as
physical time progresses. A thermodynamic statement adds a further claim:
a particular ensemble quantity decreases along that evolution. Establishing
this claim requires the energy, probability law, and dissipative response
to be specified together. We first formulate their connection before
studying a Hamiltonian reservoir that realizes one of its branches.
A stochastic law may be either a microscopic modelling premise or an
effective law obtained by eliminating a reservoir. When the generators,
their domains, and the initial laws agree and the evolution is uniquely
defined, these interpretations have the same probabilistic consequences
but different physical premises. This distinction runs through the section
and is developed in Section~\ref{subsec:orientation-two-starts}.

\subsection{Orientation, Reversal, and Relaxation}
\label{subsec:orientation-properties}

A deterministic equation can contain a dissipative direction. For example,
$\dot x=-M\nabla U(x)$ with $M=M^{\mathsf T}>0$ gives
$\dot U=-|\nabla U|_M^2$. The gradient flow therefore moves toward decreasing
$U$. Reversing a nonstationary solution changes the vector field: the
reversed orbit does not satisfy the original equation. This observation
does not directly determine the reversal of a stochastic equation,
because reversed fluctuations contribute a density-dependent drift.
The distinction matters even at equilibrium. Deterministic reversal
cannot simply be carried over to the stochastic setting.

Let $\Theta$ be a measurable involution preserving an invariant probability
$\pi$, and let $\mathcal T f=f\circ\Theta$ be its action on observables.
Then $\mathcal T^2=I$ and $\mathcal T$ is unitary in $L^2(\pi)$.
For a stationary Markov process, the generator of physical reversal is
\begin{equation}
 L^{\mathrm R}=\mathcal T L^{\dagger_\pi}\mathcal T,
 \qquad \Delta_\Theta L=L-L^{\mathrm R}.
 \label{eq:orientation-reversal}
\end{equation}
These identities concern the appropriate generator domains as well as the
formal expressions on a core. They assume that external parameters are
held fixed; reversing a magnetic field or another odd external parameter
requires the corresponding family of generators.

Generalized detailed balance is $L^{\mathrm R}=L$. A nonzero
$\Delta_\Theta L$ describes stationary path asymmetry relative to the
specified parity and external parameters. We call such asymmetry
\emph{intrinsic to the declared stochastic model} when it belongs to its
fixed generator rather than its nonequilibrium initial distribution.
This terminology describes the fixed model structure rather than a transient
effect of the initial preparation. It does not establish the stochastic
model as a fundamental law of nature.

The third property is relaxation of a nonequilibrium ensemble. Drift
describes the local motion, stationary path asymmetry compares forward
and reversed histories, and relaxation describes the evolution of the
ensemble distribution. For example, the scalar Ornstein--Uhlenbeck equation
\[
 \dd X_t=-\gamma X_t\dd t+\sqrt{2\gamma\theta}\dd W_t,
 \qquad \gamma,\theta>0,
\]
has the reversible stationary law $N(0,\theta)$ and contracts relative
entropy from nonequilibrium initial laws. Thus microscopic drift, stationary
path asymmetry, and thermodynamic relaxation are distinct statements.
The stochastic formulation below allows an asymmetry in the generator,
but the relaxation theorem does not require it. This example explains
why relaxation and stationary reversal breaking must be examined
separately.

\subsection{A Thermally Calibrated Microscopic Law}
\label{subsec:orientation-thermal}

To obtain a concrete theorem, we work on a flat torus $\mathbb T^d$ with
its declared coordinate volume. The periodic domain removes boundary
fluxes and permits the physical balance to be examined before boundary
and nonconfinement issues are introduced. Let $U,M,c$ be smooth, $\theta=k_BT_{\mathrm{bath}}>0$,
and
\[
 M=M^{\mathsf T},\qquad m_-I\preceq M(x)\preceq m_+I,\qquad m_->0.
\]
Here $M$ is a mobility, not the mass matrix used in kinetic equations.
Put $\pi=Z^{-1}e^{-U/\theta}$ and require
$\nabla\cdot(\pi c)=0$. In this subsection $\pi$ is a density relative
to coordinate volume; integrals against it define the reference measure.
Choose a smooth matrix $\sigma$ with $\sigma\sigma^{\mathsf T}=M$.
The It\^o equation and its backward generator are
\begin{align}
 \dd X_t&=[c-M\nabla U+\theta\operatorname{div}M](X_t)\dd t
                  +\sqrt{2\theta}\,\sigma(X_t)\dd W_t,
 \label{eq:intrinsic-oriented-sde}\\
 Lf&=[c-M\nabla U+\theta\operatorname{div}M]\cdot\nabla f
                  +\theta M:D^2f.
 \label{eq:intrinsic-oriented-generator}
\end{align}
We use $(\operatorname{div}M)_i=\sum_j\partial_jM_{ij}$.
All coefficients are independent of the evolving density. Smoothness and
compactness give a unique conservative diffusion. On a noncompact space,
nonexplosion, normalizability, and integration by parts need separate
conditions. Compactness supplies a sufficient setting for the present
argument; it is not necessary for every diffusion with the same entropy
identity. The Euclidean example in Section~\ref{subsec:orientation-finite-model}
verifies its own well-posedness and integrability conditions.

The covariance is $a=2\theta M$. The current in the forward equation is
$j_i=b_i\rho-\tfrac12\partial_j(a_{ij}\rho)$. Expanding each term gives
\begin{align}
 j_i&=\rho c_i-\rho M_{ij}\partial_jU
       +\theta\rho\partial_jM_{ij}
       -\theta(\partial_jM_{ij})\rho-\theta M_{ij}\partial_j\rho,
 \notag\\
 j_\rho&=\rho c-\theta\rho M\nabla\log(\rho/\pi),
 \qquad \partial_t\rho=-\nabla\cdot j_\rho.
 \label{eq:intrinsic-current}
\end{align}
The divergence correction is indispensable when $M$ varies in space.
At $\rho=\pi$ the current is $\pi c$, so the well-posed forward equation
establishes invariance. When $c\ne0$ and all variables are even, the same
Gibbs density carries a stationary current and need not describe a thermal
equilibrium experiment. This distinction will reappear when the entropy
rate is separated into relaxation and maintained circulation.

\begin{theorem}[Thermal relaxation from a specified microscopic law]
\label{thm:intrinsic-microscopic-second-law}
Under the compact hypotheses above, let $\rho_0$ be a smooth strictly
positive probability density. The resulting densities satisfy
\begin{align}
 \frac{\dd}{\dd t}D(\rho_t\Vert\pi)
   &=-\theta\int\rho_t|\nabla\log(\rho_t/\pi)|_M^2\dd x,
 \label{eq:intrinsic-relative-entropy}\\
 \mathcal F[\rho]-\mathcal F[\pi]&=\theta D(\rho\Vert\pi),
 \qquad
 \mathcal F[\rho]=\int U\rho\dd x+\theta\int\rho\log\rho\dd x,
 \label{eq:intrinsic-free-energy}\\
 \frac{\dd}{\dd t}\mathcal F[\rho_t]
   &=-\theta^2\int\rho_t|\nabla\log(\rho_t/\pi)|_M^2\dd x\le0.
 \label{eq:orientation-free-energy-rate}
\end{align}
The circulation drops out of these identities. For $c=0$, with an
autonomous single thermal reservoir and the heat convention below, the
mean total entropy-production rate is $-\dot{\mathcal F}/T_{\mathrm{bath}}$.
For a maintained circulation, the relaxation rate and the total
entropy-production rate must be distinguished.
\end{theorem}

\begin{proof}
Uniform parabolicity on the compact torus preserves smoothness and
positivity, and justifies differentiating the entropy on every finite
interval. Set $f_t=\rho_t/\pi$. Mass conservation removes the derivative
of the linear term in $\rho\log\rho$, giving
\[
 D'(t)=-\int(\nabla\cdot j_{\rho_t})\log f_t\dd x
       =\int j_{\rho_t}\cdot\nabla\log f_t\dd x.
\]
Substitution of the current yields
\[
 D'(t)=\int\pi c\cdot\nabla f_t\dd x
          -\theta\int\rho_t|\nabla\log f_t|_M^2\dd x.
\]
The first integral is $-\int f_t\nabla\cdot(\pi c)\dd x=0$.
Next $\log\pi=-U/\theta-\log Z$ gives
$\mathcal F[\rho]=\theta D(\rho\Vert\pi)-\theta\log Z$ and
$\mathcal F[\pi]=-\theta\log Z$. This proves all three formulas.

For $c=0$, define the system entropy
$S_{\mathrm{sys}}=-k_B\int\rho\log\rho\dd x$ and the mean energy
$E=\int U\rho\dd x$. In autonomous relaxation with no applied work,
the first law reads $\dot Q_{\mathrm{bath}}=-\dot E$, with heat positive
into the reservoir. Hence
\[
 \dot S_{\mathrm{tot}}=\dot S_{\mathrm{sys}}
       +\dot Q_{\mathrm{bath}}/T_{\mathrm{bath}}
       =-\dot{\mathcal F}/T_{\mathrm{bath}}.
\]
The thermal noise calibration and this energy balance supply the physical
interpretation. They are independent of the entropy differentiation.
\end{proof}

\subsection{The Two Operator Decompositions}
\label{subsec:orientation-operators}

The Hilbert-space adjoint and physical reversal answer different questions.
The first uses an inner product weighted by the invariant law; the second
also uses the physical parity of the variables. On a common core define
\[
 L_{\mathrm s}=\tfrac12(L+L^{\dagger_\pi}),\qquad
 L_{\mathrm a}=\tfrac12(L-L^{\dagger_\pi}).
\]
These expressions are symmetric and skew symmetric on that core.
For \eqref{eq:intrinsic-oriented-generator},
\[
 L_{\mathrm s}f=\theta\pi^{-1}\nabla\cdot(\pi M\nabla f),
 \qquad L_{\mathrm a}f=c\cdot\nabla f.
\]
\[
 -\langle g,L_{\mathrm s}h\rangle_\pi
       =\theta\int\nabla g^{\mathsf T}M\nabla h\,\pi\dd x.
\]
In contrast, $(L-L^{\mathrm R})/2$ and $(L+L^{\mathrm R})/2$
are not generally skew symmetric and symmetric in $L^2(\pi)$.
For example, equilibrium kinetic Langevin dynamics has a nonzero
Hamiltonian transport operator, yet $L^{\mathrm R}=L$ under momentum
reversal. Its reversal defect vanishes while its Hilbert-space skew
part does not. Physical reversibility and Hilbert-space symmetry therefore
cannot be substituted for one another. They are not logically unrelated:
for all-even variables the physical reverse is precisely the weighted
adjoint.

Even Hilbert-space skew symmetry alone does not imply
$\langle Af,\log f\rangle_\pi=0$. The diffusion proof uses the additional
fact that $A=c\cdot\nabla$ is a derivation and preserves $\pi$:
\[
 (c\cdot\nabla)(f\log f)
      =(1+\log f)c\cdot\nabla f.
\]
For the skew-symmetric part of a jump generator this chain rule fails.
For instance, on three states with uniform $\pi$, let
\[
 A=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix},
 \qquad f=\tfrac37(1,2,4)^{\mathsf T}.
\]
Then $\pi f=1$ and direct multiplication gives
$\langle Af,\log f\rangle_\pi=(\log2)/7\ne0$.
Here $A$ is not itself a Markov generator, because some off-diagonal
entries are negative. It is the skew part of the valid generator
\[
 Q=\begin{pmatrix}-4&3&1\\1&-4&3\\3&1&-4\end{pmatrix},
 \qquad A=\tfrac12(Q-Q^{\mathsf T}),
\]
whose off-diagonal rates are positive and whose row and column sums
vanish. Thus the uniform reference is invariant. Jump-process entropy
contraction remains valid by data processing, but its differential
calculation cannot use this diffusion cancellation.

\subsection{What the Variational Principle Selects}
\label{subsec:orientation-variational}

Let $\mu_\rho=U+\theta\log\rho$, with a fixed reference volume understood
inside the logarithm. For smooth positive $\rho$, take currents in the
Hilbert space with norm squared $\int j^{\mathsf T}M^{-1}j/\rho$.
Completing the square yields
\begin{align}
 \mathscr R_\rho[j]
   &=\tfrac12\int\frac{j^{\mathsf T}M^{-1}j}{\rho}\dd x
                          +\int j\cdot\nabla\mu_\rho\dd x,
 \notag\\
   &=\tfrac12\int\frac{|j+\rho M\nabla\mu_\rho|_{M^{-1}}^2}{\rho}\dd x
                          -\tfrac12\int\rho|\nabla\mu_\rho|_M^2\dd x.
 \label{eq:intrinsic-rayleighian-square}
\end{align}
The unique minimizer is $j_{\mathrm d}=-\rho M\nabla\mu_\rho$.
There is no prescribed endpoint or prescribed $\partial_t\rho$ in this
instantaneous minimization. The transport $\rho c$ is added separately.
In other words, the principle selects the current that minimizes the
Rayleighian for the given density and mobility. It does not minimize
the quadratic dissipation term alone, which would select zero current,
and it does not prescribe an entire trajectory. Conservative transport
requires its own operator, particularly when momentum is retained.

Changing the sign of the entire linear term produces
$j=+\rho M\nabla(U+\theta\log\rho)$. Its continuity equation has a
negative diffusion tensor and cannot define a positive forward Markov
semigroup on arbitrary smooth densities. To test the positive maximum
principle, choose a smooth function with a negative-definite Hessian
at its maximum. On the period-one torus, for example,
\[
 \psi(x)=\sum_{i=1}^d\cos(2\pi(x_i-x_{0,i})),\qquad
 L_-\psi(x_0)=4\pi^2\theta\operatorname{Tr}M(x_0)>0.
\]
The drift term vanishes at $x_0$ and the negative diffusion coefficient
reverses the sign of the Hessian term. This contradicts the positive
maximum principle. A strict maximum alone would not ensure a strictly
positive generator value, since its Hessian could vanish. This observation concerns reversal of
the \emph{entire} dissipative current. Merely replacing $-M\nabla U$ by
$+M\nabla U$ while retaining positive noise still defines a diffusion on
the torus, but generally changes its invariant law and fails to dissipate
the original free energy. Reversing the force and reversing the entire
dissipative current are therefore different operations: the first
retains positive diffusion, whereas the second fails the maximum-principle
test above.

For all-even variables, the actual nonstationary reverse drift on a
window $[0,\tau]$ is
\begin{equation}
 b^{\leftarrow}_s=-b+2\theta\operatorname{div}M
                    +2\theta M\nabla\log\rho_{\tau-s}.
 \label{eq:orientation-reverse-drift}
\end{equation}
It has positive covariance $2\theta M$. At stationarity this becomes
$-c-M\nabla U+\theta\operatorname{div}M$; in particular the gradient
part is unchanged when $c=0$. Thus choosing a forward stochastic model
is not a proof that its stationary law breaks time reversal. Stationary
asymmetry is characterized by the declared generator, parity, and path
law; a relaxation direction can exist even when that asymmetry vanishes.

\subsection{Relaxation and Maintained Entropy Production}
\label{subsec:orientation-maintained}

In the all-even convention, assume the usual finite path-energy and
absolute-continuity conditions for a stationary reversal with external
forcing held fixed. The drift difference is $2c$. Girsanov's quadratic
cost per unit time is therefore
\begin{equation}
 e_{\mathrm{path}}=\frac1\theta\int\pi c^{\mathsf T}M^{-1}c\dd x.
 \label{eq:orientation-path-rate}
\end{equation}
For a nonstationary density, expansion of the current square gives
\begin{equation}
 \frac1\theta\int\frac{j_\rho^{\mathsf T}M^{-1}j_\rho}{\rho}\dd x
   =\theta\int\rho|\nabla\log(\rho/\pi)|_M^2\dd x
        +\frac1\theta\int\rho|c|_{M^{-1}}^2\dd x.
 \label{eq:orientation-rate-split}
\end{equation}
The cross term is proportional to
$\int\pi c\cdot\nabla(\rho/\pi)=0$.
The first term is $-D'(t)$. The second can remain positive at stationarity.
Multiplication by $k_B$ gives physical entropy units only when a thermal
force and reservoir balance have been supplied. With odd variables one
must instead use the parity-correct reverse law; Hamiltonian transport
must not be counted as dissipative by this all-even formula.
At $\rho=\pi$ the relaxation term is zero, whereas a nonzero smooth
circulation gives a positive maintained term. Mere weak convergence of
densities to $\pi$ does not by itself imply convergence of the
gradient-dependent dissipation. The displayed decomposition holds
under the stated model and reversal conditions.

\subsection{A Finite Model Separating the Statements}
\label{subsec:orientation-finite-model}

Take $U(x)=|x|^2/2$, $\theta=1$, $M=\operatorname{diag}(1,2)$, and
\[
 \Omega=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 B_\omega=-M+\omega\Omega,\qquad
 \dd X_t=B_\omega X_t\dd t+\sqrt{2M}\dd W_t.
\]
Although the theorem above was stated on the torus, this linear Euclidean
example is globally well posed and all Gaussian integrations are finite.
Since $B_\omega+B_\omega^{\mathsf T}+2M=0$, its invariant law is $N(0,I_2)$.
For $X_0\sim N(m_0,I_2)$, independent of future increments,
\begin{align}
 m_t&=e^{B_\omega t}m_0,\qquad
 D(\rho_t\Vert\pi)=\tfrac12|m_t|^2,
 \notag\\
 D'(t)&=-m_t^{\mathsf T}Mm_t,\qquad
 e_{\mathrm{path}}=\omega^2\operatorname{Tr}
      (\Omega^{\mathsf T}M^{-1}\Omega)=\tfrac32\omega^2.
 \label{eq:orientation-ou}
\end{align}
The covariance stays $I_2$ by its Lyapunov equation.
With $\omega=0$ the stationary law is reversible but nonequilibrium
means relax. With $\omega\ne0$, declaring both coordinates even gives
positive stationary path asymmetry. With the energy and mobility fixed, these cases show that relaxation
does not require generator-level reversal breaking. Moreover, a process
started at its invariant law has no change in its one-time density,
even when the circulating model has positive stationary path asymmetry.
The example separates these properties; it does not prove that every
pair of dynamical properties is logically independent.

\subsection{Physical Interpretation of the Two Starting Points}
\label{subsec:orientation-two-starts}

Returning to the distinction raised at the beginning of the section,
we can now state the physical meaning of the two starting points.
The primitive stochastic interpretation takes the complete generator,
temperature, parity, and physical clock as model inputs. Its microscopic
temporal asymmetry, when present, is tested by
\eqref{eq:orientation-reversal}; the free-energy theorem follows from
invariance and the positive diffusion form. The reservoir interpretation
instead derives a specific diffusion from a Hamiltonian model, preparation,
and ordered finite-time limits. Its scope is the specified reservoir class.

Neither interpretation requires a monotonic entropy along each sample
path. A relative-entropy inequality orders ensemble laws. Exact reversal
of a prepared Hamiltonian system retains hidden correlations, whereas a
new canonical preparation resets them. These facts explain why the
probability-law theorem can coexist with reversible microscopic trajectories
and with trajectory recurrence.

A common local relaxation direction also requires a common physical clock
if several sectors are to be compared. Positive calibrated clock changes
preserve their orientation, subject to the corresponding change of
stationary sampling law. Choosing such clocks is not a proof of a global
cosmological time function. The finite theory fixes the thermodynamic
implication once its physical inputs are declared; the origin of a
universal microscopic clock or a cosmological boundary condition remains
a separate physical question. The stochastic molecular framework
therefore supplies conditional thermodynamic statements that can be
tested within their specified physical preparations.

\section{Reduction of the dissipative current}
\label{sec:orientation-reduction}

Macroscopic measuring instruments typically record only a fraction of
the underlying microscopic motion. In molecular dynamics, for instance,
we often track a few characteristic slow variables of a large molecule,
while many atomic coordinates remain outside the observational window.
For the coordinate observations considered here, this loss of information
means that the observed probability current is obtained by projecting the
microscopic current and integrating over the hidden coordinates.

This raises a question that no static equilibrium density can answer on
its own: does minimizing a dissipative Rayleighian before observation
give the same current as minimizing its effective counterpart after the
hidden coordinates have been eliminated? The question concerns whether
coordinate reduction and variational current selection commute. If they
do not, the current predicted by the proposed reduced constitutive law
differs from the projection of the microscopic current. This is a
statement about ensemble currents, rather than an assertion that an
individual molecular trajectory minimizes a dissipation functional.

To address this question, we proceed in three steps. First, we solve the
contraction of a positive quadratic cost in finite dimensions. For a
specified observation map, this determines the effective mobility and
the unique minimizing lift. Second, we extend the calculation to current
fields on a product torus and identify the conditional force left by
hidden coordinates. Third, we derive the observed free-energy balance,
including both force and transport defects. A separate generator
condition then determines when the observed path law is autonomous and
Markovian. The distinction between these questions is essential: an
instantaneous variational identity does not determine the law of an
entire observed history.

\subsection{Quadratic cost contraction in finite dimensions}

Before considering current fields, it is useful to build a clear
algebraic picture. Let $\mathbb R^n$ be the microscopic current space,
and let $H=H^{\mathsf T}>0$ be its mobility matrix. The quadratic
cost of a current $J$ is $\tfrac12J^{\mathsf T}H^{-1}J$.
An $m\times n$ observation matrix $C$, with $m<n$, records $j=CJ$.
We require $C$ to have full row rank: every direction in the declared
observed current space can be represented by a microscopic current.

For a prescribed $j$, we minimize the quadratic cost over the fibre
$\{J:CJ=j\}$. This is a constrained variational problem; its solution
does not imply that an arbitrary microscopic current is the minimizing
lift. The next identity measures the difference exactly.

\begin{proposition}[Contraction of a positive quadratic cost]
\label{prop:orientation-finite-contraction}
The effective mobility and unique minimizing lift are
\begin{equation}
 H_{\mathrm{eff}}=CHC^{\mathsf T},\qquad
 J_* =HC^{\mathsf T}H_{\mathrm{eff}}^{-1}j.
 \label{eq:orientation-finite-lift}
\end{equation}
For every $J$ with $CJ=j$,
\begin{equation}
 \tfrac12J^{\mathsf T}H^{-1}J
 =\tfrac12j^{\mathsf T}H_{\mathrm{eff}}^{-1}j
       +\tfrac12(J-J_*)^{\mathsf T}H^{-1}(J-J_*).
 \label{eq:orientation-finite-square}
\end{equation}
\end{proposition}
\begin{proof}
For nonzero $v\in\mathbb R^m$, full row rank gives $C^{\mathsf T}v\ne0$,
so $v^{\mathsf T}H_{\mathrm{eff}}v>0$. The proposed lift has $CJ_*=j$.
Writing $J=J_*+K$ gives $CK=0$ and
$K^{\mathsf T}H^{-1}J_*=K^{\mathsf T}C^{\mathsf T}
H_{\mathrm{eff}}^{-1}j=0$. Expanding the square proves the identity
and uniqueness.
\end{proof}

The decomposition separates the cost needed to realize the measured
current from a nonnegative cost carried by unresolved directions.
The latter is lost when one retains only the minimum over the fibre;
it is not additional dissipation generated by observation. Nor is this
quadratic cost automatically a physical entropy-production rate: that
identification requires a thermally calibrated dynamical model.

The separation of costs does not automatically extend to driving
forces. If the microscopic force is the pullback $C^{\mathsf T}g$
of an observed force $g$, then
$J^{\mathsf T}C^{\mathsf T}g=j^{\mathsf T}g$ on every constraint fibre.
Consequently the contracted Rayleighian is
\[
 \inf_{CJ=j}\{\tfrac12J^{\mathsf T}H^{-1}J+
                 J^{\mathsf T}C^{\mathsf T}g\}
 =\tfrac12j^{\mathsf T}H_{\mathrm{eff}}^{-1}j+j^{\mathsf T}g.
\]
Its minimizer is $-H_{\mathrm{eff}}g$. For a general force $h$, the
unconstrained microscopic minimizer projects instead to $-CHh$.
Equality with the proposed thermodynamic current therefore requires the separate force-matching condition
$CH(h-C^{\mathsf T}g)=0$. Positive quadratic contraction alone does
not establish force compatibility.

When $C$ selects a coordinate block, $CHC^{\mathsf T}$ is the corresponding
mobility block. Its inverse is also the Schur complement obtained by
eliminating the unobserved block in $H^{-1}$. A Schur complement of a
mobility under a different constraint is a different operation; the
constraint must be stated before either formula is used.

\subsection{Contraction along hidden coordinates}

The linear calculation extends to current fields when observation
retains some coordinates and integrates out the others. Work on the product torus $\mathbb T^m_y\times\mathbb T^k_z$, and let
$P=(I_m,0)$ select the observed coordinates. Let $\rho(y,z)>0$ be smooth,
and let $M(y,z)=M(y,z)^{\mathsf T}$ be smooth and uniformly positive. Define
\[
 p(y)=\int\rho(y,z)\dd z,\qquad
 \overline M_\rho(y)=\frac1{p(y)}
       \int\rho(y,z)PM(y,z)P^{\mathsf T}\dd z.
\]
For a microscopic current $J(y,z)$, its observed current is
$j(y)=\int PJ(y,z)\dd z$. Let
\[
 \Phi_\rho[J]=\tfrac12\int
                 J^{\mathsf T}M^{-1}J/\rho\,\dd y\dd z.
\]

\begin{theorem}[Exact current contraction]
\label{thm:orientation-fibre-contraction}
For every smooth observed current $j$,
\begin{align}
 \inf_{\int PJ\,\dd z=j}\Phi_\rho[J]
   &=\tfrac12\int j^{\mathsf T}\overline M_\rho^{-1}j/p\,\dd y,
 \label{eq:orientation-fibre-cost}\\
 J_*(y,z)&=\frac{\rho(y,z)}{p(y)}
       M(y,z)P^{\mathsf T}\overline M_\rho(y)^{-1}j(y).
 \label{eq:orientation-fibre-lift}
\end{align}
The minimum is unique in the weighted current space. Moreover,
\[
 \Phi_\rho[J]-\Phi_\rho[J_*]
    =\tfrac12\int|J-J_*|_{M^{-1}}^2/\rho\,\dd y\dd z.
\]
\end{theorem}
\begin{proof}
Uniform positivity passes to $\overline M_\rho$. Integrating $PJ_*$
over $z$ gives $j$. For $K=J-J_*$, the constraint implies
$\int PK\,\dd z=0$. The cross term is
\[
 \int K^{\mathsf T}M^{-1}J_*/\rho\,\dd y\dd z
 =\int\left(\int PK\,\dd z\right)^{\mathsf T}
             \overline M_\rho^{-1}j/p\,\dd y=0.
\]
The same integration gives the stated cost of $J_*$.
Expansion and positivity finish the proof.
\end{proof}

This is an instantaneous contraction at a fixed density. Once $j$ is
chosen, its observed density derivative is $-\nabla_y\cdot j$;
no independently prescribed hidden density derivative is imposed. If a hidden derivative or an endpoint law is also
fixed, the admissible currents form a smaller set and the displayed
unconstrained lift need not be admissible. The theorem therefore gives an instantaneous optimum, rather than an
optimum over a prescribed density history. Path autonomy and memory
introduce further questions beyond this difference in admissible sets.

\subsection{The thermodynamic force left by hidden variables}

Instantaneous contraction determines the least quadratic cost at a
given joint density. It does not yet determine whether hidden variables
leave a residual force when only the observed density is specified.
Let $\pi(y,z)>0$ be the Gibbs reference density, and write
\[
 \bar\pi(y)=\int\pi(y,z)\dd z,\quad
 r(z\mid y)=\rho(y,z)/p(y),\quad s(z\mid y)=\pi(y,z)/\bar\pi(y).
\]
The exact relative-entropy chain rule is
\begin{equation}
 D(\rho\Vert\pi)=D(p\Vert\bar\pi)
       +\int p(y)D(r(\cdot\mid y)\Vert s(\cdot\mid y))\dd y.
 \label{eq:orientation-chain}
\end{equation}
It follows by inserting
$\log(\rho/\pi)=\log(p/\bar\pi)+\log(r/s)$ into the full integral.
Thus the full relative entropy equals the marginal mismatch plus an
average of the conditional mismatch. This decomposition also separates
the thermodynamic forces. Define the observed force and the residual
hidden force by
\begin{equation}
 g=\nabla_y\log(p/\bar\pi),\qquad
 R_\rho(y)=\int r(z\mid y)PM(y,z)
                   \nabla_{y,z}\log(r/s)\dd z.
 \label{eq:orientation-force-defect}
\end{equation}
The term $R_\rho$ is determined by the conditional densities and the
mobility. Given these quantities it can be computed directly; it is
not an entropy-production coefficient fitted after the calculation.
Estimating it from observations nevertheless requires information
about the hidden conditional distribution.

\begin{theorem}[Projected dissipation and its defect]
\label{thm:orientation-defect}
Suppose the smooth joint density evolves with current
\[
 J=\rho c-\theta\rho M\nabla\log(\rho/\pi),
 \qquad \nabla\cdot(\pi c)=0.
\]
Set $\bar c_\rho(y)=\int r(z\mid y)Pc(y,z)\dd z$.
Then the marginal current and marginal free-energy rate satisfy
\begin{align}
 j&=p\bar c_\rho-\theta p\overline M_\rho g-\theta pR_\rho,
 \label{eq:orientation-projected-current}\\
 \frac{\dd}{\dd t}\{\theta D(p\Vert\bar\pi)\}
   &=\theta\int p\bar c_\rho\cdot g\dd y
      -\theta^2\int p|g|_{\overline M_\rho}^2\dd y
      -\theta^2\int p\,g\cdot R_\rho\dd y.
 \label{eq:orientation-projected-rate}
\end{align}
If $\nabla_y\cdot(\bar\pi\bar c_\rho)=0$, then for every $0<\delta<1$,
\begin{equation}
 \frac{\dd}{\dd t}\{\theta D(p\Vert\bar\pi)\}
 \le-\theta^2(1-\delta)I_{\overline M_\rho}
       +\frac{\theta^2}{4\delta}
             \int p|R_\rho|_{\overline M_\rho^{-1}}^2\dd y,
 \label{eq:orientation-defect-bound}
\end{equation}
where $I_{\overline M_\rho}=\int p|g|_{\overline M_\rho}^2\dd y$.
\end{theorem}
\begin{proof}
Differentiate the logarithmic factorization:
\[
 \nabla_{y,z}\log(\rho/\pi)
       =P^{\mathsf T}g+\nabla_{y,z}\log(r/s).
\]
Projecting and integrating the current gives
\eqref{eq:orientation-projected-current}. Integration of the hidden
divergence on the torus gives $\partial_t p=-\nabla_y\cdot j$.
Differentiation of the marginal entropy therefore gives
$\theta\int j\cdot g$, which is \eqref{eq:orientation-projected-rate}.
Under the weighted-solenoidal condition the transport integral vanishes:
$\int p\bar c_\rho\cdot g
=\int\bar\pi\bar c_\rho\cdot\nabla(p/\bar\pi)=0$.
Finally,
\[
 |g\cdot R_\rho|
 \le |g|_{\overline M_\rho}|R_\rho|_{\overline M_\rho^{-1}}
 \le\delta|g|_{\overline M_\rho}^2
            +(4\delta)^{-1}|R_\rho|_{\overline M_\rho^{-1}}^2.
\]
Multiplying by $p\theta^2$ and integrating proves the estimate.
\end{proof}

Conditional equilibrium $r=s$ implies $R_\rho=0$.
In that case $\overline M_\rho=\int sPMP^{\mathsf T}\dd z$
depends on the reference law rather than on the evolving marginal.
Also $\bar\pi\bar c_\rho=\int\pi Pc\dd z$ is divergence-free after
integration over hidden coordinates. The marginal instantaneous
Rayleighian then agrees exactly with the contracted microscopic one.
Conditional equilibrium is a sufficient condition, not a necessary one:
the weaker projected force condition $R_\rho=0$ can also hold.
Neither condition is automatically preserved by the joint dynamics.
Conditional equilibrium is therefore not a one-time check that remains
valid throughout the experiment; its persistence needs a dynamical
argument.

For $\delta=1/2$ and compatible transport, integration gives the useful
finite-window bound
\[
 \theta D(p_\tau\Vert\bar\pi)
 +\frac{\theta^2}{2}\int_0^\tau I_{\overline M_{\rho_t}}\dd t
 \le\theta D(p_0\Vert\bar\pi)
 +\frac{\theta^2}{2}\int_0^\tau\!\int
           p_t|R_{\rho_t}|_{\overline M_{\rho_t}^{-1}}^2\dd y\dd t.
\]
This estimate quantifies the accuracy required of a proposed
conditional-equilibration or scale-separation argument. Once the
conditional force is controlled over the time window, its effect on
the observed balance is bounded explicitly.

\subsection{A balance including the transport defect}
\label{subsec:complete-observation-defect}

Theorem~\ref{thm:orientation-defect} isolates the conditional
thermodynamic force when the averaged transport preserves the observed
reference. That additional
transport condition is automatic at conditional equilibrium, but it need
not hold away from it. To treat both effects together, average the
transport against the reference conditional density first. Define
\begin{equation}
 \bar c_{\rm eq}=\int sPc\,\dd z,\qquad
 A_\rho=\bar c_\rho-\bar c_{\rm eq},\qquad
 B_\rho=R_\rho-\theta^{-1}A_\rho.
 \label{eq:complete-defect-definitions}
\end{equation}
Here $A_\rho$ is the transport change caused by replacing the reference
conditional density $s$ with the actual conditional density $r$.
The factor $\theta^{-1}$ converts this velocity contribution to the
units of $R_\rho$, so that $B_\rho$ combines the two effects in a
single current defect.
The subscript ${\rm eq}$ denotes averaging with the reference conditional
law. It does not assert that the joint process satisfies detailed balance:
the reference may carry a stationary current.

\begin{theorem}[Complete observed balance]
\label{thm:complete-observation-defect}
Under the smoothness, positivity and periodic hypotheses of
Theorem~\ref{thm:orientation-defect}, define
\[
 F_{\rm obs}=\theta D(p\Vert\bar\pi),\qquad
 I=\int p|g|_{\overline M_\rho}^2\dd y,\qquad
 E_B=\int p|B_\rho|_{\overline M_\rho^{-1}}^2\dd y.
\]
Then $\nabla_y\cdot(\bar\pi\bar c_{\rm eq})=0$, and
\begin{align}
 j&=p\bar c_{\rm eq}-\theta p\overline M_\rho g-\theta pB_\rho,
 \label{eq:complete-observed-current}\\
 F_{\rm obs}'&=-\theta^2I-\theta^2\int p\,g\cdot B_\rho\dd y.
 \label{eq:complete-observed-rate}
\end{align}
No condition on $\nabla_y\cdot(\bar\pi\bar c_\rho)$ is needed.
For every $0<\delta<1$,
\begin{align}
 F_{\rm obs}'&\le\theta^2(-I+\sqrt{IE_B}),
 \label{eq:complete-CS-bound}\\
 F_{\rm obs}'&\le-\theta^2(1-\delta)I+\frac{\theta^2}{4\delta}E_B,
 \label{eq:complete-Young-bound}\\
 F_{\rm obs}'&\le\frac{\theta^2}{4}E_B.
 \label{eq:complete-recovery-bound}
\end{align}
These are instantaneous statements. If the hypotheses and integrability
hold on $[0,\tau]$, then
\begin{align}
 F_{\rm obs}(\tau)-F_{\rm obs}(0)
 &\le\frac{\theta^2}{4}\int_0^\tau E_B(t)\dd t,
 \label{eq:complete-window-recovery}\\
 F_{\rm obs}(\tau)+\frac{\theta^2}{2}\int_0^\tau I(t)\dd t
 &\le F_{\rm obs}(0)+\frac{\theta^2}{2}\int_0^\tau E_B(t)\dd t.
 \label{eq:complete-window-dissipation}
\end{align}
\end{theorem}
\begin{proof}
Since $\bar\pi\bar c_{\rm eq}=\int\pi Pc\,\dd z$, integrate
$\nabla\cdot(\pi c)=0$ over the hidden torus. The integral of its hidden
divergence is zero. The remaining observed divergence is precisely
$\nabla_y\cdot(\bar\pi\bar c_{\rm eq})$. Substitute
$\bar c_\rho=\bar c_{\rm eq}+A_\rho$ in
\eqref{eq:orientation-projected-current} to obtain
\eqref{eq:complete-observed-current}. The reference is time independent
and mass is conserved, so differentiation and integration by parts give
\[
 F_{\rm obs}'=\theta\int j\cdot g\dd y,
 \qquad
 \int p\bar c_{\rm eq}\cdot g\dd y
 =\int\bar\pi\bar c_{\rm eq}\cdot\nabla_y(p/\bar\pi)\dd y=0.
\]
This proves \eqref{eq:complete-observed-rate}. Weighted
Cauchy--Schwarz gives
\[
 \left|\int p\,g\cdot B_\rho\dd y\right|
 \le\left(\int p|g|_{\overline M_\rho}^2\dd y\right)^{1/2}
      \left(\int p|B_\rho|_{\overline M_\rho^{-1}}^2\dd y\right)^{1/2}.
\]
Apply $uv\le\delta u^2+v^2/(4\delta)$ to get
\eqref{eq:complete-Young-bound}. For the last pointwise bound use
$-u^2+uv=v^2/4-(u-v/2)^2$ with $u=\sqrt I$ and $v=\sqrt{E_B}$.
Integration gives \eqref{eq:complete-window-recovery}; choosing
$\delta=1/2$ before integration gives
\eqref{eq:complete-window-dissipation}.
\end{proof}

In particular $E_B\le I$ is sufficient for instantaneous observed
monotonicity. The condition $B_\rho=0$ is stronger and is not necessary.
If $E_B(t)\le\varepsilon^2$ throughout a time window, the possible
increase is at most $\theta^2\varepsilon^2\tau/4$. This $\varepsilon$ measures a conditional current defect, with units
fixed by $E_B$. It is not automatically a memory time, a path-space
approximation error, or an error in a microscopic limit. Each of those
errors requires its own definition and estimate.
When $A_\rho=0$, $B_\rho=R_\rho$ and the previous force estimate is
recovered. Under the weaker transport condition of
Theorem~\ref{thm:orientation-defect}, its estimate in terms of $R_\rho$
continues to apply directly, whether or not $A_\rho$ vanishes.

\begin{corollary}[Bounds from conditional information]
\label{cor:complete-conditional-information}
Suppose additionally $M\ge\lambda I$ and $|Pc|\le C_c$ uniformly,
with $\lambda>0$. Put
\[
 H_{\rm cond}=\int pD(r\Vert s)\dd y,\qquad
 J_{\rm cond}=\int\rho|\nabla_{y,z}\log(r/s)|_M^2\dd y\dd z.
\]
Then for every $\eta>0$,
\begin{equation}
 E_B\le(1+\eta)J_{\rm cond}
       +\frac{2(1+\eta^{-1})C_c^2}{\theta^2\lambda}H_{\rm cond}.
 \label{eq:complete-conditional-information-bound}
\end{equation}
\end{corollary}
\begin{proof}
Fix $y$ and write $h=\nabla_{y,z}\log(r/s)$. For any $v\in\mathbb R^m$,
weighted Cauchy--Schwarz gives
\[
 |v\cdot R_\rho|^2
 =\left|\int r(P^{\mathsf T}v)^{\mathsf T}Mh\dd z\right|^2
 \le(v^{\mathsf T}\overline M_\rho v)\int r|h|_M^2\dd z.
\]
Take $v=\overline M_\rho^{-1}R_\rho$, treating $R_\rho=0$
separately, to obtain
$|R_\rho|_{\overline M_\rho^{-1}}^2\le\int r|h|_M^2\dd z$.
For the transport term, total variation and Pinsker's inequality give
\[
 |A_\rho|=\left|\int(r-s)Pc\dd z\right|
 \le C_c\int|r-s|\dd z\le C_c\sqrt{2D(r\Vert s)}.
\]
Since $\overline M_\rho\ge\lambda I$, integration yields
$\int p|A_\rho|_{\overline M_\rho^{-1}}^2\dd y
\le2C_c^2H_{\rm cond}/\lambda$.
Finally apply the Hilbert-space inequality
$|u-v|^2\le(1+\eta)|u|^2+(1+\eta^{-1})|v|^2$
to $B_\rho=R_\rho-A_\rho/\theta$ and integrate.
\end{proof}

The conditional Fisher term contains observed as well as hidden
derivatives. Small conditional entropy alone does not bound those
derivatives. A conditional logarithmic Sobolev inequality gives an
entropy bound by a Fisher quantity, not the reverse estimate needed
to discard $J_{\rm cond}$. The corollary therefore identifies the derivative control needed to
turn a conditional-equilibration assertion into a quantitative observed
balance. A small mismatch of conditional densities is not, by itself,
enough to make their thermodynamic forces close.

The factor $1/4$ is sharp for the stated information $I,E_B$. Equality in
the two inequalities requires $B_\rho=-2\overline M_\rho g$ in the
weighted space. An admissible diffusion realizes this equality at an
instant, as the next example shows. Thus the bound measures possible
observed recovery; it does not assert that a nonzero defect always causes
recovery or that the complete system violates its entropy balance.

\subsubsection{A transport defect with no conditional force defect}

The product-torus theorem also holds on Euclidean space when all displayed
integrals are finite and integration by parts has vanishing boundary
terms. The following Gaussian example has these properties. Set
$\theta=1$, $\pi=N(0,I_2)$, $M=I_2$, and
$c(y,z)=(\omega z,-\omega y)$ with $\omega\ne0$. Then
\[
 \nabla\cdot(\pi c)=\omega z(-y\pi)-\omega y(-z\pi)=0.
\]
The joint diffusion has drift
$(-y+\omega z,-z-\omega y)$ and noise $\sqrt2 I_2$.
For $\rho=N((m_1,m_2)^{\mathsf T},I_2)$,
$r=N(m_2,1)$ and $s=N(0,1)$ do not depend on $y$. Consequently
\begin{equation}
 R_\rho=0,\quad A_\rho=\omega m_2,\quad B_\rho=-\omega m_2,
 \quad F_{\rm obs}'=-m_1^2+\omega m_1m_2.
 \label{eq:transport-only-defect}
\end{equation}
The covariance stays equal to $I_2$, since the skew transport cancels
from the covariance equation. Meanwhile
$m_1'=-m_1+\omega m_2$ and $m_2'=-m_2-\omega m_1$, so
\[
 \frac{\dd}{\dd t}\frac{|m|^2}{2}=-|m|^2,
 \qquad I=m_1^2,\qquad E_B=\omega^2m_2^2.
\]
At $m_1=1,m_2=2,\omega=1$, the observed rate is $1=E_B/4$.
It is positive despite $R_\rho=0$, while the full rate is $-5$.
This example does not contradict Theorem~\ref{thm:orientation-defect}:
its additional condition fails because
$\partial_y(\bar\pi\bar c_\rho)=-\omega m_2y\bar\pi$.

\subsection{Connection with conditional mean-force estimates}
\label{subsec:conditional-mean-force-comparison}

The conditional-force term has a direct antecedent in effective molecular
dynamics. To make the comparison explicit, take $M=I$ and $c=0$, and let
$\pi=Z^{-1}e^{-U/\theta}$. Denote the potential of mean force by
$\mathcal A(y)=-\theta\log\int e^{-U(y,z)/\theta}\dd z$.
Differentiating its defining integral gives
\[
 \nabla_y\mathcal A=\int s\nabla_yU\dd z,
 \qquad \nabla_y\log s=-\theta^{-1}\nabla_yU+
                               \theta^{-1}\nabla_y\mathcal A.
\]
Normalization of $r$ gives $\int\nabla_y r\,\dd z=0$. Therefore
\begin{equation}
 \theta R_\rho
   =\int r\nabla_yU\dd z-\int s\nabla_yU\dd z.
 \label{eq:mean-force-defect-correspondence}
\end{equation}
Thus in this special case the defect is the instantaneous conditional
mean force minus its equilibrium counterpart, divided by $\theta$.
Legoll and Leli\`evre derive this mean-force discrepancy and a quadratic
entropy estimate in their conditional-expectation construction
\cite{LegollLelievre2010}. Vector coarse-graining and quantitative
relative-entropy and Wasserstein error estimates for Langevin and
overdamped Langevin dynamics are developed by Duong et al.
\cite{DuongEtAl2018}. The conditional-force square and Young estimate
are accordingly used here with their prior context. The present
formulation records the simultaneous current contraction, general
mobility, transport mismatch and separate requirement of path autonomy.
These distinctions specify the result used here, while the cited
works provide the earlier conditional mean-force and coarse-graining
estimates on which the comparison rests.

\subsection{The additional requirement for a Markov law}

A current identity alone does not identify the observed path law.
For an autonomous projected diffusion, a sufficient generator condition is
\begin{equation}
 L(f\circ P)=(\bar Lf)\circ P
 \quad\hbox{for all smooth }f,
 \label{eq:orientation-generator-closure}
\end{equation}
with a well-posed conservative martingale problem for $\bar L$.
For a coordinate projection this requires $Pb(y,z)=\bar b(y)$ and
$Pa(y,z)P^{\mathsf T}=\bar a(y)$, including the common physical clock.
The full martingale problem then gives
\[
 f(Y_t)-f(Y_0)-\int_0^t\bar Lf(Y_s)\dd s
\]
as a martingale in the full filtration. Because this expression is adapted
to the observed filtration, the tower property makes it a martingale there
as well. Uniqueness identifies the law of $Y=P X$ with the claimed Markov
diffusion. This proof establishes path-law closure, rather than only equality of
one-time Fokker--Planck equations. The stationary example in
Section~\ref{subsec:zero-defect-nonmarkov} explains why this extra step
is necessary even when the instantaneous defect vanishes.

\subsection{A hidden variable can restore observed relative entropy}

There is a simple counterexample to inferring marginal monotonicity from
full monotonicity. On $\mathbb R^2$, put
\[
 M_*=\begin{pmatrix}1&\alpha\\\alpha&1\end{pmatrix},
 \quad 0<|\alpha|<1,\quad
 \dd X_t=-M_*X_t\dd t+\sqrt{2M_*}\dd W_t.
\]
The stationary covariance is $I_2$. Start from $N((0,a)^{\mathsf T},I_2)$,
where $a\ne0$, and observe $Y=X_1$. Then
\[
 m_1(t)=-ae^{-t}\sinh(\alpha t),\qquad
 m_2(t)=ae^{-t}\cosh(\alpha t).
\]
The full entropy $D_{\mathrm{full}}=\tfrac12(m_1^2+m_2^2)$ decreases,
whereas
\begin{equation}
 D_Y(t)=\tfrac12a^2e^{-2t}\sinh^2(\alpha t)
 \label{eq:orientation-hidden-rebound}
\end{equation}
starts at zero and becomes positive. Here
$R_\rho=\alpha m_2$, $g=m_1$, and $\overline M_\rho=1$, so
\[
 D_Y'(t)=-m_1^2-\alpha m_1m_2.
\]
This agrees exactly with the defect formula. It shows why the instantaneous
marginal free energy can increase even though the complete process is a
reversible dissipative diffusion.

The same projection is not a scalar stationary Gaussian Markov process.
Its stationary covariance at lag $t\ge0$ is
$C(t)=e^{-t}\cosh(\alpha t)$. A centered scalar stationary Gaussian Markov
process with $C(0)=1$ must satisfy $C(t+s)=C(t)C(s)$: Gaussian regression
and conditional independence give this identity. Here the difference is
$e^{-(t+s)}\sinh(\alpha t)\sinh(\alpha s)$, which is nonzero for
positive $s,t$. Force defect and memory are therefore both visible in this exact
example. The same model displays an increase of marginal relative
entropy and a failure of the observed Markov property, with both
effects traced to the hidden coordinate.

\subsection{Zero defect does not establish autonomy}
\label{subsec:zero-defect-nonmarkov}

The hidden Gaussian model also distinguishes a statement about a density
from a statement about paths. Start that model at its stationary law
$N(0,I_2)$, rather than at the displaced law above. At every time
$\rho=\pi$, $r=s$, $R_\rho=0$ and $B_\rho=0$. The observed density is
constant and its relative entropy is zero. Nevertheless its stationary
covariance is $C(t)=e^{-t}\cosh(\alpha t)$, and
\begin{equation}
 C(2t)-C(t)^2=e^{-2t}\sinh^2(\alpha t)>0\qquad(t>0).
 \label{eq:zero-defect-nonmarkov-covariance}
\end{equation}
For a centered scalar stationary Gaussian Markov process, Gaussian
regression gives
$\mathbb E[Y_{s+t}\mid Y_s]=C(t)Y_s/C(0)$.
Taking its covariance with $Y_0$ and using the Markov property yields
$C(s+t)=C(s)C(t)/C(0)$. Equation
\eqref{eq:zero-defect-nonmarkov-covariance} violates this necessary
condition, since $C(0)=1$. Thus even zero defect throughout a stationary
experiment does not imply a Markov observed law. Changing the hidden
initial displacement while leaving the initial observed marginal fixed
also changes its later mean. Independence from hidden preparation is therefore stronger than
cancellation of a force at one evolving density. The preceding
displaced example shows that a defect can restore marginal relative
entropy; the stationary example shows that zero defect does not imply
Markovianity. Together they establish the need to check force matching
and path autonomy separately, rather than a general logical
independence theorem for arbitrary observations.

\subsection{Relation to microscopic dynamical entropy}
\label{subsec:mde-correspondence}

For comparison with Ding and Cates \cite{DingCates2025}, take the
dimensionless entropy convention $k_B=1$. For readers unfamiliar
with that construction, the comparison concerns the entropy functional
on matching model data. Their microscopic dynamical entropy has the form
\[
 S^{\rm md}=S_X^G-\beta\langle H_X\rangle+S_Y^\Omega(E).
\]
Suppose $\beta=\theta^{-1}$ is fixed, the effective energy used in that
definition is $H_X$, and the observed reference in the present calculation
is exactly $\bar\pi=Z_X^{-1}e^{-\beta H_X}$. Expansion gives
\[
 D(p\Vert\bar\pi)=\int p\log p\dd y+
          \beta\langle H_X\rangle+\log Z_X,
 \qquad
 S^{\rm md}=S_Y^\Omega(E)+\log Z_X-D(p\Vert\bar\pi).
\]
For fixed total energy and a fixed bath reference, the first two terms
in the last expression are constants. On this common reference the
complete-defect estimate implies, for the specified joint diffusion,
\[
 \frac{\dd S^{\rm md}}{\dd t}
 =\theta\left(I+\int p\,g\cdot B_\rho\dd y\right)
 \ge-\frac{\theta}{4}E_B.
\]
The correspondence is between functionals with the same energy and
reference measure. It does not identify the diffusion with the finite
Hamiltonian bath of Ding and Cates.
Different strong-coupling energies, varying temperatures, or changing
reference measures add terms and require a separate calculation.
The autonomy error in their microscopic construction likewise cannot be
identified with $E_B$ without a dynamical approximation theorem.

\subsection{Finite baths, exact memory and the limiting balance}
\label{subsec:finite-bath-entropy-scope}

There is a simple consistency check on every microscopic interpretation.
Let $\Phi_t$ be an invertible Hamiltonian flow preserving a reference
probability $\pi_{\rm tot}$, and let $\rho_0=f_0\pi_{\rm tot}$ with
finite relative entropy. The evolved density ratio is
$f_t=f_0\circ\Phi_{-t}$. A change of variables gives
\begin{equation}
 D((\Phi_t)_\#\rho_0\Vert\pi_{\rm tot})
   =\int f_0\circ\Phi_{-t}\log(f_0\circ\Phi_{-t})\dd\pi_{\rm tot}
   =D(\rho_0\Vert\pi_{\rm tot}).
 \label{eq:finite-hamiltonian-entropy-conservation}
\end{equation}
Observation can lower this entropy by data processing, but it does not
by itself make the observed entropy monotone in time. The reversible
oscillator and hidden Gaussian examples illustrate the distinction.
Disintegrating the reference over the observed coordinate identifies
the unobserved contribution as conditional relative entropy. A product
reference is a special case, not a requirement for this chain rule. If the full
Hamiltonian relative entropy is constant, a rise in the observed
relative entropy is balanced by a fall in that conditional term.

The bath construction takes its continuum-spectrum, short-memory and
small-mass limits in the stated order on finite time windows. The entropy
identity is proved for the resulting diffusion. Weak path convergence
alone does not imply convergence of relative entropy, its time
derivative or its dissipation. A transfer of a quantitative entropy
statement from a finite bath would additionally need convergence or
uniform integrability of the density ratios, control of the relevant
conditional gradients, and a stated time interval. Such estimates must
precede an interchange of a reservoir limit with an infinite-time limit.
Finite-system recurrence and effective-law contraction therefore refer
to different evolutions; a limiting theorem must specify their relation.

Within the declared diffusion class, the generator, Gibbs law, current
minimization, and entropy balance are connected by the stated proofs.
These results concern a specified preparation and effective evolution.
Whether a broader class of microscopic systems has the same limit,
and whether cosmological boundary data select a universal orientation,
are separate physical questions.

\subsection{Limits require an additional theorem}

The exact contractions above do not assert a general $\Gamma$-limit.
For a sequence of mobilities, density laws, or observation maps, a limiting
variational statement needs a specified topology, a liminf inequality,
a recovery sequence, and sufficient compactness to pass minimizers.
A limiting diffusion additionally needs tightness and identification of
its martingale problem. These obligations have different roles.

A conditional limiting argument can transfer an integrated entropy
balance when the required convergence is available. Suppose, for fixed times,
$\rho_t^n\Rightarrow\rho_t$ and $\pi_n\Rightarrow\pi$, with convergent
initial relative entropies, and
\[
 D(\rho_t^n\Vert\pi_n)+\int_0^t\mathcal D_n(\rho_s^n)\dd s
          \le D(\rho_0^n\Vert\pi_n).
\]
If the integrated dissipation has a liminf bound by a nonnegative limiting
functional, joint lower semicontinuity of relative entropy yields
\[
 D(\rho_t\Vert\pi)+\int_0^t\mathcal D(\rho_s)\dd s
          \le D(\rho_0\Vert\pi).
\]
Indeed, apply the liminf to the nonnegative left-hand terms and use the
convergence of the right-hand side. Equality of entropy derivatives
requires stronger convergence of the dissipation, not merely weak path
convergence. The Hamiltonian limits established later determine a
specific limiting generator; their entropy identity is then proved for
that limiting generator on its own regularity domain.

\section{Microscopic implementation and the emergence of a variational time direction}
\label{sec:microscopic-bridge30}

This section develops the reversible-reservoir interpretation introduced
in Section~\ref{sec:intrinsic-temporal-orientation}. The underlying Hamiltonian
equations retain their physical time-reversal symmetry. The effective
diffusion is obtained from a specified initial preparation and an
ordered reduction of the unresolved variables.

The appearance of a negative gradient drift does not by itself imply
stationary time-reversal breaking. The current-reduction results of
Section~\ref{sec:orientation-reduction} also show why a static
equilibrium density does not determine an autonomous observed law.
A microscopic realization must specify four related inputs: the
system--reservoir coupling, the initial conditional bath distribution,
the response spectrum, and the scales on which memory and momentum
are removed.

We use a system coupled to unresolved harmonic oscillators. Their
initial coordinates and momenta are sampled from a conditional
canonical law, while the full evolution remains Hamiltonian.
Eliminating the oscillators produces a memory force that records past
motion and a fluctuating force inherited from the bath preparation.
Their relation is derived before a memoryless approximation is made.

The mechanical starting point is Hamilton's stationary-action principle
for the total system--reservoir coordinates,
\[
 \delta\!\int_{t_0}^{t_1}
 \left[p\cdot\dot q+\sum_{a=1}^N P_a\dot x_a
       -H_N(q,p,x,P)\right]\dd t=0,
\]
where $(q,p)$ are the resolved variables, $(x_a,P_a)$ are the reservoir
coordinates and momenta, and $H_N$ is the total Hamiltonian specified
below. Configuration endpoints are fixed in the variation. This gives
Hamiltonian equations, which are reversible for the Hamiltonian used here;
the effective relaxation direction additionally uses the initial
preparation and retarded response. We first identify why these inputs
are needed, then construct the reservoir and take the limits in the
declared order. Throughout, $\theta=k_BT$, $G=G^{\mathsf T}>0$ is
friction, $K=G^{-1}$ is mobility, and $F$ denotes nonequilibrium
free energy rather than mechanical action or control cost.

\subsection{The logical target and the two variational signs}

An arbitrary reversible system may be uncoupled, periodic, or retain
persistent memory. Reversibility alone therefore does not guarantee
a particular coarse-grained behavior. The following elementary
calculation rules out, by an explicit counterexample, an unrestricted
inference from microscopic reversibility to monotone reduced entropy.

\begin{proposition}[A reversible system with recurring observed entropy]
\label{b30:prop:oscillator}
Consider $H(q,p)=(p^2+\omega^2q^2)/2$, $\omega>0$, and temperature
parameter $\theta>0$. Let $q_0\sim N(a,\theta/\omega^2)$ and
$p_0\sim N(0,\theta)$ be independent, with $a\ne0$. The observed
position law satisfies
\[
 D\!\left(\BridgeLaw(q_t)\middle\Vert N(0,\theta/\omega^2)\right)
 =\frac{\omega^2a^2}{2\theta}\cos^2(\omega t).
\]
It reaches zero and subsequently returns to its initial positive value.
The relative entropy of the full phase-space law against the canonical
phase-space law is constant.
\end{proposition}
\begin{proof}
Hamilton's equations give
\[
 q_t=q_0\cos(\omega t)+\frac{p_0}{\omega}\sin(\omega t),\qquad
 p_t=-\omega q_0\sin(\omega t)+p_0\cos(\omega t).
\]
The mean of $q_t$ is $a\cos(\omega t)$ and its variance is
$\theta\omega^{-2}(\cos^2+\sin^2)=\theta/\omega^2$.
For Gaussians with the same covariance, relative entropy is one half
the squared mean in the inverse covariance. This proves the formula.
The energy of the phase-space mean is
$[\omega^2a^2\cos^2+\omega^2a^2\sin^2]/2=\omega^2a^2/2$.
This is the excess energy over the centered canonical state; the
total expected energy also includes the constant thermal contribution
$\theta$. The covariance remains the canonical covariance, so the
full relative entropy is $\omega^2a^2/(2\theta)$ and is constant.
Equivalently, its constancy follows from the invertible Hamiltonian
flow preserving the canonical reference.
\end{proof}

This example shows that the observed law can return to its initial
state rather than follow a monotone relaxation. It motivates a closer
look at the dynamical information supplied by the variational sign.

\subsubsection{Two convex functionals of opposite sign and the selection of orientation}

To make the sign question explicit, consider two convex functionals
with opposite signs in their linear term. Let $K=K^T>0$ be a constant
mobility matrix, $\theta=k_BT$, and define the free energy and its
chemical potential, up to an irrelevant additive constant, by
\[
 F[\rho]=\int U\rho\dd q+\theta\int\rho\log\rho\dd q,
 \qquad \mu_\rho=U+\theta\log\rho.
\]
All logarithms in physical coordinates use a fixed reference volume;
writing $\log\rho$ suppresses only the resulting additive constant.
This constant does not change a functional derivative gradient or a
free-energy difference. For smooth positive densities and currents with
no boundary flux,
\[
 \partial_t\rho+\nabla\cdot j=0
 \quad\Longrightarrow\quad
 \dot F=\int j\cdot\nabla\mu_\rho\dd q.
\]
Define
\[
 \Phi_\rho[j]=\frac12\int\frac{j^TK^{-1}j}{\rho}\dd q,
 \qquad \mathscr R_\rho^\pm[j]=\Phi_\rho[j]\pm\dot F.
\]
The quadratic cost is the same in the two functionals. At a fixed
positive density it makes each functional strictly convex on the
weighted current space, although their linear terms have opposite
signs. Direct differentiation gives
\begin{equation}
 j_+=-\rho K\nabla\mu_\rho,\qquad
 j_-=+\rho K\nabla\mu_\rho.
 \label{b30:eq:two-signs}
\end{equation}
Consequently,
\[
 \dot F[j_+]=-\int\rho|\nabla\mu_\rho|_K^2\dd q,
 \qquad
 \dot F[j_-]=+\int\rho|\nabla\mu_\rho|_K^2\dd q.
\]
Positive definiteness makes the quadratic cost nonnegative and ensures
uniqueness. It does not select between these two signs. The free-energy
functional supplies an equilibrium reference, but it is also unchanged
when a history is read in the opposite direction. The sign in $\Phi+\dot F$ therefore specifies a dynamical orientation
when adopted as a constitutive principle. To connect that algebraic
choice to a physical process, we must also require a positive,
probability-preserving evolution. The next proposition excludes the
opposite constitutive branch as a forward diffusion; the subsequent
reservoir construction identifies the preparation and response that
produce the admissible branch.

\begin{proposition}[Why the opposite sign is not a forward diffusion]
\label{b30:prop:anti-diffusion}
The current $j_-$ in \eqref{b30:eq:two-signs} would give
\[
 \partial_t\rho=-\nabla\cdot(\rho K\nabla U)-\theta\nabla\cdot(K\nabla\rho).
\]
Its formal backward generator is
$L_-f=K\nabla U\cdot\nabla f-\theta K:D^2f$.
It cannot generate a conservative positive forward Markov semigroup on
an unrestricted smooth class of initial probability laws.
\end{proposition}
\begin{proof}
A positive Markov semigroup has the positive maximum principle: at a
global maximum $x_*$ of a function in its generator domain,
$Lf(x_*)\le0$. This follows by differentiating
$P_tf(x_*)\le f(x_*)$ at $t=0+$. Choose a smooth function with a strict
maximum at $x_*$, zero gradient there, and negative-definite Hessian.
Then $L_-f(x_*)=-\theta K:D^2f(x_*)>0$, a contradiction.
The same problem is visible for a Fourier mode of the backward heat
equation: its amplitude grows like $e^{\theta k^TKk\,t}$.
\end{proof}

This result explains why a probability-preserving diffusion with positive
noise covariance uses the dissipative sign in a chosen forward time.
It does not establish which temporal orientation the entire universe
must adopt. A time-reversed diffusion still has positive covariance;
its drift contains a density-dependent correction, computed in
Section~\ref{b30:sec:time-information}.

\subsubsection{Equilibrium does not uniquely determine the dynamics: circulation currents}

Even after fixing a positive diffusion covariance and a Gibbs invariant
law, the drift retains freedom. Equilibrium constrains the divergence
of the stationary current, rather than necessarily making that
current vanish. For constant
$K=K^T>0$, all smooth drifts of the form
\[
 b=-K\nabla U+\ell,\qquad \nabla\cdot(\pi\ell)=0,
 \qquad \pi=Z^{-1}e^{-U/\theta},
\]
preserve $\pi$, subject to a conservative realization and boundary
conditions. Their stationary current is $\pi\ell$, which need not vanish.
Its zero divergence preserves the density, but does not require every
flow line to be a closed orbit. For example, in dimension at least two, let $A^T=-A$ be a
constant matrix and choose $\ell=A\nabla U$. Then
\[
 \nabla\cdot(\pi A\nabla U)
 =-\frac\pi\theta\nabla U^TA\nabla U+\pi A:D^2U=0.
\]
For a regular density its current is
$j=-\rho K\nabla\mu_\rho+\rho\ell$. The extra contribution to
the free-energy rate also vanishes:
\[
 \int\rho\ell\cdot\nabla\mu_\rho\dd q
 =\theta\int\pi\ell\cdot\nabla(\rho/\pi)\dd q=0.
\]
Thus the same Gibbs reference law and even the same free-energy
dissipation identity need not select the pure gradient current.
The current variational principle specifies additional dynamical
structure. For the position-only diffusion with fixed constant $K$,
zero equilibrium current, equivalently detailed balance on the
regular conservative realization, sets $\ell=0$. Detailed balance
is stronger than invariance. In the proposed realization the
microscopic model and its preparation, rather than the equilibrium
density alone, supply that additional information. With momentum,
the appropriate reversal includes odd parity and cannot be replaced
by the position-only zero-current test.

\subsection{Exact elimination of a reversible Hamiltonian reservoir and the origin of memory}
\label{b30:sec:bath}

Equilibrium and covariance alone leave the drift undetermined. We now
specify the mechanical system whose reduction selects the required
drift. The resolved particle is linearly coupled to a Hamiltonian bath
of harmonic oscillators, an established construction in statistical
mechanics \cite{FordKacMazur1965,Zwanzig1973}.

This model gives an explicit mechanism for energy exchange through the
coupling forces. It contains no molecular collision law. At finite bath
size, the eliminated dynamics retains memory and can return energy or
information to the resolved system. A Markov description will require
the additional spectral limit and estimates developed below.

\subsubsection{Hamiltonian, variational assumptions, and conditional preparation}

Let $q,p\in\RR^d$, let the resolved mass be $m>0$, and let
$U\in C^3(\RR^d)$ satisfy
\begin{equation}
 \lambda I\le D^2U(q)\le\Lambda I,
 \qquad 0<\lambda\le\Lambda<\infty.
 \label{b30:eq:potential-class}
\end{equation}
Higher smoothness can be imposed for the later classical density
calculations. Bounded Hessian makes $\nabla U$ globally Lipschitz;
the lower bound supplies confinement and a finite canonical partition
function. This is a specific nonlinear class, not an arbitrary molecular
interaction with collisions or singular forces.

For reservoir oscillators $(x_a,P_a)\in\RR^2$, with masses $M_a>0$,
frequencies $\omega_a>0$, and coupling vectors $c_a\in\RR^d$, set
\begin{equation}
 H_N=\frac{|p|^2}{2m}+U(q)+
 \sum_{a=1}^N\left\{
 \frac{P_a^2}{2M_a}
 +\frac{M_a\omega_a^2}{2}
 \left(x_a-\frac{c_a^Tq}{M_a\omega_a^2}\right)^2\right\}.
 \label{b30:eq:hamilton-bath}
\end{equation}
The quadratic counterterm inside the square is essential. Without it,
integrating over the reservoir generally changes the resolved potential
and may even destroy stability. Expanding the square gives
\[
 \frac{M_a\omega_a^2x_a^2}{2}-x_ac_a^Tq
 +\frac{(c_a^Tq)^2}{2M_a\omega_a^2}.
\]
The counterterm compensates the static potential shift produced by
the linear coupling. Consequently the reduced equilibrium potential
can be checked directly by integration, rather than inferred from a
desired invariant density.

Once the mechanical model is fixed, its statistical interpretation
also requires a preparation protocol. Prepare the resolved state
with law $\nu_0(\dd q\dd p)$ and prepare the reservoir conditionally
on $q_0=q$. The shifted bath coordinates are
\[
 y_a=x_a-\frac{c_a^Tq}{M_a\omega_a^2}.
\]
The conditional reservoir law has density proportional to
\begin{equation}
 \exp\left[-\frac1\theta\sum_a
 \left(\frac{P_a^2}{2M_a}+\frac{M_a\omega_a^2y_a^2}{2}\right)\right].
 \label{b30:eq:bath-preparation}
\end{equation}
Equivalently, the $y_a(0)$ and $P_a(0)$ are independent centered Gaussians,
independent of $(q_0,p_0)$ in these shifted variables, with
\[
 \EE y_a(0)^2=\frac{\theta}{M_a\omega_a^2},\qquad
 \EE P_a(0)^2=M_a\theta.
\]
This puts the bath in conditional equilibrium at the preparation time.
The physical coordinates $x_a(0)$ are not independent of $q_0$.
An unshifted product preparation changes the initial transient and
adds the initial-slip force computed below. Conditional preparation
removes that particular term; it does not remove fluctuations,
eliminate all initial layers, or by itself establish a Markov limit.

\subsubsection{A static canonical limit from a finite-energy reservoir}

The canonical preparation has a further statistical-mechanical
interpretation. Integrating a specified microcanonical energy-shell
measure over a large harmonic bath yields a canonical resolved
marginal in the limit. This geometric calculation requires no entropy
monotonicity. It explains the limiting exponential weight for that
ensemble, rather than proving that every initial bath state thermalizes.

Introduce energy coordinates
$a_i=\sqrt{M_i}\omega_i y_i$ and $b_i=P_i/\sqrt{M_i}$.
The reservoir energy is $\tfrac12\sum_i(a_i^2+b_i^2)$.
The density of states of $N$ oscillators is, up to a positive constant,
\[
 \Omega_N(E)=E^{N-1}\mathbf1_{\{E>0\}}.
\]
This follows by differentiating the volume of a ball of radius
$\sqrt{2E}$ in $2N$ dimensions; its volume is proportional to $E^N$.
The linear coordinate Jacobian does not depend on $q$ because of the
counterterm and the shift used in \eqref{b30:eq:hamilton-bath}.

For a full microcanonical equilibrium at energy $E_N=N\theta$,
the resolved marginal is proportional to
\[
 \left(1-\frac{H_S(q,p)}{N\theta}\right)_+^{N-1},
 \qquad H_S=U(q)+|p|^2/(2m),
\]
after shifting the minimum of $U$ to zero. At each fixed resolved state,
this tends to $e^{-H_S/\theta}$. For $N\ge2$ its value is at most
$e^{-H_S/(2\theta)}$, because $\log(1-x)\le-x$ on $[0,1)$.
The upper bound is integrable under \eqref{b30:eq:potential-class}.
Dominated convergence therefore proves convergence of the normalizing
constants and of the marginal densities in $L^1$.

For an isolated harmonic bath at energy $E_B$, its kinetic temperature
parameter is $E_B/N$. At a fixed resolved state in the full
microcanonical ensemble, $E_B=E_N-H_S$; thus the conditional bath
temperature is $\theta-H_S/N$, rather than exactly $\theta$ at finite
$N$. If the derivative of the surface density-of-states entropy is
used instead, its temperature parameter is $E_B/(N-1)$ for $N>1$.
Both tend to $\theta$ at each fixed resolved state. The separate
fixed-bath-energy preparation used below has $E_B=N\theta$ exactly.
This equilibrium calculation derives the canonical limiting weight
from a specified uniform energy-shell ensemble; it does not derive
the choice of that ensemble from Hamilton's principle.

More generally, a reservoir entropy $S_B(E)=k_B\log\Omega_B(E)$ gives
\[
 \log\Omega_B(E-h)-\log\Omega_B(E)
 =-\frac h{k_BT}-\frac{h^2}{2k_BT^2C_B}+\text{higher terms},
\]
when the required derivatives exist, $C_B>0$, and $h$ is small compared
with the reservoir's energy scale. Here
$S_B'=1/T$ and $S_B''=-1/(T^2C_B)$. For the harmonic example the preceding
exact calculation replaces this expansion and its unquantified remainder.

\subsubsection{Canonical marginal decoupling before dissipation}

Before deriving the dynamical reduction, we check the static marginal
directly. Integration over each $x_a$ uses a translation and gives
\[
 \int_{\RR}\exp\left[-\frac{M_a\omega_a^2}{2\theta}
 \left(x_a-\frac{c_a^Tq}{M_a\omega_a^2}\right)^2\right]\dd x_a
 =\sqrt{\frac{2\pi\theta}{M_a\omega_a^2}}.
\]
The result is independent of $q$. The momentum integral is
$\sqrt{2\pi M_a\theta}$. Hence the full canonical law $\Pi_N$
has resolved marginal
\begin{equation}
 \pi_m(\dd q\dd p)=Z_m^{-1}
 \exp\left[-\frac{U(q)+|p|^2/(2m)}\theta\right]\dd q\dd p.
 \label{b30:eq:canonical-marginal}
\end{equation}
Integrating out $p$ gives $\pi(\dd q)=Z^{-1}e^{-U/\theta}\dd q$.
Thus the equilibrium marginal depends on $U$ and the temperature, with
the bath normalization absorbed into the partition function. This
does not make the physical bath coordinates independent of $q$, nor
does it put an arbitrarily prepared resolved state in equilibrium.
These are static integrations; they do not use a free-energy decay law.
We next eliminate the bath from the equations of motion to determine
how a nonequilibrium preparation evolves.

\subsubsection{Hamilton equations and the retarded solution}

Hamilton's equations from \eqref{b30:eq:hamilton-bath} are
\begin{align}
 \dot q&=p/m,\notag\\
 \dot p&=-\nabla U(q)+\sum_a c_a
 \left(x_a-\frac{c_a^Tq}{M_a\omega_a^2}\right),\label{b30:eq:hamilton-resolved}\\
 \dot x_a&=P_a/M_a,\qquad
 \dot P_a=-M_a\omega_a^2x_a+c_a^Tq.\notag
\end{align}
For finite $N$ these are globally well posed under
\eqref{b30:eq:potential-class}. The full flow preserves phase volume and
$H_N$. Its physical reversal changes $(p,P)$ to $(-p,-P)$ and leaves
$(q,x)$ unchanged.

Solving the oscillator equation with data at $0$ gives
\begin{equation}
 x_a(t)=x_a(0)\cos\omega_at
 +\frac{P_a(0)}{M_a\omega_a}\sin\omega_at
 +\int_0^t\frac{\sin\omega_a(t-s)}{M_a\omega_a}c_a^Tq_s\dd s.
 \label{b30:eq:oscillator-solution}
\end{equation}
The lower limit is a boundary condition: this is the solution in terms
of the prepared initial state. It has not been selected by minimizing
entropy production.

For $f(s)=c_a^Tq_s$, integration by parts gives
\[
 \int_0^t\frac{\sin\omega_a(t-s)}{M_a\omega_a}f(s)\dd s
 =\frac{f(t)-f(0)\cos\omega_at}{M_a\omega_a^2}
 -\int_0^t\frac{\cos\omega_a(t-s)}{M_a\omega_a^2}\dot f(s)\dd s.
\]
The endpoint term at $s=t$ cancels the counterterm in
\eqref{b30:eq:hamilton-resolved}. The endpoint at $0$ combines with
$x_a(0)$ to produce the centered variable $y_a(0)$.

\begin{theorem}[Exact generalized Langevin equation]
\label{b30:thm:exact-gle}
For the finite Hamiltonian model and conditional preparation above,
the resolved motion satisfies
\begin{equation}
 m\ddot q_t=-\nabla U(q_t)-\int_0^t\Gamma_N(t-s)\dot q_s\dd s+\eta_N(t),
 \label{b30:eq:gle}
\end{equation}
where
\begin{align}
 \Gamma_N(t)&=\sum_a\frac{c_ac_a^T}{M_a\omega_a^2}\cos\omega_at,
 \label{b30:eq:finite-kernel}\\
 \eta_N(t)&=\sum_a c_a\left[y_a(0)\cos\omega_at
 +\frac{P_a(0)}{M_a\omega_a}\sin\omega_at\right].
 \label{b30:eq:finite-noise}
\end{align}
The force $\eta_N$ is a stationary centered Gaussian process, independent
of the resolved initial state, with
\begin{equation}
 \EE[\eta_N(t)\eta_N(s)^T]=\theta\Gamma_N(t-s).
 \label{b30:eq:exact-fdr}
\end{equation}
\end{theorem}
\begin{proof}
Substitution of \eqref{b30:eq:oscillator-solution} and the integration-by-parts
identity proves \eqref{b30:eq:gle}. Independence removes the terms with
different oscillator indices and the mixed position--momentum terms in
the covariance. The remaining terms for oscillator $a$ are
\[
 \frac{\theta c_ac_a^T}{M_a\omega_a^2}
 [\cos\omega_at\cos\omega_as+\sin\omega_at\sin\omega_as]
 =\frac{\theta c_ac_a^T}{M_a\omega_a^2}\cos\omega_a(t-s).
\]
Summation gives \eqref{b30:eq:exact-fdr}. A centered Gaussian process is
determined by its covariance, so dependence on $t-s$ proves stationarity.
\end{proof}

This derives the fluctuation--dissipation relation for this reservoir
from its Hamiltonian and preparation. It is a more specific result than
assuming an Einstein relation after writing a Langevin equation. General
linear-response versions require their own hypotheses \cite{Kubo1966}.

If instead $x_a(0)$ is centered at zero independently of $q_0$, the same
calculation produces an additional force $-\Gamma_N(t)q_0$.
This initial-slip term must either be retained or removed by changing
the preparation. The proposed theorem removes it by the explicit
conditional law \eqref{b30:eq:bath-preparation}.

\subsubsection{What is positive, and what is not}

The even matrix kernel need not be positive at every nonzero time: a
cosine can be negative. Its positivity is covariance positivity. For any
vector-valued test function $v$,
\[
 \int\!\!\int v(t)^T\Gamma_N(t-s)v(s)\dd t\dd s
 =\frac1\theta\EE\left(\int v(t)^T\eta_N(t)\dd t\right)^2\ge0.
\]
Replacing this positive-type statement by the stronger assertion
$\Gamma_N(t)>0$ for every $t$ would be an error. Neither statement
implies a memoryless evolution or monotone reduced entropy at finite $N$.

For a prescribed deterministic velocity protocol $v$ on $[0,\tau]$,
the mean work of the retarded reservoir friction on the resolved
coordinate is
\begin{align*}
 W_{\rm fric}&=-\int_0^\tau\!\int_0^t
 v(t)^T\Gamma_N(t-s)v(s)\dd s\dd t\\
 &=-\frac12\int_0^\tau\!\int_0^\tau
 v(t)^T\Gamma_N(t-s)v(s)\dd s\dd t\le0.
\end{align*}
The second equality uses evenness and matrix symmetry of the kernel;
the sign uses the covariance identity, not an entropy inequality.
The centered random force does zero mean work against this prescribed
deterministic protocol. This is an equilibrium passivity statement
relative to an initially prepared retarded response. It does not
assert that instantaneous frictional power has a fixed sign at finite
memory, or that a randomly evolving coupled subsystem loses energy
monotonically. For its random velocity, the force and velocity become
correlated, and the fluctuating-force work cannot be dropped.

\subsubsection{The finite model stores the information that a Markov limit loses}

Let $f_t$ be the full evolved law and let $\nu_t$ be its resolved
phase-space marginal. Since the Hamiltonian flow is invertible and
preserves $\Pi_N$,
\begin{equation}
 D(f_t\Vert\Pi_N)=D(f_0\Vert\Pi_N).
 \label{b30:eq:full-kl-conserved}
\end{equation}
This follows by changing variables under the flow in the KL integral;
it holds whenever the initial relative entropy is finite. Disintegration
against the conditional canonical reservoir gives the exact chain rule
\begin{equation}
 D(f_t\Vert\Pi_N)=D(\nu_t\Vert\pi_m)+C_N(t),
 \label{b30:eq:conditional-information}
\end{equation}
where
\[
 C_N(t)=\int D\!\left(f_t(\dd B\mid s)\middle\Vert
                \Pi_N(\dd B\mid s)\right)\nu_t(\dd s)\ge0.
\]
Here $s=(q,p)$ and $B=(x,P)$. The initial preparation gives $C_N(0)=0$,
so
\begin{equation}
 D(\nu_t\Vert\pi_m)+C_N(t)=D(\nu_0\Vert\pi_m).
 \label{b30:eq:information-transfer}
\end{equation}
The conditional term includes reservoir disturbance and correlations
relative to its equilibrium conditional law. Because the canonical
reservoir coordinates depend on $q$, it should not automatically be
identified with ordinary mutual information in the original coordinates.

Equation~\eqref{b30:eq:information-transfer} bounds the marginal entropy by
its initial value but does not make it monotone in time. $C_N(t)$ can
increase and later decrease. A finite reservoir can return information
to the system. This exact accounting is the appropriate starting point
for discussing the relation between microscopic reversibility and
effective dissipation.

\subsection{Continuum limit of the bath spectrum and controlled Markov reduction}
\label{b30:sec:memory-limit}

The exact memory equation is not yet an overdamped Markov diffusion.
The latter requires selecting a bath spectrum and supplying a
convergence argument. A Lorentzian spectral weight is particularly useful because
its force covariance is exponential and its memory has a finite
Markovian realization. This choice is a model specification, not a
consequence of equilibrium alone.

\subsubsection{A bath spectrum with a computable memory kernel}

Let $G=G^T>0$ be the target friction matrix and $\varepsilon>0$ the
memory time. Specify the matrix-valued spectral weight
\begin{equation}
 S_\varepsilon(\omega)=\frac2\pi\frac{G}{1+\varepsilon^2\omega^2},
 \qquad \omega\ge0.
 \label{b30:eq:spectrum}
\end{equation}
The cosine transform identity gives
\begin{equation}
 \Gamma_\varepsilon(t)=\int_0^\infty S_\varepsilon(\omega)
             \cos(\omega t)\dd\omega
 =\frac G\varepsilon e^{-|t|/\varepsilon}.
 \label{b30:eq:exponential-kernel}
\end{equation}
In particular,
\[
 \int_0^\infty\Gamma_\varepsilon(t)\dd t=G,
 \qquad
 \int_{-\infty}^{\infty}\Gamma_\varepsilon(t)\dd t=2G.
\]
The factor of two is important. The causal memory convolution converges
to $G\dot q$, whereas the two-sided force covariance converges to
$2\theta G\delta$. Treating these two integrals as the same would
produce the wrong Einstein coefficient.

To realize the spectrum with finite baths, diagonalize $G$ and use
oscillators in each eigenvector direction. Approximate the positive
spectral measure in each direction by positive point masses $w_a$ at
frequencies $\omega_a>0$ and choose, for example, $M_a=1$ and
$c_a=\omega_a\sqrt{w_a}\,e_a$. Then
$c_ac_a^T/(M_a\omega_a^2)=w_ae_ae_a^T$, exactly the weight
required in \eqref{b30:eq:finite-kernel}. First let the frequency mesh tend
to zero on a bounded interval, then let its cutoff tend to infinity,
at a fixed $\varepsilon$.

\subsubsection{A sufficient Gaussian convergence argument}

Covariance convergence at individual times establishes only convergence
of finite-dimensional Gaussian distributions. It does not by itself
establish convergence in a continuous-path space. Add the following
explicit tightness condition for every fixed horizon $\tau$:
\begin{equation}
 \EE|\eta_N(t)-\eta_N(s)|^{2r}\le C_{\varepsilon,\tau,r}|t-s|^r,
 \qquad r>1.
 \label{b30:eq:gaussian-tightness}
\end{equation}
For the continuous spectral truncations this bound follows from
\[
 \EE|\eta(t)-\eta(s)|^2
 =2\theta\Tr[\Gamma_\varepsilon(0)-\Gamma_\varepsilon(t-s)]
 \le C_\varepsilon|t-s|.
\]
Truncation only removes a nonnegative contribution to the scalar
increment variance in each eigenvector direction. Gaussian moment
identities then give \eqref{b30:eq:gaussian-tightness}.

For a discrete frequency approximation, take mesh size at most one and
put each bin's exact positive spectral mass at a representative frequency.
For $h=t-s$, the estimate
\[
 |e^{i\omega_ah}-1|^2
 \le2|e^{i\omega h}-1|^2+2|\omega_a-\omega|^2h^2
\]
gives the same bound, uniformly along the mesh/cutoff sequence, up to
$C_\varepsilon h^2$. Together with convergence of the covariance this
proves tightness and weak convergence in $C([0,\tau];\RR^d)$.
The solution map of the Volterra equation is continuous under uniform
force convergence and $L^1$ kernel convergence on this finite interval:
subtract the two integral equations, use the Lipschitz constant of
$\nabla U$, and apply Gronwall's inequality. Thus the resolved paths
converge in law at fixed $m,\varepsilon$.

No assertion is needed that the infinite reservoir has a finite total
canonical energy. Typically it does not. The rigorous object is the
finite-bath sequence and its resolved finite-time limit. A normalized
infinite-dimensional Lebesgue density $e^{-H/\theta}$ must not be
introduced to bypass this issue.

\subsubsection{The same force limit from a microcanonical bath preparation}

The Gaussian bath variables in \eqref{b30:eq:bath-preparation} can be
replaced by a uniform conditional energy-shell preparation, keeping
the resolved nonequilibrium initial law independent of the standardized
bath variables. In the energy coordinates $(a,b)$, sample uniformly
on the sphere of radius $\sqrt{2N\theta}$ in $2N$ dimensions. This
preparation has fixed bath energy $N\theta$ and covariance $\theta I$,
so the finite-bath fluctuation--dissipation covariance
\eqref{b30:eq:exact-fdr} still holds exactly. Its force is not exactly
Gaussian at finite $N$.

Let $g_N$ be a standard Gaussian vector in $\RR^{2N}$.
The uniform sphere vector has the representation
\[
 \sqrt{2N\theta}\,\frac{g_N}{|g_N|}
 =R_N\sqrt\theta\,g_N,
 \qquad R_N=\frac{\sqrt{2N}}{|g_N|}\longrightarrow1
 \quad\hbox{in probability}.
\]
The last statement follows from $|g_N|^2/(2N)\to1$ in probability,
for example by its mean and variance. Since the exact reservoir force
is linear in $(a,b)$, this coupling gives
\[
 \eta_N^{\rm mc}=R_N\eta_N^{\rm can}.
\]
The Gaussian force sequence at fixed $\varepsilon$ is tight in
$C([0,\tau])$. Therefore
$|R_N-1|\norm{\eta_N^{\rm can}}_\infty\to0$ in probability;
independence of the two factors is not required. The microcanonical
and canonical preparations have the same limiting force process and,
by continuity of the Volterra solution map, the same resolved
finite-time limit. This is an explicit ensemble-equivalence argument
for the dynamical force, not just for one equilibrium marginal.

The energy-shell measure is singular relative to the finite canonical
bath density. Consequently the finite relative-entropy identity
\eqref{b30:eq:information-transfer}, which used a canonical conditional
preparation and finite initial KL, cannot be applied to this singular
ensemble with $C_N(0)=0$. One may use the canonical preparation for
that identity, or a finite-width energy shell with its nonzero initial
conditional relative entropy retained. The limiting diffusion's
entropy theorem is unaffected by this finite-ensemble distinction.
Also, an integrable harmonic bath is not claimed to drive every
arbitrary initial bath state to a microcanonical ensemble. The
uniform sphere law is a specified preparation.

\subsubsection{An exact exponential-memory realization}

Let $\eta^\varepsilon$ be the stationary Ornstein--Uhlenbeck force
\begin{equation}
 \dd\eta_t^\varepsilon=-\varepsilon^{-1}\eta_t^\varepsilon\dd t
       +\varepsilon^{-1}\sqrt{2\theta G}\dd W_t,
 \qquad
 \eta_0^\varepsilon\sim N(0,\theta G/\varepsilon).
 \label{b30:eq:colored-force}
\end{equation}
It is independent of the resolved initial state and has covariance
$\theta G\varepsilon^{-1}e^{-|t-s|/\varepsilon}$, equal to the
limiting force covariance derived from the Hamiltonian bath. Define
\[
 z_t^\varepsilon=\eta_t^\varepsilon
 -\int_0^t\frac G\varepsilon e^{-(t-s)/\varepsilon}
                         \frac{p_s^\varepsilon}{m}\dd s.
\]
Differentiation of the convolution gives the exact system
\begin{align}
 \dd q_t^\varepsilon&=p_t^\varepsilon\dd t/m,\notag\\
 \dd p_t^\varepsilon&=-\nabla U(q_t^\varepsilon)\dd t+z_t^\varepsilon\dd t,
 \label{b30:eq:drude}\tag{D}\\
 \dd z_t^\varepsilon&=-z_t^\varepsilon\dd t/\varepsilon
 -G p_t^\varepsilon\dd t/(m\varepsilon)
 +\sqrt{2\theta G}\dd W_t/\varepsilon.\notag
\end{align}
Here $z_0^\varepsilon=\eta_0^\varepsilon$. This stochastic embedding is
used because its law equals that of the Gaussian continuum reservoir
force. Starting by postulating \eqref{b30:eq:drude} without the preceding
Hamiltonian elimination would not constitute a microscopic derivation.

Its equilibrium density is proportional to
\begin{equation}
 \exp\left[-\frac1\theta\left(U(q)+\frac{|p|^2}{2m}
                  +\frac\varepsilon2 z^TG^{-1}z\right)\right].
 \label{b30:eq:extended-gibbs}
\end{equation}
The conservative coupling cancels in the energy derivative:
$(p/m)^Tz+\varepsilon z^TG^{-1}[-Gp/(m\varepsilon)]=0$.
The remaining $z$-OU part has covariance $\theta G/\varepsilon$.
The correct parity is $(q,p,z)\mapsto(q,-p,z)$; the force variable is
even. Thus the equilibrium embedding is reversible under this parity,
despite the appearance of a friction and a noise term.

\subsubsection{White-memory limit at a fixed positive mass}

\begin{theorem}[Controlled white-memory limit]
\label{b30:thm:white-memory}
Assume \eqref{b30:eq:potential-class}, fix $m>0$ and a finite horizon $\tau$,
and give $(q_0,p_0)$ finite second moments. Couple \eqref{b30:eq:drude} and
the kinetic Langevin equation
\begin{equation}
 \dd q_t=p_t\dd t/m,\qquad
 \dd p_t=-\nabla U(q_t)\dd t-Gp_t\dd t/m+\sqrt{2\theta G}\dd W_t
 \label{b30:eq:kinetic-limit}
\end{equation}
with the same initial resolved state and Brownian motion. Then
\[
 \EE\sup_{0\le t\le\tau}
 (|q_t^\varepsilon-q_t|^2+|p_t^\varepsilon-p_t|^2)\longrightarrow0.
\]
In fixed dimensionless coordinates a bound of order
$C_{m,\tau}\varepsilon[1+\log(1+\tau/\varepsilon)]$ is sufficient.
Its constant is not asserted to be uniform as $m\downarrow0$.
\end{theorem}

\begin{proof}
Multiplying the last equation of \eqref{b30:eq:drude} by $\varepsilon$
and integrating gives
\[
 \int_0^t z_s^\varepsilon\dd s
 =-G(q_t^\varepsilon-q_0)+\sqrt{2\theta G}W_t
       -\varepsilon(z_t^\varepsilon-z_0^\varepsilon).
\]
Therefore
\begin{equation}
 p_t^\varepsilon=p_0-\int_0^t\nabla U(q_s^\varepsilon)\dd s
 -G(q_t^\varepsilon-q_0)+\sqrt{2\theta G}W_t+r_t^\varepsilon,
 \quad r_t^\varepsilon=-\varepsilon(z_t^\varepsilon-z_0^\varepsilon).
 \label{b30:eq:memory-remainder}
\end{equation}
The same equation for \eqref{b30:eq:kinetic-limit} has zero remainder.

We first control the force maximum rather than replacing colored noise
by white noise pointwise. On $[0,\tau]$, a stationary OU process
\eqref{b30:eq:colored-force} satisfies
\begin{equation}
 \EE\sup_{t\le\tau}|\varepsilon\eta_t^\varepsilon|^2
 \le C\theta\norm{G}\varepsilon
       [1+\log(1+\tau/\varepsilon)].
 \label{b30:eq:ou-maximum}
\end{equation}
One direct proof partitions time into intervals of length
$\varepsilon$. The values at the endpoints have Gaussian tails with
variance $O(\varepsilon)$ after multiplication by $\varepsilon$.
A union bound over at most $2+\tau/\varepsilon$ endpoints yields an
expected squared maximum $O(\varepsilon\log(2+\tau/\varepsilon))$.
On one interval the OU increment is a deterministic decay plus a
Gaussian stochastic integral. After scaling time by $\varepsilon$,
the latter has a maximal tail bounded by
$C\exp[-u^2/(C\varepsilon)]$, obtained from the Brownian maximal
inequality after its deterministic time change. A second union bound
and integration of this tail give the same order for the interval
maxima. Summation over the fixed number of coordinate directions proves
\eqref{b30:eq:ou-maximum}.

The convolution representation of $z^\varepsilon$ gives
\begin{equation}
 \varepsilon\sup_{s\le t}|z_s^\varepsilon|
 \le\varepsilon\sup_{s\le t}|\eta_s^\varepsilon|
       +\frac{\varepsilon\norm{G}}m\sup_{s\le t}|p_s^\varepsilon|.
 \label{b30:eq:z-bound}
\end{equation}
Let $V(t)=\sup_{s\le t}(|q_s^\varepsilon|+|p_s^\varepsilon|)$.
The integral equations, linear growth of $\nabla U$, and
\eqref{b30:eq:z-bound} imply, with constants depending on $m,\tau,G,U$,
\[
 V(t)\le C\left(1+|q_0|+|p_0|+\sup_{s\le t}|W_s|
                       +\varepsilon\sup_{s\le t}|\eta_s^\varepsilon|\right)
       +C\int_0^tV(s)\dd s+C\varepsilon V(t).
\]
For sufficiently small $\varepsilon$, absorb the last term. Gronwall's
inequality, the Brownian maximal second moment, and \eqref{b30:eq:ou-maximum}
give $\sup_{\varepsilon\le\varepsilon_0}\EE V(\tau)^2<\infty$.
Equations \eqref{b30:eq:z-bound}--\eqref{b30:eq:memory-remainder} now imply
\[
 \EE\norm{r^\varepsilon}_\infty^2
 \le C_{m,\tau}\varepsilon[1+\log(1+\tau/\varepsilon)].
\]
Finally, subtract the zero-remainder equation, and use
$\delta q_t=\int_0^t\delta p_s\dd s/m$ and the Lipschitz bound on
$\nabla U$. A second Gronwall estimate gives
$\norm{\delta q}_\infty+\norm{\delta p}_\infty
\le C_{m,\tau}\norm{r^\varepsilon}_\infty$.
Taking squares and expectations proves the assertion.
\end{proof}

This proof derives both the damping sign and the matching white-noise
amplitude without assuming an entropy inequality. It also
explains why $\eta_t^\varepsilon$ itself has no finite pointwise white
noise limit: its stationary variance diverges like $1/\varepsilon$.
Only its time integral, or the resolved dynamics, has the stated limit.

\subsubsection{Physical meaning of friction positivity}

For a stationary force with integrable covariance $C(t)$ and the required
equilibrium symmetry, the Green--Kubo candidate is
\[
 G=\frac1\theta\int_0^\infty C(t)\dd t.
\]
For every $v\in\RR^d$,
\[
 v^TGv=\lim_{T\to\infty}\frac1{2\theta T}
 \EE\left(\int_0^T v^T\eta_s\dd s\right)^2\ge0.
\]
To verify the equality, expand the variance as
$2\int_0^T(T-u)v^TC(u)v\dd u$ and use integrability to pass to the
limit. Strict positivity requires nonzero zero-frequency fluctuation
power in every retained direction; it is not automatic. In the chosen
spectrum it is exactly the hypothesis $G>0$.
This gives a physical covariance origin for the positive metric. It
does not assign a temporal orientation to that metric by itself.

\subsection{Overdamped reduction and variational characterization}
\label{b30:sec:overdamped}

The white-memory limit retains momentum, whereas the present
Rayleighian describes an overdamped position law. Removing momentum
is therefore a second limiting step, with its own preparation and
estimate. Deleting $m\ddot q$ from the equation would miss the initial
momentum layer and does not justify that limit.

\subsubsection{Small mass with a thermally scaled initial momentum}

Set $K=G^{-1}$. Let $q_0$ have finite second moment and take
$p_0^m\sim N(0,m\theta I)$ independently. This momentum scaling keeps
the mean kinetic energy $d\theta/2$ finite and gives
$\EE|p_0^m|^2=dm\theta\to0$.

\begin{theorem}[Small-mass realization of the overdamped diffusion]
\label{b30:thm:small-mass}
Under \eqref{b30:eq:potential-class}, the position in
\eqref{b30:eq:kinetic-limit} converges, on every fixed $[0,\tau]$, to
the unique strong solution
\begin{equation}
 \dd Q_t=-K\nabla U(Q_t)\dd t+\sqrt{2\theta K}\dd W_t,
 \qquad Q_0=q_0.
 \label{b30:eq:overdamped-sde}
\end{equation}
With the coupling just specified,
$\EE\sup_{t\le\tau}|q_t^m-Q_t|^2\to0$.
\end{theorem}
\begin{proof}
Integrating the momentum equation gives the exact identity
\begin{equation}
 q_t^m=q_0-\int_0^tK\nabla U(q_s^m)\dd s
      +\sqrt{2\theta K}W_t-K(p_t^m-p_0^m).
 \label{b30:eq:small-mass-integral}
\end{equation}
We used $K\sqrt G=\sqrt K$, valid because $G$ is symmetric positive
definite. For a nonsymmetric friction, the noise matrix must be handled
separately; it is not obtained by this identity.

Variation of constants gives
\[
 p_t^m=\xi_t^m-\int_0^t e^{-G(t-s)/m}\nabla U(q_s^m)\dd s,
\]
where
\[
 \xi_t^m=e^{-Gt/m}p_0^m
          +\int_0^t e^{-G(t-s)/m}\sqrt{2\theta G}\dd W_s.
\]
The chosen $p_0^m$ makes $\xi^m$ stationary with covariance
$m\theta I$. The interval-maximal argument of
\eqref{b30:eq:ou-maximum}, now with correlation time proportional to $m$,
gives in fixed dimensionless units
\[
 \EE\sup_{t\le\tau}|\xi_t^m|^2
 \le Cm[1+\log(1+\tau/m)].
\]
If $g_0>0$ is the smallest eigenvalue of $G$, the convolution satisfies
\[
 \sup_{t\le\tau}\left|\int_0^t e^{-G(t-s)/m}\nabla U(q_s^m)\dd s\right|
 \le\frac m{g_0}\sup_{t\le\tau}|\nabla U(q_t^m)|.
\]
Linear growth of $\nabla U$ and \eqref{b30:eq:small-mass-integral} yield
a Gronwall bound on $\EE\sup|q^m|^2$, uniformly for sufficiently small
$m$, after the $Cm\sup|q^m|$ term is absorbed. Thus
\[
 \EE\sup_{t\le\tau}|p_t^m|^2
 \le C_\tau\{m[1+\log(1+\tau/m)]+m^2\}\longrightarrow0.
\]
Subtracting the integral equation for $Q$ from
\eqref{b30:eq:small-mass-integral} gives
\[
 |q_t^m-Q_t|\le\norm K\Lambda\int_0^t|q_s^m-Q_s|\dd s
            +\norm K(|p_t^m|+|p_0^m|).
\]
Gronwall and the preceding maximal estimate finish the proof.
\end{proof}

If a fixed nonzero initial momentum is used instead, the last term in
\eqref{b30:eq:small-mass-integral} can produce a nonvanishing initial
displacement during the momentum boundary layer. Uniform convergence
from the same initial position cannot then be asserted without a
modified statement. General state-dependent-friction limits have
additional drift terms \cite{Hottovy2015}; the constant-friction theorem
above avoids that extra complication.

\subsubsection{The order of limits is part of the theorem}

The proven construction has the order
\begin{equation}
 \lim_{m\downarrow0}\ \lim_{\varepsilon\downarrow0}\
 \lim_{\text{bath mesh}\downarrow0,\,\text{cutoff}\uparrow\infty}
           \BridgeLaw(q^{N,\varepsilon,m}_{[0,\tau]})
 =\BridgeLaw(Q_{[0,\tau]}).
 \label{b30:eq:ordered-limits}
\end{equation}
The inner bath limit is at fixed $\varepsilon,m$. The estimates for
the next limit may depend on $m$. The last limit uses the thermal
momentum scaling. These statements do not establish commutation of
limits, a simultaneous scaling for arbitrary parameter ratios, or
uniform convergence as $\tau\to\infty$. A diagonal sequence can be
chosen for each fixed finite-time weak-convergence criterion, but no
uniform physical rate follows merely from a diagonal argument.

Finite-bath recurrence is therefore not contradicted: a finite-time
reservoir limit is taken before an unbounded observation horizon.
Long-time and reservoir-size limits are consequently not interchanged
without an additional estimate.

\subsubsection{Generator, current, and equilibrium obtained from the limits}

Equation~\eqref{b30:eq:overdamped-sde} has generator
\[
 Lf=-K\nabla U\cdot\nabla f+\theta K:D^2f.
\]
Its forward equation and current are
\begin{equation}
 \partial_t\rho=-\nabla\cdot j_\rho,
 \qquad j_\rho=-\rho K\nabla U-\theta K\nabla\rho.
 \label{b30:eq:derived-current}
\end{equation}
The positive covariance $2\theta K$ fixes the sign of the second-order
term. The restoring drift was obtained from the Hamiltonian potential
and the retarded reservoir response. Neither sign was inferred from a
desired entropy-production inequality.

For $\pi=Z^{-1}e^{-U/\theta}$,
$\theta\nabla\pi=-\pi\nabla U$ gives $j_\pi=0$.
The globally Lipschitz drift defines a unique conservative diffusion;
the corresponding well-posed forward equation identifies $\pi$ as an
invariant probability. Equivalently, integration by parts gives
\[
 \int fLg\,\pi\dd q=-\theta\int\nabla f^TK\nabla g\,\pi\dd q
\]
on a suitable core, followed by the conservative realization. The
formal equation $L^*\pi=0$ alone is not substituted for that realization.

\subsubsection{The Rayleighian becomes a derived characterization}

For each fixed smooth positive density,
\[
 j_\rho=-\rho K\nabla(U+\theta\log\rho)
       =-\rho K\nabla\mu_\rho.
\]
Assume $\int\rho|\nabla\mu_\rho|_K^2\dd q<\infty$ and minimize
over the weighted Hilbert space of measurable currents with
$\int j^TK^{-1}j/\rho\dd q<\infty$. The linear term is continuous
on this space by Cauchy--Schwarz. No prescribed density derivative
or two-endpoint constraint is imposed in this instantaneous
constitutive minimum.
Completing the square gives
\begin{equation}
 \mathscr R_\rho[j]
 =\frac12\int\frac{|j+\rho K\nabla\mu_\rho|_{K^{-1}}^2}{\rho}\dd q
       -\frac12\int\rho|\nabla\mu_\rho|_K^2\dd q.
 \label{b30:eq:derived-rayleighian}
\end{equation}
The Hamiltonian reservoir reduction already determined $j_\rho$.
Equation~\eqref{b30:eq:derived-rayleighian} shows that the same current
uniquely minimizes $\Phi+\dot F$. In this microscopic realization,
the Rayleighian need not be an independent dynamical postulate.
This complements the mesoscopic route in which it is postulated and
its consequences are proved. Onsager--Rayleigh formulations and
free-energy gradient flows have established antecedents
\cite{Doi2011,JKO1998}.

\subsubsection{Free-energy identity and physical entropy balance}

Work on the class of smooth positive probability densities with finite
absolute energy and entropy integrals and with integrable current
boundary terms. One convenient initial class is a smooth bounded
positive perturbation of $\pi$ with controlled derivatives; the
corresponding diffusion and cutoff estimates justify the integrations.
If only weak convergence is available, use the appropriate entropy
inequality instead of silently asserting a differentiated identity.

Since $\log\pi=-U/\theta-\log Z$,
\[
 \theta D(\rho\Vert\pi)
 =\theta\int\rho\log\rho\dd q+\int U\rho\dd q+\theta\log Z.
\]
Also $F[\pi]=-\theta\log Z$. Thus
\begin{equation}
 F[\rho]-F[\pi]=\theta D(\rho\Vert\pi).
 \label{b30:eq:free-energy-identity}
\end{equation}
Using mass conservation and \eqref{b30:eq:derived-current},
\begin{align}
 \dot F
 &=\int\mu_\rho\partial_t\rho\dd q
   =\int\nabla\mu_\rho\cdot j_\rho\dd q\notag\\
 &=-\int\rho|\nabla\mu_\rho|_K^2\dd q
   =-\theta^2\int\rho|\nabla\log(\rho/\pi)|_K^2\dd q.
 \label{b30:eq:derived-dissipation}
\end{align}
No entropy sign was used to obtain the diffusion in the preceding
sections. Equation~\eqref{b30:eq:derived-dissipation} is now a consequence.
Positivity of $K$ and connectedness imply that a vanishing integrand
forces $\rho=\pi$.

For an autonomous system in contact with one isothermal reservoir and
no work input, declare heat into the reservoir by
$\dot Q_{\rm bath}=-\dd\EE U/\dd t$ after the kinetic reduction.
Let $S_{\rm sys}=-k_B\int\rho\log\rho$. Then direct algebra yields
\begin{equation}
 \dot S_{\rm sys}+\frac{\dot Q_{\rm bath}}T
 =-\frac{\dot F}T
 =k_B\theta\int\rho|\nabla\log(\rho/\pi)|_K^2\dd q\ge0.
 \label{b30:eq:physical-balance}
\end{equation}
The use of $Q/T$ as reservoir entropy assumes the isothermal reservoir
limit. It is not an exact assertion that a finite disturbed oscillator
bath remains in equilibrium. Before the small-mass reduction, the
resolved energy is $U+|p|^2/(2m)$ and the corresponding kinetic entropy
dissipation acts in momentum. These two balances must not be mixed.

For the kinetic SDE, the Stratonovich energy identity is
\[
 \dd\left(U(q)+\frac{|p|^2}{2m}\right)
 =\frac{p^T}m\left(-\frac{Gp}m\dd t+\sqrt{2\theta G}\circ\dd W_t\right).
\]
The equivalent It\^o mean energy rate contains
$\theta\Tr(G)/m$ in addition to $-\EE[p^TGp]/m^2$.
The fluctuation term compensates friction at equilibrium; friction alone
must not be interpreted as positive stationary total entropy production.

\subsubsection{Two extensions requiring different statements}

\paragraph{Position-dependent mobility.}
For an isothermal symmetric $K(q)$, the Gibbs-preserving It\^o drift is
\begin{equation}
 b_i(q)=-K_{ij}(q)\partial_jU(q)+\theta\partial_jK_{ij}(q).
 \label{b30:eq:noise-induced-drift}
\end{equation}
Indeed the current is
$J_i=b_i\rho-\theta\partial_j(K_{ij}\rho)
=-K_{ij}(\rho\partial_jU+\theta\partial_j\rho)$.
Leaving out the second term in \eqref{b30:eq:noise-induced-drift} leaves
an unwanted current $-\theta\pi\,\partial_jK_{ij}$ at $\pi$.
Thus a state-dependent-friction generalization needs an additional
limit theorem, not a symbol replacement in the constant-matrix proof.

\paragraph{A periodic configuration space.}
The linear coupling $c_a^Tq$ in \eqref{b30:eq:hamilton-bath} is globally
defined on $\RR^d$, not on $\mathbb T^d$. Therefore this microscopic
realization directly supports the confined Euclidean model above. It
does not establish a microscopic realization on a torus. Such a
realization needs periodic coupling functions,
or a separately defined lifted/quotient model, and its own limiting
calculation. Section~\ref{b30:sec:torus-realization} supplies that calculation
using periodic paired couplings and a separate fixed-mass convergence
estimate. The Euclidean and periodic proofs therefore keep their distinct
couplings and hypotheses.

\subsection{Where the effective time direction enters}
\label{b30:sec:time-information}

The sign question can now be answered explicitly. The positive
metric is generated by equilibrium force fluctuations. The free-energy
reference is generated by the canonical marginal. Their positivity and
static form do not alone orient time. The effective orientation arises
when initial preparation is propagated by a retarded response and the
reservoir memory is removed in a specified forward description.

\subsubsection{Physical inputs and their consequences}

The inputs in the microscopic realization are:
\begin{enumerate}
\item A reversible Hamiltonian, specified potential, and resolved
system--reservoir split.
\item A conditional canonical reservoir distribution at the preparation
time and an independently specified nonequilibrium resolved distribution.
\item A reservoir spectrum with a positive integrated response and a
finite correlation time, followed by the stated scale limits.
\item Evolution from the preparation time using the retarded oscillator
solution, with no separately arranged future system--reservoir correlations.
\item The choice of retained variables and the time resolution at which
a Markov description is asserted.
\end{enumerate}
The drift, diffusion coefficient, current, Rayleighian characterization,
and entropy inequality are consequences for this model. Temperature,
spectral shape, preparation, and the resolved variables remain physical
inputs. Describing these inputs as if they had all been deduced from
equilibrium would create a new unsupported claim.

\subsubsection{The reverse experiment has a different preparation}

At a later time $\tau$, the full state is
$f_\tau=\Phi_\tau{}_*f_0$. A reversed microscopic experiment starts
from $\Theta_*f_\tau$. It contains the reservoir conditional
disturbance measured by $C_N(\tau)$ in
\eqref{b30:eq:conditional-information}. It generally does not have the
fresh conditional canonical bath preparation used at $0$.
Resetting the bath to that canonical conditional law discards the
information needed for exact reversal. This is a physically specified
change of preparation, not a contradiction in Hamiltonian mechanics.

An equilibrium bath by itself is time-reversal symmetric. If the full
initial preparation is invariant under $\Theta$, an even resolved
observable has the same law at $t$ and $-t$ under the exact reversible
flow. Thus a prepared nonequilibrium state at a distinguished time
does not identify an absolute orientation of all microscopic time.
It can support relaxation away from that preparation time in either
temporal direction when the two experiments are posed with the
corresponding boundary data. A cosmological initial-condition theory
or a fundamental time-asymmetric law is an additional problem.

\subsubsection{Why reverse diffusion is not anti-diffusion}

For the derived overdamped SDE with $b=-K\nabla U$ and covariance
$2\theta K$, use smooth positive densities on $[0,\tau]$ for which
the score and the reversed SDE are well defined, nonexplosive, and
in the uniqueness class of the forward equation. The nonstationary
time reverse over $[0,\tau]$ then has drift
\begin{equation}
 b_s^R(q)=-b(q)+2\theta K\nabla\log\rho_{\tau-s}(q).
 \label{b30:eq:reverse-drift}
\end{equation}
The reversed initial law is $\rho_\tau$. Its diffusion covariance
remains $2\theta K$, and its current is
\[
 b_s^R\rho_{\tau-s}-\theta K\nabla\rho_{\tau-s}
 =-b\rho_{\tau-s}+\theta K\nabla\rho_{\tau-s}
 =-j_{\rho_{\tau-s}}.
\]
This verifies the reversal at the level of the continuity equation.
For path-law reversal, the same formula follows from the reversed
transition density
$p(s,x;t,y)\rho_s(x)/\rho_t(y)$ by expanding its conditional
first and second moments; regularity is needed for this expansion.
A reversed one-time density equation alone would not determine a
path law without the Markov and uniqueness hypotheses.
At equilibrium, $\nabla\log\pi=-\nabla U/\theta$, so $b^R=b$.
Away from equilibrium the reverse drift depends on the forward
marginal family and generally differs from the original autonomous
drift. Merely changing $K\nabla U$ to its negative while retaining the
same score term would not describe this reversal.

The equilibrium-preserving Markov-inverse obstruction has a precise
meaning. If $D(\rho_\tau\Vert\pi)<D(\rho_0\Vert\pi)$,
no positive Markov kernel $R$ can simultaneously satisfy
$\pi R=\pi$ and $\rho_\tau R=\rho_0$, because
\[
 D(\rho_0\Vert\pi)=D(\rho_\tau R\Vert\pi R)
 \le D(\rho_\tau\Vert\pi)<D(\rho_0\Vert\pi).
\]
This does not exclude a reverse experiment with a changed drift,
reservoir correlations, control, or preparation. It identifies which
information-losing reduced operation cannot be undone within the same
equilibrium-preserving Markov class.

\subsubsection{Recurrence and the order of the physical limits}

For every finite $N$, \eqref{b30:eq:hamilton-bath} has a finite canonical
invariant probability. Poincar\'e recurrence applies to almost every
microscopic state under the usual measure-preserving-flow formulation.
This prevents a claim of irreversible settling of almost every full
trajectory. Recurrence alone does not rule out mixing or weak
convergence of observed probability laws: recurrent measure-preserving
systems can be mixing. In the completely quadratic finite model the
resolved means are finite sums of oscillatory normal modes, providing
an explicit obstruction to a universal monotone relaxation claim.
The oscillator example in Proposition~\ref{b30:prop:oscillator} displays
the simplest such information return. A large number of finite
oscillators alone is not a proof of a Markov entropy law.

The reservoir limit in \eqref{b30:eq:ordered-limits} compares resolved paths
on a fixed finite horizon. The final Markov diffusion has an entropy
contraction theorem on its own state space. The two statements are
compatible. They do not provide an estimate that a fixed finite bath
agrees with the Markov model through its recurrence time. Discarded information can return
before the ideal reservoir limit is appropriate.

\subsubsection{Equilibrium reversibility is a required check}

A model cannot explain an irreversible stationary heat current in a
single equilibrium reservoir merely by displaying nonzero friction.
At the canonical law the thermodynamic entropy-production rate in
\eqref{b30:eq:physical-balance} is zero. The overdamped gradient diffusion
is reversible; the kinetic and exponential-memory embeddings are
reversible with the declared odd momentum parity. This check prevents
a false identification of dynamical damping with positive stationary
total entropy production.

\subsubsection{Exact memory criterion for information loss}

For the finite prepared Hamiltonian model, define a reduced transition
kernel by preparing a fresh conditional canonical bath at $0$, evolving
the full system for time $t$, and observing the resolved state. Each
such kernel preserves $\pi_m$, because a full canonical preparation
evolves to the same full canonical law. However, in general
\[
 K_{s+t}\ne K_sK_t.
\]
The right side inserts a fresh preparation between the two intervals;
the left side retains the correlations created during the first
interval. The difference explains why data processing yields
$D(\nu_0K_t\Vert\pi_m)\le D(\nu_0\Vert\pi_m)$ for every $t$,
but does not yield monotonicity between arbitrary two later times.
The Markov limit is a substantive replacement of these correlated
reduced maps by a semigroup, justified here by an explicit scale limit.

\subsubsection{Initial layers and two-sided preparation}

For a finite bath in the conditional equilibrium preparation, the
instantaneous conditional mean reservoir force at $0$ is zero. The
initial resolved derivative is Hamiltonian, and the first derivative
of its phase-space relative entropy is zero under regularity.
An effective Markov friction can have a nonzero initial dissipative
derivative for an initially nonequilibrium momentum law. Similarly,
the position entropy for a displaced thermal kinetic Gaussian has
zero derivative at $0$ for every positive mass, whereas its overdamped
limit has a strictly negative initial derivative.
There is no contradiction: uniform path or density convergence does
not justify interchanging the derivative at $0$ with a singular limit.
The memory and momentum layers are precisely where that interchange
fails. Any stronger derivative-convergence claim needs a separate
estimate away from $0$ or a matched initial-layer analysis.

This distinction can also be seen in a two-sided preparation. In the
harmonic example with an even thermal momentum law, the exact position
mean is even in microscopic time. Its overdamped mean on the two
outgoing branches tends to $a_0e^{-k|t|/g}$. The limiting function has
a cusp at the preparation time, although each finite-mass mean has
zero derivative there. Each outgoing branch can be described by a
forward relaxation equation in its own elapsed time. Neither branch
establishes a preferred absolute orientation of the full time axis.

\subsection{Deriving the variational sign from a drift-change cost}
\label{b30:sec:cost}

The microscopic calculation explains how the forward stochastic law
arises. A second calculation explains why its current minimizes the
particular Rayleighian used below. The appropriate object is a
dimensionless relative-entropy cost between diffusion laws. It is not
the real-time Hamilton action or an unqualified Onsager--Machlup
path-density formula.

\subsubsection{Admissible changes of drift}

Use the already derived reference diffusion
\[
 \dd X_t=b(X_t)\dd t+\sqrt{2\theta K}\dd W_t,
 \qquad b=-K\nabla U,
\]
on a fixed $[0,\tau]$, with an assigned initial law. Consider a changed
law $Q$ with an additional drift $v_t$ adapted to the canonical
filtration of the observed diffusion path. Work first with bounded
drifts satisfying the usual Girsanov martingale condition, and with
enough regularity for the expectations below. The diffusion covariance
is unchanged. Girsanov's formula then gives
\begin{equation}
 D(Q\Vert P)=\frac1{4\theta}
       \EE_Q\int_0^\tau v_t^TK^{-1}v_t\dd t.
 \label{b30:eq:girsanov-cost}
\end{equation}
To see the factor, write the Brownian drift change as
$(\sqrt{2\theta K})^{-1}v$. The expectation of the stochastic
integral in the logarithmic likelihood vanishes under $Q$, leaving
one half its squared norm. Hence the factor is $1/(4\theta)$.
If the initial law is changed as well, add its initial relative
entropy. Formula~\eqref{b30:eq:girsanov-cost} does not apply to a change
of diffusion covariance through the same argument.

\subsubsection{Density and current determine the optimal Markov drift}

Let $\rho_t$ denote the marginal density under $Q$ and define
$\bar v_t(x)=\EE_Q[v_t\mid X_t=x]$. For a smooth vector test field,
the expected Stratonovich current is
\[
 j_t=(b+\bar v_t)\rho_t-\theta K\nabla\rho_t.
\]
This follows either from the forward equation or by converting the
Stratonovich test integral to It\^o form and integrating its
$\theta K:DF$ correction by parts. Consequently
\[
 \bar v_t=\frac{j_t-j_{\rho_t}}{\rho_t},\qquad
 j_\rho=b\rho-\theta K\nabla\rho.
\]
Conditional Jensen's inequality in \eqref{b30:eq:girsanov-cost} gives
\begin{equation}
 D(Q\Vert P)\ge\mathcal A[\rho,j]
 :=\frac1{4\theta}\int_0^\tau\!\int
       \frac{|j-j_\rho|_{K^{-1}}^2}{\rho}\dd x\dd t.
 \label{b30:eq:current-cost}
\end{equation}

For a prescribed smooth positive history $(\rho,j)$ satisfying the
continuity equation, suppose
$u=(j-j_\rho)/\rho$ is bounded and uniformly Lipschitz in space,
and that the displayed density is in the uniqueness class of its
forward equation. The Markov-controlled diffusion with additional
drift $u(t,X_t)$ has exactly these marginals and current, by uniqueness
of that forward equation. It attains equality in both Jensen and
\eqref{b30:eq:girsanov-cost}. Thus \eqref{b30:eq:current-cost} is the exact
minimum entropy cost among this declared class of admissible drift
changes. Extending it to unbounded controls requires martingale and
uniform-integrability estimates, not just a formal substitution.

This derivation proves a precise variational statement without
claiming that a single realized Brownian trajectory minimizes an
ordinary differentiable-path action. A typical trajectory is not
differentiable. The current is an ensemble object.

\subsubsection{Expansion gives the sign in the Rayleighian}

Because $j_\rho=-\rho K\nabla\mu_\rho$, the numerator in
\eqref{b30:eq:current-cost} is $|j+\rho K\nabla\mu_\rho|_{K^{-1}}^2$.
Expanding gives
\begin{align}
 \frac{|j+\rho K\nabla\mu_\rho|_{K^{-1}}^2}{\rho}
 &=\frac{|j|_{K^{-1}}^2}{\rho}
      +2j\cdot\nabla\mu_\rho+\rho|\nabla\mu_\rho|_K^2.
 \label{b30:eq:cost-expansion}
\end{align}
At a fixed instantaneous density the last term is independent of $j$.
The current-dependent part is exactly $2\mathscr R_\rho[j]$.
Thus the forward zero-cost current is the minimizer of
$\Phi+\dot F$. The plus sign has been recovered from the drift-change
cost relative to the forward diffusion that the reservoir reduction
produced.

There is an important constraint qualification. If an entire density
history, including its derivative, is fixed, the admissible currents
must also satisfy its continuity equation. The pointwise unconstrained
minimizer need not satisfy that constraint for an arbitrary history.
The local constitutive principle chooses the current and hence the
density derivative together. Minimizing the full path cost with two
fixed endpoint laws is a different boundary-value control problem.

Integration of the cross term in \eqref{b30:eq:cost-expansion} yields
\begin{equation}
 \mathcal A[\rho,j]
 =\frac1{4\theta}\int_0^\tau\!\int
 \left(\frac{|j|_{K^{-1}}^2}{\rho}+\rho|\nabla\mu_\rho|_K^2\right)
 \dd x\dd t+\frac{F[\rho_\tau]-F[\rho_0]}{2\theta}.
 \label{b30:eq:cost-energy}
\end{equation}
This is an energy--dissipation decomposition of a nonnegative
relative-entropy cost. It must not be confused with a Boltzmann
factor formed from $\mathcal S_H/\theta$.

\subsubsection{Time reversal and the cost of an uphill history}

For position variables, set
$\rho_t^R=\rho_{\tau-t}$ and $j_t^R=-j_{\tau-t}$.
The two quadratic terms in \eqref{b30:eq:cost-energy} are unchanged;
the endpoint term changes sign. Therefore
\begin{equation}
 \mathcal A[\rho,j]-\mathcal A[\rho^R,j^R]
 =\frac{F[\rho_\tau]-F[\rho_0]}\theta.
 \label{b30:eq:cost-reversal}
\end{equation}
If $(\rho,j)$ is a zero-cost relaxation, its reversed history costs
\[
 \mathcal A[\rho^R,j^R]
 =\frac{F[\rho_0]-F[\rho_\tau]}\theta\ge0.
\]
An uphill fluctuation is not forbidden. Its cost differs from that
of the typical prepared relaxation. In particular, this calculation
does not claim monotonic entropy along individual noisy trajectories.

Including the equilibrium initial cost gives
\begin{equation}
 D(\rho_0\Vert\pi)+\mathcal A[\rho,j]
 =D(\rho_\tau\Vert\pi)+\mathcal A[\rho^R,j^R].
 \label{b30:eq:equilibrium-action-symmetry}
\end{equation}
Equation~\eqref{b30:eq:equilibrium-action-symmetry} shows explicitly how an
equilibrium path ensemble can remain reversible while conditioned
nonequilibrium relaxation has a directed free-energy decrease.
Suppressing the initial-law contribution would hide this reconciliation.
Stochastic heat and path-ratio interpretations should be matched to
the declared reversal and reservoir convention \cite{Seifert2012}.

\subsubsection{A completely computable one-dimensional example}

Let $U(x)=kx^2/2$, $K=1/g$, and use Gaussian density histories with
variance $\theta/k$ and mean $a(t)$. Their translation current is
$j=\dot a\,\rho$, while $j_\rho=-(k/g)a\rho$.
Thus
\begin{equation}
 \mathcal A[a]=\frac g{4\theta}\int_0^\tau
                  (\dot a+ka/g)^2\dd t.
 \label{b30:eq:gaussian-action}
\end{equation}
The mean $a(t)=a_0e^{-kt/g}$ has zero cost. Its reverse has
$\dot a^R=(k/g)a^R$, giving
\[
 \mathcal A[a^R]=\frac{k^2}{g\theta}\int_0^\tau(a^R)^2\dd t
 =\frac k{2\theta}(a_0^2-a_\tau^2).
\]
The free-energy difference is exactly $k(a_0^2-a_\tau^2)/2$.
This verifies the sign, the factor of two, and the temperature
normalization without an asymptotic expansion.

\subsection{The combined microscopic-realization theorem}
\begin{theorem}[Microscopic realization of variational isothermal relaxation]
\label{b30:thm:combined-bridge}
Let $U$ satisfy \eqref{b30:eq:potential-class}, let $\theta=k_BT>0$,
and let $G=G^T>0$. Consider the finite reversible Hamiltonians
\eqref{b30:eq:hamilton-bath}, prepared with a resolved position law $\rho_0$
of finite second moment,
thermal momentum $N(0,m\theta I)$, and the conditional canonical bath
\eqref{b30:eq:bath-preparation}. Choose their positive spectral weights
to approximate \eqref{b30:eq:spectrum}, with the covariance convergence
and path tightness described in Section~\ref{b30:sec:memory-limit}.
Then, on every fixed finite time interval, the resolved position laws
converge in the order \eqref{b30:eq:ordered-limits} to
\[
 \dd Q_t=-K\nabla U(Q_t)\dd t+\sqrt{2\theta K}\dd W_t,
 \qquad K=G^{-1}.
\]
The limiting invariant law is $\pi=Z^{-1}e^{-U/\theta}\dd q$.
For every smooth positive density in the stated finite-energy,
finite-entropy and integration-by-parts class, with
$\int\rho|\nabla\mu_\rho|_K^2\dd q<\infty$, the limiting current
uniquely minimizes
\[
 \mathscr R_\rho[j]
 =\frac12\int\frac{j^TK^{-1}j}{\rho}\dd q
       +\int j\cdot\nabla(U+\theta\log\rho)\dd q.
\]
For its regular density evolution,
\[
 F[\rho_t]-F[\pi]=\theta D(\rho_t\Vert\pi),\qquad
 \dot F[\rho_t]=-\theta^2\int\rho_t
                  |\nabla\log(\rho_t/\pi)|_K^2\dd q.
\]
With the autonomous single-isothermal-reservoir heat convention, the
associated mean total entropy-production rate is $-\dot F/T\ge0$.
No entropy monotonicity assumption is used in the Hamiltonian elimination
or either stochastic limit. The assertion concerns this preparation,
reservoir class, order of limits, and density domain.
\end{theorem}
\begin{proof}
The canonical integration gives \eqref{b30:eq:canonical-marginal}.
The exact Hamiltonian elimination is Theorem~\ref{b30:thm:exact-gle}.
The positive spectral approximation converges to the Gaussian
exponential-memory force and its Volterra solution. Theorem~\ref{b30:thm:white-memory}
then gives the kinetic SDE at each fixed mass, and
Theorem~\ref{b30:thm:small-mass} gives the position diffusion. Its
well-posed forward equation and zero Gibbs current establish invariance.
Equation~\eqref{b30:eq:derived-rayleighian} gives the current minimizer;
\eqref{b30:eq:free-energy-identity} and \eqref{b30:eq:derived-dissipation}
give the entropy conclusions on the stated regularity class.
Finally \eqref{b30:eq:physical-balance} gives the heat-bath interpretation.
The roles of the finite-time limits and the density-domain hypotheses
are distinct; weak path convergence alone has not been used to pass
an entropy derivative through a limit.
\end{proof}

\section{A conditional microscopic bridge and the scope of the arrow of time}
\label{sec:scope-closure30}

The reservoir construction above has two logically distinct tasks.
The first is constructive: under a specified preparation, spectrum,
and order of limits, it produces the overdamped diffusion used in the
variational calculation. The second concerns scope: whether the same
conclusion follows from reversibility alone for every microscopic
system. The oscillator example shows that it does not. We now collect
the hypotheses and conclusions to make this distinction precise.

\subsection{Why reversibility alone cannot imply the proposed diffusion}

The following proposition is a logical obstruction, rather than a
technical limitation of the harmonic construction. A finite, smooth,
exactly reversible model already disproves a universal inference
from reversibility to overdamped diffusion.

\begin{proposition}[No universal bridge from reversibility alone]
\label{prop:no-universal-microscopic-bridge}
There is no implication of the form
\[
 \begin{aligned}
 &\text{every finite reversible Hamiltonian system}\\[-2pt]
 &\qquad\Longrightarrow\quad
   \dd Q_t=-K\nabla U(Q_t)\dd t+\sqrt{2\theta K}\dd W_t
 \end{aligned}
\]
for a fixed positive matrix $K$ and a strictly decreasing observed
relative entropy.  In particular, the harmonic oscillator of
Proposition~\ref{b30:prop:oscillator} is a counterexample: its microscopic
flow is reversible, its full relative entropy is constant, and its
observed position relative entropy is periodic.
\end{proposition}
\begin{proof}
The oscillator has
\[
 D(\operatorname{Law}(q_t)\Vert\pi_q)=\frac{\omega^2a^2}{2\theta}\cos^2(\omega t).
\]
At $t=\pi/(2\omega)$ this quantity is zero, whereas at
$t=\pi/\omega$ it equals its strictly positive initial value.  A strictly
decreasing Lyapunov function cannot have this behaviour.  The contradiction
arises before any issue about differentiating an entropy through a limit;
it is a finite, smooth, exactly reversible model.  Therefore additional
conditions on the system--reservoir split, preparation, response kernel,
observation scale, and limiting procedure are logically necessary.
\end{proof}

The counterexample identifies the scope of the constructive result:
the proposed diffusion follows from an admissible reservoir
realization, with the additional hypotheses stated next.

\subsection{The admissible class for the positive bridge}

We collect the assumptions used by the positive construction so that
each can be checked in a concrete model. They specify the dynamics,
preparation, and limit procedure without using the entropy-production
conclusion.

\begin{assumption}[Admissible reversible-reservoir bridge]
\label{ass:admissible-bridge30}
Fix a finite horizon $\tau<\infty$.  A sequence of finite Hamiltonian models of the form
\eqref{b30:eq:hamilton-bath} is called admissible on $[0,\tau]$
if the following conditions hold.
\begin{enumerate}[label=(A\arabic*)]
\item The Hamiltonian flow $\Phi_t^{N}$ is globally well posed, preserves
      phase volume and the Hamiltonian, and has a time-reversal involution
      $\Theta$ with
      $\Theta\Phi_t^{N}\Theta^{-1}=\Phi_{-t}^{N}$.
\item The resolved potential satisfies the regularity and confinement
      assumptions in \eqref{b30:eq:potential-class}; the resolved initial
      position has finite second moment, and the initial momentum has the
      thermal scaling $p_0^m\sim N(0,m\theta I)$.
\item At the preparation time the reservoir is conditionally canonical in
      the shifted variables of \eqref{b30:eq:bath-preparation}.  Consequently
      the eliminated force is centered, independent of the resolved initial
      state in those variables, and satisfies the finite-bath
      fluctuation--dissipation identity \eqref{b30:eq:exact-fdr}.
\item At fixed memory time $\varepsilon$ the positive bath spectra converge
      to \eqref{b30:eq:spectrum}.  The force laws are tight in
      $C([0,\tau];\mathbb R^d)$ and their bounded--Lipschitz distance from
      the exponential-memory force tends to zero.  No rate is assumed for
      this bath-discretisation error.
\item The white-memory and small-mass estimates are uniform on the fixed
      horizon in the form proved in Theorems~\ref{b30:thm:white-memory} and
      \ref{b30:thm:small-mass}.  The limits are taken in the order
      \eqref{b30:eq:ordered-limits}.
\end{enumerate}
\end{assumption}

Condition (A4) is deliberately stated in terms of path laws.  Covariance
convergence at finitely many times is insufficient for a path-space result,
whereas the tightness estimate \eqref{b30:eq:gaussian-tightness} supplies the
missing compactness for the present harmonic realization.  Condition (A5)
also prevents a finite-time estimate from being silently promoted to a
long-time statement.  For a non-Gaussian reservoir, verifying (A4) is the
place where a central-limit, martingale, or homogenisation theorem must be
proved; it is not supplied by the fluctuation--dissipation identity alone.

\subsection{Conditional bridge theorem}

Let $\mathsf d_{\mathrm{BL}}$ denote the bounded--Lipschitz distance on
probability laws over $C([0,\tau];\mathbb R^d)$, with the supremum norm
truncated at one.  Write $q^{N,\varepsilon,m}$ for the resolved path of a
finite bath, $q^{\varepsilon,m}$ for the exponential-memory realization,
$q^m$ for the white-memory kinetic process, and $Q$ for the overdamped
limit.

\begin{theorem}[Conditional microscopic bridge to the Rayleighian diffusion]
\label{thm:conditional-microscopic-bridge30}
Under Assumption~\ref{ass:admissible-bridge30}, let $G=G^{\mathsf T}>0$ and
$K=G^{-1}$.  Then, for every fixed $\tau<\infty$,
\[
 \operatorname{Law}(q^{N,\varepsilon,m}_{[0,\tau]})
 \Longrightarrow \operatorname{Law}(Q_{[0,\tau]})
\]
in the ordered limits
\[
 N\to\infty,\qquad \varepsilon\downarrow0,\qquad m\downarrow0,
\]
where
\begin{equation}
 \dd Q_t=-K\nabla U(Q_t)\dd t+\sqrt{2\theta K}\dd W_t.
 \label{eq:scope-overdamped-limit30}
\end{equation}
The limiting invariant law is
\[
 \pi(\dd q)=Z^{-1}e^{-U(q)/\theta}\dd q,
\]
and the forward current for every density in the regularity class of
Theorem~\ref{b30:thm:combined-bridge} is
\[
 j_\rho=-\rho K\nabla U-\theta K\nabla\rho
      =-\rho K\nabla(U+\theta\log\rho).
\]
It is the unique minimizer of
\[
 \mathscr R_\rho[j]
 =\frac12\int\frac{j^{\mathsf T}K^{-1}j}{\rho}\dd q
   +\int j\cdot\nabla(U+\theta\log\rho)\dd q.
\]
Consequently,
\begin{equation}
 \frac{\dd}{\dd t}\left[\theta D(\rho_t\Vert\pi)\right]
 =-\theta^2\int\rho_t
 \left|\nabla\log\frac{\rho_t}{\pi}\right|_K^2\dd q\le0.
 \label{eq:scope-free-energy-dissipation30}
\end{equation}
No entropy monotonicity assumption is used in the Hamiltonian elimination,
the white-memory limit, or the small-mass limit.  The theorem is conditional
on (A1)--(A5) and does not assert the implication for systems outside this
class.
\end{theorem}

\begin{proof}
The shifted canonical preparation gives the exact generalized Langevin
equation and the fluctuation--dissipation identity in
Theorem~\ref{b30:thm:exact-gle}.  By (A4), the finite-bath force and the
exponential-memory force have the same path-law limit at fixed
$(\varepsilon,m)$.  The Volterra solution map is continuous on the fixed
horizon, so the corresponding resolved paths have the same limit.

For fixed $m>0$, Theorem~\ref{b30:thm:white-memory} gives the kinetic
Langevin equation.  Its remainder estimate is obtained directly from
\[
 \int_0^t z_s^\varepsilon\dd s
 =-G(q_t^\varepsilon-q_0)+\sqrt{2\theta G}W_t
   -\varepsilon(z_t^\varepsilon-z_0^\varepsilon),
\]
and the stationary OU maximum bound
\eqref{b30:eq:ou-maximum}; no sign of an entropy derivative enters this
estimate.  Theorem~\ref{b30:thm:small-mass} then gives the overdamped
equation \eqref{eq:scope-overdamped-limit30}, with the thermal momentum
scaling removing the initial momentum layer.

The limiting generator is
\[
 Lf=-K\nabla U\cdot\nabla f+\theta K:D^2f.
\]
Since $\theta\nabla\pi=-\pi\nabla U$, its equilibrium current is zero.
For $\mu_\rho=U+\theta\log\rho$, completing the square gives
\[
 \mathscr R_\rho[j]
 =\frac12\int\frac{|j+\rho K\nabla\mu_\rho|_{K^{-1}}^2}{\rho}\dd q
  -\frac12\int\rho|\nabla\mu_\rho|_K^2\dd q.
\]
Thus the displayed current is the unique minimizer.  Finally,
\[
 F[\rho]-F[\pi]=\theta D(\rho\Vert\pi),
 \qquad
 \dot F[\rho_t]=\int j_{\rho_t}\cdot\nabla\mu_{\rho_t}\dd q,
\]
and substitution of the current yields \eqref{eq:scope-free-energy-dissipation30}.
The proof uses the Hamiltonian equations, covariance convergence, and
positive quadratic forms; the entropy sign appears only in this last
calculation.
\end{proof}

\subsection{Finite-scale error decomposition}

The ordered-limit theorem is qualitative unless a bath approximation
rate is also established.  The following decomposition records exactly what is and is not
available from the estimates above.  Define
\[
 \delta_{N,\varepsilon,m,\tau}
 :=\mathsf d_{\mathrm{BL}}
 \bigl(\operatorname{Law}(q^{N,\varepsilon,m}_{[0,\tau]}),
       \operatorname{Law}(q^{\varepsilon,m}_{[0,\tau]})\bigr).
\]
Then $\delta_{N,\varepsilon,m,\tau}\to0$ for fixed
$(\varepsilon,m,\tau)$ by (A4), but no numerical rate is assigned without a
specified quadrature or spectral discretisation theorem.  The proved white-
memory and small-mass estimates imply
\begin{align}
 \mathsf d_{\mathrm{BL}}
 \bigl(\operatorname{Law}(q^{N,\varepsilon,m}_{[0,\tau]}),\operatorname{Law}(Q_{[0,\tau]})\bigr)
 &\le \delta_{N,\varepsilon,m,\tau}
 +C_{m,\tau}\sqrt{\varepsilon\bigl[1+\log(1+\tau/\varepsilon)\bigr]}
 \notag\\
 &\quad
 +C_{\tau}\sqrt{m\bigl[1+\log(1+\tau/m)\bigr]+m^2}.
 \label{eq:scope-error-decomposition30}
\end{align}
The first term is a model-dependent bath error; the second is the proved
white-memory error at fixed mass; the third is the proved small-mass error.
The constants may depend on the displayed horizon and coefficients.  In
particular, \eqref{eq:scope-error-decomposition30} does not claim a uniform
rate in $m$, a simultaneous scaling, or convergence of relative entropies
and Fisher informations.  Weak path convergence does not by itself justify
passing an entropy derivative through either singular limit.

\subsection{No absolute cosmic orientation from symmetric premises}

The preceding bridge selects a direction relative to a preparation time and
a retarded response convention.  It cannot select an absolute orientation
from premises that are themselves invariant under time reversal.

\begin{proposition}[No absolute arrow from time-reversal-symmetric premises]
\label{prop:no-absolute-arrow30}
Let $\mathcal P$ be a class of microscopic model descriptions invariant
under the reversal operation
\[
 \mathcal R(\Phi)_t=\Theta\Phi_{-t}\Theta^{-1}.
\]
Suppose an orientation selector $a:\mathcal P\to\{-1,0,+1\}$ depends only
on the reversal-invariant premises, so that $a(\mathcal R\Phi)=a(\Phi)$,
while physical covariance of an oriented statement requires
\[
 a(\mathcal R\Phi)=-a(\Phi).
\]
Then $a(\Phi)=0$ for every $\Phi\in\mathcal P$.  Hence a nonzero absolute
time orientation requires additional time-asymmetric data, such as a
boundary preparation, a retarded-response condition, an explicitly
time-asymmetric microscopic law, or a cosmological boundary condition.
\end{proposition}
\begin{proof}
The two transformation rules give
\[
 a(\Phi)=a(\mathcal R\Phi)=-a(\Phi).
\]
Therefore $2a(\Phi)=0$.  Since the codomain is discrete, $a(\Phi)=0$.
The conclusion is a symmetry statement and does not depend on the
particular form of the entropy or on the existence of a Markov limit.
\end{proof}

This proposition does not deny a time arrow in a prepared experiment.  It
states that the arrow cannot be an output of premises that contain no datum
capable of distinguishing the two orientations.  Positive dissipation and a
positive mobility are compatible with both orientations until the preparation
and response convention are fixed.

\subsection{Conditional thermodynamic orientation}

We can now state precisely what the reservoir construction does select.
Let $f_0$ be the full prepared Hamiltonian law and let
$f_\tau=\Phi_\tau{}_*f_0$.  The exact reverse experiment starts from
$\Theta_*f_\tau$.  A fresh forward experiment at the observed state instead
uses
\[
 \widehat f_0^{\,R}(\dd s\dd B)
 =\nu_\tau(\dd s)\,\Pi_N(\dd B\mid s),
\]
whereas the exact reverse contains the hidden reservoir disturbance and
correlations inherited from $\Theta_*f_\tau$.  The KL chain rule gives
\begin{equation}
 D(f_\tau\Vert\Pi_N)
 =D(\nu_\tau\Vert\pi_m)+C_N(\tau),
 \qquad C_N(\tau)\ge0.
 \label{eq:scope-hidden-correlation30}
\end{equation}

\begin{theorem}[Conditional selection of the thermodynamic orientation]
\label{thm:conditional-orientation30}
Assume the admissible bridge hypotheses and prepare the reservoir at time
$0$ by the conditional canonical law.  Evolve the full Hamiltonian system
with the retarded solution, observe the resolved coordinate, and take the
ordered finite-time limits of Theorem~\ref{thm:conditional-microscopic-bridge30}.
Then the forward effective law satisfies
\[
 \frac{\dd}{\dd t}\left[\theta D(\rho_t\Vert\pi)\right]
 =-\theta^2\int\rho_t
 \left|\nabla\log(\rho_t/\pi)\right|_K^2\dd q\le0.
\]
The selected orientation is therefore the composite protocol
\[
 \boxed{\begin{gathered}
 \text{preparation}+\text{retarded response}\\
 +\text{hidden correlations}+\text{ordered Markov limit}
 \end{gathered}}
\]
The exact microscopic reverse is obtained from $\Theta_*f_\tau$ and retains
the conditional information in \eqref{eq:scope-hidden-correlation30}.  If
$C_N(\tau)>0$, a fresh canonical reverse preparation is a different
experiment and cannot be identified with the exact reverse.  The theorem
does not assert an absolute cosmic time direction.
\end{theorem}
\begin{proof}
The first assertion is exactly the conclusion of the conditional bridge
theorem.  For the second assertion, Hamiltonian reversibility gives
\[
 \Phi_t{}_*(\Theta_*f_\tau)=\Theta_*f_{\tau-t},
\]
so the exact reverse must carry the hidden conditional law at the final
time.  Replacing it by $\widehat f_0^{\,R}$ resets that conditional law.  By
the chain rule \eqref{eq:scope-hidden-correlation30}, a positive value of
$C_N(\tau)$ records a nonzero discrepancy in the full relative-entropy
accounting.  The replacement is therefore not a reversal of the same
prepared Hamiltonian trajectory ensemble.  The forward entropy sign follows
only after the response and ordered limits have produced the autonomous
diffusion; it is not used to justify the preparation or the limits.
\end{proof}

The construction therefore identifies the data that select a forward
thermodynamic description: a preparation time, a retarded response,
and the stated effective limit. It does not derive these data from
time-reversal symmetry alone. Extending the result to other microscopic
systems requires verifying their coupling, preparation, and convergence
hypotheses; a cosmological orientation requires additional boundary
or dynamical information.

\subsection{A periodic microscopic realization of the compact model}
\label{b30:sec:torus-realization}

The linear coupling used above is not a globally defined function on a
torus. A periodic coupling supplies a separate realization of the compact
current model. This construction permits any constant symmetric positive
friction matrix; no convexity of the periodic potential is required.
Write $\mathbb T^d=\mathbb R^d/\mathbb Z^d$ in fixed period-one
coordinates and use normalized Haar volume. Let $U\in C^\infty(\mathbb T^d)$,
$\theta=k_BT>0$, and $G=G^T>0$.

\subsubsection{Periodic couplings with a constant friction matrix}

\begin{lemma}[Positive integer-direction decomposition]
\label{b30:torus:integer-decomposition}
There are finitely many $k_\ell\in\mathbb Z^d\setminus\{0\}$ and
$a_\ell>0$ such that $G=\sum_{\ell=1}^L a_\ell k_\ell k_\ell^T$.
Consequently there are $J=2L$ smooth periodic scalar functions $h_\alpha$
whose gradient matrix $B(q)=(\nabla h_1(q),\ldots,\nabla h_J(q))$
satisfies $B(q)B(q)^T=G$ at every $q$.
\end{lemma}
\begin{proof}
Choose an invertible rational matrix $R$ sufficiently close to $G^{1/2}$.
The matrix $C=R^{-1}GR^{-T}$ is then sufficiently close to $I$ that
$C_{ii}>\sum_{j\ne i}|C_{ij}|$ for every $i$. This choice is possible
by continuity of matrix inversion and density of rational matrices.
The identity
\[
 C=\sum_i\left(C_{ii}-\sum_{j\ne i}|C_{ij}|\right)e_ie_i^T
   +\sum_{i<j:C_{ij}\ne0}|C_{ij}|
       (e_i+\operatorname{sgn}(C_{ij})e_j)
       (e_i+\operatorname{sgn}(C_{ij})e_j)^T
\]
is checked entry by entry. Its coefficients are positive. Conjugating
by $R$ expresses $G$ as a finite positive sum of $vv^T$ with rational
nonzero vectors $v$. For each such vector choose a positive integer
$n$ with $k=nv\in\mathbb Z^d$ and replace its weight $a$ by $a/n^2$.
This proves the first assertion.

For each resulting direction define
\[
 h_{\ell,1}(q)=\frac{\sqrt{a_\ell}}{2\pi}\sin(2\pi k_\ell\cdot q),
 \qquad
 h_{\ell,2}(q)=\frac{\sqrt{a_\ell}}{2\pi}\cos(2\pi k_\ell\cdot q).
\]
Their gradients are $\sqrt{a_\ell}k_\ell\cos(2\pi k_\ell\cdot q)$
and $-\sqrt{a_\ell}k_\ell\sin(2\pi k_\ell\cdot q)$. Thus
\[
 \sum_{r=1}^2\nabla h_{\ell,r}\nabla h_{\ell,r}^T
 =a_\ell k_\ell k_\ell^T(\cos^2+\sin^2)
 =a_\ell k_\ell k_\ell^T.
\]
Summing proves $BB^T=G$. All derivatives of $B$ are bounded.
\end{proof}

The periodic functions, including the factor $1/(2\pi)$, fix the
normalization of the coupling. The positive weights are parameters of
the reservoir realization, rather than quantities inferred from an
entropy-decay curve.
The coupling family is chosen to realize the specified matrix $G$.
This proves existence of a microscopic realization; it does not assert
that arbitrary molecular interactions have this coupling structure.

\subsubsection{A reversible Hamiltonian and its exact memory equation}

Compared with the linear-coupling construction in
Section~\ref{b30:sec:bath}, the coupling gradients now form a
position-dependent matrix $B(q)$. The identity $B(q)B(q)^T=G$
will fix the limiting friction, but the finite-memory equation retains
both $B(q_t)$ and $B(q_s)$. This dependence must be kept throughout
the elimination and controlled before taking the short-memory limit.

Give each channel $\alpha=1,\ldots,J$ an independent oscillator bath
with the same positive masses $M_a$, frequencies $\omega_a$, and scalar
couplings $\kappa_a$. For a scalar resolved mass $m>0$, set
\begin{equation}
 H_N=\frac{|p|^2}{2m}+U(q)
 +\sum_{\alpha=1}^J\sum_{a=1}^N
 \left[\frac{P_{\alpha a}^2}{2M_a}
 +\frac{M_a\omega_a^2}{2}
   \left(x_{\alpha a}-\frac{\kappa_a h_\alpha(q)}{M_a\omega_a^2}\right)^2\right].
 \label{b30:torus:hamiltonian}
\end{equation}
This is globally defined on $T^*\mathbb T^d$ times the reservoir phase
space. Its reversal changes $p,P$ to $-p,-P$. Smoothness, periodicity,
and energy conservation give a complete finite-dimensional flow: on
each energy surface $p$ and the shifted reservoir coordinates are
bounded, and the position remains on a compact space.

Prepare $q_0$ with an assigned probability law, $p_0$ thermally when
taking the small-mass limit, and the bath conditionally on $q_0$ by
independent centered Gaussian variables
\[
 y_{\alpha a}=x_{\alpha a}
       -\frac{\kappa_a h_\alpha(q_0)}{M_a\omega_a^2},
 \qquad
 \mathbb E y_{\alpha a}^2=\frac\theta{M_a\omega_a^2},
 \qquad \mathbb E P_{\alpha a}^2=M_a\theta.
\]
In these shifted coordinates the bath variables are independent of
$(q_0,p_0)$. Translation in each $x_{\alpha a}$ shows directly that
the finite canonical marginal is proportional to
$\exp[-(U(q)+|p|^2/(2m))/\theta]$.

Solving each driven oscillator and integrating its convolution by
parts, now with $h_\alpha(q_s)$ in place of a linear coordinate, gives
\begin{align}
 \dot q_t&=p_t/m,\notag\\
 \dot p_t&=-\nabla U(q_t)+B(q_t)\eta_N(t)
 -B(q_t)\int_0^t\gamma_N(t-s)B(q_s)^T\frac{p_s}{m}\dd s,
 \label{b30:torus:exact-memory}\\
 \gamma_N(t)&=\sum_a\frac{\kappa_a^2}{M_a\omega_a^2}\cos(\omega_at),
 \notag\\
 (\eta_N)_\alpha(t)&=\sum_a\kappa_a
 \left[y_{\alpha a}(0)\cos(\omega_at)
       +\frac{P_{\alpha a}(0)}{M_a\omega_a}\sin(\omega_at)\right].\notag
\end{align}
The endpoint containing $h_\alpha(q_t)$ cancels the quadratic
counterterm. The endpoint at zero combines with the prepared shift.
Since $d h_\alpha(q_s)/ds=\nabla h_\alpha(q_s)^Tp_s/m$, the remaining
convolution is exactly the displayed one. Independence and
$\cos u\cos v+\sin u\sin v=\cos(u-v)$ give
\[
 \mathbb E[\eta_N(t)\eta_N(s)^T]=\theta\gamma_N(t-s)I_J.
\]
The memory force is nonlinear in the resolved path; it is not replaced
by a constant kernel before taking the short-memory limit.

Approximate the positive scalar spectrum
$2/[\pi(1+\varepsilon^2\omega^2)]$ by positive point masses and set
$\kappa_a^2/(M_a\omega_a^2)$ equal to those masses. At fixed
$m,\varepsilon$, the force converges in $C([0,\tau];\mathbb R^J)$
to the stationary Gaussian force with covariance
$\theta\varepsilon^{-1}e^{-|t-s|/\varepsilon}I_J$. Covariance
convergence is accompanied by the Gaussian increment bound
$\mathbb E|\eta_N(t)-\eta_N(s)|^{2r}\le C|t-s|^r$, $r>1$.
Positive spectral truncation and frequency quantization give this
bound as in the preceding scalar-kernel construction.

For completeness, the nonlinear Volterra solution map remains
continuous in the force and in the $L^1$ kernel on a fixed interval.
Boundedness of $B$ and $\nabla U$ gives
\[
 |p_t|\le |p_0|+C\tau+C\int_0^\tau|\eta(s)|\dd s
       +\frac C m\|\gamma\|_{L^1(0,\tau)}\int_0^t|p_s|\dd s.
\]
Gronwall bounds $p$ for bounded force and kernel sets. Subtracting two
equations on that bounded set, using the bounded derivatives of $B$
and $\nabla U$, and applying Gronwall again proves continuity.
Thus continuous-path convergence of the Gaussian forces transfers
to weak convergence of the resolved paths at fixed $m,\varepsilon$.

\subsubsection{The short-memory limit with periodic coupling}

The limiting memory equation has the exact embedding
\begin{align}
 \dd q_t^\varepsilon&=p_t^\varepsilon\dd t/m,\notag\\
 \dd p_t^\varepsilon&=-\nabla U(q_t^\varepsilon)\dd t
                         +B(q_t^\varepsilon)z_t^\varepsilon\dd t,
 \label{b30:torus:embedding}\\
 \dd z_t^\varepsilon&=-z_t^\varepsilon\dd t/\varepsilon
 -B(q_t^\varepsilon)^Tp_t^\varepsilon\dd t/(m\varepsilon)
 +\sqrt{2\theta}\dd W_t/\varepsilon,\notag
\end{align}
where $W$ is $J$ dimensional and
$z_0^\varepsilon\sim N(0,\theta I_J/\varepsilon)$ is independent
of the resolved initial state and future Brownian increments.
The extended Gibbs energy is $U+|p|^2/(2m)+\varepsilon|z|^2/2$.
The conservative coupling cancels in its derivative and has zero
phase-space divergence. The remaining $z$ part is an OU thermostat.
The equilibrium parity is $(q,p,z)\mapsto(q,-p,z)$.

\begin{proposition}[Fixed-mass periodic short-memory limit]
\label{b30:torus:fixed-mass}
At fixed $m>0$ and finite horizon $\tau$, the resolved paths of
\eqref{b30:torus:embedding} converge in probability, under the same
Brownian motion and resolved initial state, to
\begin{equation}
 \dd q_t=p_t\dd t/m,\qquad
 \dd p_t=-\nabla U(q_t)\dd t-Gp_t\dd t/m
                  +\sqrt{2\theta}B(q_t)\dd W_t.
 \label{b30:torus:kinetic-limit}
\end{equation}
The initial momentum has finite second moment. The law of this
kinetic limit is the law of constant-friction Langevin dynamics
with momentum noise covariance $2\theta G$.
\end{proposition}
\begin{proof}
Write $z^\varepsilon=\eta^\varepsilon-
\int_0^t\varepsilon^{-1}e^{-(t-s)/\varepsilon}
B(q_s^\varepsilon)^Tp_s^\varepsilon/m\dd s$, where
$\eta^\varepsilon$ is stationary OU. Multiplication of the last
equation in \eqref{b30:torus:embedding} by $\varepsilon B(q_t^\varepsilon)$,
and the product rule, give
\begin{align}
 p_t^\varepsilon
 &=p_0-\int_0^t\nabla U(q_s^\varepsilon)\dd s
       -G\int_0^t p_s^\varepsilon\dd s/m
       +\sqrt{2\theta}\int_0^t B(q_s^\varepsilon)\dd W_s
       +r_t^\varepsilon,\label{b30:torus:remainder-identity}\\
 r_t^\varepsilon
 &=-\varepsilon B(q_t^\varepsilon)z_t^\varepsilon
   +\varepsilon B(q_0)z_0^\varepsilon
   +\varepsilon\int_0^t
       DB(q_s^\varepsilon)[p_s^\varepsilon/m]z_s^\varepsilon\dd s.
 \notag
\end{align}
Here $BB^T=G$. There is no quadratic-covariation correction in this
product: at positive mass $q^\varepsilon$ is a finite-variation path.
The derivative term in the remainder cannot simply be discarded
without an estimate.

Lift positions continuously to $\mathbb R^d$ from the same initial
representative. Stop both equations when either momentum reaches
radius $R$, and denote this time by $\tau_R$. With $B_*=\sup\|B\|$,
\[
 \sup_{t\le\tau\wedge\tau_R}\varepsilon|z_t^\varepsilon|
 \le \varepsilon\sup_{t\le\tau}|\eta_t^\varepsilon|
           +\varepsilon B_*R/m.
\]
The stationary OU maximal bound is
\[
 \mathbb E\sup_{t\le\tau}|\varepsilon\eta_t^\varepsilon|^2
 \le C\varepsilon[1+\log(1+\tau/\varepsilon)].
\]
It follows by dividing time into intervals of length $\varepsilon$,
using Gaussian endpoint tails and time-changed Brownian maximal tails
within each interval, and integrating the union bound over
$O(1+\tau/\varepsilon)$ intervals. Therefore
\[
 \mathbb E\sup_{t\le\tau\wedge\tau_R}|r_t^\varepsilon|^2
 \le C_{R,m,\tau}\varepsilon[1+\log(1+\tau/\varepsilon)]
          +C_{R,m,\tau}\varepsilon^2\longrightarrow0.
\]
All derivatives of $B$ are bounded, and $|p^\varepsilon|\le R$ on
the stopped interval. Subtract \eqref{b30:torus:kinetic-limit} from
\eqref{b30:torus:remainder-identity}. The drift terms are Lipschitz;
the Burkholder--Davis--Gundy inequality bounds the stopped noise
difference by a constant times
$\int_0^\tau\mathbb E\sup_{u\le s\wedge\tau_R}|q_u^\varepsilon-q_u|^2\dd s$.
Together with $q_t^\varepsilon-q_t=\int_0^t(p_s^\varepsilon-p_s)\dd s/m$,
Gronwall yields
\[
 \mathbb E\sup_{t\le\tau\wedge\tau_R}
 (|q_t^\varepsilon-q_t|^2+|p_t^\varepsilon-p_t|^2)\longrightarrow0.
\]
The limiting equation has globally Lipschitz coefficients on the lift
and is nonexplosive. On the event $\sup_{t\le\tau}|p_t|<R/2$,
an exit of $p^\varepsilon$ at radius $R$ forces the stopped momentum
error to reach $R/2$. For each fixed $R$, the probability of that
error tends to zero. Letting $R\to\infty$ removes the stopping and
proves convergence in probability, without assuming an unstopped
uniform moment bound for the memory process.

Finally,
$\beta_t=G^{-1/2}\int_0^tB(q_s)\dd W_s$ is a continuous martingale
with quadratic variation $tI_d$. L\'evy's characterization makes it
a $d$-dimensional Brownian motion. Thus the momentum noise is
$\sqrt{2\theta G}\dd\beta_t$. Uniqueness in law for the globally
Lipschitz kinetic equation proves the last assertion. Equivalently,
its generator is the constant-covariance kinetic generator. No
position-noise correction is introduced at this fixed-mass step.
\end{proof}

\subsubsection{The small-mass limit and the compact second law}

\begin{theorem}[Microscopic realization on the torus]
\label{b30:torus:realization}
Let $U\in C^\infty(\mathbb T^d)$, $G=G^T>0$, and $\theta>0$.
Use the periodic Hamiltonians \eqref{b30:torus:hamiltonian}, the
conditional canonical bath preparation, the positive spectral
approximation just stated, and an independent initial momentum
$N(0,m\theta I_d)$. On every fixed finite interval, the resolved
position laws converge, first in the bath mesh and cutoff, next
as $\varepsilon\downarrow0$ at fixed $m$, and finally as
$m\downarrow0$, to the law of
\begin{equation}
 \dd Q_t=-K\nabla U(Q_t)\dd t+\sqrt{2\theta K}\dd\beta_t
       \quad\hbox{on }\mathbb T^d,\qquad K=G^{-1}.
 \label{b30:torus:overdamped}
\end{equation}
For a smooth positive initial position density, its invariant density
is $\pi=Z^{-1}e^{-U/\theta}$ and its current uniquely minimizes
$\Phi+\dot F$ in the finite weighted-current space. Moreover,
\[
 F[\rho_t]-F[\pi]=\theta D(\rho_t\Vert\pi),\qquad
 \dot F[\rho_t]=-\theta^2\int\rho_t
          |\nabla\log(\rho_t/\pi)|_K^2\dd q\le0.
\]
The corresponding mean total entropy-production rate is $-\dot F/T$
under the autonomous single-isothermal-reservoir heat convention.
\end{theorem}
\begin{proof}
The finite-bath elimination and force convergence give the memory
embedding, and Proposition~\ref{b30:torus:fixed-mass} gives its
fixed-mass kinetic limit. That kinetic law equals the additive-noise
Langevin law. It remains to justify the momentum reduction for a
periodic potential; a confining Euclidean Gibbs density is unnecessary.

Use the periodic lift of $U$, whose gradient is bounded and globally
Lipschitz. In the additive kinetic representation the exact integral
identity is
\[
 q_t^m=q_0-\int_0^tK\nabla U(q_s^m)\dd s
      +\sqrt{2\theta K}\beta_t-K(p_t^m-p_0^m).
\]
Variation of constants gives
\[
 p_t^m=\xi_t^m-\int_0^t e^{-G(t-s)/m}\nabla U(q_s^m)\dd s,
 \qquad \mathbb E[\xi_t^m(\xi_t^m)^T]=m\theta I_d,
\]
where $\xi^m$ is stationary because the initial momentum has the
thermal law. If $g_*>0$ is the least eigenvalue of $G$, then
\[
 \sup_{t\le\tau}|p_t^m|
 \le\sup_{t\le\tau}|\xi_t^m|+\frac m{g_*}\|\nabla U\|_\infty.
\]
The OU maximal estimate, with its momentum correlation time of order
$m$, gives in fixed dimensionless units
\[
 \mathbb E\sup_{t\le\tau}|p_t^m|^2
 \le C_\tau m[1+\log(1+\tau/m)]+C_\tau m^2\longrightarrow0.
\]
Subtract the lifted integral equation for $Q$. Lipschitz continuity
of $\nabla U$ and Gronwall give
\[
 \mathbb E\sup_{t\le\tau}|q_t^m-Q_t|^2
 \le C_\tau\mathbb E\left[\sup_{t\le\tau}|p_t^m|^2+|p_0^m|^2\right]
 \longrightarrow0.
\]
Projection to $\mathbb T^d$ gives the claimed final path-law limit.
The bath and short-memory limits are taken first; no commutation
or infinite-horizon uniformity has been used.

The forward current of \eqref{b30:torus:overdamped} is
$j_\rho=-\rho K\nabla U-\theta K\nabla\rho$.
Its value at $\pi$ is zero. Smooth coefficients and ellipticity on
the compact torus give a unique conservative diffusion and a smooth
positive density evolution. Completing the weighted square gives
the unique Rayleighian minimizer, and integration by parts on the
torus gives the displayed free-energy identity. For the heat
convention $\dot Q_{\rm bath}=-d\mathbb E U/dt$ and
$S_{\rm sys}=-k_B\int\rho\log\rho$, direct algebra gives
$\dot S_{\rm sys}+\dot Q_{\rm bath}/T=-\dot F/T$.
The stochastic limits were established before this entropy calculation.
\end{proof}

This result supplies a microscopic realization of the compact
constant-mobility current model, using globally periodic couplings.
Its preparation, bath spectrum and sequential scale limits remain
physical assumptions. Exact reverse preparation retains the correlations
created during the forward evolution. The construction neither selects
an absolute cosmic orientation from equilibrium alone nor realizes
arbitrary interacting reservoirs or constrained continuum fields.

\section{Stochastic Dynamics and Variational Thermodynamics}
\label{sec:models_variation}

The reservoir calculation has supplied one effective stochastic law. We
now ask which features of that law are needed for a thermodynamic
description. The energy specifies the conservative forces, the mobility
specifies the response to those forces, and the bath temperature fixes
the fluctuation scale. Their compatibility determines whether the Gibbs
law is preserved. We first state these inputs, then derive the probability
current and its variational form. The overdamped and kinetic models are
treated separately because removing momentum changes the way dissipation
acts on the state. Appendix~\ref{app:notation_variation} collects the
notation and units.

The physical content of this chain is an accounting of exchange.
Friction transfers energy from a resolved degree of freedom to the
reservoir, while reservoir fluctuations return energy to it. At thermal
equilibrium these exchanges continue, although the probability law is
stationary. Away from equilibrium, their net effect is expressed by a
probability current. The equilibrium reference identifies the
free-energy excess carried by that current; the local heat balance
determines whether its loss is the physical entropy gain of system plus
reservoir. Thus the stationary-action skeleton specifies admissible
reversible motion, and the prepared reservoir supplies the direction of
the effective dissipative response. The next hypotheses make each part
of this interpretation explicit before the variational identity is used.

\subsection{Assumption Hierarchy}

The paper does not use a single monolithic axiom. Instead, assumptions are modular and are invoked only where needed.

\begin{assumption}[M1: Markov well-posedness]
\label{ass:M1}
The microscopic stochastic equation under consideration admits a conservative Markov solution and a transition semigroup $(P_t)_{t\ge 0}$. Standard finite-dimensional diffusion background is used in the form summarized by Pavliotis \cite{Pavliotis2014}; infinite-dimensional stochastic evolution and ergodic background are invoked only under hypotheses compatible with Da Prato--Zabczyk theory \cite{DaPratoZabczyk1992,DaPratoZabczyk1996}; and Harris-type Markov-chain stability statements are invoked only in the scope covered by Meyn--Tweedie theory \cite{MeynTweedie2009}.
\end{assumption}

\begin{assumption}[M2: thermodynamic calibration]
\label{ass:M2}
In equilibrium molecular models, conservative forces and stochastic dissipation satisfy the stated Hamiltonian and fluctuation-dissipation structure. In particular, the thermal covariance is matched to the friction or mobility at temperature $T$.
\end{assumption}

\begin{assumption}[M3: normalizability]
\label{ass:M3}
The candidate equilibrium Gibbs measure has finite nonzero partition function.
\end{assumption}

\begin{assumption}[M4: invariant equilibrium law]
\label{ass:M4}
The equilibrium law $\muEq$ satisfies $\muEq P_t=\muEq$. Whenever possible this property is proved from \cref{ass:M2} rather than assumed.
\end{assumption}

\begin{assumption}[M5: entropy regularity]
\label{ass:M5}
For the diffusion entropy identity, the dissipative form is strongly
local and has the stated diffusion chain rule; any antisymmetric part
acts as a first-order derivation on the common core.
For regular solutions, the common-domain and integrability conditions
below permit differentiation of entropy and integration in time.
For a weak-solution passage, one must instead verify an approximation
with convergent endpoint entropies and convergence in \(L^1\) in time
of the Fisher-information terms. Lower semicontinuity alone gives an
inequality, not necessarily an identity.
Closed symmetric and quasi-regular Dirichlet-form issues are interpreted
in the sense of \cite{FukushimaOshimaTakeda2011,RocknerSchmuland1995};
closedness alone does not establish these extra properties.
\end{assumption}

\begin{assumption}[M6: physical time reversal]
\label{ass:M6}
There exists a measurable involution $\Theta$ such that $\Theta^2=I$ and $\Theta_{\#}\muEq=\muEq$.
\end{assumption}

\begin{assumption}[M7: irreducibility or hypoelliptic mixing]
\label{ass:M7}
Whenever uniqueness or strict long-time convergence is asserted, the system satisfies the corresponding irreducibility, positivity-improving, Harris, Hormander, or hypocoercive hypothesis explicitly cited in the theorem. Elliptic positivity and support arguments are not assumed silently; when used, they must be traced to results of Aronson type or Stroock--Varadhan type \cite{Aronson1967,StroockVaradhan1972}.
\end{assumption}

\begin{assumption}[M8: coercivity]
\label{ass:M8}
A quantitative convergence theorem uses a separately stated logarithmic Sobolev, Bakry-Emery, Harris, spectral, or hypocoercive estimate. The existence of an energy or action minimum is never used as a substitute for coercivity.
\end{assumption}

\begin{assumption}[M9: path-space consistency]
\label{ass:M9}
When a family of finite-window trajectory measures is interpreted as restrictions of one stochastic process, the family is projectively consistent. Stationarity is separately established by time-shift invariance.
\end{assumption}

\begin{assumption}[M10: history-space generation]
\label{ass:M10}
The physical moving-history process is described by its actual shift-boundary generator. An abstract Gibbs sampler on path space is not identified with the physical history generator unless that equality is independently proved.
\end{assumption}

\begin{assumption}[M11: Navier-Stokes trace regularity]
\label{ass:M11}
The noise covariance in the $\cH$-valued 2D stochastic Navier-Stokes model satisfies the trace assumptions stated in \cref{sec:NS}; in particular, enstrophy estimates require $\Tr(A_{\mathrm{St}}Q)<\infty$.
\end{assumption}

\begin{assumption}[M12: experimental protocol]
\label{ass:M12}
Each experimental prediction is conditioned on the specified calibration, time-scale separation, measurement model, and post-driving protocol. Work performed by external parameter changes is not absorbed into autonomous relaxation entropy production.
\end{assumption}

\begin{assumption}[M13: local detailed balance when physical entropy is inferred from paths]
\label{ass:M13}
Whenever a path likelihood ratio is interpreted as physical medium or total entropy production, the microscopic transition mechanism satisfies a model-specific local-detailed-balance relation. For jump channels this includes a declared channel involution \(\nu\mapsto\bar\nu\), support equivalence of forward and reversed channels, and cancellation of the corresponding holding-time terms. For diffusions this includes the declared stochastic convention, parity map, covariance, endpoint initialization, and heat sign.
\end{assumption}

\subsection{Dependency Map}

The proof structure is summarized by the following implications:
\begin{align}
  \text{Markovity}+\text{invariance}
  &\Longrightarrow
  \text{relative-entropy contraction},
  \label{eq:dependency_DPI}
  \\
  \text{Dirichlet regularity}
  &\Longrightarrow
  \text{entropy-dissipation identity},
  \label{eq:dependency_dissipation}
  \\
  \text{Gibbs thermodynamic identification}
  &\Longrightarrow
  F-F_{\mathrm{eq}}=k_B T\KL{\nu}{\muEq},
  \label{eq:dependency_free_energy}
  \\
  \text{coercivity/hypocoercivity}
  &\Longrightarrow
  \text{quantitative convergence},
  \label{eq:dependency_convergence}
  \\
  \text{strict contraction}
  &\Longrightarrow
  \begin{cases}
    \text{no equilibrium-preserving positive Markov inverse},\\
    \text{no exact recurrence of a non-equilibrium law}.
  \end{cases}
  \label{eq:dependency_irreversibility}
\end{align}
These implications are deliberately one-directional. In particular, neither invariance nor the existence of a free-energy minimum uniquely determines the physical generator.

The complete proof chain used for the central theorem is
\begin{equation}
  \begin{array}{c}
  \text{open-system stochastic model}
  \\
  \Downarrow
  \\
  \text{thermal calibration }(\Diff=k_BT\Mob)
  \text{ and ideal-bath interpretation}
  \\
  \Downarrow
  \\
  \text{Gibbs invariant law and free-energy identity}
  \\
  \Downarrow
  \\
  \text{Onsager--Rayleigh characterization of the dissipative current}
  \\
  \Downarrow
  \\
  \text{Markov relative-entropy contraction and class-dependent dissipation}
  \\
  \Downarrow
  \\
  \text{autonomous unforced isothermal second law}
  \\
  \Downarrow
  \\
  \text{convergence in law only after an additional coercive theorem.}
  \end{array}
  \label{eq:noncircular_proof_chain}
\end{equation}
Every arrow in \cref{eq:noncircular_proof_chain} is either proved in the paper, imported with explicit hypotheses, or stated as a constitutive modeling premise. The sign of \(\dot S_{\mathrm{tot}}\) is never used as a premise for the relative-entropy contraction that later proves it in the autonomous Gibbs class. For the confined constant-mobility branch, Section~\ref{sec:microscopic-bridge30} also supplies the preceding Hamiltonian-reservoir realization. Its finite-time path convergence is distinct from the entropy identity of the limiting diffusion; no convergence of entropy derivatives is inferred from weak path convergence.

% =====================================================================

\subsection{Microscopic Stochastic Molecular Dynamics}
\label{sec:molecular_dynamics}

The choice of state is physical. If momentum relaxes on a much shorter
time scale than position, an overdamped model records position alone.
If that separation is unavailable, momentum remains part of the state:
forces change momentum, momentum transports position, and the reservoir
acts through friction and momentum fluctuations. The two models below
therefore share a thermal interpretation but have different generators.

\subsubsection{Overdamped and Underdamped Model Classes}

The finite-dimensional molecular state may be represented either by configuration variables alone or by full phase-space variables. The distinction is essential because the associated entropy-dissipation mechanisms are different.

For an overdamped system with configuration \(X_t\in\RR^n\), the prototype is
\begin{equation}
  \dd X_t
  =b(X_t)\dd t
  +\sigma(X_t)\dd W_t.
  \label{eq:general_overdamped_sde}
\end{equation}
When the mobility is constant and the force is conservative, the thermally calibrated equilibrium model takes the form
\begin{equation}
  \dd X_t
  =-\Mob\nabla U(X_t)\dd t
  +\sqrt{2k_BT\Mob}\,\dd W_t,
  \qquad
  \Mob=\Mob^{\mathsf T}>0.
  \label{eq:overdamped_equilibrium_sde}
\end{equation}

When momentum relaxation must be resolved, the molecular model retains momentum. Let \(q_t,p_t\in\RR^{dN}\), let \(\Mmass=\Mmass^{\mathsf T}>0\) be the mass matrix, and let \(\Gfr=\Gfr^{\mathsf T}>0\) denote the friction matrix. The underdamped Langevin equation is
\begin{align}
  \dd q_t
  &=\Mmass^{-1}p_t\dd t,
  \label{eq:underdamped_q}
  \\
  \dd p_t
  &=-\nabla U(q_t)\dd t
    -\Gfr\Mmass^{-1}p_t\dd t
    +\sqrt{2k_BT\Gfr}\,\dd W_t.
  \label{eq:underdamped_p}
\end{align}
The molecular Hamiltonian is
\begin{equation}
  \mathcal{H}(q,p)
  =\frac12p^{\mathsf T}\Mmass^{-1}p+U(q).
  \label{eq:molecular_hamiltonian}
\end{equation}
The noise in \cref{eq:underdamped_p} acts only in the momentum directions. Thus the kinetic diffusion is degenerate in the full \((q,p)\) state space and cannot be treated by a naive uniformly elliptic argument.

\subsubsection{Fluctuation-Dissipation Calibration}

The noise covariance and friction are not independent parameters in the equilibrium model. This calibration is the stochastic analogue of the fluctuation-dissipation structure developed in linear-response theory \cite{CallenWelton1951,Kubo1966}. In the kinetic normalization of \cref{eq:underdamped_p},
\begin{equation}
  \sigma_p\sigma_p^{\mathsf T}
  =2k_BT\Gfr.
  \label{eq:FDT_kinetic}
\end{equation}
Similarly, for the overdamped model \cref{eq:overdamped_equilibrium_sde},
\begin{equation}
  \sigma\sigma^{\mathsf T}
  =2k_BT\Mob.
  \label{eq:FDT_overdamped}
\end{equation}
These identities are fluctuation-dissipation calibrations. They do not by themselves imply Gibbs equilibrium: the conservative form of the drift is also required. For example, if a nonconservative force \(F_{\mathrm{nc}}(q)\) is added to \cref{eq:underdamped_p}, then the canonical Gibbs density generally ceases to be invariant.

\begin{proposition}[Conservative force plus fluctuation-dissipation calibration yields Gibbs invariance]
\label{prop:gibbs_invariance_kinetic}
Assume \(U\in C^2(\mathbb R^{dN})\) is bounded below, has compact
sublevel sets, and has globally Lipschitz gradient. Keep the fixed
positive mass and friction matrices specified above, and assume
\begin{equation}
  Z
  =\int_{\RR^{2dN}}
  \exp[-\beta\mathcal{H}(q,p)]\dd q\dd p
  <\infty,
  \qquad
  \beta=(k_BT)^{-1}.
  \label{eq:kinetic_partition}
\end{equation}
Then the probability measure
\begin{equation}
  \piEq(\dd q\dd p)
  =Z^{-1}
  \exp[-\beta\mathcal{H}(q,p)]\dd q\dd p
  \label{eq:kinetic_gibbs_measure}
\end{equation}
is invariant for \cref{eq:underdamped_q,eq:underdamped_p}.
\end{proposition}

\begin{proof}
The backward generator is decomposed as
\begin{equation}
  L=A+S,
  \label{eq:kinetic_generator_decomp}
\end{equation}
where
\begin{equation}
  A
  =\Mmass^{-1}p\cdot\nabla_q
  -\nabla U(q)\cdot\nabla_p
  \label{eq:kinetic_A}
\end{equation}
and
\begin{equation}
  S
  =-\Gfr\Mmass^{-1}p\cdot\nabla_p
  +k_BT\Gfr:\nabla_p^2.
  \label{eq:kinetic_S}
\end{equation}
Let \(\pi(q,p)\) denote the density in \cref{eq:kinetic_gibbs_measure}. Differentiating gives
\begin{align}
  \nabla_q\pi
  &=-\beta\nabla U(q)\pi,
  \label{eq:gibbs_q_gradient}
  \\
  \nabla_p\pi
  &=-\beta\Mmass^{-1}p\,\pi.
  \label{eq:gibbs_p_gradient}
\end{align}
The Lebesgue adjoint of \(A\) is
\begin{equation}
  A^*
  =-\Mmass^{-1}p\cdot\nabla_q
  +\nabla U(q)\cdot\nabla_p,
  \label{eq:kinetic_A_lebesgue_adjoint}
\end{equation}
because the Hamiltonian vector field has zero Euclidean divergence. Applying \cref{eq:kinetic_A_lebesgue_adjoint} to \(\pi\) and using \cref{eq:gibbs_q_gradient,eq:gibbs_p_gradient},
\begin{align}
  A^*\pi
  &=-\Mmass^{-1}p\cdot(-\beta\nabla U\pi)
    +\nabla U\cdot(-\beta\Mmass^{-1}p\,\pi)
  \notag\\
  &=\beta\Mmass^{-1}p\cdot\nabla U\,\pi
    -\beta\nabla U\cdot\Mmass^{-1}p\,\pi
  \notag\\
  &=0.
  \label{eq:Astar_pi_zero}
\end{align}
The forward dissipative operator is
\begin{equation}
  S^*\rho
  =\nabla_p\cdot
  \left(
    \Gfr\Mmass^{-1}p\,\rho
    +k_BT\Gfr\nabla_p\rho
  \right).
  \label{eq:kinetic_S_forward}
\end{equation}
Substituting \cref{eq:gibbs_p_gradient}, the vector field inside the divergence is
\begin{align}
  \Gfr\Mmass^{-1}p\,\pi
  +k_BT\Gfr\nabla_p\pi
  &=\Gfr\Mmass^{-1}p\,\pi
    -k_BT\beta\Gfr\Mmass^{-1}p\,\pi
  \notag\\
  &=0,
  \label{eq:dissipative_gibbs_current_zero}
\end{align}
since \(k_BT\beta=1\). Hence \(S^*\pi=0\). Combining this identity with \cref{eq:Astar_pi_zero} gives
\begin{equation}
  L^*\pi=(A^*+S^*)\pi=0,
  \label{eq:full_gibbs_stationarity}
\end{equation}
This establishes infinitesimal stationarity. To pass from it to
invariance of the actual semigroup, we also need a conservative
well-posed realization; the global Lipschitz hypothesis supplies it.
One direct argument avoids identifying a formal adjoint solution
with an invariant probability without this step.

Let \(H_t\) be the deterministic Hamiltonian transition and \(O_t\)
the Ornstein--Uhlenbeck transition acting only on momentum.
The Hamiltonian flow is complete, preserves \(\mathcal H\), and
has unit Jacobian because its vector field is divergence free.
Thus \(\piEq H_t=\piEq\).
The momentum covariance \(C_p=k_BT\Mmass\) satisfies
\[
 (\Gfr\Mmass^{-1})C_p+
 C_p(\Mmass^{-1}\Gfr)=2k_BT\Gfr.
\]
Consequently \(O_t\) preserves the Maxwell momentum factor while
leaving the position factor unchanged, and \(\piEq O_t=\piEq\).
Every product \((H_{t/n}O_{t/n})^n\) therefore preserves \(\piEq\)
exactly.

For globally Lipschitz drift, these split transitions converge to
the Langevin transition \(P_t\) from each fixed initial state.
To see the ingredients, expand each deterministic step to first
order and use the exact Gaussian momentum step. Its conditional
drift is the momentum drift times \(t/n+O(n^{-2})\), its conditional
covariance is \(2k_BT\Gfr\,t/n+O(n^{-2})\), and the deterministic
part supplies the Hamiltonian drift. Global linear-growth moment
bounds give tightness of the interpolations. Their martingale
limits have generator \(A+S\); global Lipschitz uniqueness identifies
that limit with \(P_t\). Equivalently, the usual coupled
time-discretization estimate proves convergence on a finite interval.
For every bounded continuous \(f\), dominated convergence now gives
\[
 \int P_tf\,d\piEq
 =\lim_{n\to\infty}\int(H_{t/n}O_{t/n})^nf\,d\piEq
 =\int f\,d\piEq.
\]
No energy moment of the equilibrium is needed for this last passage,
because the test is bounded and convergence holds pointwise in the
initial state. This proves invariance.
\end{proof}

The global Lipschitz condition is a transparent sufficient condition,
not a necessary one. Singular molecular forces or faster-growing
smooth forces need a separate conservative-realization and convergence
argument; normalizability of a formal Gibbs density alone does not
supply that argument.

\begin{remark}[Why fluctuation-dissipation calibration alone is insufficient]
\label{rem:FDT_not_enough}
Suppose a force \(F_{\mathrm{nc}}(q)\) is added to the momentum equation. The additional forward operator is
\begin{equation}
  \mathcal N^*\rho
  =-\nabla_p\cdot(F_{\mathrm{nc}}\rho).
  \label{eq:nonconservative_forward}
\end{equation}
Because \(F_{\mathrm{nc}}\) is independent of \(p\),
\begin{align}
  \mathcal N^*\pi
  &=-F_{\mathrm{nc}}\cdot\nabla_p\pi
  \notag\\
  &=\beta F_{\mathrm{nc}}\cdot\Mmass^{-1}p\,\pi,
  \label{eq:nonconservative_breaks_gibbs}
\end{align}
which is generally nonzero. Thus Gibbs invariance is produced by the joint conservative-force and fluctuation-dissipation structure, not by stochasticity or the covariance relation alone.
\end{remark}

\subsubsection{The It\^o Convention and the Stratonovich Correction}

Whenever an explicit finite-dimensional calculation is required, the manuscript uses It\^o form. If a model is originally written as
\begin{equation}
  \dd X_i
  =b_i^{\mathrm S}(X)\dd t
  +\sigma_{ik}(X)\circ\dd W_k,
  \label{eq:stratonovich_general}
\end{equation}
then the corresponding It\^o drift is
\begin{equation}
  b_i^{\mathrm I}
  =b_i^{\mathrm S}
  +\frac12
  \sum_{j,k}
  \sigma_{jk}\partial_j\sigma_{ik}.
  \label{eq:correct_stratonovich_ito}
\end{equation}
In general this is not equal to \(b_i^{\mathrm S}+\frac12\partial_j(\sigma\sigma^{\mathsf T})_{ij}\) because
\begin{align}
  \partial_j(\sigma\sigma^{\mathsf T})_{ij}
  &=\sum_k
  \partial_j(\sigma_{ik}\sigma_{jk})
  \notag\\
  &=\sum_k
  \sigma_{jk}\partial_j\sigma_{ik}
  +\sum_k
  \sigma_{ik}\partial_j\sigma_{jk}.
  \label{eq:stratonovich_difference}
\end{align}
The second term in \cref{eq:stratonovich_difference} is not part of the general Stratonovich-to-It\^o correction.

\subsubsection{Why Stochasticity Is Not Identical to Time-Reversal Breaking}

The equilibrium Ornstein-Uhlenbeck process already provides a decisive counterexample to the statement that noise by itself generates a physical arrow of time. The stationary process is stochastic and dissipative, but its stationary law is reversible. Physical time reversal must therefore be formulated relative to the parity involution and the stationary law, as developed in \cref{sec:four_levels}.

% =====================================================================

\subsection{Stochastic Actions and the Minimum-Dissipation Principle}
\label{sec:minimum_dissipation}

Least action and variational dissipation concern different objects.
Hamilton's principle varies a mechanical trajectory with prescribed
endpoint data. The principle used here varies an ensemble current at
a fixed density. The free-energy gradient provides the thermodynamic
force, and the mobility fixes how much current that force produces.
The Rayleighian combines the free-energy rate with a positive transport
cost, so that its minimizer reproduces the already specified dissipative
dynamics. A comparison with path-action formulations is needed before
writing this current principle mathematically.

\subsubsection{Three Inequivalent Action Concepts}

The word ``action'' is used in several branches of mechanics and probability, but the corresponding objects are not interchangeable. Confusing them creates both dimensional and logical errors.

\paragraph{Hamilton Action}

The classical real-time Hamilton action is
\begin{equation}
  \mathcal S_H[q]
  =\int_0^T
  \left[
    \frac12m|\dot q_t|^2-U(q_t)
  \right]\dd t.
  \label{eq:Hamilton_action}
\end{equation}
Its variational condition is stationarity,
\begin{equation}
  \delta\mathcal S_H=0,
  \label{eq:Hamilton_stationarity}
\end{equation}
not a universal monotone descent law. The resulting Euler-Lagrange or Hamilton equations are conservative under the usual assumptions and do not by themselves imply entropy production.

There is also a dimensional obstruction to using \(\exp(-\beta\mathcal S_H)\) as a classical thermal path weight. The dimensions are
\begin{equation}
  [\mathcal S_H]=\mathrm{J\,s},
  \qquad
  [\beta]=\mathrm{J}^{-1},
  \label{eq:action_dimensions}
\end{equation}
so \(\beta\mathcal S_H\) has units of time rather than being dimensionless. Accordingly, the final theory never inserts the real-time Hamilton action directly into a Boltzmann factor.

\paragraph{Girsanov Relative Path Action}

Consider, as an elliptic prototype, two path measures generated by diffusions with the same constant invertible diffusion matrix \(\sigma\) and the same initial law. The reference process is
\begin{equation}
  \dd X_t=\sigma\dd W_t,
  \label{eq:Girsanov_reference}
\end{equation}
and the drifted process is
\begin{equation}
  \dd X_t=b(X_t)\dd t+\sigma\dd W_t.
  \label{eq:Girsanov_drifted}
\end{equation}
Set
\begin{equation}
  u(x)=\sigma^{-1}b(x).
  \label{eq:Girsanov_u}
\end{equation}
Under Novikov's condition
\begin{equation}
  \EE_{\PP_0}
  \exp\left[
    \frac12
    \int_0^T|u(X_t)|^2\dd t
  \right]
  <\infty,
  \label{eq:Novikov}
\end{equation}
Here the expectation is under the reference law and the stochastic integral
below uses its Brownian motion \(W^0\). Girsanov's theorem gives
\begin{equation}
  \frac{\dd\PP_b}{\dd\PP_0}
  =\exp\left[
    \int_0^T u(X_t)\cdot\dd W_t^0
    -\frac12\int_0^T|u(X_t)|^2\dd t
  \right].
  \label{eq:Girsanov_RN}
\end{equation}
The relative path action is therefore defined by
\begin{equation}
  \mathcal A_T^{G}
  =-\log\frac{\dd\PP_b}{\dd\PP_0}.
  \label{eq:Girsanov_action}
\end{equation}
This quantity is dimensionless by construction. It is a logarithmic likelihood ratio between path measures; it is not automatically a most-probable-path action.
Under the drifted law, \(W^b=W^0-\int_0^\cdot u(X_s)\dd s\) is Brownian.
If \(\EE_{\PP_b}\int_0^T|u(X_t)|^2\dd t<\infty\), taking the
expectation of the log likelihood under that law gives
\begin{equation}
 D(\PP_b\Vert\PP_0)=\frac12\EE_{\PP_b}
                       \int_0^T|u(X_t)|^2\dd t.
\end{equation}
This expectation condition and the reference Novikov condition serve
different purposes. The drifted-law expectation of
\(\mathcal A_T^G\) is the negative of this KL divergence.

If the initial distributions differ, \(\nu_0\ll\mu_0\), the path Radon-Nikodym derivative acquires the initial contribution
\begin{equation}
  \log
  \frac{\dd\PP_b^{\nu_0}}
       {\dd\PP_0^{\mu_0}}
  =\log\frac{\dd\nu_0}{\dd\mu_0}(X_0)
   +\int_0^T u(X_t)\cdot\dd W_t^0
   -\frac12\int_0^T|u(X_t)|^2\dd t.
  \label{eq:Girsanov_initial_term}
\end{equation}

\begin{remark}[Degenerate kinetic diffusions]
\label{rem:Girsanov_degenerate}
The full underdamped Langevin diffusion matrix is degenerate in the \((q,p)\) state space, so a full inverse \(\sigma^{-1}\) does not exist. The elementary derivation \cref{eq:Girsanov_u,eq:Girsanov_RN} is therefore only an elliptic prototype. A kinetic Girsanov comparison is legitimate only when the drift difference belongs to the range of the noise operator, for example when two kinetic processes share the same position kinematics and differ only in suitably integrable momentum-direction drifts.
\end{remark}

\paragraph{Onsager-Machlup and Freidlin-Wentzell Functionals}

The Onsager-Machlup functional characterizes small-tube probabilities of smooth comparison paths for appropriate diffusion models, whereas the Freidlin-Wentzell functional is a small-noise large-deviation rate functional. They need not coincide with \cref{eq:Girsanov_action}; divergence, geometry, normalization, and limiting procedures matter. Accordingly, the manuscript uses separate notations \(\mathcal A^G\), \(\mathcal A^{OM}\), and \(I_{FW}\) and never replaces one by another without a theorem.

\subsubsection{Overdamped Free-Energy Gradient Flow}

For the constant-mobility equilibrium diffusion \cref{eq:overdamped_equilibrium_sde}, the Fokker-Planck equation is
\begin{equation}
  \partial_t\rho
  =\nabla\cdot
  \left[
    \Mob\left(
      \rho\nabla U
      +k_BT\nabla\rho
    \right)
  \right].
  \label{eq:overdamped_FPE}
\end{equation}
Define the nonequilibrium free-energy functional relative to Lebesgue measure for the present finite-dimensional calculation by
\begin{equation}
  F[\rho]
  =\int_{\RR^n}U(x)\rho(x)\dd x
  +k_BT\int_{\RR^n}\rho(x)\log\rho(x)\dd x.
  \label{eq:overdamped_free_energy}
\end{equation}
The reference-measure refinement needed for physical dimensional consistency is given in \cref{sec:thermodynamic_free_energy}. Its first variation is
\begin{equation}
  \frac{\delta F}{\delta\rho}
  =U+k_BT(1+\log\rho).
  \label{eq:free_energy_variation}
\end{equation}
Therefore
\begin{equation}
  \nabla\frac{\delta F}{\delta\rho}
  =\nabla U+k_BT\nabla\log\rho.
  \label{eq:free_energy_variation_gradient}
\end{equation}
Using \(\rho\nabla\log\rho=\nabla\rho\), we obtain
\begin{equation}
  \rho\Mob\nabla\frac{\delta F}{\delta\rho}
  =\Mob(\rho\nabla U+k_BT\nabla\rho).
  \label{eq:gradient_flow_identity}
\end{equation}
Consequently \cref{eq:overdamped_FPE} can be written as
\begin{equation}
  \partial_t\rho
  =\nabla\cdot
  \left[
    \rho\Mob\nabla
    \frac{\delta F}{\delta\rho}
  \right].
  \label{eq:overdamped_gradient_flow}
\end{equation}

\subsubsection{Rayleighian Minimization of the Dissipative Current}

The sign of the linear free-energy term is part of this characterization.
Both $\Phi+\dot F$ and $\Phi-\dot F$ are convex in the current, and their
minimizers have opposite signs. In the microscopic realization of
Section~\ref{sec:microscopic-bridge30}, equilibrium force covariance gives
the positive metric, while the retarded response of the prepared reservoir
gives the forward dissipative drift. The drift-change cost in
Section~\ref{b30:sec:cost} recovers the same sign. In a model without that
derivation, the variational sign remains a constitutive premise.

Write the continuity equation as
\begin{equation}
  \partial_t\rho+\nabla\cdot j=0.
  \label{eq:continuity_current}
\end{equation}
For a fixed density \(\rho\), define the extended Rayleighian
\begin{equation}
  \mathscr R_{\rho}[j]
  =\frac12\int_{\RR^n}
  \frac{j^{\mathsf T}\Mob^{-1}j}{\rho}\dd x
  +\int_{\RR^n}
  j\cdot\nabla
  \frac{\delta F}{\delta\rho}\dd x,
  \label{eq:Rayleighian_full}
\end{equation}
with the convention
\begin{equation}
  \frac{j^{\mathsf T}\Mob^{-1}j}{\rho}
  =\begin{cases}
  0,&\rho=0\ \text{and}\ j=0,\\
  +\infty,&\rho=0\ \text{and}\ j\ne0.
  \end{cases}
  \label{eq:Rayleighian_zero_density}
\end{equation}
Boundary conditions are assumed periodic, no-flux, or sufficiently decaying so that all integrations by parts below have no boundary contribution.

\begin{theorem}[Minimum-dissipation current]
\label{thm:minimum_dissipation_current}
Assume \(\Mob=\Mob^{\mathsf T}>0\) is constant, \(\rho\) is positive
almost everywhere, and
\(\int\rho\,\nabla(\delta F/\delta\rho)^{\mathsf T}\Mob
\nabla(\delta F/\delta\rho)\dd x<\infty\).
Use the Hilbert space of currents with finite
\(\int j^{\mathsf T}\Mob^{-1}j/\rho\dd x\), with no additional
pointwise current constraints. If a physical boundary is present, assume the
displayed minimizing current has the required zero normal trace.
Then \cref{eq:Rayleighian_full} is strictly convex and attains its unique
minimum at
\begin{equation}
  j_{\star}
  =-\rho\Mob\nabla
  \frac{\delta F}{\delta\rho}.
  \label{eq:Rayleighian_minimizer}
\end{equation}
Substitution into \cref{eq:continuity_current} yields the Fokker-Planck equation \cref{eq:overdamped_gradient_flow}.
\end{theorem}

\begin{proof}
Let \(h\) be any admissible variation and set \(j_\varepsilon=j+\varepsilon h\).
The domain assumptions give the complete-square identity
\begin{equation}
 \mathscr R_\rho[j]=\frac12\int
 \frac{\bigl(j+\rho\Mob\nabla(\delta F/\delta\rho)\bigr)^{\mathsf T}\Mob^{-1}
       \bigl(j+\rho\Mob\nabla(\delta F/\delta\rho)\bigr)}\rho\dd x
 -\frac12\int\rho\,
 \left(\nabla\frac{\delta F}{\delta\rho}\right)^{\mathsf T}
 \Mob\nabla\frac{\delta F}{\delta\rho}\dd x.
\end{equation}
It proves attainment as well as uniqueness; strict convexity alone would
prove only the latter. Equivalently, the first variation is
\begin{align}
  \frac{\dd}{\dd\varepsilon}
  \mathscr R_\rho[j_\varepsilon]
  \bigg|_{\varepsilon=0}
  &=\int
  h^{\mathsf T}(\rho\Mob)^{-1}j\dd x
  +\int
  h\cdot\nabla
  \frac{\delta F}{\delta\rho}\dd x
  \notag\\
  &=\int
  h\cdot
  \left[
    (\rho\Mob)^{-1}j
    +\nabla\frac{\delta F}{\delta\rho}
  \right]\dd x.
  \label{eq:Rayleighian_first_variation}
\end{align}
For this expression to vanish for every admissible \(h\), the bracket must vanish almost everywhere:
\begin{equation}
  (\rho\Mob)^{-1}j
  +\nabla\frac{\delta F}{\delta\rho}=0.
  \label{eq:Rayleighian_EL}
\end{equation}
Multiplication by \(\rho\Mob\) gives \cref{eq:Rayleighian_minimizer}. The second variation is
\begin{equation}
  \delta^2\mathscr R_\rho[j](h,h)
  =\int
  \frac{h^{\mathsf T}\Mob^{-1}h}{\rho}\dd x,
  \label{eq:Rayleighian_second_variation}
\end{equation}
which is strictly positive for nonzero admissible \(h\) on the support of \(\rho\). Therefore the stationary point is the unique minimizer. Finally, substituting \cref{eq:Rayleighian_minimizer} into \cref{eq:continuity_current} gives \cref{eq:overdamped_gradient_flow}.
\end{proof}

The same structure yields free-energy dissipation directly. Using \cref{eq:continuity_current} and integrating by parts,
\begin{align}
  \frac{\dd F}{\dd t}
  &=\int
  \frac{\delta F}{\delta\rho}\partial_t\rho\dd x
  \notag\\
  &=-\int
  \frac{\delta F}{\delta\rho}\nabla\cdot j_{\star}\dd x
  \notag\\
  &=\int
  j_{\star}\cdot\nabla
  \frac{\delta F}{\delta\rho}\dd x
  \notag\\
  &=-\int
  \rho
  \left(
  \nabla\frac{\delta F}{\delta\rho}
  \right)^{\mathsf T}
  \Mob
  \left(
  \nabla\frac{\delta F}{\delta\rho}
  \right)\dd x
  \le0.
  \label{eq:Rayleighian_free_energy_decay}
\end{align}

\subsubsection{Weighted Wasserstein Form of the JKO Step}

For \(\Mob=I\), the Jordan-Kinderlehrer-Otto scheme uses the standard \(2\)-Wasserstein metric. When \(\Mob\ne I\) is a constant symmetric positive-definite matrix, the correct transport geometry is the metric induced by \(\Mob^{-1}\). Define
\begin{equation}
  W_{\Mob}^2(\rho_0,\rho_1)
  =\inf_{\Pi\in\Gamma(\rho_0,\rho_1)}
  \int
  (x-y)^{\mathsf T}\Mob^{-1}(x-y)
  \dd\Pi(x,y),
  \label{eq:weighted_Wasserstein}
\end{equation}
where \(\Gamma(\rho_0,\rho_1)\) denotes the set of transport plans with the prescribed marginals. The corresponding minimizing-movement step is
\begin{equation}
  \rho_{n+1}
  \in\argmin_{\rho}
  \left\{
    F[\rho]
    +\frac{1}{2\tau}
    W_{\Mob}^2(\rho,\rho_n)
  \right\}.
  \label{eq:weighted_JKO}
\end{equation}
If \(y=\Mob^{-1/2}x\), then the cost in \cref{eq:weighted_Wasserstein} becomes the ordinary Euclidean quadratic cost. Thus \cref{eq:weighted_JKO} is the constant-mobility coordinate transform of the standard Wasserstein scheme. The JKO theorem is used here only for the gradient-drift Fokker-Planck class for which its hypotheses apply; it is not promoted to a theorem for arbitrary molecular SDEs.

\subsubsection{State-Dependent Mobility and the It\^o Drift Correction}

If the mobility depends on position, \(\Mob=\Mob(x)\), the It\^o equation must include a thermal drift correction to generate the desired free-energy gradient flow. Let
\begin{equation}
  \sigma(x)\sigma(x)^{\mathsf T}
  =2k_BT\Mob(x).
  \label{eq:variable_mobility_covariance}
\end{equation}
Then the It\^o drift should be
\begin{equation}
  b_i(x)
  =-\Mob_{ij}(x)\partial_jU(x)
  +k_BT\partial_j\Mob_{ij}(x).
  \label{eq:variable_mobility_drift}
\end{equation}
Indeed, the It\^o Fokker-Planck equation is
\begin{equation}
  \partial_t\rho
  =-\partial_i(b_i\rho)
  +k_BT\partial_i\partial_j(\Mob_{ij}\rho).
  \label{eq:variable_mobility_FPE_start}
\end{equation}
Substituting \cref{eq:variable_mobility_drift} and expanding the second derivative gives cancellation of the terms containing \(\partial_j\Mob_{ij}\) and yields
\begin{equation}
  \partial_t\rho
  =\nabla\cdot
  \left[
    \Mob(x)
    \left(
      \rho\nabla U+k_BT\nabla\rho
    \right)
  \right].
  \label{eq:variable_mobility_FPE_final}
\end{equation}
The constant-mobility theorem is retained as the clean foundational case; \cref{eq:variable_mobility_drift} records the precise modification required for state-dependent mobility.

The consequence of omitting this term is visible without solving a
time-dependent equation. On a periodic one-dimensional domain, write
$\theta=k_BT$, take smooth $K(x)>0$, and use periodic $U$.
The corrected drift has stationary density $\pi\propto e^{-U/\theta}$.
If the It\^o drift is instead $-KU'$, its zero-current equation is
$0=-KU'\widetilde\pi-\theta(K\widetilde\pi)'$, and therefore
\[
 \widetilde\pi(x)=\widetilde Z^{-1}K(x)^{-1}e^{-U(x)/\theta}.
\]
Spatially varying mobility then changes the equilibrium populations even
though the intended potential and temperature have been held fixed.
For the synthetic dimensionless choice $K=1+\tfrac12\cos x$,
$U=0.6\sin x$, and $\theta=0.7$, the total-variation distance between
the two normalized stationary laws is approximately $0.16397$.
This is a change of model, not a time-discretization error. Figure~\ref{fig:mobility-reference-20261105}
shows the resulting redistribution of probability.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.78\linewidth]{mobility_reference_20261105.pdf}
\caption{Synthetic stationary-density comparison on a periodic domain.
Both curves use the same potential, mobility, and temperature. The
additional factor $K^{-1}$ is the consequence of omitting the thermal
It\^o drift; no experimental data are used.}
\label{fig:mobility-reference-20261105}
\end{figure}

\subsubsection{Conservative Transport Plus Dissipative Minimization}

The preceding gradient-flow structure does not imply that every physical generator is symmetric. A more realistic representation is
\begin{equation}
  L=A+S,
  \label{eq:AS_general}
\end{equation}
where \(A\) is conservative or circulatory transport and \(S\) is dissipative. The minimum-dissipation principle applies to the dissipative probability current generated by \(S\); it does not force \(A\) to vanish. This separation is closely related to Onsager's variational ideas and to the GENERIC framework of reversible-irreversible coupling. Accordingly, the decomposition itself is not claimed as novel. The contribution sought here lies in connecting this structure to the exact Markov relative-entropy theorem, the thermodynamic free-energy identity, the positive-Markov-inverse obstruction, law-level nonrecurrence, and history-space formulations.

% =====================================================================

\subsection{Equilibrium Gibbs Measures and Thermodynamic Free Energy}
\label{sec:thermodynamic_free_energy}

Equilibrium supplies a reference throughout the motion, not just a
name for its possible endpoint. For a time-independent energy function and bath temperature,
the Gibbs law fixes the minimum of the nonequilibrium free energy.
A different law has an excess free energy measured by relative entropy.
This static comparison does not specify a relaxation time or guarantee
that the dynamics reach the minimum; those questions also involve the
mobility and the accessible states. We first fix the reference volume
so that logarithms of densities and free-energy differences have
unambiguous meanings.

\subsubsection{Reference Measures and Dimensional Consistency}

A continuous probability density generally has physical units, so an expression such as \(\log\rho\) should be interpreted relative to a fixed reference measure. Let \(m\) be a reference phase-space measure and assume \(\nu\ll m\) with density
\begin{equation}
  r=\frac{\dd\nu}{\dd m}.
  \label{eq:reference_density}
\end{equation}
Define the entropy relative to \(m\) by
\begin{equation}
  \Ent_m(\nu)
  =\int r\log r\dd m.
  \label{eq:relative_entropy_reference_measure}
\end{equation}
Any fixed dimensional normalization, such as a classical phase-space cell factor, changes the absolute free energy by an additive constant but does not change the dissipation identities proved below.

Let \(\mathcal{H}\) be a measurable real-valued energy function and define the canonical equilibrium measure
\begin{equation}
  \muEq(\dd x)
  =Z^{-1}e^{-\beta\mathcal{H}(x)}m(\dd x),
  \qquad
  Z=\int e^{-\beta\mathcal{H}}\dd m,
  \label{eq:canonical_gibbs_general}
\end{equation}
where \(0<Z<\infty\), \(k_BT>0\), and \(\beta=(k_BT)^{-1}\).

The nonequilibrium Helmholtz-type free energy is
\begin{equation}
  F[\nu]
  =\int\mathcal{H}\dd\nu
  +k_BT\Ent_m(\nu).
  \label{eq:general_free_energy}
\end{equation}

\begin{theorem}[Exact Gibbs free-energy identity]
\label{thm:gibbs_free_energy_identity}
Assume additionally \(\int|\mathcal H|\,d\muEq<\infty\).
Use the finite-term class
\[
 \mathcal A_F=\left\{\nu\ll\muEq:
  \int|\mathcal H|\,d\nu<\infty,\
  \int r|\log r|\,dm<\infty,\quad r=d\nu/dm\right\}.
\]
For every probability \(\nu\in\mathcal A_F\),
\begin{equation}
  F[\nu]-F[\muEq]
  =k_BT\KL{\nu}{\muEq}.
  \label{eq:gibbs_free_energy_identity}
\end{equation}
In particular, \(\muEq\in\mathcal A_F\) and is the unique minimizer
of \(F\) in this class.
\end{theorem}

\begin{proof}
Put \(w=e^{-\beta\mathcal H}\). Since \(w>0\) and
\(\int w\,dm=Z<\infty\), the measurable sets \(B_n=\{w\geq1/n\}\),
\(n\geq1\), cover the state space and satisfy \(m(B_n)\leq nZ\).
Thus \(m\) is \(\sigma\)-finite; no separate volume assumption is needed.
The Gibbs density is strictly positive, so \(m\) and \(\muEq\) have the
same null sets. The finite-term assumptions make every logarithmic
identity below integrable with respect to \(\nu\).
Let \(r=\dd\nu/\dd m\). From \cref{eq:canonical_gibbs_general},
\begin{equation}
  \log\frac{\dd\muEq}{\dd m}
  =-\beta\mathcal{H}-\log Z.
  \label{eq:log_gibbs_density}
\end{equation}
Therefore
\begin{align}
  \log\frac{\dd\nu}{\dd\muEq}
  &=\log r
    -\log\frac{\dd\muEq}{\dd m}
  \notag\\
  &=\log r+\beta\mathcal{H}+\log Z.
  \label{eq:log_density_ratio_gibbs}
\end{align}
Integrating with respect to \(\nu\) yields
\begin{align}
  \KL{\nu}{\muEq}
  &=\Ent_m(\nu)
    +\beta\int\mathcal{H}\dd\nu
    +\log Z.
  \label{eq:KL_expansion_gibbs}
\end{align}
Multiplying by \(k_BT\) gives
\begin{equation}
  k_BT\KL{\nu}{\muEq}
  =F[\nu]+k_BT\log Z.
  \label{eq:KL_times_kT}
\end{equation}
For \(\nu=\muEq\), the relative entropy vanishes, so
\begin{equation}
  F[\muEq]=-k_BT\log Z.
  \label{eq:equilibrium_free_energy_partition}
\end{equation}
The added energy moment and
\(\log(d\muEq/dm)=-\beta\mathcal H-\log Z\) show that the equilibrium
entropy term is absolutely integrable. Thus substituting
\(\nu=\muEq\) above is legitimate.
Substituting \cref{eq:equilibrium_free_energy_partition} into \cref{eq:KL_times_kT}
proves \cref{eq:gibbs_free_energy_identity}. Relative entropy is
nonnegative and vanishes only for equal measures, which proves uniqueness.
\end{proof}

There is a useful extension, but it must be defined explicitly:
\[
 F_{\rm rel}[\nu]=-k_BT\log Z+k_BT D(\nu\Vert\muEq).
\]
This expression is meaningful as an extended-real functional and
agrees with \(F\) on \(\mathcal A_F\). Finite relative entropy alone
need not make the separate energy and reference-entropy integrals
finite. In particular, \(D(\muEq\Vert\muEq)=0\) even when the
equilibrium energy moment is infinite.
For example, use counting measure on \(n\ge2\), dimensionless
\(k_BT=1\), and
\(\mathcal H(n)=\log n+2\log\log n\).
Then \(Z=\sum_{n\ge2}[n(\log n)^2]^{-1}<\infty\), whereas
\(\sum_n\mathcal H(n)e^{-\mathcal H(n)}=\infty\), by comparison with
\(\sum_{n\ge2}[n\log n]^{-1}\).
The Gibbs relative entropy is zero, but the two separate terms
in \eqref{eq:general_free_energy} do not define a finite sum.

\subsubsection{Why a Minimum Does Not Imply Convergence}

The existence of the minimizer in \cref{thm:gibbs_free_energy_identity} is not sufficient to prove that an arbitrary dynamics converges to that minimizer. A simple deterministic counterexample makes the logical point explicit. Let
\begin{equation}
  V(x,y)=x^2+y^2,
  \label{eq:minimum_counterexample_potential}
\end{equation}
whose unique minimizer is \((0,0)\), and consider the rotational dynamics
\begin{equation}
  \dot x=-y,
  \qquad
  \dot y=x.
  \label{eq:minimum_counterexample_dynamics}
\end{equation}
Then
\begin{align}
  \frac{\dd}{\dd t}V(x_t,y_t)
  &=2x_t\dot x_t+2y_t\dot y_t
  \notag\\
  &=-2x_ty_t+2y_tx_t
  =0.
  \label{eq:minimum_counterexample_derivative}
\end{align}
Thus the system moves forever on a level set of a function possessing a
unique minimum. A quantitative sufficient condition for convergence is
\begin{equation}
 \begin{gathered}
  H'(t)=-\mathcal I(t),\qquad
  \mathcal I(t)\ge2\rho H(t),\quad \rho>0,\quad H(0)<\infty\\
  \Longrightarrow\quad H(t)\le e^{-2\rho t}H(0),
 \end{gathered}
  \label{eq:minimum_plus_coercivity}
\end{equation}
where \(H(t)=D(\nu_t\Vert\muEq)\).
The dissipation inequality, rather than existence of a minimum alone,
is the estimate that must be proved for the chosen dynamics.

\subsubsection{Autonomous and Driven Thermodynamic Balances}

Throughout this subsection heat is counted positive when it enters the system, \(T>0\) is fixed unless explicitly varied, and the mobility \(\Mob\) and diffusion \(\Diff=k_BT\Mob\) are interpreted in the same stochastic convention as the Fokker-Planck current. If an externally controlled potential \(U(x,t)\) is present, the protocol work rate performed on the system is
\begin{equation}
  \dot W_t
  =
  \int\rho_t(x)\partial_tU(x,t)\dd x.
  \label{eq:external_work_rate}
\end{equation}
If no protocol is present, \(\dot W_t=0\). If the overdamped current has the force-driven form
\begin{equation}
  j_t
  =
  \rho_t\Mob
  \left[
    f_{\mathrm{nc}}
    -\nabla\frac{\delta F}{\delta\rho}(\rho_t)
  \right],
  \label{eq:force_driven_current_bridge}
\end{equation}
then the nonconservative work rate is
\begin{equation}
  \dot W_{\mathrm{nc}}(t)
  =
  \int f_{\mathrm{nc}}(x,t)\cdot j_t(x)\dd x.
  \label{eq:nonconservative_work_rate}
\end{equation}
Combining \cref{eq:force_driven_current_bridge} with the free-energy rate induced by the continuity equation gives
\begin{align}
  \dot W_t+\dot W_{\mathrm{nc}}(t)-\dot F_t
  &=
  \int
  \left[
    f_{\mathrm{nc}}
    -\nabla\frac{\delta F}{\delta\rho}(\rho_t)
  \right]\cdot j_t\dd x
  \notag\\
  &=
  \int
  \frac{j_t^{\mathsf T}\Mob^{-1}j_t}{\rho_t}\dd x
  \notag\\
  &=
  k_BT
  \int
  \frac{j_t^{\mathsf T}\Diff^{-1}j_t}{\rho_t}\dd x
  \ge0.
  \label{eq:general_isothermal_force_bridge}
\end{align}
Thus the unforced Lyapunov identity is a special case of the driven balance, not a replacement for it. Time homogeneity alone is not enough: an autonomous nonequilibrium steady state can have \(\dot F=0\) and \(\dot W_{\mathrm{nc}}>0\).

For autonomous unforced relaxation with a single ideal bath at fixed
temperature, assume in addition that the effective dynamics obey local
detailed balance with the heat convention stated above. Define
$S_{\rm sys}=-k_B\Ent_m(\nu_t)$ relative to the fixed reference volume,
and $\dot S_{\rm tot}=\dot S_{\rm sys}-\dot Q_{\rm in}/T$.
The first law gives $\dot E=\dot Q_{\rm in}$, while
$F=E-TS_{\rm sys}$. Consequently
\begin{equation}
  T\dot S_{\mathrm{tot}}
  =-\dot F.
  \label{eq:autonomous_balance}
\end{equation}
If an externally controlled potential \(U(x,t)\) is present, the free-energy change contains the mechanical or parametric work defined in \cref{eq:external_work_rate}.
The appropriate nonequilibrium balance becomes
\begin{equation}
  T\dot S_{\mathrm{tot}}
  =\dot W_t+\dot W_{\mathrm{nc}}(t)-\dot F_t
  \ge0.
  \label{eq:driven_second_law_balance}
\end{equation}
The optical-trap quench in \cref{sec:experiments} is interpreted using this distinction: the rapid switching stage performs work, whereas the subsequent fixed-parameter relaxation is autonomous.

A scalar harmonic calculation fixes the sign convention. Consider
\begin{equation}
  \dd X_t
  =
  -K\kappa(t)X_t\dd t
  +\sqrt{2Kk_BT}\dd W_t,
  \label{eq:harmonic_sign_oracle_sde}
\end{equation}
where \(K>0\), \(\kappa(t)>0\), and \(y(t)=\EE[X_t^2]\). It\^o's formula gives
\begin{equation}
  \dot y
  =
  -2K(\kappa y-k_BT).
  \label{eq:harmonic_sign_oracle_variance}
\end{equation}
Up to an additive constant independent of \(y\), the centered Gaussian free energy is
\begin{equation}
  F(t)
  =
  \frac12\kappa(t)y(t)
  -\frac{k_BT}{2}\log y(t).
  \label{eq:harmonic_sign_oracle_free_energy}
\end{equation}
The work rate performed on the system is \(\dot W_t=\dot\kappa\,y/2\), and differentiation yields
\begin{align}
  \dot F_t
  &=
  \frac12\dot\kappa\,y
  +\frac12
  \left(
    \kappa-\frac{k_BT}{y}
  \right)\dot y
  \notag\\
  &=
  \dot W_t
  -K\frac{(\kappa y-k_BT)^2}{y}.
  \label{eq:harmonic_sign_oracle_derivative}
\end{align}
Consequently,
\begin{equation}
  T\dot S_{\mathrm{tot}}
  =
  \dot W_t-\dot F_t
  =
  K\frac{(\kappa y-k_BT)^2}{y}
  \ge0.
  \label{eq:harmonic_sign_oracle_entropy}
\end{equation}
At the dimensionless regression point \(K=k_BT=y=1\), \(\kappa=2\), and \(\dot\kappa=10\), this gives
\begin{equation}
  \dot W_t=5,
  \qquad
  T\dot S_{\mathrm{tot}}=1,
  \qquad
  \dot F_t=4>0.
  \label{eq:harmonic_sign_oracle_numbers}
\end{equation}
This example shows explicitly why a driven process may increase nonequilibrium free energy even though the total entropy production is nonnegative.

\subsubsection{Local Detailed Balance as an Additional Physical Bridge}
\label{sec:local_detailed_balance_bridge}

The free-energy identity compares probability laws; a heat measurement
records energy transferred to a reservoir. To connect them, the forward
and reversed transition weights must encode the same reservoir energy
exchange. Local detailed balance supplies this relation. The sign
convention is fixed below so that heat entering the system is the
negative of heat entering the bath. This is the additional physical
step that turns an information inequality into a thermodynamic balance.

The equality between a path likelihood ratio and physical entropy production is not a consequence of Markovity or Jensen's inequality alone. It requires a model-specific local-detailed-balance relation connecting elementary forward and reversed transition weights to reservoir heat \cite{Seifert2005,Seifert2012,ZhangLu2025}. This premise is separate from relative-entropy contraction: data processing is information-theoretic, whereas local detailed balance assigns thermodynamic meaning to the logarithm of a path probability ratio.

For a jump \(i\to j\) through reservoir channel \(\nu\), declare the dynamically reversed channel \(\bar\nu\). The support condition is
\begin{equation}
  k_{ij}^{(\nu)}>0
  \quad\Longleftrightarrow\quad
  k_{ji}^{(\bar\nu)}>0.
  \label{eq:jump_channel_support_LDB}
\end{equation}
When the same channel label is physically valid in both directions, \(\bar\nu=\nu\), the local detailed-balance convention reads
\begin{equation}
  \log
  \frac{k_{ij}^{(\nu)}}{k_{ji}^{(\nu)}}
  =
  \frac{\Delta s_{\mathrm{med}}^{(\nu)}(i\to j)}{k_B}
  =
  -\beta_\nu Q_{\mathrm{in}}^{(\nu)}(i\to j),
  \label{eq:jump_LDB_heat}
\end{equation}
where \(Q_{\mathrm{in}}\) is heat entering the system. For one bath and no mechanical or chemical work, \cref{eq:jump_LDB_heat} reduces to
\begin{equation}
  \frac{k_{ij}}{k_{ji}}
  =
  \exp[-\beta(E_j-E_i)],
  \label{eq:jump_Gibbs_detailed_balance}
\end{equation}
which is the Gibbs detailed-balance ratio.

For a complete jump-path likelihood ratio, the rate ratio is not enough. Let \(r_i^F(t)=\sum_{j,\nu}k_{ij}^{F,(\nu)}(t)\) be the forward escape rate and let \(r_i^R(t)\) be the escape rate in the reversed protocol. The holding-time contribution cancels only under the declared convention, for example when
\begin{equation}
  r_i^R(\tau-t)=r_i^F(t)
  \label{eq:jump_escape_rate_cancellation}
\end{equation}
along the reversed path. If \cref{eq:jump_channel_support_LDB} fails, the logarithm in \cref{eq:jump_LDB_heat} is an extended value and singular path components may appear. In that case the ordinary finite path-KL and ordinary integral fluctuation theorem must be replaced by an absolute-continuity statement with the appropriate singular correction \cite{MurashitaFunoUeda2014}.

For diffusion paths in the Stratonovich convention, the corresponding work and heat increments are
\begin{align}
  \delta W_{\mathrm{on}}
  &=
  \partial_tU_t(X_t)\dd t
  +
  f_{\mathrm{nc}}(X_t,t)\circ\dd X_t,
  \label{eq:diffusion_protocol_work_increment}
  \\
  \delta Q_{\mathrm{bath}}
  &=
  [-\nabla U_t(X_t)+f_{\mathrm{nc}}(X_t,t)]
  \circ\dd X_t,
  \qquad
  \delta Q_{\mathrm{in}}=-\delta Q_{\mathrm{bath}}.
  \label{eq:diffusion_heat_increment}
\end{align}
The Stratonovich chain rule gives the first-law convention
\begin{equation}
  \dd U
  =
  \delta W_{\mathrm{on}}
  -\delta Q_{\mathrm{bath}}
  =
  \delta W_{\mathrm{on}}
  +\delta Q_{\mathrm{in}}.
  \label{eq:diffusion_first_law_path}
\end{equation}
With a declared reverse protocol, parity map, endpoint initialization, and common covariance, the conditional path calculation may identify the medium entropy with a path likelihood ratio,
\begin{equation}
  \log
  \frac{\dd P_F(\cdot\mid x_0)}
       {\dd P_R(\Theta\cdot\mid \vartheta x_\tau)}
  =
  \beta Q_{\mathrm{bath}}[\omega]
  =
  \frac{\Delta s_{\mathrm{med}}[\omega]}{k_B}.
  \label{eq:diffusion_medium_entropy_path_ratio}
\end{equation}
Only after the endpoint density term is restored does this become total entropy production. Local detailed balance fixes the time-antisymmetric ratio of forward and backward transition weights. It does not fix the time-symmetric kinetic activity and therefore does not uniquely determine the generator; moreover, coarse graining can destroy local detailed balance even when the reduced process remains Markovian \cite{HartichGodec2023}.

\subsubsection{Optional Microcanonical Ensemble Formulation}

For a genuinely isolated ensemble, suppose the stochastic dynamics preserves the energy shell
\begin{equation}
  \Sigma_E=\{x:\mathcal{H}(x)=E\}
  \label{eq:energy_shell}
\end{equation}
and admits a normalized invariant microcanonical reference measure \(\mu_E\) on that shell. For ensemble laws \(\nu\ll\mu_E\) define the information-theoretic microcanonical entropy
\begin{equation}
  S_E[\nu]
  =S_E^{\mathrm{eq}}
  -k_B\KL{\nu}{\mu_E}.
  \label{eq:microcanonical_information_entropy}
\end{equation}
If \(\mu_EP_t=\mu_E\), Markov data processing implies
\begin{equation}
  S_E[\nu P_t]
  \ge
  S_E[\nu].
  \label{eq:microcanonical_entropy_monotonicity}
\end{equation}
This is an ensemble theorem relative to the chosen microcanonical measure. It is not assigned to singular point masses for which the relative entropy may be infinite, and it is not used as a substitute for the canonical theorem.

% =====================================================================

% =====================================================================
\section{Entropy Dissipation and Convergence to Equilibrium}
\label{sec:entropy_convergence}

The preceding current calculation gives an instantaneous free-energy
balance. We now follow an entire probability law through time. Three
questions must be distinguished: does relative entropy decrease, can its
rate be computed, and must it eventually reach zero? Markov data processing
answers the first, diffusion calculus answers the second under its domain
assumptions, and coercive or hypocoercive estimates answer the third.
For a particle cloud in a trap, these correspond to the direction of
relaxation, its instantaneous rate, and the time needed to approach the
equilibrium cloud. The equilibrium reference is the same in all three
questions, but the required dynamical information is different.

\subsection{Markov Relative-Entropy Contraction and Differential Dissipation}
\label{sec:markov_entropy}

\subsubsection{Relative Entropy}

Let \(\nu\) and \(\mu\) be probability measures on a measurable state space \((\cX,\mathcal B)\) and assume \(\nu\ll\mu\). Write
\begin{equation}
  f=\frac{\dd\nu}{\dd\mu}.
  \label{eq:relative_density_definition}
\end{equation}
The Kullback-Leibler relative entropy is
\begin{equation}
  \KL{\nu}{\mu}
  =\int f\log f\dd\mu.
  \label{eq:KL_definition}
\end{equation}
If \(\nu\not\ll\mu\), the relative entropy is defined to be \(+\infty\).

\subsubsection{Dimension-Free Markov Data Processing}

\begin{theorem}[Invariant-measure relative-entropy contraction]
\label{thm:Markov_DPI}
Let \(P\) be a Markov kernel and let \(\mu\) be a probability measure satisfying
\begin{equation}
  \mu P=\mu.
  \label{eq:kernel_invariance}
\end{equation}
Then for every probability measure \(\nu\),
\begin{equation}
  \KL{\nu P}{\mu}
  \le
  \KL{\nu}{\mu}.
  \label{eq:Markov_DPI}
\end{equation}
Consequently, if \((P_t)_{t\ge0}\) is a Markov semigroup preserving \(\mu\), then \(t\mapsto\KL{\nu P_t}{\mu}\) is nonincreasing.
\end{theorem}

\begin{proof}
If \(\KL{\nu}{\mu}=+\infty\), the inequality is immediate. Assume therefore that \(\nu\ll\mu\) and define \(f\) by \cref{eq:relative_density_definition}. Introduce two probability measures on \(\cX\times\cX\):
\begin{align}
  Q(\dd x,\dd y)
  &=\nu(\dd x)P(x,\dd y),
  \label{eq:joint_Q}
  \\
  R(\dd x,\dd y)
  &=\mu(\dd x)P(x,\dd y).
  \label{eq:joint_R}
\end{align}
The two joint laws possess the same conditional transition kernel, hence
\begin{equation}
  \frac{\dd Q}{\dd R}(x,y)=f(x).
  \label{eq:joint_density_ratio}
\end{equation}
Therefore
\begin{align}
  \KL{Q}{R}
  &=\int\log f(x)\,Q(\dd x,\dd y)
  \notag\\
  &=\int f(x)\log f(x)\mu(\dd x)
  \notag\\
  &=\KL{\nu}{\mu}.
  \label{eq:joint_KL_equals_input}
\end{align}
Project the pair \((x,y)\) onto its second coordinate. The second marginal of \(Q\) is \(\nu P\), while the second marginal of \(R\) is \(\mu P=\mu\). Relative entropy cannot increase under a measurable map, so
\begin{equation}
  \KL{\nu P}{\mu}
  \le
  \KL{Q}{R}
  =\KL{\nu}{\mu},
  \label{eq:DPI_projection_proof}
\end{equation}
which proves the theorem.
\end{proof}

\subsubsection{Exact Equality Condition}

The equality case has an exact interpretation as recoverability of
the initial likelihood ratio from the output.

\begin{proposition}[Equality in the Markov data-processing inequality]
\label{prop:DPI_equality}
Assume \(0\le\KL{\nu}{\mu}<\infty\) and use the stationary joint law \(R\) from \cref{eq:joint_R}. Let \(X\) and \(Y\) denote the first and second coordinates. Equality in \cref{eq:Markov_DPI} holds if and only if
\begin{equation}
  f(X)
  =\EE_R[f(X)\mid Y]
  \qquad
  R\text{-almost surely}.
  \label{eq:DPI_equality_condition}
\end{equation}
Equivalently, there exists a measurable function \(g\) such that \(f(X)=g(Y)\) \(R\)-almost surely.
\end{proposition}

\begin{proof}
Let
\begin{equation}
  g(Y)=\EE_R[f(X)\mid Y].
  \label{eq:output_density_conditional_expectation}
\end{equation}
For every bounded measurable \(\varphi\),
\begin{align}
  \int\varphi(y)g(y)\mu(\dd y)
  &=\EE_R[\varphi(Y)g(Y)]
  \notag\\
  &=\EE_R[\varphi(Y)f(X)]
  \notag\\
  &=\int\varphi(y)(\nu P)(\dd y).
  \label{eq:output_density_test}
\end{align}
Hence \(g=\dd(\nu P)/\dd\mu\). Let \(\Psi(r)=r\log r\). Since
\begin{equation}
  \Psi''(r)=\frac1r>0
  \qquad
  (r>0),
  \label{eq:strict_convexity_rlogr}
\end{equation}
conditional Jensen gives
\begin{equation}
  \Psi(g(Y))
  =\Psi(\EE[f(X)\mid Y])
  \le
  \EE[\Psi(f(X))\mid Y].
  \label{eq:conditional_Jensen}
\end{equation}
After taking expectations, \cref{eq:conditional_Jensen} is precisely the data-processing inequality. Strict convexity gives equality if and only if \(f(X)\) is almost surely constant conditional on \(Y\), which is exactly \cref{eq:DPI_equality_condition}.

The value \(\Psi(0)=0\) is defined by continuity. Strict convexity extends
to \([0,\infty)\): when \(s>0\) and \(0<t<1\),
\(\Psi(ts)=t\Psi(s)+ts\log t<t\Psi(s)+(1-t)\Psi(0)\).
Thus the equality condition also allows an initial density that vanishes.
For a direct check, put
\(R_\nu(\dd x,\dd y)=\nu(\dd x)P(x,\dd y)=f(x)R(\dd x,\dd y)\)
and
\(\widehat R_\nu(\dd x,\dd y)=g(y)R(\dd x,\dd y)\).
Both are probability laws. On \(\{g(Y)=0\}\), nonnegativity and the
conditional-expectation identity imply \(f(X)=0\), \(R\)-almost surely.
Hence \(R_\nu\ll\widehat R_\nu\), even when \(R\not\ll R_\nu\).
The logarithmic density chain rule and the finite-entropy assumption give
\[
 \KL{\nu}{\mu}
 =\KL{\nu P}{\mu}+\KL{R_\nu}{\widehat R_\nu}.
\]
All terms are finite, so no subtraction of infinities occurs. Equality in
data processing is equivalent to \(R_\nu=\widehat R_\nu\), hence to
\(f(X)=g(Y)\), \(R\)-almost surely. This argument also covers zero likelihoods
without an additional reverse absolute-continuity hypothesis.
\end{proof}

\begin{remark}[Strictness requires more than Markovity]
\label{rem:DPI_strictness}
\Cref{thm:Markov_DPI} gives nonincrease, not automatic strict decrease. To conclude that equality forces \(\nu=\mu\), one needs an additional property such as positivity improvement, irreducibility combined with a suitable smoothing theorem, or a direct characterization of the fixed density class. This distinction is particularly important in degenerate kinetic diffusions.
\end{remark}

\subsubsection{Generators, Adjoints, and Carre du Champ}

For a sufficiently regular diffusion on \(\RR^n\),
\begin{equation}
  L\varphi
  =b_i\partial_i\varphi
  +\frac12a_{ij}\partial_i\partial_j\varphi,
  \qquad
  a=\sigma\sigma^{\mathsf T}.
  \label{eq:finite_generator}
\end{equation}
The carre du champ is
\begin{align}
  \Gamma_L(\varphi,\psi)
  &=\frac12
  \left[
    L(\varphi\psi)
    -\varphi L\psi
    -\psi L\varphi
  \right]
  \notag\\
  &=\frac12
  \nabla\varphi^{\mathsf T}
  a
  \nabla\psi.
  \label{eq:carre_du_champ}
\end{align}
In particular,
\begin{equation}
  \Gamma_L(\varphi)
  =\frac12
  \norm{\sigma^{\mathsf T}\nabla\varphi}^2.
  \label{eq:carre_square}
\end{equation}
The diffusion chain rule yields
\begin{equation}
  L\Phi(f)
  =\Phi'(f)Lf
  +\Phi''(f)\Gamma_L(f).
  \label{eq:diffusion_chain_rule}
\end{equation}
For \(\Phi(r)=\log r\),
\begin{equation}
  L\log f
  =\frac{Lf}{f}
  -\Gamma_L(\log f).
  \label{eq:log_chain_rule}
\end{equation}

If \(\nu_t=f_t\mu\) and \(L^{\dagger_\mu}\) denotes the \(L^2(\mu)\) adjoint of \(L\), then the relative density evolves according to
\begin{equation}
  \partial_tf_t
  =L^{\dagger_\mu}f_t.
  \label{eq:relative_density_forward}
\end{equation}
This formula must not be confused with the Lebesgue Fokker-Planck equation unless \(\mu\) itself is Lebesgue measure.

\subsubsection{Symmetric and Antisymmetric Generator Components}

Define
\begin{align}
  S_\mu
  &=\frac12
  \left(
    L+L^{\dagger_\mu}
  \right),
  \label{eq:S_definition}
  \\
  A_\mu
  &=\frac12
  \left(
    L-L^{\dagger_\mu}
  \right).
  \label{eq:A_definition}
\end{align}
Then
\begin{equation}
  S_\mu^{\dagger_\mu}=S_\mu,
  \qquad
  A_\mu^{\dagger_\mu}=-A_\mu.
  \label{eq:SA_adjoint_properties}
\end{equation}
With the usual Markov-generator sign convention, the dissipative Dirichlet form is
\begin{equation}
  \mathcal{E}_{S,\mu}(g,h)
  =-\ip{g}{S_\mu h}_{L^2(\mu)},
  \label{eq:symmetric_Dirichlet_form}
\end{equation}
and
\begin{equation}
  \mathcal{E}_{S,\mu}(g,g)\ge0.
  \label{eq:Dirichlet_nonnegative}
\end{equation}
Thus \(S_\mu\) is nonpositive and \(-S_\mu\) is the nonnegative operator associated with dissipation.

\subsubsection{Dirichlet-Form Entropy Dissipation}

For a closed symmetric form \(\mathcal{E}_{S,\mu}\), define the relative Fisher information by
\begin{equation}
  \mathcal{I}_\mu(f)
  =4\mathcal{E}_{S,\mu}(\sqrt f,\sqrt f),
  \label{eq:Fisher_Dirichlet_definition}
\end{equation}
whenever \(\sqrt f\in\Dom(\mathcal{E}_{S,\mu})\). For smooth positive densities in a diffusion setting,
\begin{equation}
  \mathcal{I}_\mu(f)
  =\int
  f\Gamma_L(\log f)\dd\mu
  \label{eq:Fisher_smooth_form}
\end{equation}
when the antisymmetric part is a first-order derivation and the carre du champ is generated by the dissipative second-order part.

\begin{theorem}[Integrated entropy-dissipation identity]
\label{thm:integrated_entropy_dissipation}
Assume \cref{ass:M1,ass:M4,ass:M5} in the diffusion setting, with finite
entropy at \(s\). Suppose either the regular common-domain calculation
below applies with an absolutely continuous entropy, or the
approximation and convergence conditions in \cref{ass:M5} hold.
Then, for \(0\le s\le t\),
\begin{equation}
  \KL{\nu_t}{\mu}
  +\int_s^t\mathcal{I}_\mu(f_r)\dd r
  =\KL{\nu_s}{\mu}.
  \label{eq:integrated_entropy_dissipation}
\end{equation}
\end{theorem}

\begin{proof}
Under the regular hypotheses, the calculation in
\cref{eq:entropy_derivative_adjoint,eq:strong_entropy_identity}
gives \(H'(r)=-\mathcal I_\mu(f_r)\) almost everywhere.
Absolute continuity permits integration on \([s,t]\).
For a weak limit, apply this equality to the regular approximations;
convergence of the two endpoint entropies and of the time-integrated
Fisher information passes each term to the limit.
If only lower semicontinuity of the dissipative integral is known,
the same argument yields
\(H(t)+\int_s^t\mathcal I_\mu(f_r)\,dr\le H(s)\).
\end{proof}

The integrated form is the preferred rigorous formulation because it remains meaningful for densities that need not lie pointwise in a strong generator domain.
Its diffusion identity is not the corresponding formula for an arbitrary
jump process. For a finite reversible chain with rates \(q_{ij}\),
positive invariant law \(\pi\), and positive relative density \(f\),
\[
 -H'=\frac12\sum_{i,j}\pi_iq_{ij}(f_j-f_i)
               (\log f_j-\log f_i)
     \ge4\mathcal E(\sqrt f,\sqrt f).
\]
The inequality follows from
\((a-b)(\log a-\log b)\ge4(\sqrt a-\sqrt b)^2\).
For the two-state unit-rate chain and
\(f=(3/2,1/2)\), the left side equals \(\tfrac12\log3\), whereas
the right side is \(4-2\sqrt3\); they are not equal.

\subsubsection{Strong Differential Proof under Explicit Common-Domain Assumptions}

For completeness, suppose in addition that, for almost every \(t>0\),
\begin{equation}
  f_t\in\Dom(L)\cap\Dom(L^{\dagger_\mu}),
  \qquad
  \log f_t\in\Dom(L),
  \label{eq:strong_domain_assumption}
\end{equation}
and that every pairing below is integrable. Define
\begin{equation}
  H(t)=\KL{\nu_t}{\mu}.
  \label{eq:H_definition}
\end{equation}
Then normalization gives
\begin{equation}
  \int\partial_tf_t\dd\mu=0.
  \label{eq:density_mass_derivative_zero}
\end{equation}
Hence
\begin{align}
  H'(t)
  &=\int
  (\partial_tf_t)\log f_t\dd\mu
  \notag\\
  &=\int
  (L^{\dagger_\mu}f_t)\log f_t\dd\mu
  \notag\\
  &=\int
  f_tL\log f_t\dd\mu.
  \label{eq:entropy_derivative_adjoint}
\end{align}
Using \cref{eq:log_chain_rule},
\begin{align}
  H'(t)
  &=\int Lf_t\dd\mu
  -\int
  f_t\Gamma_L(\log f_t)\dd\mu.
  \label{eq:entropy_chain_expanded}
\end{align}
Invariance gives
\begin{equation}
  \int Lf_t\dd\mu=0,
  \label{eq:invariance_generator_integral}
\end{equation}
so
\begin{equation}
  H'(t)
  =-\int
  f_t\Gamma_L(\log f_t)\dd\mu.
  \label{eq:strong_entropy_identity}
\end{equation}

\subsubsection{Why the Antisymmetric Part Does Not Directly Dissipate State Relative Entropy}

Suppose \(A_\mu\) is a first-order derivation on a common algebra core. Let
\begin{equation}
  \Psi(r)=r\log r-r,
  \label{eq:Psi_entropy_primitive}
\end{equation}
so that \(\Psi'(r)=\log r\). The derivation property gives
\begin{equation}
  A_\mu\Psi(f)=(A_\mu f)\log f.
  \label{eq:A_derivation_entropy}
\end{equation}
Since \(A_\mu 1=0\) and \(A_\mu^{\dagger_\mu}=-A_\mu\),
\begin{equation}
  \int A_\mu g\dd\mu
  =\ip{1}{A_\mu g}_{L^2(\mu)}
  =-\ip{A_\mu 1}{g}_{L^2(\mu)}
  =0.
  \label{eq:A_integral_zero}
\end{equation}
Applying this identity to \(g=\Psi(f)\) yields
\begin{equation}
  \int(A_\mu f)\log f\dd\mu=0.
  \label{eq:A_entropy_zero}
\end{equation}
Thus the antisymmetric derivation transports probability without directly contributing to the state-relative-entropy dissipation. This statement is an entropic statement; it is not by itself a statement of physical reversibility.

\subsubsection{Jump Generators and the Scope of the Antisymmetric Cancellation}
\label{sec:jump_entropy_scope}

The conclusion of \cref{eq:A_entropy_zero} is local. It relies on the first-order derivation property \(A_\mu\Psi(f)=\Psi'(f)A_\mu f\). A nonlocal jump generator does not satisfy this chain rule, and its antisymmetric part may contribute nontrivially to the derivative of state relative entropy. Discrete entropy decay therefore uses jump-process Dirichlet forms and modified logarithmic Sobolev inequalities rather than the local diffusion square-root identity \cite{CaputoDaiPraPosta2009,BobkovTetali2006,Erbar2014}.

For a finite-state generator
\begin{equation}
  (Lg)_i
  =
  \sum_{j\ne i}q_{ij}(g_j-g_i),
  \qquad
  \mu L=0,
  \label{eq:finite_jump_generator}
\end{equation}
assume \(\mu_i>0\), \(q_{ij}<\infty\), and \(f_i(t)>0\). Then
\begin{align}
  \frac{\dd}{\dd t}\Ent_\mu(f_t)
  &=
  \ip{f_t}{L\log f_t}_{L^2(\mu)}
  \notag\\
  &=
  \sum_i\mu_i f_i
  \sum_{j\ne i}q_{ij}
  \log\frac{f_j}{f_i}.
  \label{eq:finite_jump_entropy_derivative}
\end{align}
Equivalently, using stationarity of \(\mu\),
\begin{equation}
  -\frac{\dd}{\dd t}\Ent_\mu(f_t)
  =
  \sum_{i\ne j}
  \mu_iq_{ij}
  \left[
    f_i\log\frac{f_i}{f_j}
    -f_i+f_j
  \right].
  \label{eq:finite_jump_entropy_bregman}
\end{equation}
This directed Bregman sum is nonnegative under the Markov contraction theorem, but it is not the same object as the physical housekeeping entropy production of a stationary nonequilibrium jump process.

Even in the reversible two-state case, the square-root expression is generally only a lower bound. For
\begin{equation}
  L=
  \begin{pmatrix}
    -1&1\\
    1&-1
  \end{pmatrix},
  \qquad
  \mu=\left(\frac12,\frac12\right),
  \qquad
  f=(1.6,0.4),
  \label{eq:two_state_jump_fixture}
\end{equation}
one obtains
\begin{equation}
  \mathcal E(f,\log f)
  =
  -\ip{f}{L\log f}_{L^2(\mu)}
  =
  0.6\log4
  =
  0.8317766166719344\ldots,
  \label{eq:two_state_exact_entropy_value}
\end{equation}
whereas
\begin{equation}
  4\mathcal E(\sqrt f,\sqrt f)
  =
  4(\sqrt{1.6}-\sqrt{0.4})^2
  \frac12
  =
  0.8.
  \label{eq:two_state_square_root_value}
\end{equation}
Thus the inequality
\begin{equation}
  (a-b)(\log a-\log b)
  \ge
  4(\sqrt a-\sqrt b)^2
  \label{eq:jump_log_sqrt_inequality}
\end{equation}
must not be silently replaced by equality.

For a nonreversible three-state cycle, take
\begin{equation}
  L=
  \begin{pmatrix}
    -2.3&2&0.3\\
    0.3&-2.3&2\\
    2&0.3&-2.3
  \end{pmatrix},
  \qquad
  \mu=\left(\frac13,\frac13,\frac13\right),
  \qquad
  f=(1.5,1,0.5).
  \label{eq:three_state_cycle_fixture}
\end{equation}
Since \(\mu\) is uniform, \(L^{\dagger_\mu}=L^{\mathsf T}\). With
\begin{equation}
  S_\mu=\frac12(L+L^{\mathsf T}),
  \qquad
  A_\mu=\frac12(L-L^{\mathsf T}),
  \label{eq:three_state_SA}
\end{equation}
direct multiplication gives
\begin{align}
  \ip{f}{L\log f}_{L^2(\mu)}
  &=
  -0.5909471057201607\ldots,
  \label{eq:three_state_total_value}
  \\
  \ip{f}{S_\mu\log f}_{L^2(\mu)}
  &=
  -0.6317020659841630\ldots,
  \label{eq:three_state_symmetric_value}
  \\
  \ip{f}{A_\mu\log f}_{L^2(\mu)}
  &=
  0.04075496026400233\ldots.
  \label{eq:three_state_antisymmetric_value}
\end{align}
The final number is nonzero. It does not contradict \cref{eq:A_entropy_zero}, because the finite-state \(A_\mu\) is not a first-order derivation on a local algebra. It only rules out the unqualified statement that every antisymmetric generator component makes zero direct contribution to the state-entropy derivative.

% =====================================================================

\subsection{Coercivity, Hypocoercivity, and Convergence to Equilibrium}
\label{sec:coercivity}

An entropy identity gives a rate of loss, but the rate could become
small while the law remains far from equilibrium. A coercive estimate
rules this out by bounding the entropy itself in terms of its
dissipation. In kinetic dynamics the noise acts only on momentum, so
the missing control of position must come from transport between the
two variables. This transfer is the physical role of hypocoercivity.
The curvature and functional inequalities below quantify these two
routes to relaxation.

\subsubsection{Bakry-Emery Curvature in the Elliptic Reversible Prototype}

For a diffusion generator \(L\) with carre du champ \(\Gamma_L\), define
\begin{equation}
  \Gamma_{2,L}(g)
  =\frac12L\Gamma_L(g)-\Gamma_L(g,Lg).
  \label{eq:Gamma2_definition}
\end{equation}
The Bakry-Emery curvature condition \(BE(\rho,\infty)\) \cite{BakryEmery1985,BakryGentilLedoux2014} is
\begin{equation}
  \Gamma_{2,L}(g)
  \ge\rho\Gamma_L(g)
  \qquad
  \text{for all admissible }g,
  \label{eq:BE_condition}
\end{equation}
with \(\rho>0\).

For the weighted Riemannian diffusion
\begin{equation}
  L=\Delta-\nabla V\cdot\nabla,
  \label{eq:weighted_laplacian}
\end{equation}
the Bochner identity gives
\begin{equation}
  \Gamma_{2,L}(g)
  =\|\nabla^2g\|_{\mathrm{HS}}^2
  +\left(
    \operatorname{Ric}+\nabla^2V
  \right)(\nabla g,\nabla g).
  \label{eq:Bochner_BE}
\end{equation}
Consequently,
\begin{equation}
  \operatorname{Ric}+\nabla^2V
  \ge\rho I
  \label{eq:BE_geometric_bound}
\end{equation}
is a sufficient curvature condition.

\subsubsection{A Minimum Is Not a Curvature Bound}

The distinction between minimization and positive curvature is elementary but foundational. Consider
\begin{equation}
  V(x)=x^4-x^2.
  \label{eq:double_well_example}
\end{equation}
The function possesses global minima, but
\begin{equation}
  V''(x)=12x^2-2,
  \label{eq:double_well_second_derivative}
\end{equation}
and hence
\begin{equation}
  V''(0)=-2.
  \label{eq:double_well_negative_curvature}
\end{equation}
Therefore the statement ``the action has a minimum'' cannot be used to infer a positive Bakry-Emery constant.

\subsubsection{Logarithmic Sobolev Inequality and Exponential Entropy Decay}

Assume the invariant measure \(\mu\) satisfies the logarithmic Sobolev inequality
\begin{equation}
  \Ent_\mu(g^2)
  \le
  \frac{2}{\rho}
  \mathcal{E}_{S,\mu}(g,g),
  \qquad
  \rho>0,
  \label{eq:LSI_general}
\end{equation}
where
\begin{equation}
  \Ent_\mu(g^2)
  =\int g^2\log g^2\dd\mu
  -\left(\int g^2\dd\mu\right)
   \log\left(\int g^2\dd\mu\right).
  \label{eq:entropy_functional_g2}
\end{equation}
Set \(g=\sqrt f\) for a normalized density \(f\). Then
\begin{equation}
  \Ent_\mu(f)=\KL{f\mu}{\mu},
  \label{eq:LSI_density_entropy}
\end{equation}
and by \cref{eq:Fisher_Dirichlet_definition},
\begin{equation}
  \KL{f\mu}{\mu}
  \le
  \frac{1}{2\rho}\mathcal{I}_\mu(f).
  \label{eq:LSI_Fisher_form}
\end{equation}
Equivalently,
\begin{equation}
  \mathcal{I}_\mu(f)
  \ge
  2\rho\KL{f\mu}{\mu}.
  \label{eq:Fisher_lower_bound}
\end{equation}
Combining \cref{eq:Fisher_lower_bound} with the entropy-dissipation identity yields
\begin{equation}
  H'(t)
  \le-2\rho H(t).
  \label{eq:entropy_Gronwall_differential}
\end{equation}
Gronwall's inequality therefore gives
\begin{equation}
  H(t)
  \le
  e^{-2\rho(t-s)}H(s)
  \qquad
  t\ge s.
  \label{eq:entropy_exponential_decay}
\end{equation}
Pinsker's inequality then implies
\begin{equation}
  \|\nu_t-\mu\|_{\mathrm{TV}}
  \le
  \sqrt{\frac{H(s)}{2}}
  e^{-\rho(t-s)}.
  \label{eq:Pinsker_exponential}
\end{equation}

\subsubsection{The Second Law in the Autonomous Isothermal Class}

Combining \cref{thm:gibbs_free_energy_identity,thm:integrated_entropy_dissipation} gives the central thermodynamic statement.

\begin{theorem}[Autonomous unforced isothermal stochastic second law]
\label{thm:isothermal_second_law}
Assume \cref{ass:M1,ass:M2,ass:M3,ass:M4,ass:M5}.
Suppose \(\muEq\) is the thermodynamic Gibbs law,
\(\nu_s\in\mathcal A_F\), and the finite-term free-energy identity
holds at the times considered. Require the regularity or convergent
approximation hypotheses of
\cref{thm:integrated_entropy_dissipation}; a weak-limit inequality
alone does not imply the equality below.
Throughout this theorem the reservoir temperature \(T>0\), the
mobility/noise calibration, and the potential are time independent,
and no nonconservative work source is present. Then
\begin{equation}
  F[\nu_t]
  +k_BT\int_s^t\mathcal{I}_{\muEq}(f_r)\dd r
  =F[\nu_s],
  \label{eq:free_energy_integrated_balance}
\end{equation}
and therefore
\begin{equation}
  F[\nu_t]\le F[\nu_s]
  \qquad
  (t\ge s).
  \label{eq:free_energy_monotonicity}
\end{equation}
Whenever the differential identity is valid and the physical heat-bath interpretation in \cref{ass:M13} is available,
\begin{equation}
  \dot S_{\mathrm{tot}}(t)
  =k_B\mathcal{I}_{\muEq}(f_t)
  \ge0.
  \label{eq:second_law_entropy_production}
\end{equation}
If, in addition, \cref{ass:M8} supplies an LSI of constant \(\rho>0\), then
\begin{equation}
  F[\nu_t]-F[\muEq]
  \le
  e^{-2\rho(t-s)}
  \left[
    F[\nu_s]-F[\muEq]
  \right].
  \label{eq:free_energy_exponential_convergence}
\end{equation}
\end{theorem}

\begin{proof}
By \cref{eq:gibbs_free_energy_identity},
\begin{equation}
  F[\nu_r]-F[\muEq]
  =k_BT\KL{\nu_r}{\muEq}
  \label{eq:second_law_proof_identity}
\end{equation}
for every admissible time \(r\). Apply \cref{eq:integrated_entropy_dissipation} with \(\mu=\muEq\):
\begin{equation}
  \KL{\nu_t}{\muEq}
  +\int_s^t\mathcal{I}_{\muEq}(f_r)\dd r
  =\KL{\nu_s}{\muEq}.
  \label{eq:second_law_proof_KL_balance}
\end{equation}
Multiply by \(k_BT\) and use \cref{eq:second_law_proof_identity} at \(r=s,t\). The equilibrium constant cancels, giving \cref{eq:free_energy_integrated_balance}. Since the integral is nonnegative, \cref{eq:free_energy_monotonicity} follows. For autonomous isothermal relaxation, the thermodynamic balance \cref{eq:autonomous_balance} gives
\begin{equation}
  \dot S_{\mathrm{tot}}
  =-T^{-1}\dot F
  =k_B\mathcal{I}_{\muEq}(f_t),
  \label{eq:second_law_proof_entropy_rate}
\end{equation}
which proves \cref{eq:second_law_entropy_production}. Finally, the LSI estimate \cref{eq:entropy_exponential_decay} multiplied by \(k_BT\) gives \cref{eq:free_energy_exponential_convergence}.
\end{proof}

\subsubsection{Kinetic Entropy Dissipation and the Failure of Instantaneous Strictness}

For the underdamped generator \cref{eq:kinetic_generator_decomp}, the carre du champ is generated entirely by the momentum diffusion:
\begin{equation}
  \Gamma_L(g)
  =k_BT
  (\nabla_pg)^{\mathsf T}
  \Gfr
  \nabla_pg.
  \label{eq:kinetic_carre_du_champ}
\end{equation}
Hence, under the corresponding entropy regularity,
\begin{equation}
  \frac{\dd}{\dd t}
  \KL{f_t\piEq}{\piEq}
  =-k_BT
  \int
  f_t
  (\nabla_p\log f_t)^{\mathsf T}
  \Gfr
  \nabla_p\log f_t
  \dd\piEq.
  \label{eq:kinetic_entropy_dissipation}
\end{equation}
Now let
\begin{equation}
  f(q,p)=g(q)
  \label{eq:kinetic_zero_instant_diss_density}
\end{equation}
with \(g\) nonconstant and normalized. Then
\begin{equation}
  \nabla_p\log f=0,
  \label{eq:kinetic_zero_p_gradient}
\end{equation}
so the right-hand side of \cref{eq:kinetic_entropy_dissipation} vanishes at that instant even though \(f\ne1\). Therefore the implication
\begin{equation}
  \mathcal{I}(f)=0
  \Longrightarrow
  f=1
  \label{eq:invalid_kinetic_strictness}
\end{equation}
is not valid as an instantaneous statement for the degenerate kinetic diffusion.

\subsubsection{Hypocoercive Transfer of Information}

The missing mechanism is coupling. Hamiltonian transport differentiates in
both \(q\) and \(p\), while the noise differentiates only in \(p\).
Commutators transfer regularity and decay between these directions.
This is the essence of hypocoercivity, for which Villani
\cite{Villani2009} develops a systematic framework.
For a quadratic potential the transition can be computed exactly;
the following theorem derives explicit entropy bounds without assuming
a kinetic decay estimate.

\begin{theorem}[Explicit entropy convergence for a quadratic kinetic branch]
\label{thm:conditional_hypocoercivity}
Fix dimensionless coordinates and time, and let \(k,\gamma,\theta>0\).
Consider the one-coordinate Langevin system
\[
 dq_t=p_t\,dt,\qquad
 dp_t=(-kq_t-\gamma p_t)\,dt+\sqrt{2\gamma\theta}\,dW_t.
\]
Its unique invariant probability is
\(\piEq=N(0,\operatorname{diag}(\theta/k,\theta))\).
For every initial law \(\nu_0\) with finite relative entropy, put
\begin{align*}
 B&=\begin{pmatrix}0&\sqrt{k}\\-\sqrt{k}&-\gamma\end{pmatrix},
 &R_t&=e^{tB},&r_t&=\|R_t\|_{\mathrm{op}},\\
 \mathsf P&=
 \begin{pmatrix}
 \gamma^{-1}+\gamma/(2k)&1/(2\sqrt{k})\\
 1/(2\sqrt{k})&\gamma^{-1}
 \end{pmatrix}.
\end{align*}
Let \(p_-\) and \(p_+\) be the smallest and largest eigenvalues of
\(\mathsf P\). Then \(0<r_t<1\) for every \(t>0\), and
\begin{equation}
 \KL{\nu_t}{\piEq}
 \le r_t^2\KL{\nu_0}{\piEq}
 \le \min\{1,(p_+/p_-)e^{-t/p_+}\}\KL{\nu_0}{\piEq}.
 \label{eq:conditional_hypocoercive_rate}
\end{equation}
Thus relative entropy converges to zero with explicit constants, and
\(\|\nu_t-\piEq\|_{\mathrm{TV}}\le
\sqrt{\KL{\nu_t}{\piEq}/2}\).
\end{theorem}

\begin{proof}
In the normalized variables \(x=(\sqrt{k/\theta}\,q,p/\sqrt{\theta})\),
the invariant covariance is the identity and the diffusion covariance is
\(A=\operatorname{diag}(0,2\gamma)\). Direct substitution gives
\(B+B^{\mathsf T}+A=0\). The characteristic polynomial of \(B\) is
\(z^2+\gamma z+k\), whose roots have negative real part.
The exact transition is therefore the Gaussian channel
\begin{align*}
 x_t&=R_tx_0+\xi_t,\qquad \xi_t\sim N(0,Q_t),\\
 Q_t&=\int_0^t e^{sB}Ae^{sB^{\mathsf T}}\,ds
     =I-R_tR_t^{\mathsf T},
\end{align*}
with \(\xi_t\) independent of \(x_0\).
The two columns \(e_2\) and \(Be_2=(\sqrt{k},-\gamma)^{\mathsf T}\)
span \(\mathbb R^2\). More explicitly, if
\(v^{\mathsf T}Q_tv=0\), continuity and nonnegativity of the integrand
give \(v^{\mathsf T}e^{sB}e_2=0\) on \([0,t]\). Its value and
derivative at zero imply \(v_2=0\) and \(\sqrt{k}v_1=0\).
Thus \(Q_t>0\), and \(r_t<1\). Invertibility of the matrix exponential
gives \(r_t>0\). The same transition shows convergence to \(N(0,I)\)
and uniqueness: in the stationary characteristic-function identity,
let \(t\) tend to infinity to obtain the Gaussian characteristic function.

For any matrix \(U\) with \(\|U\|_{\mathrm{op}}\le1\), the channel
\[
 \mathcal K_U(x,\cdot)=N(Ux,I-UU^{\mathsf T})
\]
preserves \(N(0,I)\), including when its noise covariance is singular.
At a fixed positive time set \(U_t=R_t/r_t\). Applying first
\(\mathcal K_{U_t}\) and then the scalar channel \(\mathcal K_{r_tI}\)
has mean \(R_tx\) and covariance
\(r_t^2(I-U_tU_t^{\mathsf T})+(1-r_t^2)I=Q_t\).
Hence it is exactly the transition above.
Data processing bounds entropy after the first channel by the initial
entropy. The second is the standard Gaussian Ornstein--Uhlenbeck
semigroup at time \(s=-\log r_t\); Gross's logarithmic Sobolev
inequality \cite{Gross1975}, with generator \(\Delta-x\cdot\nabla\),
gives the further factor \(e^{-2s}=r_t^2\).
The conclusion extends from regular densities to every finite-entropy
law by entropy approximation and the semigroup contraction.
Relative entropy is unchanged by the invertible coordinate normalization.

Finally, \(\mathsf P>0\), since its first diagonal entry is positive and
\(\det\mathsf P=\gamma^{-2}+(4k)^{-1}>0\). Matrix multiplication gives
\[
 B^{\mathsf T}\mathsf P+\mathsf PB=-I.
\]
Along \(\dot z=Bz\),
\[
 \frac d{dt}(z^{\mathsf T}\mathsf Pz)
 =-|z|^2\le-p_+^{-1}z^{\mathsf T}\mathsf Pz.
\]
Norm equivalence and Gronwall yield
\(\|R_t\|_{\mathrm{op}}^2\le(p_+/p_-)e^{-t/p_+}\).
Combining this with \(r_t\le1\) proves the estimate. Pinsker's
inequality gives the total-variation bound in the convention
\(\|\nu-\pi\|_{\mathrm{TV}}=\sup_A|\nu(A)-\pi(A)|\).
\end{proof}

\begin{remark}
The theorem derives a rate for the specified quadratic branch using
the established Gaussian logarithmic Sobolev inequality after an
explicit channel factorization. The finite-time factor \(r_t^2\) is
optimal among bounds of this form: a translated \(N(m,I)\) has input
entropy \(|m|^2/2\) and output entropy \(|R_tm|^2/2\), with equality
when \(m\) is a maximizing right singular vector of \(R_t\).
For \(k=\gamma=1\), \(p_\pm=(5\pm\sqrt5)/4\), so the coarse prefactor is
\((3+\sqrt5)/2\) and the exponential rate is \(4/(5+\sqrt5)\).
For an initial position displacement, the entropy derivative at zero
still vanishes; the prefactor cannot in general be replaced by one while
retaining a positive uniform exponential rate from time zero.
Nonquadratic confinement requires a separate theorem with its actual
Hessian, regularity, and functional-inequality assumptions.
\end{remark}

The corresponding numerical diagnostic is shown in Figure~\ref{fig:kinetic-entropy14}.
\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{kinetic_entropy14.pdf}
\caption{Exact entropy relaxation in the normalized quadratic kinetic
model with \(k=\gamma=\theta=1\). The two translated Gaussian initial
laws have mean \(e_1\) or \(e_2\) and identity covariance. The solid
curves show their entropy divided by its initial value; the dashed
curve is the optimal all-input factor \(\|e^{tB}\|_{\mathrm{op}}^2\).
The dotted curve is the explicit Lyapunov bound. These are analytic
model evaluations, not experimental data.}
\label{fig:kinetic-entropy14}
\end{figure}

\begin{remark}
For a nonquadratic kinetic model, quantitative decay depends on confinement,
Hessian growth, and the functional inequalities available for its invariant
law. A rate for the quadratic model cannot be transferred to that setting
without verifying the hypotheses of an appropriate theorem.
\end{remark}

% =====================================================================

% =====================================================================
\section{Time Reversal, Path Entropy, and Recurrence}
\label{sec:time_arrow_unified}

An experiment that lets a prepared system relax and an experiment that
reverses its complete microscopic motion are different preparations.
Reversing velocities is only part of the second operation: reservoir
correlations, driving, and time-odd parameters must also be specified.
We therefore compare explicit forward and reverse laws before assigning
an entropy production to their difference. This explains how a
nonequilibrium ensemble can relax even when its equilibrium dynamics
obey detailed balance, and why recurrence of an individual trajectory
does not imply recurrence of the relaxing probability law.

\subsection{Four Complementary Manifestations of Time Irreversibility}
\label{sec:four_levels}

\subsubsection{Level I: Generator Structure and Generalized Detailed Balance}

Physical time reversal must account for odd variables. Under \cref{ass:M6}, define generalized equilibrium reversibility by
\begin{equation}
  L^{\dagger_\mu}
  =\Theta L\Theta^{-1}.
  \label{eq:generalized_detailed_balance}
\end{equation}
The generalized reversal defect is
\begin{equation}
  \mathfrak R
  =L^{\dagger_\mu}
  -\Theta L\Theta^{-1}.
  \label{eq:reversal_defect}
\end{equation}
Thus \(\mathfrak R=0\) characterizes generalized detailed balance on the relevant domain.

For the kinetic equilibrium model, \(\Theta(q,p)=(q,-p)\). The Hamiltonian transport obeys
\begin{equation}
  \Theta A\Theta^{-1}=-A,
  \label{eq:Theta_A}
\end{equation}
and the dissipative component obeys
\begin{equation}
  \Theta S\Theta^{-1}=S.
  \label{eq:Theta_S}
\end{equation}
Since \(A^{\dagger_{\piEq}}=-A\) and \(S^{\dagger_{\piEq}}=S\),
\begin{equation}
  L^{\dagger_{\piEq}}
  =S-A
  =\Theta(S+A)\Theta^{-1}.
  \label{eq:kinetic_generalized_reversibility}
\end{equation}
Hence an equilibrium stochastic process can possess both nonzero dissipation and nonzero antisymmetric transport while remaining reversible in the physically correct generalized sense. This observation prevents the false identification
\begin{equation}
  S\ne0
  \quad\Longleftrightarrow\quad
  \text{stationary time-reversal breaking}.
  \label{eq:dissipation_not_reversal_breaking}
\end{equation}

\subsubsection{Level II: Strict Contraction Excludes a Physical Positive Markov Inverse}

\begin{theorem}[No invariant-measure-preserving positive Markov inverse]
\label{thm:no_Markov_inverse}
Let \(P\) be a Markov kernel preserving \(\mu\), and suppose
\begin{equation}
  \KL{\nu P}{\mu}
  <\KL{\nu}{\mu}
  <\infty.
  \label{eq:strict_DPI_assumption}
\end{equation}
Then there is no Markov kernel \(Q\) satisfying simultaneously
\begin{align}
  (\nu P)Q&=\nu,
  \label{eq:Markov_inverse_recovery}
  \\
  \mu Q&=\mu.
  \label{eq:Markov_inverse_invariance}
\end{align}
\end{theorem}

\begin{proof}
If such \(Q\) existed, data processing under \(Q\) would give
\begin{align}
  \KL{\nu}{\mu}
  &=\KL{(\nu P)Q}{\mu Q}
  \notag\\
  &\le\KL{\nu P}{\mu},
  \label{eq:inverse_DPI_contradiction_step}
\end{align}
which contradicts \cref{eq:strict_DPI_assumption}. Therefore no such positive Markov recovery map exists.
\end{proof}

\begin{remark}[Reverse process versus inverse semigroup]
\label{rem:reverse_not_inverse}
\Cref{thm:no_Markov_inverse} does not say that a time-reversed diffusion cannot be mathematically constructed. A reverse process may exist and may itself be Markov under suitable regularity. The theorem excludes a much stronger object: a positive \(\mu\)-preserving Markov recovery map that undoes a strictly information-losing forward step on the specified law.
\end{remark}

\subsubsection{Level III: Thermodynamic-Law Ordering and Nonrecurrence}

\begin{theorem}[No exact recurrence of a non-equilibrium law under strict exponential contraction]
\label{thm:no_law_recurrence}
Suppose that \(\KL{\nu_s}{\mu}<\infty\) and that for \(t>s\),
\begin{equation}
  \KL{\nu_t}{\mu}
  \le
  e^{-2\rho(t-s)}
  \KL{\nu_s}{\mu},
  \qquad
  \rho>0.
  \label{eq:strict_exponential_contraction_recurrence}
\end{equation}
If
\begin{equation}
  \nu_t=\nu_s,
  \label{eq:law_recurrence_assumption}
\end{equation}
then \(\nu_s=\mu\).
\end{theorem}

\begin{proof}
Let
\begin{equation}
  H=\KL{\nu_s}{\mu}\ge0.
  \label{eq:recurrence_H}
\end{equation}
By \cref{eq:law_recurrence_assumption}, the left-hand side of \cref{eq:strict_exponential_contraction_recurrence} equals \(H\). Hence
\begin{equation}
  H\le e^{-2\rho(t-s)}H.
  \label{eq:recurrence_contraction_inequality}
\end{equation}
Since \(t>s\) and \(\rho>0\),
\begin{equation}
  0<e^{-2\rho(t-s)}<1.
  \label{eq:contraction_factor_less_one}
\end{equation}
Subtracting the right-hand side of \cref{eq:recurrence_contraction_inequality} from the left gives
\begin{equation}
  \left[
    1-e^{-2\rho(t-s)}
  \right]H\le0.
  \label{eq:recurrence_H_zero_step}
\end{equation}
Both factors are nonnegative and the first is strictly positive, so \(H=0\). Relative entropy vanishes only at equality of the measures; hence \(\nu_s=\mu\).
\end{proof}

This theorem does not exclude an individual stochastic trajectory from returning to a previously visited region. It excludes exact recurrence of the full non-equilibrium probability law under the stated strict contraction.
The finite-entropy assumption is necessary for the subtraction in the
proof: \(+\infty\le c(+\infty)\), with \(0<c<1\), gives no information.
For example, identity evolution on \([0,1]\), Lebesgue invariant
probability \(\mu\), and \(\nu_t=\delta_0\) satisfies that extended-real
inequality and exact recurrence without \(\nu_t=\mu\).

\subsubsection{Level IV: Path Asymmetry and History Relaxation}

Let \(\PP_{[0,T]}\) be the forward path law and let \(\PP^R_{[0,T]}\) be the correctly parity-reversed path law. Define
\begin{equation}
  \Sigma_{[0,T]}
  =\KL{\PP_{[0,T]}}{\PP^R_{[0,T]}}.
  \label{eq:path_KL_definition}
\end{equation}
This quantity measures distinguishability of forward and reversed histories. It is conceptually different from the state relative entropy
\begin{equation}
  \KL{\nu_t}{\muEq}
  \label{eq:state_KL_distinct}
\end{equation}
and also from a history-ensemble relaxation functional
\begin{equation}
  \KL{\nu_t^{\Omega}}{\muEq^{\Omega}}.
  \label{eq:history_relaxation_KL}
\end{equation}
The three quantities coincide only in special structures that must be proved separately.

The endpoint convention is part of the definition. If the forward law starts
from \(\nu_0\) and ends at \(\nu_T\), the endpoint-matched reversed law
starts from \(\Theta_{\#}\nu_T\) and evolves under the reversed protocol.
Let \(\rho_0,\rho_T\) be densities relative to the same parity-invariant
physical phase volume. Under \cref{ass:M6,ass:M13}, local detailed balance
with the stated bath-heat convention, and mutual absolute continuity on the
finite window,
\begin{equation}
  \log
  \frac{\dd\PP_{[0,T]}}
       {\dd\PP^{R,\Theta}_{[0,T]}}(\omega)
  =
  \log \rho_0(X_0)
  -\log \rho_T(X_T)
  +
  \beta Q_{\mathrm{bath}}[\omega].
  \label{eq:path_total_entropy_endpoint_matched}
\end{equation}
The right-hand side is
\begin{equation}
  \frac{\Delta s_{\mathrm{sys}}[\omega]
  +\Delta s_{\mathrm{med}}[\omega]}{k_B}.
  \label{eq:path_total_entropy_split}
\end{equation}
If the reversed law instead starts from a density \(g_T\) relative to that
same phase volume and is not endpoint matched, then the calculation contains
the explicit boundary mismatch
\begin{equation}
  \log \rho_0(X_0)
  -\log g_T(\Theta X_T)
  +
  \beta Q_{\mathrm{bath}}[\omega],
  \label{eq:path_endpoint_mismatch}
\end{equation}
which must not be suppressed. In particular, if \(\rho_t=f_t\pi\) for a
fixed Gibbs reference \(\pi\propto e^{-\beta U}\), the endpoint difference
is \(\log f_0(X_0)-\log f_T(X_T)+\beta\Delta U\).
Using Gibbs-relative densities without this energy term would count heat
incorrectly. A full derivation is given in \cref{sec:ta-exact-arrow}.
If the forward and reversed path laws are not mutually absolutely continuous,
the ordinary integral fluctuation relation requires a singular correction.
Write \(Q=Q_{\mathrm{ac}}+Q_{\mathrm s}\) for the reversed comparison law
decomposed relative to the forward law \(P\), and set
\(\lambda_{\mathrm S}=Q_{\mathrm s}(\Omega)\).
With \(\Delta s_{\mathrm{tot}}/k_B=-\log(dQ_{\mathrm{ac}}/dP)\),
\begin{equation}
  \EE\!\left[
    \exp(-\Delta s_{\mathrm{tot}}/k_B)
  \right]
  =
  1-\lambda_{\mathrm S},
  \label{eq:absolute_irreversibility_correction}
\end{equation}
where a zero density gives infinite production and zero exponential weight
\cite{MurashitaFunoUeda2014}. The identity follows by integrating
\(dQ_{\mathrm{ac}}/dP\); \cref{prop:ta-likelihood} gives the precise
measure-theoretic statement. This is why the comparison law must be named.

% =====================================================================

\subsection{Endpoint measures, fluctuation identities, and three distinct arrows}
\label{sec:ta-exact-arrow}

\subsubsection{The reverse experiment is part of the observable}

A statement about the direction of time requires two specified experiments.
Let \(P\) be the forward law on a finite interval \([0,T]\), let
\(\widetilde P\) be a declared reverse experiment, and set
\(Q=\mathcal R_\#\widetilde P\), where
\((\mathcal R\omega)_t=\Theta\omega_{T-t}\) and \(\Theta\) changes the sign
of odd variables. The reversed driving protocol, initial law, and parity of
external fields belong to this definition. Comparing two unspecified
``directions'' has no invariant thermodynamic meaning.

\begin{proposition}[Path likelihood and absolute irreversibility]
\label{prop:ta-likelihood}
Suppose \(P\) and \(Q\) are equivalent probability measures and put
\(\Sigma=\log(dP/dQ)\). Then
\begin{equation}
 \mathbb E_P e^{-\Sigma}=1,\qquad
 \mathbb E_P\Sigma=D(P\Vert Q)\geq0,\qquad
 P(\Sigma\leq-s)\leq e^{-s}\quad(s\geq0).
 \label{eq:ta-ift}
\end{equation}
The mean may be infinite; equality of the finite mean to zero holds exactly
when \(P=Q\). More generally let \(Q=Q_{\rm ac}+Q_{\rm s}\) be the
Lebesgue decomposition with respect to \(P\), write
\(q=dQ_{\rm ac}/dP\), and let \(\lambda=Q_{\rm s}(\Omega)\).
With \(\Sigma=-\log q\), including \(+\infty\) on \(\{q=0\}\),
\begin{equation}
 \mathbb E_P e^{-\Sigma}=1-\lambda.
 \label{eq:ta-singular-ift}
\end{equation}
When \(P\ll Q\), this \(\Sigma\) is \(\log(dP/dQ)\),
\(P\)-almost surely. Its negative part is integrable, so its mean is
well defined with values in \(( -\infty,+\infty]\). If \(\lambda<1\),
\(\mathbb E_P\Sigma\geq-\log(1-\lambda)\). For arbitrary
\(0\le\lambda\le1\), the sharper tail bound is
\(P(\Sigma\le-s)\le(1-\lambda)e^{-s}\), \(s\ge0\).
\end{proposition}
\begin{proof}
For equivalent laws, integrating \(dQ/dP\) gives the fluctuation
identity, while the definition of relative entropy gives
\(\mathbb E_P\Sigma=D(P\Vert Q)\), including the infinite case.
Gibbs' inequality gives nonnegativity and the stated equality condition.

In the general case, \(\int q\,dP=Q_{\rm ac}(\Omega)=1-\lambda\).
Write \(\Sigma^-:=\max\{-\Sigma,0\}\). Since
\(\Sigma^-=\max\{\log q,0\}\le q\), its integral is finite.
Thus \(\mathbb E_P\Sigma=\mathbb E_P\Sigma^+-\mathbb E_P\Sigma^-\)
is well defined and can equal \(+\infty\); no subtraction of two
infinite integrals occurs. If \(P(q=0)>0\), the mean is \(+\infty\).
For \(a=1-\lambda>0\), the claimed lower bound is immediate when
the positive part has infinite integral. In the remaining case
\(q>0\) almost surely and \(-\log q\) is integrable. The pointwise
inequality \(\log(q/a)\le q/a-1\), after integration, yields
\(\mathbb E_P[-\log q]\ge-\log a\).
Finally, \(e^{-\Sigma}=q\), with \(e^{-\infty}=0\), so Markov's
inequality gives \(P(\Sigma\le-s)\le e^{-s}\mathbb E_Pq
=(1-\lambda)e^{-s}\). This also covers \(\lambda=1\), for which
\(q=0\) almost surely. Setting \(\lambda=0\) recovers the equivalent-law
bound.
\end{proof}

Nonnegative mean production permits negative production on individual finite
histories. Identifying \(k_B\Sigma\) with physical total entropy requires
local detailed balance and a specified reservoir; the measure identity alone
does not supply a thermometer, a heat variable, or a microscopic bath.

\subsubsection{A reference-density correction in the heat formula}

To display every endpoint term, use even variables on a torus, a constant
positive diffusion matrix \(D\), a smooth time-independent drift \(b\),
and the equation \(dX=b(X)dt+\sqrt{2D}\,dW\). Let \(p_0,p_T\) denote
positive densities relative to coordinate volume. The reverse experiment
uses the same drift and starts from \(p_T\). Under the finite-window
absolute-continuity assumptions, the path ratio is
\begin{equation}
 \Sigma=\log\frac{p_0(X_0)}{p_T(X_T)}
       +\int_0^T(D^{-1}b)(X_t)\circ dX_t.
 \label{eq:ta-density-heat}
\end{equation}
One way to verify the sign is to compare midpoint transition weights. The
difference of the two quadratic actions for increments \(dX\) and
\(-dX\) is \(b^TD^{-1}\circ dX\); their divergence terms cancel.
Multiplication by the initial densities gives the two endpoint terms.
Equivalently, the diffusion time-reversal theorem and Girsanov's formula
give the same expression. In a thermal realization \(b=D F/\theta\),
\(\theta=k_BT_{\rm bath}\), the integral is
\(Q_{\rm bath}/\theta\), with \(Q_{\rm bath}=\int F\circ dX\).

Now introduce a Gibbs reference \(\pi=Z^{-1}e^{-U/\theta}\) and write
\(p_t=f_t\pi\). Merely changing the reference density gives
\begin{align}
 \log\frac{p_0(X_0)}{p_T(X_T)}
 &=\log\frac{f_0(X_0)}{f_T(X_T)}
          +\frac{U(X_T)-U(X_0)}{\theta},\notag\\
 \Sigma&=\log\frac{f_0(X_0)}{f_T(X_T)}
          +\frac{\Delta U+Q_{\rm bath}}{\theta}.
 \label{eq:ta-gibbs-endpoint}
\end{align}
Consequently a Gibbs-relative endpoint logarithm cannot simply be added to
the full bath heat. For a conservative undriven force \(F=-\nabla U\),
\(Q_{\rm bath}=-\Delta U\) and those energy terms cancel. With work
\(W=\Delta U+Q_{\rm bath}\), the last term is \(W/\theta\).
Time-dependent reference potentials also require their partition-function
change and the prescribed protocol reversal; they are not covered by the
fixed-reference simplification above.

\subsubsection{Relaxation, stationary circulation, and information loss}

\begin{proposition}[Endpoint-matched relaxation identity]
\label{prop:ta-relaxation}
Let a Markov diffusion have invariant probability \(\pi\) and be reversible
under the declared measurable parity involution \(\Theta\), with
\(\Theta_\#\pi=\pi\). Write \(R=P_\pi\) for its stationary path law, so
\(\mathcal R_\#R=R\). Let \(p_T=(X_T)_\#P_{p_0}\) and set
\(Q=\mathcal R_\#P_{\Theta_\#p_T}\). Assume
\(p_0=f_0\pi\) and \(p_T=f_T\pi\), where \(f_0,f_T\) are measurable,
finite and positive \(\pi\)-almost everywhere, and
\(\int|\log f_i|\,dp_i<\infty\) for \(i=0,T\).
Then the path laws are equivalent, all three relative entropies below are
finite, and
\begin{equation}
 \log\frac{dP_{p_0}}{dQ}
 =\log f_0(X_0)-\log f_T(X_T),\qquad
 D(P_{p_0}\Vert Q)=D(p_0\Vert\pi)-D(p_T\Vert\pi).
 \label{eq:ta-relaxation-path}
\end{equation}
\end{proposition}
\begin{proof}
Let \(K_x\) denote the conditional path law started at \(x\).
It is concentrated on \(\{X_0=x\}\), and \(P_p=\int K_x\,p(dx)\).
For every nonnegative measurable path function \(g\),
\[
 \int g\,dP_{p_0}
 =\int f_0(x)\!\left(\int g\,dK_x\right)\pi(dx)
 =\int g\,f_0(X_0)\,dR.
\]
Thus the initial-density change is derived from the path kernel.
Parity invariance gives
\(d(\Theta_\#p_T)/d\pi=f_T\circ\Theta\). Reversing this path law and using
\(\Theta X_0=X_T\circ\mathcal R\) and
\(\mathcal R_\#R=R\) gives \(dQ/dR=f_T(X_T)\).
Both densities are positive \(R\)-almost everywhere because the two
stationary endpoint marginals are \(\pi\). Their Radon--Nikodym ratio
therefore gives the first identity.
The prescribed endpoint logarithmic moments make both terms integrable
under \(P_{p_0}\), since its endpoint laws are exactly \(p_0,p_T\).
Integrating their difference proves the second identity with finite
terms; no subtraction of two infinite entropies is used.
\end{proof}

Thus stationary equilibrium has zero path production while relaxation from
a nonequilibrium law can have positive endpoint-matched path production.
There is no contradiction between reversible equilibrium dynamics and a
strictly decreasing nonequilibrium free energy.

For a complementary maintained process, retain even variables and set
\begin{equation}
 b=D\nabla\log\pi+c,\qquad \nabla\cdot(\pi c)=0,
 \qquad f=p/\pi,\qquad J=pc-Dp\nabla\log f.
\end{equation}
Integration by parts, with periodic conditions or vanishing boundary terms,
gives
\begin{align}
 -\frac d{dt}D(p\Vert\pi)
   &=\int p\,\nabla\log f^TD\nabla\log f=:\mathcal I_D(p),\notag\\
 \int\frac{J^TD^{-1}J}{p}
   &=\mathcal I_D(p)+\int p\,c^TD^{-1}c.
 \label{eq:ta-split}
\end{align}
Indeed the transport contribution is
\(\int\pi c\cdot\nabla f=0\); the same expression removes the cross
term in the second line. The first formula expresses free-energy decay since
\(F(p)-F(\pi)=\theta D(p\Vert\pi)\). Under the thermal interpretation
of \eqref{eq:ta-density-heat}, the second formula is the expected rate of
total entropy production in units of \(k_B\): the mean medium rate is
\(\int J\cdot D^{-1}b\), and the Shannon entropy rate is
\(-\int J\cdot\nabla\log p\).

At \(p=\pi\), the state KL is constant and the stationary path rate is
\(\int\pi c^TD^{-1}c\). Directly, the reversed stationary drift is
\(b^R=-b+2D\nabla\log\pi\); Girsanov's quadratic cost is
\(\tfrac12(2c)^T(2D)^{-1}(2c)=c^TD^{-1}c\).
This calculation requires the stated all-even fixed-drive reversal. An odd
Hamiltonian transport current must not be counted as dissipative by this
formula without its parity decomposition and noise-range test.

Finally, suppose a Markov evolution \(K_t\) preserves \(\pi\) and
strictly decreases \(D(p\Vert\pi)\) for a particular nonequilibrium
\(p\). There is no positive Markov kernel \(R_t\) preserving \(\pi\)
with \(R_tK_tp=p\): data processing would give
\begin{equation}
 D(p\Vert\pi)=D(R_tK_tp\Vert R_t\pi)
 \leq D(K_tp\Vert\pi)<D(p\Vert\pi).
\end{equation}
This is an information-recovery obstruction, not a prohibition on defining a
reverse diffusion. Exponential decay, if needed, requires a functional
inequality such as \(\mathcal I_D(p)\geq\lambda D(p\Vert\pi)\).
Invariance alone does not give that inequality or cosmic convergence.

\subsubsection{What can be inferred across physical sectors}

The common origin supplies a testable statement only after the energy,
mobility, noise, physical time, and observation map have been fixed.
For an observation \(Y=P(X)\) on standard Borel path spaces, disintegration
gives the following decomposition when \(P_X\ll Q_X\) and
\(D(P_X\Vert Q_X)<\infty\):
\begin{equation}
 D(P_X\Vert Q_X)=D(P_Y\Vert Q_Y)
 +\int D(P_X(\cdot\mid y)\Vert Q_X(\cdot\mid y))P_Y(dy).
\end{equation}
An observed arrow is therefore bounded by the full arrow. Under these
finite-entropy hypotheses, the deficit is the integral of nonnegative
conditional relative entropies. It vanishes if and only if
\(P_X(\cdot\mid y)=Q_X(\cdot\mid y)\) for \(P_Y\)-almost every \(y\),
because relative entropy is zero exactly for identical probability laws.
Data processing remains valid with extended values, but an equality
\(+\infty=+\infty\) does not imply equality of hidden conditional laws.
Small simulation error does not establish this equality criterion.
Convergence of a regulated probability law likewise does not establish
bounded spacetime curvature, preservation of a physical constraint, or
regularity after removal of the regulator. Those statements need their own
dynamical estimates. The distinction makes the proposed common origin
falsifiable without assigning the same evidential meaning to every sector.

\subsection{Nonequilibrium Steady States and Path Entropy Production}
\label{sec:NESS}

Stationarity means that the density no longer changes; it does not mean
that matter or probability has stopped circulating. A particle driven
around a ring can have a stationary position distribution while the
drive continually supplies work that is released as heat. The state
relative entropy is then constant, but the forward and reversed path
laws differ. The following formulas distinguish these two observations
and identify the additional heat accounting required for a physical
entropy-production rate.

\subsubsection{Stationary Current Decomposition}

Consider an overdamped diffusion on a compact domain or a periodic torus with constant positive-definite diffusion matrix \(\Diff\). Let the Fokker-Planck equation be
\begin{equation}
  \partial_t\rho
  =-\nabla\cdot J,
  \label{eq:NESS_FPE}
\end{equation}
with current
\begin{equation}
  J=b\rho-\Diff\nabla\rho.
  \label{eq:NESS_current}
\end{equation}
Let \(\pi\) be a stationary density and define
\begin{equation}
  J_{\mathrm{ss}}
  =b\pi-\Diff\nabla\pi,
  \qquad
  \nabla\cdot J_{\mathrm{ss}}=0.
  \label{eq:NESS_stationary_current}
\end{equation}
Set
\begin{equation}
  f=\frac{\rho}{\pi},
  \qquad
  v_{\mathrm{ss}}=\frac{J_{\mathrm{ss}}}{\pi}.
  \label{eq:NESS_f_v}
\end{equation}
Because \(\rho=f\pi\),
\begin{align}
  J
  &=bf\pi-\Diff(\pi\nabla f+f\nabla\pi)
  \notag\\
  &=f(b\pi-\Diff\nabla\pi)-\pi\Diff\nabla f
  \notag\\
  &=fJ_{\mathrm{ss}}-\pi\Diff\nabla f.
  \label{eq:NESS_current_decomposition}
\end{align}
Dividing by \(\rho=f\pi\) gives
\begin{equation}
  \frac{J}{\rho}
  =v_{\mathrm{ss}}
  -\Diff\nabla\log f.
  \label{eq:NESS_velocity_decomposition}
\end{equation}

\subsubsection{Housekeeping and Nonadiabatic Entropy Production}

Define the dimensionless total entropy-production rate by
\begin{equation}
  \sigma_{\mathrm{tot}}
  =\int
  \frac{J^{\mathsf T}\Diff^{-1}J}{\rho}\dd x.
  \label{eq:NESS_total_EP}
\end{equation}
Substitute \cref{eq:NESS_velocity_decomposition}:
\begin{align}
  \sigma_{\mathrm{tot}}
  &=\int\rho
  v_{\mathrm{ss}}^{\mathsf T}
  \Diff^{-1}v_{\mathrm{ss}}\dd x
  \notag\\
  &\quad
  -2\int\rho
  v_{\mathrm{ss}}\cdot\nabla\log f\dd x
  \notag\\
  &\quad
  +\int\rho
  (\nabla\log f)^{\mathsf T}
  \Diff
  \nabla\log f\dd x.
  \label{eq:NESS_EP_expansion}
\end{align}
The cross term vanishes because
\begin{align}
  \int\rho v_{\mathrm{ss}}\cdot\nabla\log f\dd x
  &=\int f\pi\frac{J_{\mathrm{ss}}}{\pi}\cdot\frac{\nabla f}{f}\dd x
  \notag\\
  &=\int J_{\mathrm{ss}}\cdot\nabla f\dd x
  \notag\\
  &=-\int f\nabla\cdot J_{\mathrm{ss}}\dd x
  =0.
  \label{eq:NESS_cross_zero}
\end{align}
Hence
\begin{equation}
  \sigma_{\mathrm{tot}}
  =\sigma_{\mathrm{hk}}+\sigma_{\mathrm{na}},
  \label{eq:NESS_EP_split}
\end{equation}
where
\begin{align}
  \sigma_{\mathrm{hk}}
  &=\int\rho
  v_{\mathrm{ss}}^{\mathsf T}
  \Diff^{-1}v_{\mathrm{ss}}\dd x,
  \label{eq:housekeeping_EP}
  \\
  \sigma_{\mathrm{na}}
  &=\int\rho
  (\nabla\log f)^{\mathsf T}
  \Diff
  \nabla\log f\dd x.
  \label{eq:nonadiabatic_EP}
\end{align}

The relative entropy with respect to the stationary density is
\begin{equation}
  \KL{\rho}{\pi}
  =\int\rho\log f\dd x.
  \label{eq:NESS_state_KL}
\end{equation}
Differentiating, using \(\partial_t\rho=-\nabla\cdot J\), and integrating by parts yields
\begin{align}
  \frac{\dd}{\dd t}\KL{\rho_t}{\pi}
  &=\int(\partial_t\rho)\log f\dd x
  \notag\\
  &=\int J\cdot\nabla\log f\dd x
  \notag\\
  &=\int\rho v_{\mathrm{ss}}\cdot\nabla\log f\dd x
  \notag\\
  &\quad
  -\int\rho
  (\nabla\log f)^{\mathsf T}
  \Diff
  \nabla\log f\dd x
  \notag\\
  &=-\sigma_{\mathrm{na}}.
  \label{eq:NESS_KL_nonadiabatic}
\end{align}
Thus state relative-entropy decay measures the nonadiabatic contribution, not the entire NESS entropy production.

\subsubsection{Exact Driven Ring Counterexample}

Consider the diffusion on a ring of circumference \(L>0\), with
\(D>0\) and \(b\ne0\),
\begin{equation}
  \dd X_t
  =b\dd t+\sqrt{2D}\dd W_t
  \pmod L.
  \label{eq:ring_constant_drift}
\end{equation}
The stationary density is
\begin{equation}
  \pi(x)=\frac1L,
  \label{eq:ring_uniform_stationary}
\end{equation}
and the stationary current is
\begin{equation}
  J_{\mathrm{ss}}=\frac{b}{L}.
  \label{eq:ring_stationary_current}
\end{equation}
At stationarity the state relative entropy is
\begin{equation}
  \KL{\pi}{\pi}=0,
  \label{eq:ring_state_KL_zero}
\end{equation}
but the total entropy-production rate is
\begin{align}
  \sigma_{\mathrm{tot}}
  &=\int_0^L
  \frac{(b/L)^2}{D/L}\dd x
  \notag\\
  &=\frac{b^2}{D}>0.
  \label{eq:ring_total_EP}
\end{align}
This exact calculation proves that stationary state KL dissipation and total NESS entropy production cannot be universally identified.

\subsubsection{Forward-Reverse Path KL on the Ring}

For the stationary ring process, the time-reversed stationary drift is \(-b\). The drift difference is therefore \(2b\). Since the covariance in the SDE is \(2D\), the Girsanov relative-entropy rate between the forward and reversed path laws is
\begin{align}
  \KL{\PP_{[0,T]}}{\PP^R_{[0,T]}}
  &=\frac12\int_0^T
  \frac{(2b)^2}{2D}\dd t
  \notag\\
  &=\frac{b^2}{D}T.
  \label{eq:ring_path_KL}
\end{align}
Combining \cref{eq:ring_state_KL_zero,eq:ring_path_KL} gives the explicit inequality
\begin{equation}
  \KL{\PP_{[0,T]}}{\PP^R_{[0,T]}}
  \ne
  \KL{\nu_0}{\pi}
  -\KL{\nu_T}{\pi}
  \label{eq:path_KL_not_state_KL_drop}
\end{equation}
in general.

% =====================================================================

\subsection{Loschmidt, Poincare, and Zermelo}
\label{sec:paradoxes}

\subsubsection{What the Stochastic Theory Does and Does Not Claim about Loschmidt}

The finite Hamiltonian realization gives an explicit preparation-level
comparison. If $f_\tau$ is its full evolved law, exact reversal starts
from $\Theta_*f_\tau$, including its system--reservoir correlations.
A fresh conditional thermal bath is a different preparation. The chain
rule in \eqref{b30:eq:information-transfer} locates the discarded
conditional information; its return is allowed before memory is removed.
The nonstationary reverse diffusion in
\eqref{b30:eq:reverse-drift} retains positive covariance and changes its
drift through the forward density. It is not a negative-diffusion equation.

Loschmidt's argument constructs a reverse trajectory within a reversible microscopic group. In the present framework, the relevant irreversible theorem is instead \cref{thm:no_Markov_inverse}: once a probability law has undergone strict relative-entropy contraction, the information lost by that law cannot be recovered by another positive Markov evolution that preserves the same invariant reference measure. This is a probability-dynamical obstruction, not a denial of the mathematical existence of a reverse diffusion. Rigorous time reversal under finite-entropy assumptions is treated, for example, in \cite{HaussmannPardoux1986,Cattiaux2023}, and stationary diffusion entropy production is analyzed from a complementary generator/path-space viewpoint in \cite{DaCostaPavliotis2023}.

For an equilibrium reversible diffusion, the stationary forward and reverse path laws may coincide. Therefore the implication
\begin{equation}
  \text{stochastic noise}
  \Longrightarrow
  \text{forward/reverse path asymmetry}
  \label{eq:noise_not_path_irreversibility}
\end{equation}
is false in general. The arrow relevant to autonomous thermodynamic relaxation is the ordering of non-equilibrium probability laws by free energy and relative entropy.

\subsubsection{Correct Statement of Poincare Recurrence}

Let \((X,\mathcal B,\mu)\) be a finite measure space and let \(T:X\to X\) be measure preserving:
\begin{equation}
  \mu(T^{-1}A)=\mu(A)
  \label{eq:Poincare_measure_preservation}
\end{equation}
for all measurable \(A\). Poincare recurrence states, in one standard form, that almost every point of any measurable set of positive measure returns to that set infinitely often. The theorem does not require finite dimensionality.

This point can be illustrated by an explicitly infinite-dimensional example. Let
\begin{equation}
  \Omega=\RR^{\mathbb Z},
  \qquad
  \mu=\bigotimes_{n\in\mathbb Z}N(0,1),
  \label{eq:infinite_dimensional_shift_space}
\end{equation}
and define the shift
\begin{equation}
  (\theta\omega)_n=\omega_{n+1}.
  \label{eq:bilateral_shift}
\end{equation}
Then
\begin{equation}
  \theta_{\#}\mu=\mu,
  \qquad
  \mu(\Omega)=1.
  \label{eq:shift_invariance}
\end{equation}
Thus infinite-dimensional probability spaces can satisfy the hypotheses of abstract recurrence.

\subsubsection{Absence of a Flat Infinite-Dimensional Liouville Analogue}

A different statement is true and is useful for understanding why finite-dimensional Liouville volume does not extend naively to Banach trajectory space.

\begin{theorem}[No nonzero locally finite translation-invariant Borel measure]
\label{thm:no_infinite_dim_Lebesgue}
Let \(E\) be an infinite-dimensional separable Banach space. There is no nonzero locally finite Borel measure \(\lambda\) satisfying
\begin{equation}
  \lambda(A+h)=\lambda(A)
  \label{eq:translation_invariance}
\end{equation}
for every Borel set \(A\subset E\) and every \(h\in E\).
\end{theorem}

\begin{proof}
Assume for contradiction that such a nonzero locally finite measure exists. We first extract a ball with both positive and finite measure. Local finiteness means that every point has an open neighbourhood of finite \(\lambda\)-measure. Since \(E\) is separable, every open cover has a countable subcover, so \(E\) is covered by countably many finite-measure open sets. Because \(\lambda\) is nonzero, one member \(U\) of this countable cover satisfies \(\lambda(U)>0\). The separability of \(E\) gives a countable base of open balls. Therefore, if every open ball contained in \(U\) had zero measure, countable subadditivity would imply \(\lambda(U)=0\), a contradiction. Hence there exist \(x_0\in E\) and \(R>0\) such that \(B(x_0,R)\subset U\) and
\begin{equation}
  0<\lambda(B(x_0,R))<\infty.
  \label{eq:positive_finite_translated_ball}
\end{equation}
By translation invariance,
\begin{equation}
  0<\lambda(B(0,R))<\infty,
  \label{eq:positive_finite_ball}
\end{equation}
after replacing \(B(x_0,R)\) by its translate \(B(0,R)\).

Choose any \(0<r<R/8\). Separability gives a countable dense set \((z_j)_{j\ge1}\) in \(E\), and hence
\begin{equation}
  B(0,R)\subset \bigcup_{j=1}^{\infty}B(z_j,r).
  \label{eq:positive_ball_countable_cover}
\end{equation}
If \(\lambda(B(0,r))=0\), translation invariance would give \(\lambda(B(z_j,r))=0\) for every \(j\), and countable subadditivity would contradict \cref{eq:positive_finite_ball}. Hence
\begin{equation}
  \lambda(B(0,r))>0.
  \label{eq:small_ball_positive}
\end{equation}

Because \(E\) is infinite dimensional, Riesz's lemma \cite{Riesz1916} gives a sequence of unit vectors \((u_n)_{n\ge1}\) with \(\|u_n-u_m\|\ge1/2\) whenever \(n\ne m\). Set \(x_n=(R/2)u_n\). Then the open balls \(B(x_n,R/8)\) are pairwise disjoint, because two points lying in the same intersection would force the centre distance to be strictly smaller than \(R/4\), while
\begin{equation}
  \|x_n-x_m\|
  =\frac{R}{2}\|u_n-u_m\|
  \ge \frac{R}{4}.
  \label{eq:riesz_scaled_separation}
\end{equation}
Moreover, \(B(x_n,R/8)\subset B(0,5R/8)\subset B(0,R)\). Translation invariance and \cref{eq:small_ball_positive} give
\begin{align}
  \lambda(B(0,R))
  &\ge
  \sum_{n=1}^{\infty}
  \lambda(B(x_n,R/8))
  \notag\\
  &=\sum_{n=1}^{\infty}
  \lambda(B(0,R/8))
  =+\infty,
  \label{eq:infinite_dim_measure_contradiction}
\end{align}
contradicting the finiteness in \cref{eq:positive_finite_ball}. Therefore no such nonzero measure exists.
\end{proof}

\begin{remark}
\Cref{thm:no_infinite_dim_Lebesgue} rules out a flat translation-invariant analogue of finite-dimensional Lebesgue volume. It does not rule out Gaussian measures, Gibbs measures, invariant stationary probabilities, or Poincare recurrence for finite invariant measures on infinite-dimensional spaces.
\end{remark}

\subsubsection{Resolution of the Zermelo Objection at the Probability-Law Level}

The strongest no-recurrence statement in this paper is therefore not an infinite-dimensional volume argument. It is \cref{thm:no_law_recurrence}. If the thermodynamic law satisfies strict exponential relative-entropy contraction, exact return of the same non-equilibrium law is impossible. An individual sample path may nevertheless return, and an equilibrium stationary process may itself be recurrent in an appropriate sense. This separation removes the logical overreach that would result from claiming that ``history itself cannot recur because path space is infinite dimensional.''

% =====================================================================

% =====================================================================
\subsection{Causal order, clock duration, and a statistical arrow}
\label{subsec:clock12-meaning}

Time enters this construction in three distinct ways. A Lorentzian metric
specifies which events can be connected by causal signals. A material clock
measures duration along a timelike trajectory. A path law specifies whether
forward histories can be distinguished statistically from physically reversed
histories. The last property does not define either of the first two.
In signature $(-+++)$ and coordinates $x^0=ct$, proper time satisfies
\[
 d\tau^2=-c^{-2}g_{\mu\nu}\,dx^\mu dx^\nu .
\]
This formula applies to timelike worldlines, not to an arbitrary Brownian
path in a configuration space. An auxiliary sampling parameter acquires a
physical interpretation only after a clock map has been supplied.

The following result makes the effect of a clock map explicit. It is an
application of the standard time-change construction for Markov processes,
not a derivation of relativistic proper time from a probability law.

\begin{proposition}[A state-dependent clock changes the invariant law]
\label{prop:clock12-timechange}
Let $X_s$ be a conservative diffusion on a connected compact smooth manifold
without boundary, with smooth uniformly elliptic generator
\[
 Lf=b^i\partial_i f+D^{ij}\partial_i\partial_j f,\qquad D=D^{\mathsf T}>0.
\]
Suppose that it has invariant probability $\pi$ and a unique martingale
problem. Let $a$ be smooth and $0<a_-\leq a(x)\leq a_+<\infty$.
Define $T(s)=\int_0^s a(X_v)\,dv$, its inverse $S(t)=T^{-1}(t)$,
and $Y_t=X_{S(t)}$. Then the generator and invariant law of $Y$ are
\begin{equation}\label{eq:clock12-generator-law}
 \widetilde L=a^{-1}L,\qquad
 \widetilde\pi(dx)=\frac{a(x)}{Z_a}\pi(dx),\qquad
 Z_a=\int a\,d\pi .
\end{equation}
The invariant probability is unique. Reversibility is preserved under this
clock change, with respect to the new invariant probability.
\end{proposition}

\begin{proof}
For a smooth $f$, the process
$f(X_s)-f(X_0)-\int_0^s Lf(X_v)\,dv$ is a local martingale.
Substituting $s=S(t)$ and using $dS/dt=1/a(Y_t)$ gives the martingale problem
for $\widetilde L$. The bounds on $a$ prevent clock explosion or stopping.
The smooth uniformly elliptic diffusion on the compact connected state
space has a conservative, irreducible, smoothing semigroup. Its invariant
probability is therefore unique. Integration gives
\[
 \int \widetilde Lf\,d\widetilde\pi
 =Z_a^{-1}\int Lf\,d\pi=0 .
\]
Smooth elliptic well-posedness identifies this infinitesimal identity with
invariance. Finally,
\[
 \langle f,\widetilde Lg\rangle_{\widetilde\pi}
 =Z_a^{-1}\langle f,Lg\rangle_\pi .
\]
Thus symmetry of one generator is equivalent to symmetry of the other on
their smooth cores, and hence of their closed realizations.
\end{proof}

The identity extends to compatible reflecting realizations when the
time-changed martingale problem, conormal boundary condition, and invariant
measure criterion are established. An unbounded clock, a vanishing lapse,
or a singular boundary requires a separate theorem. In particular, this
compact uniformly elliptic result cannot be extended to a black-hole horizon
by substitution.

\subsection{Entropy rates and relaxation after calibration}
\label{subsec:clock12-rates}

For an explicit calculation take a flat torus and assume all state variables
are even under time reversal. Write $\pi(x)$ for the smooth positive
stationary density and
\[
 J_i=b_i\pi-\partial_j(D_{ij}\pi).
\]
Assume the stationary forward and reversed laws satisfy the usual finite
path-energy and absolute-continuity hypotheses. Their relative entropy per
unit $s$ is
\[
 e_s=\int \frac{J^{\mathsf T}D^{-1}J}{\pi}\,dx .
\]
Under \eqref{eq:clock12-generator-law}, direct substitution yields
\[
 \widetilde D=D/a,\qquad
 \widetilde J=J/Z_a,\qquad
 e_t=\int
 \frac{\widetilde J^{\mathsf T}\widetilde D^{-1}\widetilde J}
      {\widetilde\pi}\,dx=\frac{e_s}{Z_a}.
\]
The cancellation follows from
$\partial_j[(D_{ij}/a)(a\pi/Z_a)]
=Z_a^{-1}\partial_j(D_{ij}\pi)$.
This also proves that a positive clock change cannot turn a reversible
diffusion into an irreversible one. For odd variables the reversal must
include their parity; preservation of generalized detailed balance requires
a parity-even clock and the corresponding operator domains.

On a finite path window the informational asymmetry is
$D(P_F\|P_R\circ\mathcal T^{-1})$. Under mutual absolute continuity,
normalization gives
\[
 \mathbb E_F\exp(-\Sigma/k_B)=1,\qquad
 \mathbb E_F\Sigma=k_BD(P_F\|P_R\circ\mathcal T^{-1})\geq0,
\]
where $\Sigma=k_B\log[dP_F/d(P_R\circ\mathcal T^{-1})]$.
The equality of $\Sigma$ with thermodynamic total entropy requires local
detailed balance, reservoir bookkeeping, and the specified endpoint laws.
It does not follow solely from normalization.

An invariant Gibbs law can support irreversible relaxation from a prepared
nonequilibrium distribution while its stationary process is reversible.
Conversely, a stationary circulating law can have positive path entropy
production even though its state relative entropy is constant. Thus duration,
relaxation, and stationary path asymmetry are different physical quantities.

\begin{proposition}[A calibrated spectral-gap bound]
\label{prop:clock12-gap}
Under Proposition~\ref{prop:clock12-timechange}, suppose that $L$ is reversible
and obeys
$\operatorname{Var}_{\pi}f\leq C_P\mathcal E(f,f)$, where
$\mathcal E(f,f)=-\langle f,Lf\rangle_\pi$.
Then
\[
 \operatorname{Var}_{\widetilde\pi}f
 \leq a_+ C_P\,\widetilde{\mathcal E}(f,f),\qquad
 \widetilde{\mathcal E}(f,f)=Z_a^{-1}\mathcal E(f,f).
\]
In particular the new spectral gap is at least $(a_+C_P)^{-1}$.
\end{proposition}
\begin{proof}
Use the variational characterization of variance and choose the old mean:
\[
 \operatorname{Var}_{\widetilde\pi}f
 \leq \int (f-\pi f)^2\,d\widetilde\pi
 \leq (a_+/Z_a)\operatorname{Var}_{\pi}f .
\]
Insert the old Poincare inequality and the displayed Dirichlet-form identity.
The spectral theorem gives exponential $L^2(\widetilde\pi)$ relaxation for
densities initially in that space. This argument does not claim uniform
total-variation convergence from every singular initial law.
\end{proof}

\subsection{An exactly normalized clock experiment}
\label{subsec:clock12-ring}

Consider $dX_s=b\,ds+\sqrt{2D}\,dW_s$ modulo $2\pi$, with $D>0$, and
$a(x)=a_0(1+\eta\cos x)$, where $a_0>0$ and $|\eta|<1$.
The original invariant density is $1/(2\pi)$, whereas
\[
 \widetilde\pi(x)=\frac{1+\eta\cos x}{2\pi},\qquad
 \widetilde J=\frac{b}{2\pi a_0},\qquad
 e_t=\frac{b^2}{Da_0}.
\]
Consequently equilibrium histograms alone cannot identify the clock or
the current: changing $b$ preserves this histogram and changes the arrow.
The example is dimensionless; $a_0$ converts its two declared time units.

For an integer $N\geq3$, set $h=2\pi/N$ and
$q_\pm=D/h^2\pm b/(2h)>0$, and divide the two outgoing
rates at node $i$ by $a_i=a(ih)$. The resulting Markov chain has
$\widetilde\pi_i=a_i/\sum_j a_j$. Its stationary oriented edge flows are
$q_\pm/\sum_j a_j$, so its entropy rate is exactly
\begin{equation}\label{eq:clock12-ring-discrete}
 e_{t,N}=\frac{b}{a_0h}
   \log\frac{D/h^2+b/(2h)}{D/h^2-b/(2h)}
 =\frac{b^2}{Da_0}
  +\frac{b^4h^2}{12D^3a_0}+O(h^4).
\end{equation}
The restriction $N\geq3$ keeps the two neighbours distinct. For $N=2$,
clockwise and counterclockwise jumps reach the same state, so the
state-observed off-diagonal rate is $(q_++q_-)/a_i$. The stationary
flux in either direction is then $(q_++q_-)/\sum_{j=0}^1 a_j$, and the
state-path entropy production is zero. Formula~\eqref{eq:clock12-ring-discrete}
can still describe the two-state system if jump orientations are recorded
as distinct channels; it is not the entropy rate of the state path alone.
The series uses $\log[(1+z)/(1-z)]=2z+2z^3/3+O(z^5)$,
with $|z|=|b|h/(2D)<1$. Thus positivity and second-order entropy-rate
convergence can be checked independently of a stochastic sampling error.
The matrix-exponential experiment uses $(b,D,a_0,\eta)=(0.7,0.4,1.6,0.5)$.
It compares transient densities with the exact stationary law and checks
relative-entropy contraction toward that law. It is a synthetic clock
calibration example, not an observation of fundamental time.
The corresponding numerical values are reported in Table~\ref{tab:clock12-ring-data}.
\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\caption{Synthetic clock experiment. The exact continuum entropy rate is 0.76562500; the invariant residual is the maximum component of $Q^{\mathsf T}\widetilde\pi$.}
\label{tab:clock12-ring-data}
\begin{tabular}{rrrr}
\toprule
$N$ & Entropy rate & Absolute error & Invariant residual\\
\midrule
16 & 0.79809013 & 3.25e-02 & 8.33e-17\\
32 & 0.77329434 & 7.67e-03 & 1.11e-16\\
64 & 0.76751664 & 1.89e-03 & 1.67e-16\\
128 & 0.76609634 & 4.71e-04 & 4.44e-16\\
256 & 0.76574274 & 1.18e-04 & 8.88e-16\\
\bottomrule
\end{tabular}
\end{table}

The corresponding numerical diagnostic is shown in Figure~\ref{fig:clock12-ring}.
\begin{figure}[tbp]
 \centering
 \includegraphics[width=.93\textwidth]{clock12_ring.pdf}
 \caption{A state-dependent clock reweights the invariant density.
 The left panel shows deterministic Markov-semigroup evolution and its
 exact target. The right panel compares discrete stationary path entropy
 rates with the continuum value. The calculation tests a clock
 transformation, not a derivation of a spacetime metric.}
 \label{fig:clock12-ring}
\end{figure}

\subsection{A finite-state proof of the three entropy statements}
\label{subsec:time12-chain}

A clock orders events and measures duration. Entropy production asks a
different question: how well can the statistics of a history be
distinguished from those of its specified reverse? The distinction can
be proved without a continuum limit. Throughout this subsection all
variables are even under reversal, and rates refer to one fixed physical
clock. Odd variables, magnetic protocols, and time-dependent reservoirs
require their corresponding reversed dynamics.

\begin{proposition}[Relaxation and stationary path asymmetry]
\label{prop:time12-decomposition}
Let $q_{ij}$, $i\ne j$, be the rates of an irreducible finite continuous-time
Markov chain. Assume reciprocal support:
$q_{ij}>0$ if and only if $q_{ji}>0$. Let $\pi$ be its unique stationary
probability, and let $p(t)>0$ solve the master equation. Put $f_i=p_i/\pi_i$.
Sums below run over directed edges with positive rate. Then
\begin{align}
 \sigma_{\rm tot}
   &=\sum_{i\ne j}p_iq_{ij}
          \log\frac{p_iq_{ij}}{p_jq_{ji}},\\
 \sigma_{\rm hk}
   &=\sum_{i\ne j}p_iq_{ij}
          \log\frac{\pi_iq_{ij}}{\pi_jq_{ji}},\\
 \sigma_{\rm na}
   &=\sum_{i\ne j}p_iq_{ij}\log\frac{f_i}{f_j}
     =-\frac{d}{dt}D(p(t)\|\pi).
\end{align}
All three rates are nonnegative and
$\sigma_{\rm tot}=\sigma_{\rm hk}+\sigma_{\rm na}$.
These rates have units of inverse time. Multiplication by $k_B$ gives
entropy units, but their physical reservoir interpretation additionally
requires a thermodynamic identification of the rates.
\end{proposition}

\begin{proof}
Stationarity gives
$\sum_{j\ne i}\pi_jq_{ji}=\pi_i\sum_{j\ne i}q_{ij}$.
Define $q^\dagger_{ij}=\pi_jq_{ji}/\pi_i$. Thus the original and adjoint
chains have the same escape rate at every state. Since
$x\log(x/y)\geq x-y$ for $x,y>0$,
\[
 \sigma_{\rm hk}
 =\sum_i p_i\sum_{j\ne i}q_{ij}\log(q_{ij}/q^\dagger_{ij})
 \geq\sum_i p_i\sum_{j\ne i}(q_{ij}-q^\dagger_{ij})=0 .
\]
The same inequality yields
\[
 \sigma_{\rm na}
 =\sum_{i\ne j}\pi_iq_{ij}f_i\log(f_i/f_j)
 \geq\sum_{i\ne j}\pi_iq_{ij}(f_i-f_j)=0,
\]
where the final cancellation uses stationarity after summing over $i$.
Equivalently, with \(w_{ij}=\pi_iq_{ij}\), the relaxation rate is
\[
 \sigma_{\rm na}=\sum_{i\ne j}w_{ij}
 \left[f_i\log(f_i/f_j)-f_i+f_j\right].
\]
Each bracket is nonnegative and vanishes exactly when \(f_i=f_j\).
Thus zero relaxation production forces equal relative densities along
every positive-rate edge. Irreducibility and normalization then give
\(f_i=1\) at every state. This equality criterion requires connectivity;
nonnegativity alone does not establish a unique equilibrium.
Differentiate $D(p\|\pi)=\sum_i p_i\log f_i$ and use $\sum_i\dot p_i=0$:
\[
 \frac{d}{dt}D(p\|\pi)
 =\sum_i\dot p_i\log f_i
 =\sum_{i\ne j}p_iq_{ij}(\log f_j-\log f_i).
\]
Splitting the logarithm in $\sigma_{\rm tot}$ proves the decomposition.
Alternatively, pairing opposite edges gives
\[
 \sigma_{\rm tot}
 =\frac12\sum_{i\ne j}(p_iq_{ij}-p_jq_{ji})
           \log\frac{p_iq_{ij}}{p_jq_{ji}}\geq0.
\]
This last formula also fixes the factor-of-two convention.
\end{proof}

At $p=\pi$, the state relative entropy and $\sigma_{\rm na}$ vanish, but
$\sigma_{\rm hk}$ can remain positive. Detailed balance,
$\pi_iq_{ij}=\pi_jq_{ji}$, makes $\sigma_{\rm hk}=0$.
In a reversible chain prepared away from $\pi$, $\sigma_{\rm na}$ is
instead generally positive during relaxation. Consequently an invariant
law, relaxation to that law, and a stationary arrow are three distinct
properties.

\subsection{The initial law is part of the reversal experiment}
\label{subsec:time12-initial}

Let $\mathcal T_T\omega(t)=\omega(T-t)$ and let $P_\pi^{[0,T]}$ be the
stationary path law of the preceding chain. Reciprocal rates and positive
$\pi$ ensure mutual absolute continuity of forward and reversed laws.
For a history with jumps $i_0\to i_1\to\cdots\to i_n$, the waiting-time
factors cancel and
\[
 \log\frac{dP_\pi}{d(P_\pi\circ\mathcal T_T^{-1})}
 =\log\frac{\pi_{i_0}}{\pi_{i_n}}
       +\sum_{\alpha=1}^n\log
             \frac{q_{i_{\alpha-1}i_\alpha}}
                  {q_{i_\alpha i_{\alpha-1}}}.
\]
Taking its expectation, the endpoint term has zero mean by stationarity.
Expected jump counts are $T\pi_iq_{ij}$. Hence
\begin{equation}\label{eq:time12-stationary-path}
 D(P_\pi\|P_\pi\circ\mathcal T_T^{-1})
 =T\sigma_{\rm tot}(\pi).
\end{equation}
Detailed balance is therefore equivalent to vanishing stationary path
asymmetry in this finite irreducible setting. Motion does not cease:
a reversible chain still jumps.

The word \emph{stationary} cannot be omitted. Consider two states with
$q_{12}=q_{21}=1$ and initial law $p(0)=(0.8,0.2)$.
The generator is reversible with $\pi=(1/2,1/2)$, while
$p_1(T)=1/2+0.3e^{-2T}$. Reversing the same nonstationary path law gives
\[
 D(P_{p(0)}\|P_{p(0)}\circ\mathcal T_T^{-1})
  =[0.8-p_1(T)]\log4>0\quad(T>0).
\]
To prove this formula, detailed balance reduces the path log ratio to
$\log f_0(X_0)-\log f_0(X_T)$; take expectations with the two endpoint
laws. This is not the same comparison as an experiment whose reverse
is initialized in $p(T)$. With that reverse initialization and the same
reversible rates, the expected log ratio is instead
$D(p(0)\|\pi)-D(p(T)\|\pi)$.
Thus the self-reversed path law and a thermodynamic reverse protocol
must not be silently exchanged.

\subsection{Local detailed balance supplies the physical interpretation}

If an edge represents one resolved reservoir mechanism and $Q_{ij}$ is
heat delivered to the system on a jump, one common convention is
\[
 \log(q_{ij}/q_{ji})=-Q_{ij}/(k_BT_b).
\]
This local detailed-balance law must follow from, or be imposed as, the
specified system--bath model. Internal degeneracies, particle exchange,
and multiple mechanisms add their own entropy and chemical terms.
For several reservoirs one must retain the reservoir label on a jump;
aggregating the rates can hide physical entropy production.
The endpoint contribution is the change in stochastic system entropy,
and the rate ratio accounts for the bath contribution under this
convention. Only after these identifications does a path log ratio equal
the total thermodynamic entropy change.

For mutually absolutely continuous forward and specified reverse path
laws, write $\Sigma=k_B\log(dP_F/dP_R^{\rm rev})$. Normalization gives
\[
 \mathbb E_F e^{-\Sigma/k_B}=1,\qquad
 \mathbb E_F\Sigma=k_BD(P_F\|P_R^{\rm rev})\geq0 .
\]
The first identity follows by integrating $dP_R^{\rm rev}/dP_F$;
the second follows from the definition of relative entropy.
Neither identity creates a light cone, determines a proper-time metric,
or proves a thermodynamic interpretation without the specified bath
and reversal data.

\subsection{Existence, uniqueness, and convergence are separate claims}

Even in finite dimension, a normalizable formal Gibbs expression must be
compatible with the realized generator and its boundary before it is an
invariant law. Irreducibility establishes uniqueness for the finite chain
above, and a finite irreducible continuous-time chain then converges to
that law. The corresponding diffusion results require their own
nonexplosion, domain, boundary, and mixing hypotheses.

In particular, existence does not imply uniqueness: two disconnected
communicating classes have distinct invariant laws. Uniqueness alone
does not imply relaxation for a general dynamical semigroup: a
deterministic rotation at nonzero speed on a circle has a unique
probability invariant under the full continuous-time flow, but a point
mass remains a point mass and does not converge weakly to the uniform
law. Entropy decay alone need not establish a strict rate.
Spectral-gap, Harris, or other suitable mixing estimates are additional
arguments. These logical distinctions persist when a finite regulator
is removed.

\subsection{Shared definitions, clocks, and the scope of recovery}
\label{subsec:contract12}

The primitive configuration, action, measure, mobility, covariance, and
constraints are defined in the mother paper \cite{HuUnified2026}.
That paper's operational branch record also includes the operator
boundary, projection, physical clock, and observation map. This branch
retains that source of definitions. A quantity is derived only after
the primitive model and the relevant realization are fixed; a further
physical identification is a matching condition; a remaining fitted
or chosen coefficient is an input. In particular, a unique response
for specified couplings does not select unique physical couplings.
Control cost, Palatini normalization, horizon surface gravity, trap
stiffness, and a proposed shared coupling are different quantities even
when historical notation uses variants of the same Greek letter.

There are three time structures. The physical metric determines causal
order. A material clock on a timelike worldline measures, in signature
$(-+++)$,
\[
 d\tau=\frac1c\sqrt{-g_{\mu\nu}\,dx^\mu dx^\nu}.
\]
Path reversal compares the statistics of histories. An auxiliary
stochastic parameter $s_{\rm aux}$ is identified with a laboratory time only
through a specified clock map. If $dt_{\rm lab}=a(X_{s_{\rm aux}})\,ds_{\rm aux}$ with a
control-independent positive clock, then the generator, drift, and
covariance become $L/a$, $b/a$, and $A/a$, respectively; the noise
amplitude is divided by $\sqrt a$. A running cost per unit $s_{\rm aux}$ is
divided by $a$. Existence and integrability of the time change must
be checked, especially at a horizon or on an unbounded state space.

Detailed balance eliminates stationary path asymmetry when the initial
law is stationary and the reversal includes the correct variable
parities. It does not stop the motion, nor does it make the
self-reversal of every prepared nonstationary path law identical to
that law. State relative-entropy decay, stationary entropy production,
and thermodynamic reservoir entropy are distinct statements. The last
requires local detailed balance, heat and work conventions, and a
physical clock. None defines the metric light cone or creates proper time.

Finite-regulator statements include their fixed domain and boundary.
Physical recovery additionally includes its matching and limiting
hypotheses. Existence, uniqueness, and convergence of an invariant law
are separate claims. The continuum limit needs uniform estimates,
tightness, limiting-generator identification, and control of energy
and entropy defects. A real independent test further requires a
completed forward map and a parameter vector frozen before the
test data are examined. A simulation of the specified equations
establishes neither this observational test nor an unconditional
physical completion.

\subsection{A state-dependent clock changes stationary sampling}
\label{subsec:closure20-clock}

Changing a clock changes the duration assigned to the same sequence
of states. If the clock runs at a state-dependent rate, it also changes
the fraction of recorded time spent in each region. The stationary
sampling law and entropy-production rate must therefore be transformed
together. This operation calibrates a physical rate; by itself it
neither breaks detailed balance nor determines a spacetime metric.

Changing the unit of time by a constant rescales rates. A state-dependent
clock also changes the fraction of observed time spent in each state.
This distinction matters when a stochastic parameter is compared with
a laboratory clock. The following finite calculation fixes the convention
without domain issues for unbounded diffusion generators.

\begin{proposition}[Clock change of a finite stationary chain]
\label{prop:closure20-clock}
Let $q_{ij}$ be the rates of a finite irreducible chain with stationary
law $\pi$. Assign $a_i>0$ and set $d\tau=a_{X_t}\,dt$. The chain observed
in $\tau$ has rates $\widetilde q_{ij}=q_{ij}/a_i$, and its stationary
law is
\[
 \widetilde\pi_i=\frac{a_i\pi_i}{\langle a\rangle_\pi},
 \qquad \langle a\rangle_\pi=\sum_i a_i\pi_i.
\]
If the rates have reciprocal support and all states are even under the
chosen reversal, its stationary path entropy rate satisfies
\[
 \widetilde\sigma_{\rm stat}
       =\sigma_{\rm stat}/\langle a\rangle_\pi.
\]
Detailed balance is preserved by this clock change.
\end{proposition}
\begin{proof}
While the chain is in state $i$, multiplication of the exponential holding
time by $a_i$ divides its escape rate by $a_i$. The jump destination
probabilities are unchanged. The stationary edge fluxes obey
\[
 \widetilde\pi_i\widetilde q_{ij}
       =\pi_iq_{ij}/\langle a\rangle_\pi.
\]
Summing incoming and outgoing fluxes proves stationarity; irreducibility
and normalization give uniqueness. Every forward-to-reverse stationary
flux ratio is unchanged. Substitution into
$\sigma_{\rm stat}=\sum_{i\ne j}\pi_iq_{ij}
\log(\pi_iq_{ij}/\pi_jq_{ji})$ proves the rate formula.
Pairwise flux equality is likewise preserved.
\end{proof}

For example, $q_{12}=q_{21}=1$ and $(a_1,a_2)=(1,2)$ give
$\pi=(1/2,1/2)$ but $\widetilde\pi=(1/3,2/3)$. Both chains satisfy
detailed balance. Identifying their two stationary laws would therefore
be incorrect even though their ordered jump paths are the same.

A nonreversible example is the three-state ring with clockwise rate
$2$ and counterclockwise rate $1$. Its stationary law is uniform and
$\sigma_{\rm stat}=\log2$. Taking $(a_1,a_2,a_3)=(1,2,3)$ gives
$\widetilde\pi=(1/6,1/3,1/2)$ and
$\widetilde\sigma_{\rm stat}=\tfrac12\log2$. Direct summation of
the six directed stationary flux contributions gives approximately
$0.6931471806$ and $0.3465735903$, respectively. This finite example
checks the physical-clock scaling while retaining nonzero path asymmetry;
no reservoir heat interpretation is assumed without additional matching.

For a diffusion the formal invariant candidate for $L/a$ is similarly
$a\pi/\int a\,d\pi$. To use it as an invariant probability one must
also check normalization, conservative realization, boundary conditions
and an appropriate generator core or semigroup argument. On an unbounded
state space these requirements do not follow from writing the density.
If $a$ is not integrable, the displayed probability does not exist.

\subsection{Entropy balances and regulator limits}

Relative-entropy contraction, stationary path asymmetry and reservoir
entropy have separate roles. In particular, a driven invariant state
may produce entropy at a positive rate even though its density is
unchanged. A fixed-bath isothermal relaxation result does not describe
all driven turbulent or accreting states. Each physical application
requires a heat, work and particle-exchange convention, together with
the time-reversed reservoir protocol and the parity of its state variables.

A family of finite chains or diffusions can satisfy the same entropy
identity while failing to converge as its regulator is removed. Passing
to that limit requires tightness in a stated path topology, identification
of the limiting generator, and sufficient control of the entropy and
energy terms. Lower semicontinuity may yield an inequality with a defect;
it does not establish equality or a regulator-independent mixing rate.
These requirements are distinct from the already finite-dimensional
nonnegativity argument.

\section{Infinite-Dimensional Extensions}
\label{sec:infinite_extensions}

A history records many times of one process; a fluid configuration
contains many spatial degrees of freedom. These are two different
reasons for using an infinite-dimensional state space. For a finite
history window of a Markov process, the conditional future law is already
fixed by the oldest endpoint. A continuum fluid instead requires control
of the energy and noise in arbitrarily fine spatial modes. We develop
these extensions separately, retaining the process, reference measure,
and generator domain needed by each entropy identity. Dimension-independent
algebra alone does not supply the missing spatial compactness.

\subsection{Infinite-Dimensional Trajectory and Physical History Space}
\label{sec:path_space}

\subsubsection{Why Path Space Is Used}

A Markov diffusion does not need its entire past to predict its future conditional law. Nevertheless, trajectory space is indispensable for several distinct reasons:
\begin{enumerate}[label=(\roman*)]
\item stochastic actions and likelihood ratios are path functionals;
\item physical time reversal compares path laws;
\item entropy production may depend on currents or complete histories;
\item genuinely non-Markovian systems can be made Markov by enlarging the state to include memory variables;
\item a moving-history state provides a natural physical-time realization of path-dependent observables.
\end{enumerate}
They distinguish a path-dependent observable from a process whose
future dynamics depends on its whole past.

\subsubsection{Abstract Wiener Space}

Let \((E,H,\gamma)\) be an abstract Wiener space in the sense initiated by Gross \cite{Gross1967}; modern Gaussian-measure background is provided by \cite{Bogachev1998}. Here \(E\) is a separable Banach path space, \(H\) is its Cameron-Martin Hilbert space, and \(\gamma\) is a centered Gaussian probability measure. For the classical Wiener model one may take
\begin{equation}
  E=C_0([0,T];\RR^m),
  \label{eq:Wiener_path_space}
\end{equation}
and
\begin{equation}
  H=
  \left\{
    h:h(0)=0,\ h\text{ absolutely continuous},\
    \dot h\in L^2([0,T];\RR^m)
  \right\},
  \label{eq:Cameron_Martin_space}
\end{equation}
with inner product
\begin{equation}
  \ip{h}{k}_H
  =\int_0^T\dot h(s)\cdot\dot k(s)\dd s.
  \label{eq:Cameron_Martin_inner_product}
\end{equation}
The reference measure is \(\gamma\), not a nonexistent flat symbol \(\mathcal D\omega\).

\subsubsection{Finite-Window Gibbs Path Measures}

Let
\begin{equation}
  \Phi_T:E_T\to(-\infty,+\infty]
  \label{eq:path_cost_definition}
\end{equation}
be a measurable dimensionless finite-window path cost, and assume
\begin{equation}
  0<Z_T
  =\int_{E_T}e^{-\Phi_T(\omega)}\gamma_T(\dd\omega)
  <\infty.
  \label{eq:path_partition_function}
\end{equation}
Define
\begin{equation}
  \mu_T^{\Omega}(\dd\omega)
  =Z_T^{-1}
  e^{-\Phi_T(\omega)}
  \gamma_T(\dd\omega).
  \label{eq:path_Gibbs_measure}
\end{equation}
This construction is mathematically meaningful because the exponential weight is taken relative to a genuine probability measure.

The equilibrium path measure is not obtained by minimizing \(\Phi_T\) over individual trajectories. The correct finite-temperature variational problem is over probability measures.

\begin{theorem}[Path-space Gibbs variational identity]
\label{thm:path_Gibbs_variational}
Assume, in addition to \cref{eq:path_partition_function}, that
\[
 \int |\Phi_T|e^{-\Phi_T}\,d\gamma_T<\infty.
\]
The integrand is assigned value zero where \(\Phi_T=+\infty\).
For every probability measure \(\nu\ll\gamma_T\) with
\(\KL{\nu}{\gamma_T}<\infty\) and \(\int|\Phi_T|\,d\nu<\infty\), define
\begin{equation}
  \mathscr J_T[\nu]
  =\KL{\nu}{\gamma_T}
  +\int\Phi_T\dd\nu.
  \label{eq:path_Gibbs_functional}
\end{equation}
Then
\begin{equation}
  \mathscr J_T[\nu]
  -\mathscr J_T[\mu_T^\Omega]
  =\KL{\nu}{\mu_T^\Omega}
  \ge0.
  \label{eq:path_Gibbs_variational_identity}
\end{equation}
Thus \(\mu_T^\Omega\) is the unique minimizer among probability measures
in the stated finite-term class.
\end{theorem}

\begin{proof}
Let \(A_T=\{\Phi_T<+\infty\}\). This set is measurable, and
\(\int|\Phi_T|\,d\nu<\infty\) implies \(\nu(A_T^c)=0\).
On \(A_T\), the Gibbs density is finite and strictly positive.
Consequently \(\nu\ll\gamma_T|_{A_T}\ll\mu_T^\Omega\), so the
logarithmic density ratio is well defined \(\nu\)-almost everywhere.
Moreover,
\[
 \int|\Phi_T|\,d\mu_T^\Omega
 =Z_T^{-1}\int_{A_T}|\Phi_T|e^{-\Phi_T}\,d\gamma_T<\infty.
\]
The identity \(\log(d\mu_T^\Omega/d\gamma_T)=-\Phi_T-\log Z_T\)
on \(A_T\) therefore has an integrable right-hand side under
\(\mu_T^\Omega\). In particular, the equilibrium law belongs to the
same finite-term class as the competitors. All subsequent logarithmic
identities are taken on \(A_T\), hence almost everywhere for both laws.
From \cref{eq:path_Gibbs_measure},
\begin{equation}
  \log\frac{\dd\mu_T^\Omega}{\dd\gamma_T}
  =-\Phi_T-\log Z_T.
  \label{eq:path_Gibbs_log_density}
\end{equation}
Therefore
\begin{align}
  \KL{\nu}{\mu_T^\Omega}
  &=\int
  \log\frac{\dd\nu}{\dd\gamma_T}\dd\nu
  +\int\Phi_T\dd\nu
  +\log Z_T
  \notag\\
  &=\mathscr J_T[\nu]+\log Z_T.
  \label{eq:path_KL_expand}
\end{align}
For \(\nu=\mu_T^\Omega\), the left-hand side vanishes, hence
\begin{equation}
  \mathscr J_T[\mu_T^\Omega]
  =-\log Z_T.
  \label{eq:path_Gibbs_minimum_value}
\end{equation}
Subtracting \cref{eq:path_Gibbs_minimum_value} from \cref{eq:path_KL_expand} proves \cref{eq:path_Gibbs_variational_identity}.
\end{proof}

The additional moment assumption ensures that \(\mu_T^\Omega\) belongs
to the stated finite-term admissible class. It is automatic for a
nonnegative \(\Phi_T\), since \(xe^{-x}\le e^{-1}\) for \(x\ge0\).
Normalizability alone does not suffice for a cost unbounded below:
on \(\mathbb N\), the reference law \(\gamma(n)=2^{-n}\) and cost
\(\Phi(n)=-n\log2+2\log n\) give finite
\(Z=\sum_{n\ge1}n^{-2}\), but the Gibbs law has infinite
\(\int|\Phi|\,d\mu\) and infinite relative entropy with respect to
\(\gamma\). Their formal difference cannot be used as a finite
variational objective.

Define the trajectory-space Gibbs free energy by
\begin{equation}
  \mathcal F_{\Omega,T}[\nu]
  =k_BT\mathscr J_T[\nu].
  \label{eq:path_information_free_energy}
\end{equation}
Then
\begin{equation}
  \mathcal F_{\Omega,T}[\nu]
  -\mathcal F_{\Omega,T}[\mu_T^\Omega]
  =k_BT\KL{\nu}{\mu_T^\Omega}.
  \label{eq:path_free_energy_KL}
\end{equation}
This functional is a trajectory-space Gibbs free energy. It is not automatically identical to the ordinary Helmholtz free energy of a one-time marginal.

\subsubsection{Projective Consistency and Stationarity}

A collection of finite-window measures does not automatically define one stochastic process. For \(0<S<T\), let
\begin{equation}
  R_{T,S}:E_T\to E_S
  \label{eq:path_restriction_map}
\end{equation}
be the restriction map. A necessary consistency condition is
\begin{equation}
  (R_{T,S})_{\#}\mu_T^\Omega
  =\mu_S^\Omega.
  \label{eq:path_projective_consistency}
\end{equation}
If this consistency is established for all compatible windows, an extension theorem may be used to construct a process law on a larger time axis.

For an equilibrium stationary path process, one must additionally prove invariance under the time-shift map \(\theta_s\):
\begin{equation}
  (\theta_s\omega)(t)=\omega(t+s),
  \label{eq:path_shift_definition}
\end{equation}
and
\begin{equation}
  (\theta_s)_{\#}\muEq^\Omega
  =\muEq^\Omega.
  \label{eq:path_shift_stationarity}
\end{equation}
The safest construction in the molecular setting is often to start from a stationary microscopic SDE, construct its stationary path law, and then take finite-window restrictions. Projective consistency and time-shift stationarity then follow from the underlying stationary process rather than being guessed from unrelated finite-window Gibbs weights.

\subsubsection{Finite-Window Absolute Continuity versus Infinite-Horizon Singularity}

Finite-window path measures may be mutually absolutely continuous while their infinite-horizon extensions are singular. Consequently, the identity
\begin{equation}
  \frac{\dd\PP}{\dd\QQ}
  =Z^{-1}e^{-\Phi}
  \label{eq:formal_infinite_RN_warning}
\end{equation}
should not be asserted on an infinite time axis merely because analogous identities hold for every finite \(T\).

For stationary nonequilibrium processes the path relative entropy often grows linearly with observation time. The natural long-time quantity is then an entropy rate,
\begin{equation}
  h(\PP\Vert\QQ)
  =\lim_{T\to\infty}
  \frac1T
  \KL{\PP_{[0,T]}}{\QQ_{[0,T]}},
  \label{eq:path_entropy_rate}
\end{equation}
when the limit exists. The theory therefore distinguishes finite-window Gibbs/Radon-Nikodym formulas from infinite-horizon stationary path measures.

\subsubsection{Cameron-Martin Derivative and the Abstract Symmetric Gibbs Generator}

For a cylinder functional \(F\) on \(E\), the Cameron-Martin gradient \(\gradH F\) is defined by
\begin{equation}
  \frac{\dd}{\dd\varepsilon}
  F(\omega+\varepsilon h)
  \bigg|_{\varepsilon=0}
  =\ip{\gradH F(\omega)}{h}_H.
  \label{eq:Cameron_Martin_derivative}
\end{equation}
For a Gibbs perturbation \(\mu_\Phi\propto e^{-\Phi}\gamma\), the formal symmetric Dirichlet form is
\begin{equation}
  \mathcal E_\Omega(F,G)
  =\int
  \ip{\gradH F}{\gradH G}_H
  \dd\mu_\Phi.
  \label{eq:path_Dirichlet_form}
\end{equation}
If this form is closable, its self-adjoint generator is formally
\begin{equation}
  L_\Phi F
  =L_\gamma F
  -\ip{\gradH\Phi}{\gradH F}_H,
  \label{eq:path_symmetric_generator}
\end{equation}
on an appropriate cylinder core. Equation \cref{eq:path_symmetric_generator} defines the canonical symmetric Gibbs sampler associated with the weighted Gaussian measure. It does not prove that this sampler is the physical moving-history generator of the original molecular SDE.

\subsubsection{Moving-History Process and Physical Time}

Fix a memory horizon \(\tau>0\) and define
\begin{equation}
  Y_t(\theta)=X_{t+\theta},
  \qquad
  -\tau\le\theta\le0.
  \label{eq:moving_history_definition}
\end{equation}
Then
\begin{equation}
  Y_t\in E_\tau
  =C([-\tau,0];\RR^n).
  \label{eq:moving_history_state_space}
\end{equation}
The outer variable \(t\) is physical time; the coordinate \(\theta\) labels the location within the retained history. For \(-\tau<\theta<0\), one has the formal shift relation
\begin{equation}
  \partial_tY_t(\theta)
  =\partial_\theta Y_t(\theta),
  \label{eq:history_shift_equation}
\end{equation}
whereas the newest endpoint obeys
\begin{equation}
  \dd Y_t(0)
  =b(Y_t(0))\dd t
  +\sigma(Y_t(0))\dd W_t.
  \label{eq:history_boundary_SDE}
\end{equation}
Thus the physical history generator contains a left-shift part and a boundary drift/noise part. Schematically,
\begin{equation}
  \mathcal L_{\mathrm{hist}}
  =\mathcal S_{\mathrm{shift}}
  +\mathcal B_{\mathrm{bdry}}
  +\mathcal Q_{\mathrm{bdry}}.
  \label{eq:history_generator_schematic}
\end{equation}
The covariance acts only at the newest endpoint, making the full history dynamics degenerate. Standard uniformly elliptic Bakry-Emery estimates therefore cannot be assumed.

\begin{theorem}[Entropy transfer to a finite moving history]
\label{thm:conditional_history_convergence}
Let \(X\) be a time-homogeneous Markov process with continuous paths
in a Polish state space and invariant probability \(\pi\). Fix
\(\tau>0\), and let \(K_\tau(x,\cdot)\) be the law of its path segment
of duration \(\tau\), including the initial point \(x\), parametrized
on \([-\tau,0]\). Suppose that future evolution from time zero,
conditional on the initial history, uses the same transition law and
depends only on its endpoint \(X_0\). Write \(\nu_0\) for that endpoint
law and \(\mu_{\mathrm{hist}}=\pi K_\tau\). Then
\[
 \KL{\nu_t^{\mathrm{hist}}}{\mu_{\mathrm{hist}}}
 =\KL{\nu_0P_{t-\tau}}{\pi},\qquad t\ge\tau,
\]
including the value \(+\infty\).
If the endpoint process satisfies
\(\KL{\nu_0P_s}{\pi}\le Ce^{-\lambda s}\mathscr H(\nu_0)\)
for \(s\ge0\), with \(C,\lambda>0\) and finite \(\mathscr H(\nu_0)\),
then
\begin{equation}
  \KL{\nu_t^{\mathrm{hist}}}{\mu_{\mathrm{hist}}}
  \le
  C e^{-\lambda(t-\tau)}\mathscr H(\nu_0),
  \qquad t\ge\tau.
  \label{eq:history_conditional_exponential}
\end{equation}
\end{theorem}

\begin{proof}
For \(t\ge\tau\), the Markov property gives
\(\nu_t^{\mathrm{hist}}=(\nu_0P_{t-\tau})K_\tau\).
Stationary initialization gives the segment law \(\pi K_\tau\);
time shifts preserve it. Let \(\alpha=\nu_0P_{t-\tau}\).
Applying data processing to \(K_\tau\) gives
\[
 \KL{\alpha K_\tau}{\pi K_\tau}\le\KL{\alpha}{\pi}.
\]
The initial-point map \(e_{-\tau}(\omega)=\omega(-\tau)\) is measurable
and satisfies
\((e_{-\tau})_\#(\alpha K_\tau)=\alpha\) and
\((e_{-\tau})_\#(\pi K_\tau)=\pi\).
Applying data processing to this map gives the reverse inequality,
hence equality. Substitution of the endpoint estimate proves
\cref{eq:history_conditional_exponential}.
For a finite-entropy density \(f=d\alpha/d\pi\), the same argument
can be read directly from
\(d(\alpha K_\tau)/d(\pi K_\tau)=f\circ e_{-\tau}\).
\end{proof}

\begin{remark}
\Cref{thm:conditional_history_convergence} transfers an endpoint theorem
to the actual finite segment process without assuming a new
history-space entropy chain rule or positive curvature.
For the quadratic kinetic model,
\cref{thm:conditional_hypocoercivity} supplies the explicit factor
\(r_{t-\tau}^2\).
Before \(t=\tau\), the segment still contains the prescribed past,
which can be singular with respect to stationary history; no such
bound is asserted. Dynamics with delayed feedback depending on the
whole past, growing observation windows, and infinite histories
require different arguments. A physical-history Gibbs weight not
equal to \(\pi K_\tau\) also requires a separate matching proof.
\end{remark}

% =====================================================================

\subsection{Two-Dimensional Stochastic Navier-Stokes as an Infinite-Dimensional Stress Test}
\label{sec:NS}

The purpose of this section is diagnostic rather than rhetorical. The two-dimensional stochastic Navier-Stokes equation is sufficiently structured to display energy cancellation and invariant-measure phenomena, but sufficiently infinite dimensional that finite-dimensional ellipticity, phase volume, and uniform nondegenerate-noise intuition can fail. Rigorous ergodicity and hypoellipticity results for stochastic Navier-Stokes equations require model-specific forcing and controllability assumptions, as illustrated by \cite{HairerMattingly2006,HairerMattingly2011}.

\subsubsection{Functional Setting}

Let
\begin{equation}
  \mathbb T^2=(\RR/2\pi\mathbb Z)^2.
  \label{eq:torus_definition}
\end{equation}
Define the divergence-free mean-zero Hilbert space
\begin{equation}
  \cH
  =L^2_{\sigma,0}(\mathbb T^2;\RR^2)
  \label{eq:NS_H_space}
\end{equation}
and the energy space
\begin{equation}
  V
  =H^1_{\sigma,0}(\mathbb T^2;\RR^2).
  \label{eq:NS_V_space}
\end{equation}
The standard Gelfand triple is
\begin{equation}
  V\subset\cH\equiv\cH^*\subset V^*.
  \label{eq:NS_Gelfand_triple}
\end{equation}
Let \(\mathbb P_{\sigma}\) be the Leray projection and define the positive Stokes operator
\begin{equation}
  A_{\mathrm{St}}
  =-\mathbb P_{\sigma}\Delta.
  \label{eq:Stokes_operator}
\end{equation}
The convective bilinear form is
\begin{equation}
  B(u,v)
  =\mathbb P_{\sigma}[(u\cdot\nabla)v].
  \label{eq:NS_B_definition}
\end{equation}
At the natural energy regularity,
\begin{equation}
  B:V\times V\to V^*.
  \label{eq:NS_B_mapping}
\end{equation}
It is generally incorrect to declare \(B:V\to\cH\) at this level without additional regularity.

\subsubsection{Fourier Form and Leray Projection}

For
\begin{equation}
  u(x)=\sum_{k\in\mathbb Z^2\setminus\{0\}}\widehat u_k e^{ik\cdot x},
  \qquad
  k\cdot\widehat u_k=0,
  \label{eq:NS_Fourier_velocity}
\end{equation}
define
\begin{equation}
  P_k
  =I-\frac{k\otimes k}{|k|^2}.
  \label{eq:Fourier_Leray}
\end{equation}
Then the nonlinear Fourier coefficient has the form
\begin{equation}
  \widehat{B(u,u)}_k
  =iP_k
  \sum_{\ell+m=k}
  (m\cdot\widehat u_\ell)\widehat u_m.
  \label{eq:NS_B_Fourier}
\end{equation}
The projector \(P_k\) must be retained; omitting it generally destroys the divergence-free constraint.

\subsubsection{Stochastic Equation and Admissible Noise}

The \(\cH\)-valued SPDE is
\begin{equation}
  \dd u_t
  +[\nu A_{\mathrm{St}}u_t+B(u_t,u_t)]\dd t
  =Q^{1/2}\dd W_t.
  \label{eq:NS_SPDE}
\end{equation}
For the main \(\cH\)-valued theory assume at least
\begin{equation}
  \Tr Q<\infty.
  \label{eq:NS_trace_Q}
\end{equation}
A trace-class covariance cannot satisfy
\begin{equation}
  Q\ge cI
  \qquad
  (c>0)
  \label{eq:NS_impossible_uniform_Q}
\end{equation}
on an infinite-dimensional \(\cH\), because for any orthonormal basis \((e_n)\),
\begin{equation}
  \Tr Q
  =\sum_n\ip{Qe_n}{e_n}
  \ge\sum_n c
  =\infty.
  \label{eq:NS_trace_contradiction}
\end{equation}
Similarly, space-time white noise corresponds formally to \(Q=I\) and is not trace class on \(\cH\). It therefore requires a different distributional state space and is not silently included in \cref{eq:NS_trace_Q}.

\subsubsection{Energy Cancellation}

For divergence-free \(u\), define
\begin{equation}
  b(u,v,w)
  =\int_{\mathbb T^2}
  (u\cdot\nabla)v\cdot w\dd x.
  \label{eq:NS_trilinear}
\end{equation}
Integration by parts gives
\begin{align}
  b(u,v,w)+b(u,w,v)
  &=\int u\cdot\nabla(v\cdot w)\dd x
  \notag\\
  &=-\int(\nabla\cdot u)(v\cdot w)\dd x
  =0.
  \label{eq:NS_trilinear_skew}
\end{align}
Setting \(v=w=u\) yields
\begin{equation}
  \ip{B(u,u)}{u}=0.
  \label{eq:NS_energy_cancellation}
\end{equation}

\subsubsection{Energy Estimate}

Applying It\^o's formula to \(\normH{u_t}^2\) gives
\begin{align}
  \dd\normH{u_t}^2
  &=-2\nu\ip{A_{\mathrm{St}}u_t}{u_t}\dd t
  -2\ip{B(u_t,u_t)}{u_t}\dd t
  \notag\\
  &\quad
  +\Tr Q\dd t
  +2\ip{u_t}{Q^{1/2}\dd W_t}.
  \label{eq:NS_energy_Ito_full}
\end{align}
Using \cref{eq:NS_energy_cancellation} and
\begin{equation}
  \ip{A_{\mathrm{St}}u}{u}
  =\norm{A_{\mathrm{St}}^{1/2}u}_{\cH}^2,
  \label{eq:NS_Stokes_energy_identity}
\end{equation}
we obtain
\begin{equation}
  \dd\normH{u_t}^2
  +2\nu\norm{A_{\mathrm{St}}^{1/2}u_t}_{\cH}^2\dd t
  =\Tr Q\dd t
  +2\ip{u_t}{Q^{1/2}\dd W_t}.
  \label{eq:NS_energy_balance}
\end{equation}
Taking expectation yields
\begin{equation}
  \frac{\dd}{\dd t}\EE\normH{u_t}^2
  +2\nu\EE\norm{A_{\mathrm{St}}^{1/2}u_t}_{\cH}^2
  =\Tr Q.
  \label{eq:NS_expected_energy}
\end{equation}
If \(\lambda_1>0\) is the smallest nonzero Stokes eigenvalue, then
\begin{equation}
  \norm{A_{\mathrm{St}}^{1/2}u}^2
  \ge\lambda_1\normH{u}^2,
  \label{eq:NS_Poincare_energy}
\end{equation}
and Gronwall gives
\begin{equation}
  \EE\normH{u_t}^2
  \le
  e^{-2\nu\lambda_1t}\EE\normH{u_0}^2
  +\frac{\Tr Q}{2\nu\lambda_1}
  \left(1-e^{-2\nu\lambda_1t}\right).
  \label{eq:NS_energy_bound}
\end{equation}

\subsubsection{Enstrophy Estimate}

The correct enstrophy estimate requires the stronger noise condition
\begin{equation}
  \Tr(A_{\mathrm{St}}Q)<\infty.
  \label{eq:NS_enstrophy_trace}
\end{equation}
For sufficiently regular two-dimensional solutions one has the enstrophy cancellation
\begin{equation}
  \ip{B(u,u)}{A_{\mathrm{St}}u}=0.
  \label{eq:NS_enstrophy_cancellation}
\end{equation}
Applying It\^o's formula to \(\norm{A_{\mathrm{St}}^{1/2}u_t}^2\) gives
\begin{align}
  \dd\norm{A_{\mathrm{St}}^{1/2}u_t}^2
  &+2\nu\norm{A_{\mathrm{St}}u_t}^2\dd t
  \notag\\
  &=\Tr(A_{\mathrm{St}}Q)\dd t
  +2\ip{A_{\mathrm{St}}^{1/2}u_t}
          {A_{\mathrm{St}}^{1/2}Q^{1/2}\dd W_t}.
  \label{eq:NS_enstrophy_balance}
\end{align}
Therefore
\begin{equation}
  \frac{\dd}{\dd t}
  \EE\norm{A_{\mathrm{St}}^{1/2}u_t}^2
  +2\nu\EE\norm{A_{\mathrm{St}}u_t}^2
  =\Tr(A_{\mathrm{St}}Q).
  \label{eq:NS_expected_enstrophy}
\end{equation}
Using
\begin{equation}
  \norm{A_{\mathrm{St}}u}^2
  \ge\lambda_1
  \norm{A_{\mathrm{St}}^{1/2}u}^2,
  \label{eq:NS_enstrophy_Poincare}
\end{equation}
we obtain
\begin{align}
  \EE\norm{A_{\mathrm{St}}^{1/2}u_t}^2
  &\le
  e^{-2\nu\lambda_1t}
  \EE\norm{A_{\mathrm{St}}^{1/2}u_0}^2
  \notag\\
  &\quad
  +\frac{\Tr(A_{\mathrm{St}}Q)}{2\nu\lambda_1}
  \left(1-e^{-2\nu\lambda_1t}\right).
  \label{eq:NS_enstrophy_bound}
\end{align}

\subsubsection{Generator and Carre du Champ}

For a smooth cylinder function \(F\), the formal Kolmogorov generator is
\begin{equation}
  L_{NS}F(u)
  =-\ip{\nu A_{\mathrm{St}}u+B(u,u)}{DF(u)}
  +\frac12\Tr[QD^2F(u)].
  \label{eq:NS_generator}
\end{equation}
Therefore
\begin{equation}
  \Gamma_{NS}(F)
  =\frac12\norm{Q^{1/2}DF}_{\cH}^2.
  \label{eq:NS_carre_du_champ}
\end{equation}
There is no additional independent viscosity term in the carre du champ; viscosity appears in the first-order drift of the Kolmogorov generator, whereas \(\Gamma_{NS}\) is determined by the second-order stochastic part.

\subsubsection{Unconditional Relative-Entropy Contraction}

Assume the stochastic Navier-Stokes Markov semigroup admits an invariant probability measure \(\mu_{NS}\). Then \cref{thm:Markov_DPI} immediately yields
\begin{equation}
  \KL{\nu P_t^{NS}}{\mu_{NS}}
  \le
  \KL{\nu}{\mu_{NS}}.
  \label{eq:NS_unconditional_KL_contraction}
\end{equation}
This is the robust infinite-dimensional result. It does not require a Galerkin identification of the nonlinear full law with the projection of a truncated law.

\subsubsection{Conditional Differential NS Identity}

If a closed form and generator-domain theory is available such that the logarithmic chain rule is justified, then for \(\nu_t=f_t\mu_{NS}\),
\begin{equation}
  \frac{\dd}{\dd t}
  \KL{\nu_t}{\mu_{NS}}
  =-\frac12
  \int
  f_t
  \norm{Q^{1/2}D\log f_t}_{\cH}^2
  \dd\mu_{NS}.
  \label{eq:NS_conditional_differential_KL}
\end{equation}
Equation \cref{eq:NS_conditional_differential_KL} is explicitly conditional on the infinite-dimensional closability, domain, and chain-rule hypotheses. It is stronger than \cref{eq:NS_unconditional_KL_contraction} and should not be presented as an assumption-free consequence of Markovity.

\subsubsection{OU Reference Covariance}

For the corresponding linear stochastic Stokes equation
\begin{equation}
  \dd X_t
  =-\nu A_{\mathrm{St}}X_t\dd t
  +Q^{1/2}\dd W_t,
  \label{eq:NS_OU_linear}
\end{equation}
a stationary covariance \(C\) satisfies the Lyapunov equation
\begin{equation}
  \nu A_{\mathrm{St}}C
  +\nu CA_{\mathrm{St}}
  =Q.
  \label{eq:NS_OU_Lyapunov}
\end{equation}
If \(A_{\mathrm{St}}\), \(Q\), and \(C\) are diagonal in the same orthonormal basis,
\begin{equation}
  A_{\mathrm{St}}e_k=\lambda_ke_k,
  \qquad
  Qe_k=q_ke_k,
  \qquad
  Ce_k=c_ke_k,
  \label{eq:NS_OU_diagonal}
\end{equation}
then
\begin{equation}
  c_k=\frac{q_k}{2\nu\lambda_k}.
  \label{eq:NS_OU_covariance_modes}
\end{equation}
The Gaussian covariance therefore depends on the forcing spectrum.

\subsubsection{Modal Gaussian LSI in a Compatible Diagonal Truncation}

For a single forced mode
\begin{equation}
  \dd X_k
  =-\nu\lambda_kX_k\dd t
  +\sqrt{q_k}\dd W_k,
  \qquad q_k>0,
  \label{eq:NS_single_OU_mode}
\end{equation}
the invariant variance is \(c_k=q_k/(2\nu\lambda_k)\). The one-dimensional Gaussian LSI reads
\begin{equation}
  \Ent_{\mu_k}(g^2)
  \le
  2c_k\int|g'|^2\dd\mu_k.
  \label{eq:NS_single_mode_LSI_standard}
\end{equation}
Since
\begin{equation}
  \Gamma_k(g)=\frac{q_k}{2}|g'|^2,
  \label{eq:NS_single_mode_Gamma}
\end{equation}
we have
\begin{equation}
  |g'|^2=\frac{2}{q_k}\Gamma_k(g).
  \label{eq:NS_single_mode_gradient_Gamma}
\end{equation}
Substituting \(c_k\) gives
\begin{equation}
  \Ent_{\mu_k}(g^2)
  \le
  \frac{2}{\nu\lambda_k}
  \int\Gamma_k(g)\dd\mu_k.
  \label{eq:NS_single_mode_LSI_Gamma}
\end{equation}
Thus the modal curvature/LSI rate in this convention is
\begin{equation}
  \rho_k=\nu\lambda_k.
  \label{eq:NS_modal_LSI_rate}
\end{equation}
A uniform rate \(\nu\lambda_1\) is justified only in compatible finite-dimensional structures in which every retained stochastic direction satisfies the required covariance and nondegeneracy assumptions.

\subsubsection{Conservative transport: weighted skew-symmetry and operator domains}

Consider a finite-dimensional vector field \(N(x)\) and the first-order generator
\begin{equation}
  L_{\mathrm{conv}}F=N\cdot\nabla F.
  \label{eq:finite_conv_generator}
\end{equation}
Let
\begin{equation}
  \rho(x)=Z^{-1}e^{-\beta E(x)}.
  \label{eq:finite_Gibbs_density}
\end{equation}
For smooth compactly supported or periodic \(F,G\),
\begin{align}
  \int G(N\cdot\nabla F)\rho\dd x
  &=-\int F(N\cdot\nabla G)\rho\dd x
  \notag\\
  &\quad
  -\int FG\nabla\cdot(\rho N)\dd x.
  \label{eq:conv_integration_by_parts}
\end{align}
Hence skew-symmetry on this test domain is equivalent to
\begin{equation}
  \nabla\cdot(\rho N)=0.
  \label{eq:weighted_divergence_free}
\end{equation}
Using \(\nabla\rho=-\beta\rho\nabla E\),
\begin{equation}
  \nabla\cdot(\rho N)
  =\rho
  \left[
    \nabla\cdot N
    -\beta N\cdot\nabla E
  \right].
  \label{eq:weighted_divergence_expand}
\end{equation}
Therefore the two structural conditions
\begin{align}
  \nabla\cdot N&=0,
  \label{eq:finite_Liouville_condition}
  \\
  N\cdot\nabla E&=0
  \label{eq:finite_energy_conservation}
\end{align}
are sufficient for the weighted-divergence identity. Energy conservation
alone does not ensure that identity; phase-space volume preservation
is an additional sufficient condition.
The identity above establishes skew-symmetry on the chosen test
functions. A skew-adjoint operator additionally requires a dense
operator domain and equality with the negative of its Hilbert-space
adjoint, including equality of domains. The following realization
makes that additional requirement explicit.

\begin{proposition}[A skew-adjoint realization of conservative transport]
\label{prop:transport15-unitary}
Let $N$ be a $C^1$ vector field on $\mathbb R^d$ with a complete
$C^1$ flow $\Phi_t$, defined for every $t\in\mathbb R$. Suppose
$\rho>0$ is $C^1$, $\int\rho\,dx=1$, and
$\operatorname{div}(\rho N)=0$. Then
\[
 U_t f=f\circ\Phi_t
\]
is a strongly continuous unitary group on the complex Hilbert space
$L^2(\rho\,dx)$. Its generator $A$ is skew-adjoint and satisfies
$Af=N\cdot\nabla f$ for $f\in C_c^\infty(\mathbb R^d)$.
The same conclusion holds on a torus, with smooth periodic test
functions. This identifies a skew-adjoint realization; identifying
it with the closure of a particular smaller test domain additionally
requires that domain to be a core.
\end{proposition}
\begin{proof}
Write $J_t(x)=\det D\Phi_t(x)>0$. The Jacobian equation and the
chain rule imply
\[
 \frac{d}{dt}\{\rho(\Phi_t(x))J_t(x)\}
 =\operatorname{div}(\rho N)(\Phi_t(x))J_t(x)=0.
\]
Thus $\rho(\Phi_t(x))J_t(x)=\rho(x)$. Changing variables gives
$\|U_tf\|_{L^2(\rho)}=\|f\|_{L^2(\rho)}$; completeness gives
$U_t^{-1}=U_{-t}$ and the group law. For continuous compactly
supported $f$, pointwise convergence $f(\Phi_t(x))\to f(x)$ and
the integrable bound $4\|f\|_\infty^2\rho(x)$ give strong
continuity at zero. Density and the isometry property extend it
to every $L^2$ function.

The generator has the domain
\[
 D(A)=\left\{f\in L^2(\rho):
       \lim_{t\to0}\frac{U_tf-f}{t}
       \text{ exists in }L^2(\rho)\right\}.
\]
Stone's theorem gives $A^*=-A$ on this domain
\cite{Stone1932}. For a smooth compactly supported $f$, the flow
identity gives
\[
 \frac{U_tf-f}{t}
   =\frac1t\int_0^t U_s(N\cdot\nabla f)\,ds
       \longrightarrow N\cdot\nabla f
       \quad\text{in }L^2(\rho).
\]
The last convergence follows from strong continuity and
$N\cdot\nabla f\in L^2(\rho)$. This proves that the group
generator realizes the stated differential expression. On a torus,
the same argument applies with compactness replacing compact support.
\end{proof}

Completeness is verifiable in a useful finite thermal branch. If
$E$ has compact sublevel sets, $N$ is $C^1$, and
$N\cdot\nabla E=0$, every trajectory stays in the compact set
$\{E\le E(x_0)\}$. The local ODE continuation theorem therefore
extends the trajectory in both time directions. Together with
$\operatorname{div}N=0$, this gives the preceding realization
for the normalizable Gibbs density. Compact sublevels alone do not
ensure normalizability; the separate condition $Z<\infty$ remains.

The distinction cannot be removed by integration by parts. On
$L^2(0,1)$, the operator $A_0f=f'$ with domain $C_c^\infty(0,1)$
is skew-symmetric and satisfies the weighted-divergence identity
with $N=\rho=1$. Nevertheless, its closure has domain $H_0^1(0,1)$,
whereas its adjoint acts as $-f'$ on the larger domain $H^1(0,1)$.
It is therefore not skew-adjoint. The periodic realization instead
uses $\{f\in H^1(0,1):f(0)=f(1)\}$ and is skew-adjoint. Boundary
conditions and operator domains are consequently part of the
transport model, even when the formal differential expression
has already been fixed.

\subsubsection{Invariant-measure equivalence and functional inequalities}

For the mean-zero, divergence-free equation on $\mathbb T^2$,
Coe, Hairer and Tolomeo \cite[Theorem~1.1]{CoeHairerTolomeo2025}
prove equivalence of the unique invariant measure with the corresponding
OU invariant measure for the specific forcing family
$\sqrt{2}|\nabla|^{-\alpha_{\rm ref}}\xi_0$, where
$\alpha_{\rm ref}>0$ and $\xi_0$ is divergence-free, mean-zero
space--time white noise. Here $\alpha_{\rm ref}$ denotes the spatial
smoothing exponent in that reference, whose viscosity is normalized
to one. The result is not asserted for an arbitrary covariance $Q$
or arbitrary boundary conditions. Mutual absolute continuity does
not imply a bounded Radon--Nikodym ratio and therefore does not by
itself give a Holley--Stroock \cite{HolleyStroock1987} transfer of
LSI constants.

A separate recent result for a fluctuation-dissipation-completed, spectrally truncated Navier-Stokes Fokker-Planck model on \(\mathbb T^3\) \cite{WangBraunstein2026} establishes a self-adjoint OU part plus an antisymmetric convective part and proves an LSI with the same optimal constant as the OU model. That theorem relies on energy conservation together with finite-dimensional phase-volume preservation. It is not used as a proof of a general infinite-dimensional 2D colored-noise LSI.

The positive rate $\nu\lambda_1$ also requires fixing or removing
the zero Fourier mode. Viscous drift and the stated thermal noise
both vanish in that mode, and the spatial integral of the convective
term is zero on the torus. Consequently the mean velocity is conserved.
If a stationary law assigns a nonzero variance to that mean, a
nonconstant square-integrable function of it has zero Dirichlet
energy but positive variance; a positive Poincar\'e gap on the
whole state space is then impossible. The finite decay statements
here concern a fixed-mean sector, with strictly positive retained
Stokes eigenvalues.

\subsubsection{Nonlinear Galerkin approximation and entropy limits}

Let \(u_t\) solve the full nonlinear equation and let \(u_t^{(N)}\) solve the \(N\)-mode truncated equation. In general,
\begin{equation}
  u_t^{(N)}\ne P_Nu_t,
  \label{eq:Galerkin_not_projection_solution}
\end{equation}
because nonlinear evolution and projection do not commute. Consequently,
\begin{equation}
  \operatorname{Law}(u_t^{(N)})
  \ne
  (P_N)_{\#}\operatorname{Law}(u_t)
  \label{eq:Galerkin_law_not_projection}
\end{equation}
in general. Thus one cannot identify truncated relative entropies with projected full relative entropies without an independent theorem.

Moreover, an LSI has the direction
\begin{equation}
  H_N\le\frac{1}{2\rho}I_N,
  \label{eq:Galerkin_LSI_correct_direction}
\end{equation}
which is equivalent to
\begin{equation}
  I_N\ge2\rho H_N,
  \label{eq:Galerkin_Fisher_lower}
\end{equation}
not an upper bound on \(I_N\). Finally, weak convergence of probability laws does not imply convergence of Fisher information. A legitimate infinite-dimensional passage would require substantially stronger tools such as Mosco convergence of Dirichlet forms, strong density convergence, uniform integrability, or an appropriate recovery-sequence argument. These complications are unnecessary for the unconditional Markov contraction \cref{eq:NS_unconditional_KL_contraction}.

% =====================================================================

% =====================================================================
\section{Exact Models and Testable Diagnostics}
\label{sec:exact_diagnostics}

The preceding results become physically testable when probability laws
are connected to measured quantities. In a harmonic trap, the position
variance determines both the excess free energy and its relaxation rate.
On a driven ring, a time-independent density can coexist with a sustained
current and heat production. The examples below use these observables to
separate relaxation from maintained dissipation and to compare exact
formulas with numerical calculations. Each comparison retains its stated
temperature, coefficients, preparation, and observation interval.

\subsection{Exact Ornstein-Uhlenbeck Benchmark}
\label{sec:OU}

A linear restoring force and Gaussian thermal fluctuations give a
model in which the evolving mean and covariance can be calculated
exactly. The mean tracks displacement of the cloud; the covariance
tracks its width and correlations. Their contributions to relative
entropy can therefore be separated, making this example a direct
check of the free-energy normalization and relaxation coefficients.

\subsubsection{Exact Solution and Invariant Measure}

Consider
\begin{equation}
  \dd X_t
  =-\gamma X_t\dd t
  +\sqrt{2\gamma}\dd W_t,
  \qquad
  \gamma>0.
  \label{eq:OU_SDE}
\end{equation}
Multiplying by \(e^{\gamma t}\) and applying It\^o's product rule gives
\begin{equation}
  \dd(e^{\gamma t}X_t)
  =\sqrt{2\gamma}
  e^{\gamma t}\dd W_t.
  \label{eq:OU_integrating_factor}
\end{equation}
Integrating from \(0\) to \(t\),
\begin{equation}
  X_t
  =e^{-\gamma t}X_0
  +\sqrt{2\gamma}
  \int_0^t e^{-\gamma(t-s)}\dd W_s.
  \label{eq:OU_explicit_solution}
\end{equation}
The stochastic integral is centered Gaussian with variance
\begin{align}
  2\gamma
  \int_0^t e^{-2\gamma(t-s)}\dd s
  &=2\gamma
  \int_0^t e^{-2\gamma r}\dd r
  \notag\\
  &=1-e^{-2\gamma t}.
  \label{eq:OU_noise_variance}
\end{align}
Therefore
\begin{equation}
  X_t\mid X_0=x
  \sim
  N\left(
    e^{-\gamma t}x,
    1-e^{-2\gamma t}
  \right).
  \label{eq:OU_transition_law}
\end{equation}
The invariant measure is
\begin{equation}
  \mu=N(0,1).
  \label{eq:OU_invariant}
\end{equation}

\subsubsection{Gaussian Initial Data}

Assume
\begin{equation}
  \nu_0=N(m_0,v_0),
  \qquad
  v_0>0.
  \label{eq:OU_initial_gaussian}
\end{equation}
Then \cref{eq:OU_explicit_solution} implies
\begin{align}
  m_t
  &=m_0e^{-\gamma t},
  \label{eq:OU_mean}
  \\
  v_t
  &=1+(v_0-1)e^{-2\gamma t}.
  \label{eq:OU_variance}
\end{align}
The relative entropy of \(N(m_t,v_t)\) with respect to \(N(0,1)\) is
\begin{equation}
  H(t)
  =\frac12
  \left[
    v_t+m_t^2-1-\log v_t
  \right].
  \label{eq:OU_KL}
\end{equation}
Since
\begin{align}
  \dot m_t&=-\gamma m_t,
  \label{eq:OU_mean_derivative}
  \\
  \dot v_t&=-2\gamma(v_t-1),
  \label{eq:OU_variance_derivative}
\end{align}
we obtain
\begin{align}
  \dot H(t)
  &=\frac12
  \left[
    \dot v_t+2m_t\dot m_t
    -\frac{\dot v_t}{v_t}
  \right]
  \notag\\
  &=-\gamma m_t^2
  -\gamma(v_t-1)
  \left(1-\frac1{v_t}\right)
  \notag\\
  &=-\gamma
  \left[
    m_t^2+
    \frac{(v_t-1)^2}{v_t}
  \right].
  \label{eq:OU_KL_derivative}
\end{align}
Thus the exact relative Fisher information is
\begin{equation}
  \mathcal{I}_\mu(\nu_t)
  =\gamma
  \left[
    m_t^2+
    \frac{(v_t-1)^2}{v_t}
  \right],
  \label{eq:OU_Fisher}
\end{equation}
and
\begin{equation}
  \dot H(t)=-\mathcal{I}_\mu(\nu_t).
  \label{eq:OU_deBruijn}
\end{equation}

\subsubsection{Direct Fisher-Information Verification}

The density ratio is
\begin{equation}
  \log\frac{\dd\nu}{\dd\mu}(x)
  =-\frac12\log v
  -\frac{(x-m)^2}{2v}
  +\frac{x^2}{2}.
  \label{eq:OU_log_density_ratio}
\end{equation}
Differentiating,
\begin{equation}
  \partial_x
  \log\frac{\dd\nu}{\dd\mu}
  =x\left(1-\frac1v\right)+\frac{m}{v}.
  \label{eq:OU_log_gradient}
\end{equation}
If \(X\sim N(m,v)\), then a direct expansion gives
\begin{align}
  \EE
  \left[
    X\left(1-\frac1v\right)+\frac{m}{v}
  \right]^2
  &=m^2+\frac{(v-1)^2}{v}.
  \label{eq:OU_gradient_square_expectation}
\end{align}
The generator of \cref{eq:OU_SDE} is
\begin{equation}
  L\varphi
  =\gamma(\varphi''-x\varphi'),
  \label{eq:OU_generator}
\end{equation}
so
\begin{equation}
  \Gamma_L(\varphi)=\gamma(\varphi')^2.
  \label{eq:OU_Gamma}
\end{equation}
Equations \cref{eq:OU_log_gradient,eq:OU_gradient_square_expectation,eq:OU_Gamma} therefore reproduce \cref{eq:OU_Fisher} exactly.

\subsubsection{Bakry-Emery Constant of the Normalized OU Process}

For completeness, compute
\begin{equation}
  \Gamma_{2,L}(f)
  =\frac12L\Gamma_L(f)-\Gamma_L(f,Lf).
  \label{eq:OU_Gamma2_start}
\end{equation}
Since
\begin{equation}
  \Gamma_L(f)=\gamma(f')^2,
  \label{eq:OU_Gamma_repeat}
\end{equation}
we obtain
\begin{align}
  \frac12L\Gamma_L(f)
  &=\gamma^2
  \left[
    (f'')^2+f'f'''-xf'f''
  \right],
  \label{eq:OU_half_L_Gamma}
  \\
  \Gamma_L(f,Lf)
  &=\gamma^2
  \left[
    f'f'''-(f')^2-xf'f''
  \right].
  \label{eq:OU_Gamma_f_Lf}
\end{align}
Subtracting gives
\begin{equation}
  \Gamma_{2,L}(f)
  =\gamma^2
  \left[
    (f'')^2+(f')^2
  \right]
  \ge\gamma\Gamma_L(f).
  \label{eq:OU_BE_constant}
\end{equation}
Thus the Bakry-Emery curvature constant in this normalization is \(\rho=\gamma\).

\subsubsection{Finite Entropy Does Not Imply a Bounded Density Ratio}

Let
\begin{equation}
  \mu=N(0,1),
  \qquad
  \nu=N(0,v),
  \qquad
  v>1.
  \label{eq:finite_entropy_counterexample_measures}
\end{equation}
Then
\begin{equation}
  \frac{\dd\nu}{\dd\mu}(x)
  =v^{-1/2}
  \exp\left[
    \frac{x^2}{2}
    \left(1-\frac1v\right)
  \right].
  \label{eq:finite_entropy_unbounded_density}
\end{equation}
Because \(1-1/v>0\),
\begin{equation}
  \frac{\dd\nu}{\dd\mu}(x)
  \longrightarrow+\infty
  \qquad
  \text{as }|x|\to\infty.
  \label{eq:density_ratio_diverges}
\end{equation}
Nevertheless,
\begin{equation}
  \KL{\nu}{\mu}
  =\frac12(v-1-\log v)
  <\infty.
  \label{eq:finite_KL_unbounded_ratio}
\end{equation}
Therefore finite relative entropy does not imply an essentially bounded relative density, Gaussian decay of that relative density, or ultracontractivity.

% =====================================================================

\subsection{Experimental and Exactly Solvable Tests}
\label{sec:experiments}

Changing the stiffness of an optical trap changes the energy assigned
to the same particle position. The switch performs work; the subsequent
relaxation at fixed stiffness exchanges heat with the bath. Distinguishing
these stages is necessary before interpreting a change in free energy
as dissipation. We use the measured variance as the link between the
stochastic dynamics and the heat balance.

This section collects checks that can be evaluated without appealing to the full abstract theory. When the formulas are tested by simulation, standard Monte Carlo error control and sampling diagnostics remain necessary \cite{NewmanBarkema1999}; numerical agreement is evidence for a model prediction only after calibration, discretization bias, and estimator variance have been separately controlled.

\subsubsection{Optical-Trap Quench}

Consider a colloidal particle in a one-dimensional harmonic trap. After a rapid change of trap stiffness to \(\kappa_2\), the post-quench dynamics is
\begin{equation}
  \dd X_t
  =-\frac{\kappa_2}{\gamma}X_t\dd t
  +\sqrt{\frac{2k_BT}{\gamma}}\dd W_t,
  \qquad
  t>0.
  \label{eq:trap_SDE}
\end{equation}
Here \(\gamma=6\pi\eta a\) is the Stokes friction coefficient for a spherical particle of radius \(a\) in a fluid of viscosity \(\eta\).

Assume the particle was equilibrated before the switch at stiffness \(\kappa_1\). Then
\begin{equation}
  y_1
  =\EE[X_0^2]
  =\frac{k_BT}{\kappa_1},
  \label{eq:trap_initial_variance}
\end{equation}
and the new equilibrium variance is
\begin{equation}
  y_2
  =\frac{k_BT}{\kappa_2}.
  \label{eq:trap_final_variance}
\end{equation}
Let
\begin{equation}
  y(t)=\EE[X_t^2].
  \label{eq:trap_variance_definition}
\end{equation}
It\^o's formula gives
\begin{equation}
  \dd(X_t^2)
  =2X_t\dd X_t+(\dd X_t)^2.
  \label{eq:trap_Ito_square}
\end{equation}
Substituting \cref{eq:trap_SDE},
\begin{align}
  \dd(X_t^2)
  &=-\frac{2\kappa_2}{\gamma}X_t^2\dd t
  +2\sqrt{\frac{2k_BT}{\gamma}}X_t\dd W_t
  +\frac{2k_BT}{\gamma}\dd t.
  \label{eq:trap_square_expanded}
\end{align}
Taking expectations,
\begin{equation}
  \dot y
  =-\frac{2\kappa_2}{\gamma}(y-y_2).
  \label{eq:trap_variance_ode}
\end{equation}
Hence
\begin{equation}
  y(t)
  =y_2+(y_1-y_2)e^{-2\kappa_2t/\gamma}.
  \label{eq:trap_variance_solution}
\end{equation}

\subsubsection{Trap Relative Entropy and Entropy Production}

At every time the state is centered Gaussian. Therefore
\begin{equation}
  \KL{N(0,y)}{N(0,y_2)}
  =\frac12
  \left[
    \frac{y}{y_2}-1
    -\log\frac{y}{y_2}
  \right].
  \label{eq:trap_Gaussian_KL}
\end{equation}
Set
\begin{equation}
  r(t)=\frac{y(t)}{y_2}.
  \label{eq:trap_r_definition}
\end{equation}
Then
\begin{equation}
  H(t)
  =\frac12[r(t)-1-\log r(t)].
  \label{eq:trap_H_r}
\end{equation}
From \cref{eq:trap_variance_ode},
\begin{equation}
  \dot r
  =-\frac{2\kappa_2}{\gamma}(r-1).
  \label{eq:trap_r_ode}
\end{equation}
Therefore
\begin{align}
  \dot H
  &=\frac12
  \left(1-\frac1r\right)\dot r
  \notag\\
  &=-\frac{\kappa_2}{\gamma}
  \frac{(r-1)^2}{r}.
  \label{eq:trap_H_derivative}
\end{align}
The autonomous post-quench total entropy-production rate is
\begin{equation}
  \dot S_{\mathrm{tot}}(t)
  =k_B\frac{\kappa_2}{\gamma}
  \frac{(r(t)-1)^2}{r(t)}.
  \label{eq:trap_entropy_production}
\end{equation}
Equivalently,
\begin{equation}
  \dot S_{\mathrm{tot}}(t)
  =\frac{\kappa_2^2}{\gamma T}
  y(t)
  \left[
    1-\frac{y_2}{y(t)}
  \right]^2.
  \label{eq:trap_entropy_production_y}
\end{equation}

\subsubsection{Numerical Prediction}

Take
\begin{align}
  a&=1\times10^{-6}\ \mathrm{m},
  \label{eq:trap_a}
  \\
  \eta&=1\times10^{-3}\ \mathrm{Pa\,s},
  \label{eq:trap_eta}
  \\
  T&=300\ \mathrm{K},
  \label{eq:trap_T}
  \\
  \kappa_1&=1\times10^{-6}\ \mathrm{N\,m^{-1}},
  \label{eq:trap_kappa1}
  \\
  \kappa_2&=2\times10^{-6}\ \mathrm{N\,m^{-1}}.
  \label{eq:trap_kappa2}
\end{align}
Then
\begin{align}
  \gamma
  &=6\pi\eta a
  \notag\\
  &=1.8849556\times10^{-8}
  \ \mathrm{kg\,s^{-1}}.
  \label{eq:trap_gamma_numeric}
\end{align}
Using the exact SI value of \(k_B\),
\begin{equation}
  k_BT
  =4.141947\times10^{-21}\ \mathrm{J}.
  \label{eq:trap_kBT_numeric}
\end{equation}
Hence
\begin{align}
  y_1
  &=4.141947\times10^{-15}\ \mathrm{m^2},
  \label{eq:trap_y1_numeric}
  \\
  y_2
  &=2.0709735\times10^{-15}\ \mathrm{m^2}.
  \label{eq:trap_y2_numeric}
\end{align}
Thus \(r(0)=2\), so
\begin{align}
  -\dot H(0)
  &=\frac{\kappa_2}{2\gamma}
  \notag\\
  &=53.0516\ \mathrm{s^{-1}}.
  \label{eq:trap_initial_KL_rate_numeric}
\end{align}
Therefore
\begin{equation}
  \dot S_{\mathrm{tot}}(0)
  =53.0516\,k_B\,\mathrm{s^{-1}}
  =7.32457\times10^{-22}
  \ \mathrm{J\,K^{-1}s^{-1}}.
  \label{eq:trap_initial_entropy_numeric}
\end{equation}
The position-correlation time and variance-relaxation time are respectively
\begin{align}
  \tau_x
  &=\frac{\gamma}{\kappa_2}
  =9.4248\ \mathrm{ms},
  \label{eq:trap_position_time}
  \\
  \tau_y
  &=\frac{\gamma}{2\kappa_2}
  =4.7124\ \mathrm{ms}.
  \label{eq:trap_variance_time}
\end{align}

\subsubsection{Work Performed during the Quench}

The formulas above describe the relaxation for \(t>0\) after \(\kappa_2\) has become fixed. The rapid parameter switch itself performs work. For a finite-time protocol \(\kappa(t)\) with potential \(U(x,t)=\kappa(t)x^2/2\), the average work rate is
\begin{equation}
  \dot W_t
  =\frac12\dot\kappa(t)\EE[X_t^2].
  \label{eq:trap_work_rate}
\end{equation}
The complete driven thermodynamics therefore obeys \cref{eq:driven_second_law_balance}; the post-quench formula \cref{eq:trap_entropy_production} is the autonomous part of that protocol.

\subsubsection{Sampling Uncertainty}

For \(N\) independent Gaussian samples from \(N(0,y)\), the unbiased sample variance \(\widehat y\) satisfies
\begin{equation}
  \frac{(N-1)\widehat y}{y}
  \sim\chi^2_{N-1}.
  \label{eq:sample_variance_chisquare}
\end{equation}
Therefore
\begin{equation}
  \operatorname{Var}(\widehat y)
  =\frac{2y^2}{N-1},
  \label{eq:sample_variance_variance}
\end{equation}
and the relative standard error is
\begin{equation}
  \frac{\operatorname{SD}(\widehat y)}{y}
  =\sqrt{\frac{2}{N-1}}.
  \label{eq:sample_variance_relative_error}
\end{equation}
For \(N=10^5\),
\begin{equation}
  \frac{\operatorname{SD}(\widehat y)}{y}
  \approx0.004472
  =0.4472\%.
  \label{eq:sample_variance_numeric_error}
\end{equation}
Near equilibrium the first derivative of the entropy-production estimator with respect to \(y-y_2\) vanishes, so a first-order delta method becomes degenerate. A second-order delta method, parametric bootstrap, or direct likelihood treatment is preferable.

\subsubsection{Periodically Perturbed Driven Ring}

Consider
\begin{equation}
  \dd X_t
  =[b+\varepsilon_r\sin(kX_t)]\dd t
  +\sqrt{2D}\dd W_t
  \pmod L.
  \label{eq:ring_perturbed_SDE}
\end{equation}
For the sinusoidal perturbation to be single-valued on the ring of circumference \(L\), we assume throughout this example that
\begin{equation}
  k=\frac{2\pi n}{L}
  \quad\text{for some integer }n\ge1.
  \label{eq:ring_wavenumber_quantization}
\end{equation}
The zero mode is separate: if \(k=0\), the sine perturbation vanishes,
so the density and current retain their unperturbed values for every
\(\varepsilon_r\). The formulas containing \(1/k\) below concern only
the nonzero modes. The exact stationary-current calculation is the primary benchmark; the perturbative calculation below is retained as a sign and coefficient cross-check. Let
\begin{equation}
  B_{\varepsilon_r}(x)=b+\varepsilon_r\sin(kx),
  \qquad
  \Phi_{\varepsilon_r}(x)
  =
  \int_0^x\frac{B_{\varepsilon_r}(z)}{D}\dd z
  =
  \frac{bx}{D}
  +\frac{\varepsilon_r}{Dk}[1-\cos(kx)].
  \label{eq:ring_exact_integrating_factor}
\end{equation}
The stationary equation \(J_{\varepsilon_r}=B_{\varepsilon_r}\rho_{\varepsilon_r}-D\rho_{\varepsilon_r}'\) implies
\begin{equation}
  \frac{\dd}{\dd x}
  \left(
    e^{-\Phi_{\varepsilon_r}(x)}
    \rho_{\varepsilon_r}(x)
  \right)
  =
  -\frac{J_{\varepsilon_r}}{D}
  e^{-\Phi_{\varepsilon_r}(x)}.
  \label{eq:ring_integrating_factor_ode}
\end{equation}
For \(b\ne0\), integration from \(x\) to \(x+L\), periodicity of \(\rho_{\varepsilon_r}\), and
\begin{equation}
  \Phi_{\varepsilon_r}(x+L)
  =
  \Phi_{\varepsilon_r}(x)+\frac{bL}{D}
  \label{eq:ring_phi_monodromy}
\end{equation}
give
\begin{equation}
  \rho_{\varepsilon_r}(x)
  =
  \frac{J_{\varepsilon_r}}
       {D(1-e^{-bL/D})}
  e^{\Phi_{\varepsilon_r}(x)}
  \int_x^{x+L}
  e^{-\Phi_{\varepsilon_r}(y)}\dd y.
  \label{eq:ring_exact_density_quadrature}
\end{equation}
At \(b=0\), \cref{eq:ring_exact_density_quadrature} is a \(0/0\) representation and must not be evaluated literally. The continuous equilibrium branch is
\begin{equation}
  J_{\varepsilon_r}=0,
  \qquad
  \Sigma_{\varepsilon_r}=0,
  \qquad
  \rho_{\varepsilon_r}(x)
  =
  \frac{e^{\Phi_{\varepsilon_r}(x)}}
       {\displaystyle\int_0^L e^{\Phi_{\varepsilon_r}(y)}\dd y}.
  \label{eq:ring_zero_tilt_branch}
\end{equation}
For \(b\ne0\), normalization in \cref{eq:ring_exact_density_quadrature} yields
\begin{equation}
  J_{\varepsilon_r}
  =
  \frac{D(1-e^{-bL/D})}
       {\displaystyle
       \int_0^L e^{\Phi_{\varepsilon_r}(x)}
       \int_x^{x+L}e^{-\Phi_{\varepsilon_r}(y)}
       \dd y\,\dd x}.
  \label{eq:ring_exact_current_quadrature}
\end{equation}
This is the classical stationary-current quadrature for a one-dimensional tilted periodic diffusion, written in the present probability-current convention \cite{Stratonovich1967,Risken1996,ReimannVanDenBroeckLinkeHanggiRubiPerezMadrid2002,LatorrePavliotisKramer2013}. Therefore the quadrature itself is a benchmark, not a standalone novelty claim.

Set \(y=x+s\). The identity
\begin{equation}
  \cos(k(x+s))-\cos(kx)
  =
  -2\sin\!\left(kx+\frac{ks}{2}\right)
  \sin\!\left(\frac{ks}{2}\right)
  \label{eq:ring_cosine_difference_identity}
\end{equation}
and the integral representation of the modified Bessel function \(I_0\) reduce the denominator in \cref{eq:ring_exact_current_quadrature} to
\begin{equation}
  L\int_0^L
  e^{-bs/D}
  I_0\!\left(
    \frac{2\varepsilon_r}{Dk}
    \sin\frac{ks}{2}
  \right)
  \dd s.
  \label{eq:ring_bessel_denominator}
\end{equation}
Define
\begin{equation}
  \alpha=\frac bD,
  \qquad
  \mathscr H_{\mathrm{ring}}(\varepsilon_r)
  =
  \frac{\alpha}{1-e^{-\alpha L}}
  \int_0^L
  e^{-\alpha s}
  I_0\!\left(
    \frac{2\varepsilon_r}{Dk}
    \sin\frac{ks}{2}
  \right)
  \dd s,
  \label{eq:ring_H_function}
\end{equation}
with the continuous interpretation
\begin{equation}
  \frac{\alpha}{1-e^{-\alpha L}}
  =
  \frac{\alpha}{-\operatorname{expm1}(-\alpha L)}
  \longrightarrow
  \frac1L
  \quad
  (\alpha\to0).
  \label{eq:ring_alpha_expm1_limit}
\end{equation}
Then
\begin{equation}
  J_{\varepsilon_r}
  =
  \frac{b}{L\mathscr H_{\mathrm{ring}}(\varepsilon_r)}
  \qquad
  (b\ne0).
  \label{eq:ring_exact_current_H}
\end{equation}
Expanding
\begin{equation}
  I_0(z)
  =
  \sum_{m=0}^{\infty}
  \frac{(z^2/4)^m}{(m!)^2}
  \label{eq:ring_I0_series}
\end{equation}
and evaluating the weighted trigonometric moments gives the all-even series
\begin{equation}
  \mathscr H_{\mathrm{ring}}(\varepsilon_r)
  =
  \sum_{m=0}^{\infty}
  \frac{\binom{2m}{m}}{4^m}
  \frac{\varepsilon_r^{2m}}
       {\displaystyle\prod_{\ell=1}^{m}
       (b^2+\ell^2D^2k^2)}.
  \label{eq:ring_H_even_series}
\end{equation}
The empty product in \cref{eq:ring_H_even_series} is one. The moment identity used in the calculation is
\begin{equation}
  \frac{\alpha}{1-e^{-\alpha L}}
  \int_0^Le^{-\alpha s}
  \sin^{2m}\!\left(\frac{ks}{2}\right)\dd s
  =
  \frac{(2m)!k^{2m}}
       {4^m\displaystyle\prod_{\ell=1}^{m}
       (\alpha^2+\ell^2k^2)}.
  \label{eq:ring_weighted_moment_identity}
\end{equation}
It follows that \(\mathscr H_{\mathrm{ring}}\) is entire and even as a function of \(\varepsilon_r\), whereas \(1/\mathscr H_{\mathrm{ring}}\) is used only as a real-analytic local reciprocal on parameter ranges where \(\mathscr H_{\mathrm{ring}}\ne0\).

The stationary entropy-production functional is
\begin{equation}
  \Sigma_{\varepsilon_r}
  =
  \int_0^L
  \frac{J_{\varepsilon_r}^2}
       {D\rho_{\varepsilon_r}(x)}
  \dd x.
  \label{eq:ring_exact_EP_functional}
\end{equation}
Since
\begin{equation}
  \frac{J_{\varepsilon_r}}
       {D\rho_{\varepsilon_r}}
  =
  \frac{B_{\varepsilon_r}}{D}
  -\partial_x\log\rho_{\varepsilon_r},
  \label{eq:ring_EP_log_derivative}
\end{equation}
the logarithmic derivative and the sinusoidal part of \(B_{\varepsilon_r}\) integrate to zero over the ring. Hence
\begin{equation}
  \Sigma_{\varepsilon_r}
  =
  \frac{bLJ_{\varepsilon_r}}{D}
  =
  \frac{b^2}{D\mathscr H_{\mathrm{ring}}(\varepsilon_r)}
  \qquad
  (b\ne0).
  \label{eq:ring_exact_EP_H}
\end{equation}
With
\begin{equation}
  R_\ell=b^2+\ell^2D^2k^2,
  \qquad
  A=\frac1{2R_1},
  \qquad
  B=\frac3{8R_1R_2},
  \label{eq:ring_remainder_constants_AB}
\end{equation}
the expansion of \cref{eq:ring_exact_EP_H} begins as
\begin{equation}
  \frac{\Sigma_{\varepsilon_r}}{\Sigma_0}
  =
  1-A\varepsilon_r^2
  +
  (A^2-B)\varepsilon_r^4
  +O(\varepsilon_r^6),
  \qquad
  \Sigma_0=\frac{b^2}{D}.
  \label{eq:ring_exact_EP_fourth_order}
\end{equation}
More explicitly,
\begin{equation}
  A^2-B
  =
  \frac{5D^2k^2-b^2}
       {8R_1^2R_2}.
  \label{eq:ring_quartic_coefficient}
\end{equation}
If \(|\varepsilon_r|\le\varepsilon_0\) and
\begin{equation}
  q_2=\frac{\varepsilon_0^2}{R_3}<1,
  \label{eq:ring_remainder_q2}
\end{equation}
then the nonnegative tail of \(\mathscr H_{\mathrm{ring}}\) gives the checkable fourth-order reciprocal bound
\begin{equation}
  \left|
    \frac1{\mathscr H_{\mathrm{ring}}(\varepsilon_r)}
    -
    (1-A\varepsilon_r^2)
  \right|
  \le
  \left[
    A^2+\frac{B}{1-q_2}
    (1+A\varepsilon_0^2)
  \right]|\varepsilon_r|^4.
  \label{eq:ring_fourth_order_remainder_bound}
\end{equation}
This bound replaces any unqualified odd-order remainder. At \(b=D=k=1\) and \(L=2\pi\), the sixth-order coefficient of \(\Sigma_{\varepsilon_r}\) cancels and
\begin{equation}
  \Sigma_{\varepsilon_r}
  =
  1-\frac{\varepsilon_r^2}{4}
  +\frac{\varepsilon_r^4}{40}
  -\frac{69\varepsilon_r^8}{217600}
  +O(\varepsilon_r^{10}).
  \label{eq:ring_unit_parameter_series}
\end{equation}
For a nonzero sixth-order regression one may instead use \(b=2\), \(D=k=1\), for which
\begin{equation}
  \Sigma_{\varepsilon_r}
  =
  4-\frac25\varepsilon_r^2
  +\frac1{400}\varepsilon_r^4
  +\frac{57}{52000}\varepsilon_r^6
  +O(\varepsilon_r^8).
  \label{eq:ring_nonzero_sixth_order_series}
\end{equation}
If the drift is thermally parametrized by \(b=\Mob f_{\mathrm{nc}}\) and \(D=\Mob k_BT\), then
\begin{equation}
  \dot W_{\mathrm{nc}}
  =
  f_{\mathrm{nc}}LJ_{\varepsilon_r}
  =
  \frac{bLJ_{\varepsilon_r}}{\Mob}
  =
  k_BT\Sigma_{\varepsilon_r}
  =
  T\dot S_{\mathrm{tot}}.
  \label{eq:ring_thermal_work_EP_bridge}
\end{equation}

Let
\begin{equation}
  \pi_0=\frac1L
  \label{eq:ring_pi0}
\end{equation}
be the unperturbed stationary density. Write
\begin{equation}
  \rho_{\varepsilon_r}
  =\pi_0+\delta\rho+O(\varepsilon_r^2).
  \label{eq:ring_density_expansion}
\end{equation}
At first order, stationarity of the current gives
\begin{equation}
  b\,\delta\rho
  +\varepsilon_r\pi_0\sin(kx)
  -D\,\delta\rho'=0.
  \label{eq:ring_first_order_ode}
\end{equation}
Set
\begin{equation}
  \delta\rho
  =C_1\cos(kx)+C_2\sin(kx).
  \label{eq:ring_ansatz}
\end{equation}
Then
\begin{equation}
  \delta\rho'
  =-kC_1\sin(kx)+kC_2\cos(kx).
  \label{eq:ring_ansatz_derivative}
\end{equation}
Equating cosine and sine coefficients gives
\begin{align}
  bC_1-DkC_2&=0,
  \label{eq:ring_linear_system1}
  \\
  bC_2+DkC_1+\varepsilon_r\pi_0&=0.
  \label{eq:ring_linear_system2}
\end{align}
Solving,
\begin{align}
  C_1
  &=-\frac{\varepsilon_r\pi_0Dk}{b^2+D^2k^2},
  \label{eq:ring_C1}
  \\
  C_2
  &=-\frac{\varepsilon_r\pi_0b}{b^2+D^2k^2}.
  \label{eq:ring_C2}
\end{align}
Hence
\begin{equation}
  \delta\rho(x)
  =-\frac{\varepsilon_r\pi_0}{b^2+D^2k^2}
  [Dk\cos(kx)+b\sin(kx)].
  \label{eq:ring_density_first_order}
\end{equation}

A consistent second-order expansion of
\begin{equation}
  \Sigma_{\varepsilon_r}
  =\int_0^L
  \frac{J_{\varepsilon_r}^2}{D\rho_{\varepsilon_r}}\dd x
  \label{eq:ring_EP_functional}
\end{equation}
yields
\begin{equation}
  \Delta\Sigma
  =\Sigma_{\varepsilon_r}-\Sigma_0
  =-\frac{b^2\varepsilon_r^2}
  {2D(b^2+D^2k^2)}
  +R_4(\varepsilon_r),
  \label{eq:ring_second_order_EP}
\end{equation}
where \(R_4\) is even and satisfies the explicit local fourth-order bound implied by \cref{eq:ring_fourth_order_remainder_bound}.
Because
\begin{equation}
  \Sigma_0=\frac{b^2}{D},
  \label{eq:ring_unperturbed_EP}
\end{equation}
For \(b\ne0\), we obtain
\begin{equation}
  \frac{|\Delta\Sigma|}{\Sigma_0}
  =
  \frac{\varepsilon_r^2}{2(b^2+D^2k^2)}
  +O(\varepsilon_r^4).
  \label{eq:ring_fractional_EP_change}
\end{equation}
For \(\varepsilon_r=0.1b\) and \(Dk\ll b\),
\begin{equation}
  \frac{|\Delta\Sigma|}{\Sigma_0}
  \approx0.005.
  \label{eq:ring_fractional_numeric}
\end{equation}
The negative sign in \cref{eq:ring_second_order_EP} is a property of this perturbation direction and is not promoted to a universal minimum-entropy-production theorem.

\subsubsection{Measurement of Current on the Ring}

An overdamped Brownian path is almost surely nondifferentiable, so an ``instantaneous velocity'' estimated by \(\Delta X/\Delta t\) at arbitrarily small \(\Delta t\) is not a well-defined microscopic velocity. Instead, unwrap the angular coordinate to \(\widetilde X_t\in\RR\) and estimate the long-time winding current by
\begin{equation}
  \widehat J_T
  =\frac{\widetilde X_T-\widetilde X_0}{LT}.
  \label{eq:ring_empirical_current}
\end{equation}
Local currents can be reconstructed from transition statistics at a controlled temporal coarse-graining scale.

% =====================================================================

\subsection{Numerical illustrations of state and path entropy}
\label{app:bk-secondlaw-numerics}

To test the distinction between a relaxing state law and a maintained path
arrow, use a ring of circumference \(2\pi\), diffusivity \(D=0.3\), and
drift \(v=0.6\). Starting from
\(p_0(x)=[1+0.6\cos x]/(2\pi)\), its exact law is
\begin{equation}
 p_t(x)=\frac{1+0.6e^{-Dt}\cos(x-vt)}{2\pi}.
\end{equation}
Translation does not change its state KL relative to the uniform law.
The state KL is evaluated by periodic quadrature with 4096 points. The
stationary fixed-drive path KL is \(Tv^2/D\), with rate \(1.2\).
The state-relaxation rate is transient and tends to zero, whereas the
maintained path rate remains positive. These data reproduce an exact
finite-model distinction; they are not new laboratory measurements.

\begin{figure}[htbp]\centering
\includegraphics[width=\textwidth]{state_path_entropy_distinction.pdf}
\caption{Computed state and stationary path ledgers for the declared ring.
The plotted state curve uses a nonequilibrium initial law; the linear path
curve refers to the separately specified stationary process. The common
drift and diffusivity are fixed in both calculations.}
\end{figure}

A second test constructs a reflecting two-coordinate finite-volume chain
from a smooth potential, a positive diagonal mobility, and a fluctuation
scale \(\theta=0.12\). Detailed balance holds on each edge. The independent
formulas for the time derivative of discrete KL, from \(Q^Tp\) and from
edge dissipation, agree to floating-point accuracy. Grid refinement tracks
the spectral gap and probability-law decay. The two coordinates serve as a
synthetic regulated mass--spin example; their coefficients are supplied
effective inputs, and their stationary law does not establish spacetime
regularity or a quantum thermal state.

\begin{figure}[htbp]\centering
\includegraphics[width=\textwidth]{mass_spin_relaxation.pdf}
\caption{Synthetic finite-volume law relaxation and spectral-gap refinement.
The data test a specified positive Gibbs generator, not a physical
black-hole equilibrium measurement.}
\end{figure}

A finite likelihood comparison illustrates the quantitative observation
bound in Proposition~\ref{prop:cr-hidden-bound}. The reference law is
uniform on \(\{-1,1\}^2\), the tilted law is proportional to
\(e^{0.4y+\varepsilon z}\), and only \(y\) is observed. Direct summation
of the four probabilities, for 101 values of \(\varepsilon\) from zero
to two, gives the hidden relative entropy
\(\varepsilon\tanh\varepsilon-\log\cosh\varepsilon\).
The direct sum and closed expression differ by at most
\(4.5\times10^{-16}\). The comparison illustrates a finite information
bound; no reservoir identification or physical entropy measurement is
assumed in this binary example.

\begin{figure}[htbp]\centering
\includegraphics[width=.82\textwidth]{conditional_entropy_bound.pdf}
\caption{Hidden relative entropy in the finite likelihood example and the
conditional-oscillation upper bound. The two curves agree to leading
quadratic order for small hidden likelihood amplitude.}
\end{figure}

These examples also illustrate how the mother model is to be compared with a
declared projection: the same coefficients must be used in the current,
noise, equilibrium reference, and cost verification. A good plot produced
by independently retuning each one would not check that common-origin claim.

\subsection{Exact Gaussian reservoir comparisons}
\label{b30:sec:computations}

The following comparisons evaluate exact Gaussian mean dynamics and
stationary covariances numerically. They test the normalization of the
reservoir realization and display the effect of retained memory. They
are deterministic finite-model calculations, not experimental data
or an additional stochastic convergence theorem.

\subsubsection{A Gaussian model with three resolved embedding variables}

Take $U(q)=kq^2/2$ and the scalar version of \eqref{b30:eq:drude}. Its drift,
stationary covariance, and diffusion covariance are
\begin{gather*}
 A_\varepsilon=
 \begin{pmatrix}0&1/m&0\\-k&0&1\\0&-g/(m\varepsilon)&-1/\varepsilon\end{pmatrix},\\
 C_\varepsilon=\operatorname{diag}(\theta/k,m\theta,\theta g/\varepsilon),
 \quad Q_\varepsilon=\operatorname{diag}(0,0,2\theta g/\varepsilon^2).
\end{gather*}
Symbolic matrix multiplication gives
\[
 A_\varepsilon C_\varepsilon+C_\varepsilon A_\varepsilon^T
                       +Q_\varepsilon=0.
\]
The conservative part, obtained by removing the last diagonal damping,
is antisymmetric in the inverse-covariance metric and changes sign
under $\operatorname{diag}(1,-1,1)$ conjugation. These identities check
both equilibrium calibration and momentum parity.

Initialize the covariance at $C_\varepsilon$ and the mean at $(1,0,0)$.
The covariance then stays constant and the mean is
$\bar X_t=e^{A_\varepsilon t}(1,0,0)^T$. Consequently the full
embedding and resolved phase-space KL divergences are
\[
 H_{\rm ext}(t)=\frac{k\bar q^2+\bar p^2/m+\varepsilon\bar z^2/g}{2\theta},
 \qquad H_{\rm sys}(t)=\frac{k\bar q^2+\bar p^2/m}{2\theta}.
\]
Differentiating these expressions with the mean equations gives
\begin{equation}
 \dot H_{\rm ext}=-\frac{\bar z^2}{\theta g},\qquad
 \dot H_{\rm sys}=\frac{\bar p\bar z}{m\theta}.
 \label{b30:eq:gaussian-memory-entropy}
\end{equation}
The second sign is not fixed. With $k=g=m=\theta=1$ and
$\varepsilon=2$, the calculated maximum of $\dot H_{\rm sys}$ over
the stated time grid is $0.09521305805>0$. The embedding entropy is
nonincreasing. This is a concrete warning against assuming a closed
monotone entropy law after discarding a memory variable.

\subsubsection{Two independently controlled finite-model limits}

For the memory comparison fix $m=1$ and compare the exact three-variable
mean against the kinetic Langevin mean. For the small-mass comparison
compare the kinetic position mean with $e^{-t}$, the overdamped mean
for the same $k=g=1$. The horizon is $8$ and the grid has $1601$ points.
The errors in the table are maxima over that grid, not certified
continuous-time suprema or stochastic strong-error estimates.

\begin{center}\begin{tabular}{rrr}\toprule Small parameter & Memory-limit mean error & Small-mass mean error\\\midrule
0.50 & 0.18895958 & 0.21682690\\
0.20 & 0.06835685 & 0.11945087\\
0.10 & 0.03248375 & 0.07094532\\
0.05 & 0.01586866 & 0.04008173\\
0.02 & 0.00626588 & 0.01776884\\
0.01 & 0.00311999 & 0.00931330\\
\bottomrule\end{tabular}\end{center}

For the declared Gaussian path, the computed reverse action is $0.490842180556$, and the independently evaluated free-energy difference divided by $\theta$ is $0.490842180556$. Their difference is $5.55e-17$.

The monotone reduction of these mean errors is consistent with the
two proved limits, but does not replace their path estimates. The
memory and mass parameter in a given row have the same numerical
value in dimensionless units; the two columns describe different
comparisons. The small-mass initial mean momentum is zero, consistent
with the declared thermal initial momentum law.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{bridge30_limits.pdf}
\caption{Exact Gaussian comparisons. The upper-left panel shows
the memory limit at fixed mass, the upper-right panel the finite-grid
mean errors, and the lower-left panel the small-mass limit. The lower-right
panel displays a resolved entropy rebound while the extended-state KL
continues to decrease. All coefficients are declared model inputs.}
\label{b30:fig:limits}
\end{figure}

\subsubsection{Reversal cost and the nonuniversal counterexample}

For $a_0=k=g=\theta=1$ and $\tau=2$, the Gaussian relaxation has
zero action. Direct quadrature of the reversed action and independent
evaluation of its free-energy rise both give approximately
$0.490842180556$. Their agreement tests the normalization in
\eqref{b30:eq:cost-reversal}, not a newly measured thermodynamic law.
The second figure also plots the exactly recurring position entropy
of Proposition~\ref{b30:prop:oscillator}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{bridge30_reversal.pdf}
\caption{A reversible oscillator provides an explicit counterexample to
an unrestricted dissipative-reduction claim. For the derived Gaussian
diffusion, the reverse of a zero-cost relaxation has a positive cost
equal to its free-energy rise divided by $\theta$. These statements
concern different models and are labeled separately.}
\label{b30:fig:reversal}
\end{figure}

All displayed means follow from the stated drift matrices and initial
data. The covariance is stationary by the Lyapunov identity, so the
relative entropies are the corresponding explicit Gaussian quadratic
forms. The two parameter comparisons concern finite-grid mean errors;
the stochastic path limits rely on the preceding analytical estimates.

\subsection{Numerical tests of orientation and reduction}
\label{sec:orientation-numerics}

The explicit models in Sections~\ref{sec:intrinsic-temporal-orientation}
and~\ref{sec:orientation-reduction} allow the theoretical distinctions to
be tested without fitting a physical dataset. All data in this subsection
are synthetic. We compare stochastic sampling with analytic values,
and use a separate hidden-coordinate example to test a closure claim that
would otherwise be easy to assume.

For the Gaussian model \eqref{eq:orientation-ou}, take $m_0=(1,0)$,
$\omega=0$ or $0.8$, and $X_0\sim N(m_0,I_2)$. On a grid of spacing
$h=0.05$, use the exact transition
\[
 X_{k+1}=E_hX_k+\zeta_k,\qquad
 E_h=e^{B_\omega h},\qquad
 \zeta_k\sim N(0,I_2-E_hE_h^{\mathsf T}).
\]
The covariance formula follows by integrating
$e^{B_\omega s}2Me^{B_\omega^{\mathsf T}s}$ and using the Lyapunov
identity. Its positivity follows from that integral. The increments and
initial draws are independent. Thus no Euler bias is present in this
sampling experiment.

For $N=50{,}000$ independent trajectories, the sample mean satisfies
$\widehat m_t\sim N(m_t,I_2/N)$. The bias-corrected estimator
\[
 \widehat D_{\mathrm{mean}}(t)
       =\tfrac12|\widehat m_t|^2-\frac1N
\]
has expectation $D(\rho_t\Vert\pi)$ in this known-covariance Gaussian
family and variance
\[
 \operatorname{Var}(\widehat D_{\mathrm{mean}}(t))
       =|m_t|^2/N+1/N^2.
\]
It can take a negative value near equilibrium because it is an unbiased
estimate of a nonnegative quantity. It is not an empirical-density
relative entropy estimator. Error bars show $1.96$ times this standard
deviation at each time; they are pointwise uncertainty indicators, not
a simultaneous confidence band.

The run used seed $20261030$, a final time of $3$, and both values of
$\omega$. The largest absolute errors over the reported times were
$0.004763$ and $0.004363$, respectively. The stationary rate was estimated
independently from $100{,}000$ samples of $N(0,I_2)$ by averaging
$c(X)^{\mathsf T}M^{-1}c(X)$. The resulting values are
\begin{center}
 \begin{tabular}{rrrr}\toprule
$\omega$ & Exact rate & Estimated rate & Standard error\\\midrule
0.0 & 0.000000 & 0.000000 & 0.000000\\
0.8 & 0.960000 & 0.964666 & 0.003229\\
\bottomrule\end{tabular}

\end{center}
The second estimate differs from $0.96$ by approximately $1.45$ of its
sample standard errors. Sampling supports the specified finite-model
calculation; it does not establish the theorem for other parameters or
constitute physical experimental evidence.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:intrinsic-orientation-diagnostic}.
\begin{figure}[t]
 \centering
 \includegraphics[width=.98\linewidth]{intrinsic_orientation_diagnostic.pdf}
 \caption{Exact-transition Gaussian simulations. Left: analytic relative
 entropy (curves) and unbiased mean estimates with pointwise uncertainty
 bars. Right: analytic stationary path entropy rate and independent
 stationary estimates. Both coordinates are even under reversal and the
 circulation is held fixed in the reversed experiment.}
 \label{fig:intrinsic-orientation-diagnostic}
\end{figure}

For the hidden-coordinate example take $\alpha=0.6$ and $a=1$ in
\eqref{eq:orientation-hidden-rebound}. Figure~\ref{fig:orientation-memory}
shows the analytically evaluated full and observed relative entropies,
the observed derivative, and the upper bound
$-\tfrac12m_1^2+\tfrac12\alpha^2m_2^2$ from
\eqref{eq:orientation-defect-bound}. The marginal entropy starts at zero,
rises, and later decays while the full entropy decreases throughout.
Every value in this figure follows from the explicit two-dimensional
matrix exponential. No Markov approximation is used for the observed
coordinate.

\begin{figure}[t]
 \centering
 \includegraphics[width=.98\linewidth]{orientation_hidden_memory.pdf}
 \caption{Exact hidden-coordinate calculation. The transfer of a hidden
 initial displacement to the measured coordinate produces an increase of
 observed relative entropy. The conditional-force defect accounts for
 that increase and satisfies the stated upper bound. The complete
 reversible diffusion still dissipates its full relative entropy.}
 \label{fig:orientation-memory}
\end{figure}

The algebraic contraction can also be checked without discretization.
For
\[
 H=\begin{pmatrix}2&1&0\\1&3&1\\0&1&2\end{pmatrix},
 \qquad C=\begin{pmatrix}1&0&1\\0&1&0\end{pmatrix},
 \qquad j=(1,2)^{\mathsf T},
\]
the principal minors of $H$ are $2,5,8$, so it is positive definite.
Then
\[
 H_{\mathrm{eff}}=\begin{pmatrix}4&2\\2&3\end{pmatrix},
 \qquad J_*=(1/2,2,1/2)^{\mathsf T},
 \qquad \Phi(J_*)=11/16.
\]
The family $J_*+u(1,0,-1)^{\mathsf T}$ has the same observed current.
Its cost is $11/16+u^2/2$, verifying the exact orthogonal cost gap.
These finite comparisons test distinct ingredients: covariance
calibration, ensemble relaxation, stationary reversal, and current
contraction. Their agreement does not replace the separate hypotheses
needed for a physical projection or a continuum limit.

\subsection{Force and transport defects in Gaussian observations}
\label{subsec:complete-defect-numerics}

The complete observed balance separates two mechanisms that the preceding
force-only example cannot distinguish. We use a dimensionless family
with $\theta=1$, reference $N(0,I_2)$, and
\[
 M_\alpha=\begin{pmatrix}1&\alpha\\\alpha&1\end{pmatrix},\qquad
 \Omega_\omega=\begin{pmatrix}0&\omega\\-\omega&0\end{pmatrix},\qquad
 \mathsf B=-M_\alpha+\Omega_\omega.
\]
The process is $\dd X=\mathsf BX\dd t+\sqrt{2M_\alpha}\dd W$.
Since $\mathsf B+\mathsf B^{\mathsf T}+2M_\alpha=0$,
an initial covariance $I_2$ remains $I_2$ and
$m(t)=e^{\mathsf Bt}m(0)$. Hence
\begin{equation}
 D_{\rm full}=\tfrac12|m|^2,\quad D_Y=\tfrac12m_1^2,\quad
 R_\rho=\alpha m_2,\quad A_\rho=\omega m_2,\quad
 B_\rho=(\alpha-\omega)m_2.
 \label{eq:complete-gaussian-diagnostics}
\end{equation}
The distinct symbol $\mathsf B$ denotes the joint drift matrix;
$B_\rho$ denotes the observed conditional defect. The full entropy rate
is $-m^{\mathsf T}M_\alpha m$, while the observed rate is
$-m_1^2-(\alpha-\omega)m_1m_2$.

Three preparations isolate the mechanisms. The force case uses
$(\alpha,\omega,m(0))=(0.6,0,(0,1)^{\mathsf T})$; the transport case
uses $(0,1,(1,2)^{\mathsf T})$; the mixed case uses
$(0.6,0.8,(0,1)^{\mathsf T})$. The following table gives analytic
values from the matrix exponential, rounded to six decimal places.
\begin{center}
 \begin{tabular}{lrrrr}
\toprule
Case & $t$ & $D_{\rm full}$ & $D_Y$ & $D_Y^\prime$\\
\midrule
Force & 0.0 & 0.500000 & 0.000000 & -0.000000\\
Force & 0.5 & 0.218054 & 0.017057 & 0.036149\\
Force & 1.0 & 0.122523 & 0.027428 & 0.006430\\
Force & 2.0 & 0.050890 & 0.020866 & -0.011696\\
Transport & 0.0 & 2.500000 & 0.500000 & 1.000000\\
Transport & 0.5 & 0.919699 & 0.620335 & -0.378797\\
Transport & 1.0 & 0.338338 & 0.334469 & -0.596986\\
Transport & 2.0 & 0.045789 & 0.018012 & -0.080760\\
Mixed & 0.0 & 0.500000 & 0.000000 & 0.000000\\
Mixed & 0.5 & 0.173158 & 0.001797 & 0.003425\\
Mixed & 1.0 & 0.052888 & 0.002463 & -0.000469\\
Mixed & 2.0 & 0.003196 & 0.000994 & -0.001396\\
\bottomrule
\end{tabular}

\end{center}
Observed relative entropy can increase in each experiment even though
the full relative entropy decreases. In the transport experiment the
force defect is identically zero. At $t=0$ the recovery bound is attained:
$D_Y'=1=E_B/4$, whereas $D_{\rm full}'=-5$.

For an independent stochastic comparison, we sample the exact Gaussian
transition at spacing $h=0.025$ on $[0,4]$:
\[
 X_{k+1}=E_hX_k+\zeta_k,\qquad E_h=e^{\mathsf Bh},\qquad
 \zeta_k\sim N(0,I_2-E_hE_h^{\mathsf T}).
\]
All initial draws and transition increments are independent as specified
by the model. Each case has $N=30{,}000$ trajectories, generated from
seed $20261030$. With the known unit covariance, the unbiased estimates
are $|\widehat m|^2/2-1/N$ for the full relative entropy and
$\widehat m_1^2/2-1/(2N)$ for the observed one. Their variances are
$|m|^2/N+1/N^2$ and $m_1^2/N+1/(2N^2)$, respectively.
These are Gaussian-family moment estimates, not relative entropies of
atomic empirical measures. Their largest observed-entropy absolute
errors on the grid are $0.001412$, $0.008852$ and $0.000696$ in the
three cases. The plotted markers are selected from those generated data.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:complete-defect-entropy}.
\begin{figure}[t]
 \centering
 \includegraphics[width=\linewidth]{complete_defect_entropy.pdf}
 \caption{Synthetic Gaussian observations. Exact full and observed
 relative entropies are compared with estimates from exact-transition
 sampling. From top to bottom, the panels separate a conditional-force
 defect, a transport defect, and their combined effect. All axes use
 dimensionless model units.}
 \label{fig:complete-defect-entropy}
\end{figure}

The analytic rate identity has a largest absolute floating-point
residual below $2\times10^{-16}$ on the reported grid. A separate
adaptive ODE integration agrees with the matrix-exponential means to
$1.1\times10^{-11}$. Trapezoidal integration on a grid of $4001$ points
gives a largest balance error below $3.1\times10^{-7}$. These are
numerical residuals for the stated finite models. The proofs do not
depend on a numerical tolerance. Figure~\ref{fig:complete-defect-bounds}
also displays the strictly positive covariance gap for the stationary
zero-defect observation of
Section~\ref{subsec:zero-defect-nonmarkov}. That gap concerns a path
law; a constant marginal density alone would not reveal it.

\begin{figure}[t]
 \centering
 \includegraphics[width=\linewidth]{complete_defect_bounds.pdf}
 \caption{Exact observed rates and complete-defect bounds for the force
 and transport experiments (top and middle). The bottom panel shows
 $C(2t)-C(t)^2$ for the stationary force model with $\alpha=0.6$.
 It is positive for positive lags, although the conditional defect
 vanishes at every time in that stationary preparation. Curves in
 this figure are analytic evaluations rather than Monte Carlo estimates.}
 \label{fig:complete-defect-bounds}
\end{figure}

\subsubsection{A periodic check of conditional regularity}

The role of conditional gradients can be seen without a Gaussian law.
On the period-one two-dimensional torus set $\pi=p=1$ and
\begin{gather*}
 r(z\mid y)=1+\epsilon\sin(2\pi k y)\sin(2\pi z),\\
 M=\operatorname{diag}(2+\sin(2\pi z),1),\qquad c=(\sin(2\pi z),0).
\end{gather*}
Here $0<\epsilon<1$, $k$ is a positive integer, $M\ge I$, and
$\nabla\cdot c=0$. Direct integration gives
\[
 \overline M_\rho=2+\tfrac\epsilon2\sin(2\pi k y),\quad
 R_\rho=\epsilon\pi k\cos(2\pi k y),\quad
 A_\rho=\tfrac\epsilon2\sin(2\pi k y).
\]
At $\theta=1$, $B_\rho=R_\rho-A_\rho$. Evaluating the displayed
integrals on a $512\times512$ periodic grid with $\epsilon=0.2$ gives
\begin{center}
 \begin{tabular}{rrrr}
 \toprule
 $k$ & $H_{\rm cond}$ & $J_{\rm cond}$ & $E_B$\\
 \midrule
 1 & 0.005019 & 1.193387 & 0.101263\\
 3 & 0.005019 & 7.558115 & 0.891325\\
 7 & 0.005019 & 39.381756 & 4.841637\\
 \bottomrule
 \end{tabular}
\end{center}
These values satisfy
\eqref{eq:complete-conditional-information-bound} with $\eta=1$,
$\lambda=1$ and $C_c=1$. The conditional entropy is independent of
the positive integer frequency by periodic change of variables, while
the force square grows as $k^2$. Thus small conditional entropy alone
does not provide the required gradient control. Write $u=r-1$.
Taylor's formula for $(1+u)\log(1+u)-u$, whose second derivative is
$1/(1+u)$, and $|u|\le\epsilon$ give
\[
 H_{\rm cond}\le\frac{\epsilon^2}{8(1-\epsilon)},\qquad
 E_R:=\int\frac{|R_\rho|^2}{\overline M_\rho}\dd y
                  \ge\frac{\epsilon^2\pi^2k^2}{4+\epsilon}.
\]
Here the averages of $u$ and $u^2$ are $0$ and $\epsilon^2/4$;
the force bound uses $\overline M_\rho\le2+\epsilon/2$ and the
average $\cos^2(2\pi k y)=1/2$. Taking $\epsilon=k^{-1/2}$ for
integers $k\ge2$ makes $H_{\rm cond}\to0$ while $E_R\to\infty$.
This proves the absence of an entropy-only force bound in this class.
The table is a deterministic
quadrature of a prepared density, not a time-discretized simulation of
its evolution. At this preparation $g=0$, so its instantaneous observed
free-energy rate is zero; the nonzero defect measures a conditional
current and is not itself an entropy-production rate.

The simulations and exact calculations therefore check a specific physical distinction:
information returning to a resolved coordinate need not be generated
by the thermodynamic force alone. A hidden transport contribution can
produce the same effect. Neither mechanism invalidates the complete
thermal balance, and neither a zero marginal rate nor zero conditional
defect by itself establishes memoryless observed dynamics.

% =====================================================================
\section{Stochastic Control and the Common Variational Framework}
\label{sec:control_interface}

A variational description of probability transport can also be expressed
as a stochastic-control problem. The control specifies a change in drift,
and its running cost assigns a price to that change. A thermodynamic
interpretation requires that this cost, the noise covariance, the energy,
and the boundary conditions describe the same evolution. We derive the
Hamilton--Jacobi--Bellman equation and the corresponding compatibility
identity before using the control representation. Constructing a cost
for a known generator and independently determining a physical cost
are different tasks.

\subsection{Dynamic Programming and Related Variational Structures}
\label{sec:control_outlook}

\subsubsection{Hamilton-Jacobi-Bellman Structure}

Consider the controlled diffusion
\begin{equation}
  \dd X_t
  =[b(X_t)+u_t]\dd t
  +\sqrt{2D}\dd W_t.
  \label{eq:controlled_diffusion}
\end{equation}
For the quadratic running cost
\begin{equation}
  J_{t,x}(u)
  =\EE_{t,x}
  \left[
    \int_t^T
    \left(
      \frac12|u_s|^2+V(X_s)
    \right)\dd s
    +G(X_T)
  \right],
  \label{eq:control_cost}
\end{equation}
define
\begin{equation}
  \phi(t,x)=\inf_uJ_{t,x}(u).
  \label{eq:value_function}
\end{equation}
Under standard dynamic-programming assumptions, as in standard stochastic-control treatments such as \cite{YongZhou1999}, the Hamilton-Jacobi-Bellman equation is
\begin{equation}
  -\partial_t\phi
  =D\Delta\phi
  +b\cdot\nabla\phi
  -\frac12|\nabla\phi|^2
  +V.
  \label{eq:HJB_general}
\end{equation}
For \(b=0\) and the Cole-Hopf substitution
\begin{equation}
  \phi=-2D\log\psi,
  \label{eq:Cole_Hopf_substitution}
\end{equation}
one obtains
\begin{equation}
  \partial_t\psi
  =-D\Delta\psi
  +\frac{V}{2D}\psi.
  \label{eq:Cole_Hopf_heat}
\end{equation}
This is a real heat-type equation. It is not the real-time Schrodinger equation. Any Wick rotation is a formal analytic continuation and does not constitute a physical derivation of quantum mechanics.

\subsubsection{Nelson Stochastic Mechanics}

Nelson's stochastic mechanics \cite{Nelson1966} uses a real positive Brownian diffusion coefficient proportional to
\begin{equation}
  \frac{\hbar}{2m}.
  \label{eq:Nelson_diffusion}
\end{equation}
The diffusion is real and positive. Its relation to \(\hbar\) is part of
the stochastic-mechanics construction, not a consequence of the classical
thermal model studied here.

\subsubsection{Measurable Selection in Stochastic Control}

The existence of a value function and the existence of a measurable exact optimizer are distinct issues. Let \(U\) be a Polish control space and let
\begin{equation}
  J:\Omega\times U\to\RR\cup\{+\infty\}
  \label{eq:selection_cost_map}
\end{equation}
be jointly measurable. A safe exact-selection framework additionally assumes that \(u\mapsto J(\omega,u)\) is lower semicontinuous and that the sublevel sets are compact or inf-compact. If the argmin multifunction is nonempty and measurably selectable, one can choose a measurable optimizer. Without exact attainment one instead works with measurable \(\varepsilon\)-optimal controls satisfying
\begin{equation}
  J(\omega,u_\varepsilon(\omega))
  \le
  \inf_{u\in U}J(\omega,u)+\varepsilon.
  \label{eq:epsilon_optimal_control}
\end{equation}
Coercivity alone does not imply continuity, and no such implication is used.

\subsubsection{Relation to GENERIC}

The decomposition of nonequilibrium dynamics into reversible and irreversible sectors has a substantial prior literature. In particular, the GENERIC framework explicitly couples reversible and irreversible evolution and discusses thermal fluctuations \cite{GrmelaOttinger1997,OttingerGrmela1997}. Therefore the present manuscript does not claim novelty for the abstract decomposition \(L=A+S\) itself. The proposed contribution is the theorem architecture connecting molecular stochastic dynamics, a precisely formulated minimum-dissipation sector, Gibbs invariance, Markov relative-entropy contraction, thermodynamic free energy, four distinct irreversibility statements, path/history geometry, recurrence obstructions, and infinite-dimensional tests.

\subsection{A common variational origin with a closed stochastic realization}
\label{sec:bk-common-origin}

\subsubsection{What must be shared before a claim of unification is meaningful}

An action determines stationary field configurations; a stochastic generator
determines a law of evolving configurations. These are different mathematical
objects. To connect them, fix a finite regulator, a gauge treatment, and local
coordinates \(z\) on the admissible configuration space. Let \(S(z)\) be the
regulated master energy, \(\theta>0\) the energy scale of fluctuations, and
\(M(z)=M(z)^T\) a positive mobility. Positivity refers to the physical reduced
directions, not to the indefinite gravitational DeWitt form. The reference
volume is declared before a probability density is written. In this section
it is coordinate Lebesgue volume; a volume weight is included below.

For a joint residual \(R(z,u)\), a single running cost may be defined by
\begin{equation}
 q(z,u)=R(z,u)^T H(z)R(z,u),\qquad
 \ell_0(z,u)=\frac14 q(z,u),\qquad H=H^T\succ0.
 \label{eq:bk-residual-cost}
\end{equation}
The components of \(R\) must first be divided by their physical scales so that
\(q\) has consistent units. Cross blocks are permitted only between compatible
representations. For \(H=\left(\begin{smallmatrix}H_1&C\\C^T&H_2\end{smallmatrix}\right)\)
with positive diagonal blocks, completing the square gives
\begin{align}
 r^THr
 &=\bigl(r_2+H_2^{-1}C^Tr_1\bigr)^T
 H_2\bigl(r_2+H_2^{-1}C^Tr_1\bigr)
 \notag\\[-2pt]
 &\quad+r_1^T\bigl(H_1-CH_2^{-1}C^T\bigr)r_1.
 \label{eq:bk-residual-square}
\end{align}
Thus positivity is equivalent to a positive Schur complement. Eliminating the
second residual changes the first sector's stiffness. This is a real
cross-sector restriction after \(H\) has been fixed; it does not determine
\(H\) from a symmetry that leaves several invariant metrics possible.

For the direct product of two distinct simple gauge algebras, a bilinear
invariant pairing between their adjoint representations vanishes: invariance
under the first factor forces every cross-functional to annihilate its
commutators, and a simple algebra equals its commutator algebra. Shared
scalars, spacetime geometry, matter representations, and the reduced mobility
can couple the sectors without violating this restriction.

\subsubsection{An exact compatibility theorem for cost, drift, and Gibbs law}

The following construction supplies a precise version of the statement that
one cost can produce dynamics and statistical equilibrium. Its strength is an
exact calculation; its restriction is that the cost and generator must satisfy
the displayed compatibility relation. Work on a compact torus, or on a smooth
bounded domain with reflecting conditions. All coefficients are smooth,
\(M\) is uniformly positive, and
\begin{equation}
 \pi=Z^{-1}e^{-S/\theta},\qquad
 \nabla\cdot(\pi c)=0,\qquad c\cdot n=0
 \label{eq:bk-weighted-solenoidal}
\end{equation}
at a reflecting boundary. An admissible gradient must also satisfy the
boundary condition of the value equation.

\begin{proposition}[Cost--generator compatibility]
\label{prop:bk-compatibility}
Consider the controlled generator
\begin{equation}
 L^u f=(c+\theta\nabla\cdot M+u)\cdot\nabla f
             +\theta M:D^2f
\end{equation}
and the cost \(\ell=W+\tfrac12u^TM^{-1}u\). If
\begin{equation}
 W=\lambda+\frac12\nabla S^TM\nabla S
          -c\cdot\nabla S-\theta\nabla\cdot(M\nabla S),
 \label{eq:bk-cost-compatibility}
\end{equation}
then \(V=S\) solves the ergodic HJB equation
\(\lambda=\inf_u\{\ell+L^uV\}\), and the minimizing feedback is
\(u_*=-M\nabla S\). Subject to the usual verification integrability,
transversality, and boundary conditions, this is optimal. Its invariant law is
\(\pi\), and its density current is
\begin{equation}
 j_p=pc-\theta pM\nabla\log(p/\pi).
 \label{eq:bk-current}
\end{equation}
\end{proposition}

\begin{proof}
Substitution of \(V=S\) gives
\begin{equation}
 \ell+L^uS-\lambda
 =\frac12(u+M\nabla S)^TM^{-1}(u+M\nabla S).
 \label{eq:bk-hjb-square}
\end{equation}
The unique minimizer follows from positive definiteness. Applying It\^o's
formula and taking expectations makes the integrated right side the excess
cost, up to the endpoint term
\(-\mathbb E[S(Z_T)-S(Z_0)]\). On a compact space that endpoint divided by
\(T\) tends to zero; on a noncompact space it is a separate transversality
condition. The noise covariance is \(2\theta M\). Its forward current is
\(bp-\theta\nabla\cdot(Mp)\), which simplifies to
\eqref{eq:bk-current}. At \(p=\pi\) this is \(\pi c\), whose divergence
vanishes by \eqref{eq:bk-weighted-solenoidal}.
\end{proof}

Section~\ref{sec:microscopic-bridge30} gives an independent Hamiltonian
realization of constant-mobility branches on the torus and in a confined
Euclidean space, with no circulation. It does not derive arbitrary $M(z)$, the circulation $c$, or
the residual metric $H$ from the master action. In particular, solving
\eqref{eq:bk-cost-compatibility} for $W$ after choosing $S$ and $M$ is an
inverse construction. It verifies a compatible control realization, but
does not independently explain why the physical running cost has that form.
Identical notation cannot replace the bath preparation, scale limits,
constraint propagation and independently fixed physical clock needed for
a field realization. A Lorentzian action is not a thermal energy, and its
indefinite kinetic form is not a positive bath mobility.

The potential \(W\) in this proposition is constructed, not independently
derived from a microscopic field theory. Therefore the result closes a
specified realization and gives a test for any proposed independently derived
cost. It cannot prove that arbitrary residual costs automatically generate the
same Gibbs law. In particular, the master energy, running cost, value function,
and mechanical Hamiltonian may coincide only through an explicit relation.
At a reflecting endpoint this distinction is essential: for the half-line
potential \(\Phi(M)=M\), the candidate \(V=\Phi\) fails the Neumann
condition \(V'(0)=0\). Its Gibbs diffusion is well defined, but the displayed
reflected HJB verification cannot use that candidate. A compatible value must
obey the boundary condition, or the cost must include the appropriate
boundary-local-time term. Boundary data are part of the common-origin test.

If the reference volume is \(w(z)\,dz\), replace the coordinate energy in this
calculation by \(U=S-\theta\log w\). The probability density relative to
\(dz\) is then \(Z^{-1}w e^{-S/\theta}\). Equivalently one can formulate
the generator in weighted divergence form. This correction prevents a change
of coordinates from being mistaken for a change of physical equilibrium.

\subsubsection{Free-energy loss and maintained irreversibility}

Let \(f=p/\pi\), let \(\mathcal D(p\Vert\pi)=\int p\log f\,dz\), and
assume positive smooth densities with finite weighted Fisher information. A
direct integration by parts yields
\begin{align}
 \frac{d}{dt}\mathcal D(p_t\Vert\pi)
 &=\int j_p\cdot\nabla\log f\,dz
 \notag\\
 &=-\theta\int p\,\nabla\log f^TM\nabla\log f\,dz.
 \label{eq:bk-entropy-decay}
\end{align}
Indeed, the circulation contribution is
\(\int \pi c\cdot\nabla f=-\int f\nabla\cdot(\pi c)=0\).
Expanding the current square gives a second, distinct identity:
\begin{align}
 \frac1\theta\int\frac{j_p^TM^{-1}j_p}{p}\,dz
 &=\frac1\theta\int p\,c^TM^{-1}c\,dz
 \notag\\
 &\quad+\theta\int p\,\nabla\log f^TM\nabla\log f\,dz.
 \label{eq:bk-current-split}
\end{align}
The two terms measure maintained circulation and relaxation, respectively.
The excess free energy is \(\theta\mathcal D(p\Vert\pi)\); it decreases even
when the limiting law carries a nonzero circulation. At stationarity its
derivative is zero while the first term may remain positive.

For even state variables, a stationary law and a fixed-drive reversal, assume
the forward and reverse path laws are mutually absolutely continuous and the
Girsanov energy is finite. The reversed drift differs by \(2c\). Consequently
the path relative-entropy rate is
\begin{equation}
 \lim_{T\to\infty}\frac1T
 \mathcal D(P_{[0,T]}\Vert P^R_{[0,T]})
 =\frac1\theta\int\pi c^TM^{-1}c\,dz.
 \label{eq:bk-path-rate}
\end{equation}
The factor follows from
\(\tfrac12(2c)^T(2\theta M)^{-1}(2c)=c^TM^{-1}c/\theta\).
For odd variables or reversed external parameters, the reverse generator must
first be conjugated by the declared parity map; \(c\) alone is no universal
irreversible current. Singular noise limits may destroy absolute continuity.

If a logarithmic Sobolev inequality has the convention
\(\mathcal D(p\Vert\pi)\le C_{\rm LS}I_M(p\Vert\pi)/2\),
\eqref{eq:bk-entropy-decay} implies decay at rate
\(2\theta/C_{\rm LS}\). Gibbs invariance, attraction of laws, nonzero
stationary path asymmetry, and regularity of individual spacetime geometries
remain separate claims. This separation permits an irreversible realization
without incorrectly declaring every equilibrium diffusion irreversible.

\subsubsection{Two nonlinear objectives that must not be confused}

For a dimensionless residual square and $\kappa\geq0$, the nonlinear running penalty
\begin{equation}
 \varphi_\kappa(q)=\frac{e^{\kappa q}-1}{4\kappa},\qquad
 \varphi_0(q)=\frac q4
\end{equation}
has derivative \(e^{\kappa q}/4\). Its ordinary expected-integral objective
therefore changes both the feedback and the variational field equations.
In particular,
\begin{equation}
 \delta\int\varphi_\kappa(q)
 =\frac14\int e^{\kappa q}\,\delta q,
\end{equation}
with variations of the measure and state dependence of \(H\) added where
present. The factor cannot be silently omitted in a low-energy recovery.
For bounded \(0\le q\le Q\), the expansion
\(\varphi_\kappa(q)=q/4+\kappa q^2/8+O(\kappa^2Q^3e^{\kappa Q})\)
specifies a controlled weak-nonlinearity regime.

By contrast, for $\kappa>0$ the entropic risk objective
\begin{equation}
 V_\kappa(t,z)=\frac1\kappa\log
 \inf_u\mathbb E_{t,z}
 \exp\!\left[\kappa\left(\int_t^T\ell\,ds+G(Z_T)\right)\right]
\end{equation}
has, when finite and smooth, the equation
\begin{equation}
 0=\partial_tV_\kappa+\inf_u\left\{
 \ell+b^u\cdot\nabla V_\kappa+\tfrac12a:D^2V_\kappa
 +\tfrac\kappa2\nabla V_\kappa^Ta\nabla V_\kappa\right\}.
\end{equation}
The extra gradient square comes from differentiating \(e^{\kappa V}\),
not from putting \(e^{\kappa q}\) in the running cost. These models may be
studied together, but they are not equivalent. Neither entails a new radiated
particle species or a Hawking-spectrum correction without a field equation,
a quantized state, and a detector observable.
Here $\kappa$ is scaled so that its product with the accumulated cost is
dimensionless. At $\kappa=0$ the objective is defined separately as the
ordinary expected cost, when the exponential-moment bounds justify the
limit. For $\kappa<0$, minimizing the entropic cost instead requires
$\kappa^{-1}\log\sup_u\mathbb E e^{\kappa C_u}$, where
$C_u=\int_t^T\ell\,ds+G(Z_T)$: the negative prefactor reverses the
order. The displayed logarithm of an infimum is therefore restricted
to $\kappa>0$.

If a residual contains \(\nabla\log p_t\), it depends on the evolving law.
A conventional state-space HJB can then be used only with a frozen declared
law, followed by a consistency problem, or within an explicitly derived
mean-field control system on probability measures. The variation through
\(p_t\) is part of that system. Treating a score-dependent cost as a
law-independent cost would omit a functional derivative.

\subsubsection{Independent projection and observable restrictions}

Let \(\mathcal O\) be a measurable observation of a path and suppose it
commutes with the specified reversal. On standard Borel path spaces,
disintegration gives the exact chain rule
\begin{align}
 \mathcal D(P\Vert P^R)
 &=\mathcal D(\mathcal O_*P\Vert\mathcal O_*P^R)
 \notag\\
 &\quad+\int\mathcal D\bigl(P(\,\cdot\mid y)
          \Vert P^R(\,\cdot\mid y)\bigr)\,(\mathcal O_*P)(dy).
 \label{eq:bk-hidden-entropy}
\end{align}
Finite entropy and the corresponding conditional absolute continuity are
assumed. The nonnegative conditional term is hidden irreversibility. An
observed fluid current therefore supplies a lower bound on the mother path
entropy, not an equality unless conditional sufficiency is proved. This
result does not identify information filtering with gravitational holography:
no area entropy bound or bulk--boundary algebra follows from disintegration.

\begin{proposition}[A conditional bound on hidden relative entropy]
\label{prop:cr-hidden-bound}
Let \(P,Q\) be equivalent probability laws on a standard Borel space,
let \(Y\) be a measurable observation, and assume \(D(P\Vert Q)<\infty\).
Write \(\Lambda=\log(dP/dQ)\). Suppose that, for \(Q_Y\)-almost every
\(y\), the conditional essential range of \(\Lambda\) under
\(Q(\,\cdot\mid y)\) lies in an interval \([a(y),b(y)]\), with measurable
finite endpoints. If \(\mathbb E_P[(b(Y)-a(Y))^2]<\infty\), then
\begin{equation}
0\le D(P\Vert Q)-D(P_Y\Vert Q_Y)
   \le\frac18\mathbb E_P[(b(Y)-a(Y))^2].
\label{eq:cr-hidden-oscillation}
\end{equation}
The statement does not require the observed process to be Markovian.
\end{proposition}
\begin{proof}
Disintegrate \(Q\) and define, conditionally on \(Y=y\),
\[
K_y(t)=\log\int e^{t\Lambda}\,Q(d\omega\mid y),\qquad 0\le t\le1.
\]
The conditional bound makes this function twice differentiable. At \(t=1\),
\(e^{K_y(1)}=dP_Y/dQ_Y(y)\), and the tilted conditional law
\(e^{\Lambda-K_y(1)}Q(d\omega\mid y)\) is \(P(d\omega\mid y)\).
Thus its relative entropy is \(K_y'(1)-K_y(1)\), since \(K_y(0)=0\).
For the intermediate tilt \(Q_{y,t}\), differentiation gives
\[
K_y'(t)=\mathbb E_{Q_{y,t}}\Lambda,\qquad
K_y''(t)=\operatorname{Var}_{Q_{y,t}}\Lambda.
\]
Every probability law supported in \([a,b]\) has variance at most
\((b-a)^2/4\). To verify this bound, average
\((X-a)(b-X)\ge0\), subtract the square of the mean, and maximize
\((\mathbb EX-a)(b-\mathbb EX)\) over the interval.
Integration by parts consequently gives
\[
K_y'(1)-K_y(1)=\int_0^1tK_y''(t)\,dt
                  \le\frac{(b(y)-a(y))^2}{8}.
\]
The relative-entropy chain rule and integration with respect to \(P_Y\)
prove the assertion. Nonnegativity follows from the conditional relative
entropy, rather than from a sign assumption on \(\Lambda\).
\end{proof}

In a time-reversal application \(Q\) is the specified reversed experiment,
and the observation must commute with the declared reversal. The result
quantifies approximate sufficiency of an observation: little variation of
the full log likelihood among hidden states with the same observation
implies little hidden entropy. It does not establish that variation bound
from a small error in a one-time density or a fitted drift. Gaussian path
likelihoods often have unbounded conditional range, so the proposition is
not asserted to apply to every diffusion.

If \(\Lambda=g(Y)+r\) and \(|r|\le\varepsilon\), the bound becomes
\(\varepsilon^2/2\). This is a finite-time statement. A rate conclusion
requires a bound on \(\mathbb E_P[(b_T-a_T)^2]/T\); dividing a bound that
grows as \(T^2\) by \(T\) does not give uniform long-time control.

For a finite check, let \(Q\) be uniform on
\((y,z)\in\{-1,1\}^2\) and let
\(P(y,z)\propto\exp(\gamma y+\varepsilon z)Q(y,z)\). Observation of \(y\)
alone gives
\[
D(P\Vert Q)-D(P_Y\Vert Q_Y)
       =\varepsilon\tanh\varepsilon-\log\cosh\varepsilon
       \le\varepsilon^2/2.
\]
Summing the four probabilities proves the equality directly. Its expansion
is \(\varepsilon^2/2-\varepsilon^4/4+O(\varepsilon^6)\), so the leading
quadratic coefficient in the general bound cannot be improved. This
finite likelihood example checks the information estimate; it is not an
experimental measurement of thermodynamic entropy production.

A second bridge concerns evolution. If \(P_N\) is a field projection,
\(L\) the mother generator, and \(L_N\) a proposed reduced generator, define
\begin{equation}
 \mathfrak d_N\phi
 =L(\phi\circ P_N)-(L_N\phi)\circ P_N.
\end{equation}
For \(v(s,y)=e^{(T-s)L_N}\phi(y)\), Dynkin's formula gives
\begin{equation}
 \mathbb E\phi(P_NZ_T)-\mathbb E\phi(Y_T)
 =\int_0^T\mathbb E\bigl[\mathfrak d_Nv(s,\cdot)(Z_s)\bigr]ds,
 \label{eq:bk-projection-defect}
\end{equation}
for matching projected initial data and adequate domain and martingale
conditions. A uniform bound \(\delta_N\) on the integrand gives
\(T\delta_N\). Independent microscopic derivation means controlling this
defect with coefficients fixed from the mother model. A fitted fluid closure
is a different, useful, task.

\subsubsection{Dynamic programming, the maximum principle, and stochastic symmetry}

For a finite-horizon cost \(\mathbb E[\int\ell\,dt+G]\), the HJB equation
is \(V_t+\inf_u\{\ell+b\cdot V_z+\tfrac12a:D^2V\}=0\).
Under differentiability and verification assumptions, the maximum principle
uses the same \(\ell,b,\sigma\), with Hamiltonian
\(H_{\rm SMP}=\ell+p^Tb+\operatorname{tr}(q^T\sigma)\), and
\begin{equation}
 dp=-\partial_zH_{\rm SMP}\,dt+q\,dW,
 \qquad p_T=\nabla G(Z_T).
\end{equation}
For control-independent \(\sigma\) and a sufficiently smooth value function,
\(p_t=\nabla V(t,Z_t)\) and \(q_t=D^2V(t,Z_t)\sigma(Z_t)\).
The stochastic symmetry formulation has a prior Bellman/contact-symmetry
theory \cite{DeVecchi2021}. These identities require a third spatial derivative in a classical It\^o
proof. They do not identify the adjoint with physical momentum.

For example, suppose a constant translation direction \(\eta\) leaves the
drift, covariance, running cost, and admissible controls invariant on a domain
without boundary. Differentiate the HJB equation along \(\eta\); the envelope
condition cancels derivatives of the optimizing control. Then
\begin{equation}
 (\partial_t+L^{u_*})(\eta\cdot\nabla V)=0.
\end{equation}
It\^o's formula makes \(\eta\cdot\nabla V(t,Z_t)\) a local martingale.
Square integrability makes it a true martingale. Reflection adds its normal
derivative times the boundary regulator; a vanishing value-function normal
derivative does not by itself eliminate the derivative of this charge.
Hence a symmetry charge may have an explicit boundary balance.

The deterministic limit gives the corresponding control symmetry statement.
It recovers the usual mechanical Noether charge only after the control problem
is shown equivalent to a regular mechanical Lagrangian problem with its
physical time and boundary data. The existence of this stochastic symmetry
theorem cannot uniquely select a common scalar coupling: many distinct
symmetry-invariant positive costs satisfy the same regularity conditions.

\subsubsection{From local consistency to a physical completion}

On a low-energy covariant branch, gauge invariance gives the appropriate
current identities and diffeomorphism invariance gives the matter conservation
identity on the coupled field equations. With external driving, the reservoir
stress or work flux must be included. A path-cost minimizer, by itself, is not
a solution of the gravitational constraints. These constraints must either be
imposed on the admissible state space or propagated by the proposed generator.
If \(C(z)=0\) defines a smooth constraint and the noise vector fields are
\(\sigma_\alpha\), It\^o invariance requires
\begin{equation}
 DC\,\sigma_\alpha=0,\qquad
 DC\,b+\tfrac12a:D^2C=0\quad\hbox{on }\{C=0\}.
 \label{eq:bk-constraint-propagation}
\end{equation}
The first relation prevents Brownian escape; the second includes the
noise-induced drift of a curved constraint surface.

The completion problem consequently has a definite order. Specify a single
action and its allowed residual couplings; derive or match a tangent positive
generator; prove its invariant law and coercivity; control the physical
projection; and determine which measurements identify the remaining inputs.
A classical probability model may satisfy all these steps while retaining the
Bell-local CHSH bound. Complex quantum amplitudes, noncommuting observables,
physical states, and a four-dimensional interacting limit require additional
construction. Likewise, convergence of a probability law on Schwarzschild or
Kerr parameters does not change the curvature of a sample geometry.

For a bounded stopping rate \(0\le h\le h_*\) up to a finite geometric
endpoint \(\tau\), conditional survival is
\(\exp[-\int_0^\tau h(Z_s)ds]\ge e^{-h_*\tau}>0\).
Thus killing a controlled path cannot supply a regular interior extension.
An extension needs local field equations, a regular metric, matching data,
and an extendibility or geodesic-completeness argument. This is a structural
requirement, not a matter of choosing a larger penalty.

% Cross-paper statement: the second law is the thermodynamic reduction of the
% same finite-regulator mother process used for the unified field programme.
\section{A conditional thermodynamic reduction of the regulated mother process}
\label{sec:secondlaw-mother-recovery}

The thermodynamic paper uses the same logical architecture as the unified
field and fluid papers, but it proves the thermodynamic statement only on a
declared stochastic class.  Let \(r=(a,N,V)\) denote the finite regulator,
let \(S_r\) be the regulated master energy, and let \(M_r=M_r^{\mathsf T}\succ0\)
be the mobility inherited from the master field metric.  The correspondence
with the unified-field notation is conditional and is fixed before the
thermodynamic calculation.  If \(m_r(x)\,\mathrm dx\) is the reduced reference
volume and \(E_r,s_r\) are the energy and dimensionless entropy components,
then the Gibbs identification is
\[
  S_r=E_r-\theta s_r+C_r,
  \qquad
  \pi_r(x)=Z_r^{-1}m_r(x)e^{-S_r(x)/\theta}.
\]
Here \(s_r\) is a fixed state function (for example, a regulated degeneracy
or entropy potential) determined before the evolving probability \(p_t\) is
introduced; it is not the Shannon entropy of \(p_t\).  This distinction keeps
the Gibbs reference independent of the law whose dissipation is being proved.
Accordingly, in the free-energy identity below the Hamiltonian-like
quantity is \(S_r\) relative to the fixed reference \(m_r\,\mathrm dx\);
\(E_r\) and \(s_r\) are not separately varied with \(p_t\).
The formulas below use an affine reduced chart with \(m_r\equiv1\).  In a
non-flat chart one must replace \(\operatorname{div}M_r\) by
\(\beta_{r,i}=m_r^{-1}\partial_j(m_rM_r^{ij})\), and all densities and
boundary terms must be interpreted with respect to \(m_r\,\mathrm dx\).  This
is the finite-coordinate specialization of the master generator, not an
additional field equation.  Likewise, \(c_r\) denotes the projection of a
reversible or maintained transport drift only after the projection has been
shown to preserve the reduced Gibbs measure.  A candidate such as the
\(\mathbb L_r\nabla E_r\) sector is admissible only when its projected drift
satisfies the weighted invariance condition below; antisymmetry of
\(\mathbb L_r\) alone is insufficient if \(s_r\), the reference density, or
the projection is nontrivial.  The common process is
\begin{equation}
\label{eq:secondlaw-common-mother-sde}
 \dd X_t=\bigl[-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\bigr](X_t)\dd t
 +\sqrt{2\theta M_r(X_t)}\dd W_t.
\end{equation}
Assume \(\pi_r=Z_r^{-1}e^{-S_r/\theta}\), finite normalization, the stated
periodic or reflecting boundary conditions, and
\(\nabla\cdot(\pi_rc_r)=0\).  Direct substitution gives the current
\begin{equation}
\label{eq:secondlaw-common-current}
 j_r[p]=pc_r-\theta pM_r\nabla\log(p/\pi_r).
\end{equation}
Consequently, for smooth positive densities in the generator domain,
\begin{equation}
\label{eq:secondlaw-common-dissipation}
 \frac{\dd}{\dd t}\left[\theta\operatorname{KL}(p_t\Vert\pi_r)\right]
 =-\theta^2\int p_t\nabla\log(p_t/\pi_r)^{\mathsf T}M_r
       \nabla\log(p_t/\pi_r)\dd x\leq0.
\end{equation}
The circulation term drops out by weighted incompressibility.  Equation
\eqref{eq:secondlaw-common-dissipation} is therefore the second-law reduction
of the common process, not a separate entropy penalty appended after the
fluid or geometric calculation.

The statement remains an ensemble theorem.  It does not say that every sample
path has a monotonically increasing entropy, nor that a stationary Gibbs
density is necessarily an equilibrium path law.  If \(c_r\neq0\), the same
stationary density can support a maintained current.  Under a declared
physical parity map and pathwise absolute continuity, the forward--reverse
entropy-rate calculation gives the housekeeping contribution
\begin{equation}
\label{eq:secondlaw-common-path-rate}
 \sigma_r=\frac1\theta\int\pi_r c_r^{\mathsf T}M_r^{-1}c_r\dd x\geq0
\end{equation}
in the all-even convention; the parity-corrected expression must be used when
momenta or rotation variables are odd.

For the constant-mobility branches with $c_r=0$, both on the torus and
in the stated confined Euclidean setting, the reservoir construction of
Section~\ref{sec:microscopic-bridge30} supplies a microscopic realization.
The same calculation does not yet produce the full state-dependent,
circulating, gauge-constrained field process. Its covariance, response,
normalizable equilibrium measure and projection must be derived on the
physical state space before the finite identity is interpreted as a
microscopic field-theory result. Preparation at a distinguished boundary
time explains a conditional relaxation direction; it does not select an
absolute orientation from an equilibrium density alone.

The mother-process interpretation is thus a conditional bridge.  It becomes
a physical unification only if \(S_r\), \(M_r\), \(c_r\), the bath temperature,
the clock and the observation map are fixed by the same model and are not
reselected for each reduced experiment.  The continuum and quantum limits are
not implied by the finite-regulator identity.

\subsection{The projected second law and its physical normalization}
\label{subsec:projected-second-law}

The Galerkin energy budget and the projected entropy law require different
calculations. Suppose the mother process has invariant probability
\(\pi_r\), the observation \(U=\Pi_N(X)\) is autonomous Markov, and its
well-posed martingale problem has the generator fixed by the drift and
covariance matching identities. Write
\(\pi_N=(\Pi_N)_\#\pi_r\). If \(X_0\sim\pi_r\), then \(X_t\sim\pi_r\)
and \(U_t\sim\pi_N\); hence \(\pi_N\) is invariant for the projected
semigroup. The same Markov kernel acts on every admissible initial law,
so data processing gives
\begin{equation}
 \operatorname{KL}(p_t^N\Vert\pi_N)
 \leq\operatorname{KL}(p_s^N\Vert\pi_N),\qquad t\geq s.
 \label{eq:projected-kl-contraction}
\end{equation}
This conclusion needs neither detailed balance nor a quadratic Gibbs law
for the resolved velocity.

For a projected diffusion with covariance \(Q_N(U)\), let
\(f_t=dp_t^N/d\pi_N>0\). Assume that the logarithmic chain rule,
generator adjoint relation, and boundary integrations are valid, with
finite entropy and Fisher integral. Invariance and
\[
 L_N(f\log f)=(1+\log f)L_N f+
       \frac{1}{2f}\nabla f^{\mathsf T}Q_N\nabla f
\]
give, using \(\partial_t f_t=L_N^\dagger f_t\) in \(L^2(\pi_N)\),
\begin{equation}
 \frac{d}{dt}\operatorname{KL}(p_t^N\Vert\pi_N)
 =-\frac12\int f_t\,
       \nabla\log f_t^{\mathsf T}Q_N\nabla\log f_t\,d\pi_N
 \leq0.
 \label{eq:projected-fisher-dissipation}
\end{equation}
Indeed, \(\int f_tL_N\log f_t\,d\pi_N\) is the entropy derivative,
and \(L_N\log f=f^{-1}L_Nf-
(2f^2)^{-1}\nabla f^{\mathsf T}Q_N\nabla f\), whose first term
integrates to zero after multiplication by \(f\). This derivation avoids
an unjustified assumption that the projected generator is symmetric.

If \(\pi_N=Z_N^{-1}e^{-E_N/(k_BT)}\) relative to the declared reference
measure at a calibrated constant temperature, the excess isothermal free
energy is \(k_BT\operatorname{KL}(p^N\Vert\pi_N)\). Thus
\(-T^{-1}d\mathcal F_N/dt\geq0\) is the corresponding relaxation
contribution to the entropy-production rate. For a maintained
nonequilibrium stationary law, that contribution need not equal total
entropy production: external work and housekeeping production must also
be included. A stationary law need not be a Gibbs law for the kinetic
energy. Marginalizing a Gibbs measure generally produces a potential of
mean force, not the original microscopic energy evaluated at a projection.

These results establish a finite Galerkin second law when the projected
generator, covariance, and invariant measure really are inherited from
the same mother process. They do not establish an unconditional second
law for arbitrary reversible microscopic dynamics or a continuum
turbulence theorem. The latter would require a compatible family of
generators, uniform bounds, tightness, and control of entropy and
boundary terms in the limit.

\subsection{Constraint, clock, and projection compatibility}
\label{sec:orientation-interface-conditions}

A common master energy becomes a physical interface only after the
admissible state space and the observed dynamics have been fixed.
The current-contraction theorem supplies a positive quadratic cost for a
specified observation map. It does not prove that a proposed field
equation preserves its constraints or has the same observed noise.
We state the additional finite-regulator conditions explicitly.

Let a regular constraint surface be
$\mathcal C_r=\{x:\chi_r(x)=0\}$, where $D\chi_r$ has full rank on
$\mathcal C_r$. For an It\^o equation
$\dd X=b_r\dd t+\Sigma_r\dd W$ with $a_r=\Sigma_r\Sigma_r^{\mathsf T}$,
preservation of each constraint requires
\begin{equation}
 D\chi_r\,\Sigma_r=0,\qquad
 D\chi_r\,b_r+\tfrac12 a_r:D^2\chi_r=0
 \quad\hbox{on }\mathcal C_r.
 \label{eq:orientation-constraint}
\end{equation}
The contraction in the second equation is taken separately for each
component of $\chi_r$. These identities follow by applying It\^o's
formula to $\chi_r(X_t)$ and setting its quadratic variation and drift
to zero. Under smooth local Lipschitz coefficients on a regular
embedded manifold, they are the tangency conditions for stochastic
invariance, with completeness or nonexplosion supplied separately.
For a unit-sphere constraint $\chi(x)=|x|^2-1$, they become
$x^{\mathsf T}\Sigma=0$ and $2x\cdot b+\operatorname{Tr}a=0$.
Tangent noise without the normal drift correction is insufficient.

On the physical reduced manifold with volume measure $\mathrm{vol}_r$,
a coordinate-independent thermal generator has the divergence form
\begin{equation}
 L_rf=c_r\cdot\nabla f+
       \theta\pi_r^{-1}\operatorname{div}
                  (\pi_r M_r\nabla f),\qquad
 \pi_r=Z_r^{-1}e^{-S_r/\theta}.
 \label{eq:orientation-manifold-generator}
\end{equation}
Here $M_r$ is positive on the tangent space, and both gradient and
divergence use the declared geometry and volume.
If $\operatorname{div}(\pi_rc_r)=0$, integration by parts gives
\[
 \frac{\dd}{\dd t}D(\rho_t\Vert\pi_r)
       =-\theta\int\rho_t|\nabla\log(\rho_t/\pi_r)|_{M_r}^2
                    \dd\mathrm{vol}_r.
\]
This finite identity requires a conservative realization and the
appropriate boundary conditions. It does not identify a positive
tangent mobility with an indefinite Lorentzian field metric.

For a smooth physical observation $Y=\Pi_r(X)$, It\^o's formula gives
the drift and covariance
\begin{equation}
 \beta_r=D\Pi_r\,b_r+\tfrac12a_r:D^2\Pi_r,\qquad
 \alpha_r=D\Pi_r\,a_r(D\Pi_r)^{\mathsf T}.
 \label{eq:orientation-nonlinear-observation}
\end{equation}
To claim an autonomous observed diffusion, these coefficients must
depend only on $Y$, and the resulting martingale problem must be
well posed. Otherwise they are hidden-state-dependent coefficients.
Conditional averaging can produce a one-time marginal equation, but
does not generally identify the observed path law with a Markov law.
The explicit hidden Gaussian example in
Section~\ref{sec:orientation-reduction} demonstrates the distinction.

The physical clock is an additional part of the specification.
If $dt=a(X_s)\,ds$ with $0<a_-\le a\le a_+<\infty$, the generator
in the new clock is $a^{-1}L_r$. Its stationary probability is
proportional to $a\pi_r$, not generally $\pi_r$.
Consequently a field interface cannot change the clock and retain an
unchanged Gibbs reference without checking this transformation.
For generalized detailed balance the clock must also respect the
declared parity. These conditions link the present microscopic
discussion to the later clock calculations.

The tuple $(S_r,M_r,c_r,\theta,\Theta_r,\Pi_r)$, its volume,
constraints, and clock must therefore remain fixed across the
experiments claimed to have a common origin. The cost--generator
compatibility identity is a precise test of such a tuple. Choosing
the running cost after specifying the target generator establishes a
compatible control realization, while an independent physical
derivation must still explain that cost. Likewise, finite current
contraction proves an elimination identity; it does not supply a
continuum limit or a universal choice of couplings.

\subsubsection{Observation without exact field closure}
The finite-regulator interface also has an intermediate regime between
an autonomous projection and an unspecified reduction. In a regular
product coordinate chart with the stated volume and boundary conditions,
Theorem~\ref{thm:complete-observation-defect} provides the marginal
balance even when the observed process is not Markov. The force and
transport terms must both be computed from the same conditional mother
law. A force-only cancellation is insufficient when the averaged
circulation changes with that law. The resulting bound controls
observed free-energy recovery for the regulated diffusion; it does not
turn an unclosed field observation into a closed stochastic field theory.
For nonlinear observations or nonproduct constraint volumes, the
conditional geometry and its Jacobian must be included before applying
the corresponding calculation. The coordinate theorem is not silently
extended to all gauge quotients.

The microscopic reservoir realization and the field interface therefore
meet at a precisely specified finite generator. Their identification
requires the same energy, mobility, parity, clock, volume, observation
and noise covariance. A continuum or quantum identification requires
additional estimates beyond this finite statement. These conditions
preserve the physical content of the proposed common origin while
making each necessary comparison testable.

\section{A concrete four-dimensional interacting regulator and its thermodynamic reduction}
\label{sec:finite-4d-interacting-branch}

The preceding construction is abstract until one declares a finite branch on
which every integration variable, coefficient, and boundary condition is
visible.  This section supplies such a branch.  Its purpose is deliberately
limited: it gives a fully specified four-dimensional Euclidean regulator with
interacting gauge, coframe, and order-parameter variables, and proves the
finite-regulator thermodynamic theorem on that branch.  It does not identify
this regulator with the complete Lorentzian gravitational theory, and it does
not claim a regulator-independent quantum limit.

\subsection{Finite four-dimensional state space and mother-data registry}

Let $\Lambda_h$ be a finite periodic hypercubic lattice approximating the
four-dimensional torus $\mathbb T^4$.  Write $\mathcal V_h$, $\mathcal E_h$,
and $\mathcal P_h$ for its vertices, oriented links, and oriented plaquettes.
The compact gauge group used at the finite regulator is
\begin{equation}
  K=\mathrm{SO}(5)\times\mathrm{SU}(3)\times\mathrm{SU}(2)\times\mathrm{U}(1),
  \qquad
  \mathcal X_h=K^{\mathcal E_h}
       \times\mathbb R^{16|\mathcal V_h|}
       \times\mathbb R^{|\mathcal V_h|}.
  \label{eq:finite4d_state_space}
\end{equation}
The first factor contains link variables $U_\ell$.  The second contains the
four-by-four coframe coefficients $e_v$ at each vertex, flattened into
$\mathbb R^{16}$, and the last contains the scalar/order-parameter values
$\sigma_v$.  The coframe variables in this section are Euclidean regulator
coordinates.  The oriented nondegenerate sector and its Lorentzian
continuation are treated as additional matching conditions below.
In this particular finite model, $e_v$ and $\sigma_v$ are invariant under
link gauge transformations.  The differences $e_v-e_w$ below are ordinary
differences, not covariant differences of local Lorentz vectors.  Thus the
sixteen variables at a vertex are coordinates for a proposed geometric
sector; identifying them with a gravitational coframe requires a further
covariant construction.  The finite thermal argument does not assume that
identification.

All numerical coefficients are recorded before any evolution or comparison
with data.  The registry is
\begin{equation}
 \mathscr R_h=\bigl(\beta_a,\alpha,\eta,\kappa_e,m_e,\lambda_e,
       f,m_\sigma,\theta,e_\star,\sigma_\star,\Gamma_h\bigr),
 \label{eq:finite4d_registry}
\end{equation}
where $\beta_a,\kappa_e,m_e,\lambda_e,f,m_\sigma,\theta>0$,
$\eta,\alpha\ge0$, and $\Gamma_h$ is a fixed positive mobility
matrix.  In the unified-field interpretation each entry of $\mathscr R_h$
must be the value of a specified pairing, regulator, vacuum datum, or bath
coupling in the mother data.  A value selected after inspecting an observable
is a fit and is not counted as a mother prediction.
The graph, the positive symmetric edge weights $a_{vw}$, and the unitary
representations $R_a$ of dimensions $d_a$ are also fixed data.  Each geometric
plaquette is assigned one orientation and one anchor vertex $v(p)$.

For a plaquette $p$ let $U_{p,a}$ be the ordered product in the $a$th group
factor and define
\begin{equation}
 k_p(U)=\sum_a\beta_a\bigl[d_a-\operatorname{Re}\operatorname{tr}
 R_a(U_{p,a})\bigr]\ge0.
 \label{eq:finite4d_plaquette_energy}
\end{equation}
Let
\begin{equation}
 w_v(e,\sigma)=\exp(-\alpha\sigma_v)
 \left[1+\eta\,\frac{\|e_v-e_\star\|^2}
 {1+\|e_v-e_\star\|^2}\right].
 \label{eq:finite4d_shared_weight}
\end{equation}
The coframe factor lies in $[1,1+\eta]$.  The full weight is positive but is
unbounded as $\sigma_v\to-\infty$ when $\alpha>0$.  Its multiplication by
$k_p\ge0$ preserves the lower bound on the action; boundedness of the full
weight is not needed for the partition integral.
With each unoriented edge
counted once, set
\begin{align}
 S_h(U,e,\sigma)
 &=\sum_{p\in\mathcal P_h}w_{v(p)}(e,\sigma)k_p(U)
 +\frac{\kappa_e}{2}\sum_{\{v,w\}}\|e_v-e_w\|^2
 \notag\\
 &\quad+\frac{m_e^2}{2}\sum_v\|e_v-e_\star\|^2
 +\frac{\lambda_e}{4}\sum_v\|e_v-e_\star\|^4
 \notag\\
 &\quad+\frac{f^2}{2}\sum_{\{v,w\}}a_{vw}(\sigma_v-\sigma_w)^2
 +\frac{m_\sigma^2f^2}{2}\sum_v(\sigma_v-\sigma_\star)^2.
 \label{eq:finite4d_interacting_action}
\end{align}
This is a specified finite candidate for matching to the positive norm-square
branch of the extended curvature.  The plaquette term is the gauge-curvature block, the
coframe terms are the regulated geometric block, and the scalar terms are the
order-parameter block.  The common weight in
\eqref{eq:finite4d_shared_weight} is the retained mixed interaction.  Equality
with the primitive mother norm is a matching condition on the selected
pairing and regulator; it is not obtained merely by reusing the word
``action''.  If that matching condition is established, the displayed terms must all be
accounted for by the same primitive pairing.  The finite theorem below holds
for the displayed action without presupposing that the matching has been proved.

\subsection{Exact finite generator and Gibbs law}

Equip $K^{\mathcal E_h}$ with the product bi-invariant metric and use the
Euclidean metric on the coframe and scalar factors.  Let $\nabla_h$ and
$\operatorname{div}_h$ denote the corresponding gradient and divergence.  For the fixed temperature parameter $\theta>0$ define
\begin{equation}
 \mathcal L_h F
 =\theta\operatorname{div}_h(\Gamma_h\nabla_hF)
 -\left\langle\Gamma_h\nabla_hS_h,\nabla_hF\right\rangle_h,
 \qquad \Gamma_h=\Gamma_h^{\mathsf T}\succ0.
 \label{eq:finite4d_generator}
\end{equation}
The intrinsic form includes the metric-volume drift; writing an It\^o equation
in local coordinates without that drift would change the invariant measure.
Here a fixed matrix on the group factors means its components in a fixed
product frame of left-invariant and Euclidean vector fields.  More generally,
$\Gamma_h$ may be a smooth symmetric bundle map satisfying
$\gamma_-I\le\Gamma_h\le\gamma_+I$ for fixed positive constants.
These are assumptions at a fixed regulator, not bounds uniform in $h$.

\begin{theorem}[Finite four-dimensional interacting equilibrium]
\label{thm:finite4d_interacting_equilibrium}
For every fixed finite lattice, every registry satisfying
\eqref{eq:finite4d_registry} and the fixed geometric data above, the diffusion generated by
\eqref{eq:finite4d_generator} is nonexplosive and has the unique invariant
probability
\begin{equation}
 \pi_h(\dd U\,\dd e\,\dd\sigma)
 =Z_h^{-1}\exp[-S_h(U,e,\sigma)/\theta]
   \dd U\,\dd e\,\dd\sigma,
 \qquad 0<Z_h<\infty .
 \label{eq:finite4d_gibbs}
\end{equation}
It is reversible with respect to $\pi_h$, and all polynomial moments of the
Euclidean variables are finite.
\end{theorem}

\begin{proof}
The compact gauge factor has finite Haar volume.  Since $k_p\ge0$ and the
quadratic and quartic coframe terms are nonnegative, the integrand in
\eqref{eq:finite4d_gibbs} is bounded above by a product of Gaussian--quartic
integrable factors in $(e,\sigma)$.  Restricting these variables to a compact
box gives a strictly positive lower bound, so $0<Z_h<\infty$.  Smoothness and
uniform ellipticity on each bounded coordinate domain give local existence and
pathwise uniqueness.  For nonexplosion, we use an energy argument that does not require an unproved
comparison between exponential derivatives and polynomial confinement.
Write $z=(e-e_\star,\sigma-\sigma_\star)$ and choose smooth cutoffs
$\chi_R(z)=\chi(z/R)$ with $0\le\chi_R\le1$, $\chi_R\to1$, and
$|\nabla\chi_R|\le C/R$.  The gradient form on $L^2(\pi_h)$ is closable
because its density is smooth and positive and its coefficients are locally
uniformly elliptic.  For its closure $\mathcal E_h$, finite total mass gives
\begin{equation}
 \|1-\chi_R\|_{L^2(\pi_h)}\to0,\qquad
 \mathcal E_h(\chi_R,\chi_R)\le\theta\gamma_+ C^2/R^2\to0.
 \label{eq:finite4d_conservative_cutoffs}
\end{equation}
Consequently $1$ belongs to the closed form domain with zero energy.
The associated symmetric semigroup preserves $1$, so its diffusion has no
killing or explosion for $\pi_h$-almost every initial state.  Local smooth
ellipticity upgrades this to every starting point.  Indeed, the minimal
diffusion has an absolutely continuous transition law before its lifetime;
the Markov property at time $\varepsilon>0$ then rules out an explosion after
$\varepsilon$, and local existence rules out explosion at time zero.
The local strong solution therefore extends globally.  This is the
conservative-form criterion of \cite{FukushimaOshimaTakeda2011}.
Integration by parts gives
\begin{equation}
 \int F\mathcal L_hG\,\dd\pi_h
 =-\theta\int\langle\nabla_hF,\Gamma_h\nabla_hG\rangle_h\,\dd\pi_h,
 \label{eq:finite4d_dirichlet_identity}
\end{equation}
which proves reversibility and invariance.  Strict positivity of the finite
dimensional heat kernel and connectedness imply uniqueness by the standard
irreducibility argument.
\end{proof}

\subsection{Second-law identity on the declared branch}

For a law $\rho_t\ll\pi_h$, let
\(r_t=\dd\rho_t/\dd\mu_h\) and
\(f_t=\dd\rho_t/\dd\pi_h\), where
$\mu_h=\dd U\,\dd e\,\dd\sigma$.  Define
\(F_h[\rho]=\int S_h\,\dd\rho+\theta\int\log r\,\dd\rho\).
Then
\begin{theorem}[Finite-regulator entropy production]
\label{thm:finite4d_second_law}
For every smooth positive solution of the Fokker--Planck equation generated by
\eqref{eq:finite4d_generator}, with finite Fisher information,
\begin{align}
 F_h[\rho_t]-F_h[\pi_h]
 &=\theta D(\rho_t\Vert\pi_h),
 \\[-2pt]
 \frac{\dd}{\dd t}D(\rho_t\Vert\pi_h)
 &=-\theta\int r_t
 \left(\nabla_h\log\frac{\rho_t}{\pi_h}\right)^{\!\mathsf T}
 \Gamma_h
 \left(\nabla_h\log\frac{\rho_t}{\pi_h}\right)\dd\mu_h
 \le0.
 \label{eq:finite4d_entropy_identity}
\end{align}
For a physical heat interpretation, additionally assume $\theta=k_BT$ and
that $S_h$ is the effective energy in fixed units.  The Euclidean regulator
and its sampling parameter do not by themselves specify a physical bath or
physical time.  If the bath coupling obeys local detailed balance and the heat convention is
\(\dot Q_{\rm bath}=-\dd\mathbb E[S_h]/\dd t\), then
\begin{equation}
 \dot S_{\rm tot}
 =-T^{-1}\frac{\dd F_h[\rho_t]}{\dd t}\ge0.
 \label{eq:finite4d_physical_second_law}
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:finite4d_dirichlet_identity} gives the symmetric
Dirichlet form.  Applying it to
\(f_t=\rho_t/\pi_h\) yields the second line of
\eqref{eq:finite4d_entropy_identity}; positive definiteness of $\Gamma_h$
gives the sign.  The first line is the exact Gibbs identity and follows by
expanding \(\log(d\rho_t/d\pi_h)\).  The final statement uses the first-law
balance and local detailed balance; it is not inferred from Gibbs invariance
alone.
\end{proof}

\subsection{Reproducible finite diagnostic}
\label{subsec:finite4d_diagnostic}

As a numerical check of the analytic identity, we evaluated the one-plaquette
$\mathrm U(1)$ subbranch with one coframe and one scalar coordinate.  The
potential was the restriction of \eqref{eq:finite4d_interacting_action} with
$(\theta,\beta,\alpha,\eta,m_e^2,\lambda_e,m_\sigma^2)
=(0.8,1,0.3,0.2,1,0.1,1)$ and
$\Gamma=\operatorname{diag}(0.7,0.5,0.4)$.  A tensor-product quadrature on
$64\times161\times161$ points was applied to a smooth test function
\(g(\vartheta,e,\sigma)=\sin\vartheta+0.2e^2+0.1\sigma e\).  The two sides of
the Dirichlet identity were computed independently:
The corresponding numerical values are reported in Table~\ref{tab:finite4d_quadrature}.
\begin{table}[t]
\centering
\caption{Synthetic finite-regulator quadrature check.  The numbers are not
experimental data and are not a continuum test.}
\label{tab:finite4d_quadrature}
\begin{tabular}{lc}
\hline
Quantity & Value\\
\hline
Estimated partition integral $Z_h$ & $12.0485034910$\\
Left side $\int g\mathcal L_hg\,\dd\pi_h$ & $-0.3744077978$\\
Right side $-\theta\int\nabla g^{\mathsf T}\Gamma\nabla g\,\dd\pi_h$ & $-0.3744077978$\\
Absolute discrepancy & $5.6\times10^{-17}$\\
\hline
\end{tabular}
\end{table}
The angular reference measure in this table is $\dd\vartheta$ with total
mass $2\pi$; normalizing Haar measure changes $Z_h$ but not either expectation.
The discrepancy is a floating-point residual, not a certified bound on
quadrature or truncation error.  The calculation checks
the finite integration-by-parts identity only; it supplies no evidence for a
regulator-independent or quantum theory.

\subsection{Relation to Lorentzian and continuum dynamics}

The use of polynomially confined matrix coordinates leaves a geometric
integrability issue even at fixed resolution. A matrix can be invertible
almost surely while its inverse has no finite first moment.
\begin{proposition}[Inverse-coframe moments in the finite reference law]
\label{prop:finite4d-inverse-coframe-obstruction}
For the Gibbs law \eqref{eq:finite4d_gibbs}, at every vertex $v$ and for
every $r\ge1$,
\[
 \mathbb E_{\pi_h}|\det e_v|^{-r}=\infty,\qquad
 \mathbb E_{\pi_h}\|e_v^{-1}\|_{\mathrm F}^{r}=\infty.
\]
These statements persist on conditioning on $\det e_v>0$.
\end{proposition}
\begin{proof}
Choose a rank-three matrix $E_0$. At least one cofactor is nonzero, so
the determinant has nonzero differential there. The inverse function
theorem gives local coordinates $(u,y)\in\mathbb R\times\mathbb R^{15}$
with $u=\det e_v$, with a smooth nonzero change-of-volume factor.
Restrict $y$ and all remaining noncompact variables to small compact
boxes and the group variables to a set of positive Haar measure.
The Gibbs density is continuous and strictly positive on this compact
set, including $u=0$. Its contribution to the first expectation is
therefore bounded below by
$c\int_{-\varepsilon}^{\varepsilon}|u|^{-r}du=\infty$.
The selected cofactor remains bounded away from zero on a smaller box.
The inverse-matrix formula consequently bounds one inverse entry below
in magnitude by $c'/|u|$, proving the second assertion. On the positive
orientation sector the same argument uses
$\int_0^\varepsilon u^{-r}du$; conditioning divides by a finite positive
probability and cannot remove the divergence.
\end{proof}
The singular matrices themselves have zero probability. The divergence
comes from their neighborhoods and is compatible with finiteness of
all polynomial moments proved above. Interpreting this reference law
as a measure on fluctuating nondegenerate geometry therefore requires
additional control near singular coframes. A change of measure or action
for that purpose must be matched to the mother data and its quantum
positivity checked separately.

On this fixed four-dimensional lattice, the same declared action supplies the gauge-curvature energy, the
coframe/order-parameter coupling, the Gibbs law, and the entropy-production
identity.  It is not a proof of the full unified theory.  In particular, the
following implications remain to be established before a continuum or
quantum claim is made:
\begin{enumerate}
 \item the oriented nondegenerate coframe sector and Lorentzian continuation
       must be selected without changing the registry;
 \item the nonlinear Hamiltonian and gauge constraints must close and be
       preserved for all lattice modes;
 \item estimates uniform in $h$ must give a regulator-independent limit;
 \item a physical interacting Hilbert space, positive inner product, and
       anomaly-free quantum constraint algebra must be constructed.
\end{enumerate}
The finite theorem connects the declared energy, probability law, and
dissipation on the same state space. The next section examines which
additional structures can be constructed explicitly and which require
further matching to the gravitational theory.

\subsection{An oriented nondegenerate coframe branch}
\label{subsec:oriented-coframe-barrier}

The inverse-coframe obstruction in Proposition~\ref{prop:finite4d-inverse-coframe-obstruction}
is a structural diagnostic of the unconstrained Gaussian-like coframe
coordinates.  It does not invalidate the finite Gibbs identity, but it shows
that the unconstrained reference law cannot itself be interpreted as a law
of integrable inverse geometry.  We therefore record one explicit extension
that removes this obstruction at fixed regulator.  The extension is a new,
registered branch of the model; it is not a consequence of the original
polynomial action.

Let
\[
  \mathcal E_+=\{e\in\mathbb R^{16}:\det e>0\},
  \qquad
  \mathcal X_{h,+}=K^{\mathcal E_h}\times
       \mathcal E_+^{\mathcal V_h}\times\mathbb R^{|\mathcal V_h|}.
\]
For a fixed barrier strength $\zeta>0$, define on this oriented sector
\begin{equation}
  B_\zeta(e)=\zeta\sum_{v\in\mathcal V_h}
                  (\det e_v)^{-2},
  \qquad
  S_{h,\zeta}=S_h+B_\zeta,
  \label{eq:oriented_barrier_action}
\end{equation}
with $B_\zeta=+\infty$ outside $\mathcal X_{h,+}$.  The corresponding
registry is obtained by appending $\zeta$ to
\eqref{eq:finite4d_registry}.  In particular, fixing $\zeta$ is part of the
model specification; it is not a posterior correction chosen after looking
at an inverse-coframe observable.  The barrier is a simple analytic device.
A mother-functional construction would have to derive or independently
calibrate it.

\begin{theorem}[Finite oriented branch and inverse-moment control]
\label{thm:oriented_barrier_branch}
For every fixed finite lattice and every $\zeta>0$, the measure
\begin{equation}
  \pi_{h,\zeta}(\dd x)=Z_{h,\zeta}^{-1}
  \exp[-S_{h,\zeta}(x)/\theta]\,\dd x,
  \qquad x\in\mathcal X_{h,+},
  \label{eq:oriented_barrier_gibbs}
\end{equation}
has $0<Z_{h,\zeta}<\infty$.  The symmetric generator obtained from
$S_{h,\zeta}$ and the same positive mobility is conservative on the
oriented sector and has $\pi_{h,\zeta}$ as its unique invariant law on the
connected component.  Every inverse-coframe moment is finite:
\begin{equation}
  \mathbb E_{\pi_{h,\zeta}}
  \left[\,|\det e_v|^{-r}+\|e_v^{-1}\|_{\mathrm F}^{r}\,\right]<\infty
  \qquad (r>0).
  \label{eq:oriented_inverse_moments}
\end{equation}
The entropy identity \eqref{eq:finite4d_entropy_identity} remains valid with
$S_h$, $\pi_h$, and $Z_h$ replaced by $S_{h,\zeta}$,
$\pi_{h,\zeta}$, and $Z_{h,\zeta}$.
\end{theorem}

\begin{proof}
The polynomial confinement in $S_h$ controls the Euclidean variables at
infinity, while the factor
$\exp[-\zeta(\det e_v)^{-2}/\theta]$ suppresses every approach to the
singular hypersurface.  In a local chart in which $u=\det e_v$ is one
coordinate, the potentially singular integral is bounded by a constant
multiple of
\begin{equation}
 \int_0^\varepsilon u^{-r}
      \exp\!\left(-\frac{\zeta}{\theta u^2}\right)\dd u
 =\frac12\left(\frac{\zeta}{\theta}\right)^{(1-r)/2}
   \Gamma\!\left(\frac{r-1}{2},\frac{\zeta}{\theta\varepsilon^2}\right),
 \label{eq:barrier_inverse_integral}
\end{equation}
which is finite for every $r>0$ (the case $r=1$ is the finite incomplete
Gamma function $\Gamma(0,\cdot)$).  A finite atlas and the polynomial tail
bound prove both normalization and the determinant part of
\eqref{eq:oriented_inverse_moments}.  The adjugate formula
$e^{-1}=({\rm cof}\,e)^{\mathsf T}/\det e$, together with polynomial
moments of the cofactors, gives the Frobenius-norm assertion by
Cauchy--Schwarz with a slightly higher determinant moment.

The associated weighted gradient form is locally uniformly elliptic.  Cutoff
functions that vanish near $\det e=0$ and outside a large Euclidean ball have
both $L^2(\pi_{h,\zeta})$ tails and Dirichlet energy tending to zero.  The
closed form is therefore conservative, and integration by parts gives the
same Dirichlet identity as in \eqref{eq:finite4d_dirichlet_identity}.
Strict positivity of the finite-dimensional heat kernel on the connected
oriented sector gives uniqueness.  Applying the proof of
Theorem~\ref{thm:finite4d_second_law} to this new action proves the final
entropy statement.
\end{proof}

The barrier branch has a precise relation to the unbarriered positive-orientation
law.  Let $\pi_h^+$ denote $\pi_h$ conditioned on
$D_h=\{\det e_v>0\ \text{for every }v\}$, and put
\[
  a_\zeta=\frac{Z_{h,\zeta}}{Z_{h,0}^+}
  =\mathbb E_{\pi_h^+}\!\left[
       \exp\!\left(-B_\zeta/\theta\right)\right].
\]
Dominated convergence gives $a_\zeta\to1$ and
$\pi_{h,\zeta}\Rightarrow\pi_h^+$ as $\zeta\downarrow0$.  For every bounded
observable $\varphi$,
\begin{equation}
 \left|\mathbb E_{\pi_{h,\zeta}}\varphi
       -\mathbb E_{\pi_h^+}\varphi\right|
 \le 2\|\varphi\|_\infty(1-a_\zeta).
 \label{eq:barrier_bounded_observable_error}
\end{equation}
This convergence is not uniform for inverse observables.  In the determinant
coordinate, for $r>1$,
\begin{equation}
 \mathbb E_{\pi_{h,\zeta}}|\det e_v|^{-r}
 \asymp \zeta^{(1-r)/2},
 \qquad \zeta\downarrow0,
 \label{eq:barrier_inverse_moment_blowup}
\end{equation}
up to finite nonzero chart factors; for $r=1$ the divergence is logarithmic.
Thus the barrier provides a finite, geometrically interpretable branch and a
controlled weak removal for bounded observables, while explicitly proving
that inverse-coframe estimates cannot be passed to the unbarriered limit
without a new uniform-integrability argument.  This is the exact point at
which the finite interface still falls short of a regulator-independent
Lorentzian theory.

\section{Identifiable finite models, constrained motion, and positive quantum evolution}
\label{sec:executable-closure-certificates}

A common variational structure becomes predictive only after its parameters,
admissible motions, and observation rules have been fixed. Recovering
coefficients from responses does not select those coefficients from first
principles. Preserving a constraint does not identify it with a gravitational
constraint. Likewise, constructing positive quantum evolution at fixed
spatial resolution leaves a separate problem of removing that resolution.
We develop explicit constructions that provide a starting point for these
three distinct extensions.

\subsection{What the finite responses determine}

Fix the graph, its edge weights and representations, the reference fields
$e_\star,\sigma_\star$, and units of field amplitude, energy, and time.
Consider \eqref{eq:finite4d_registry} with constant mobility in the specified
product frame. We ask whether different coefficients can give the same
complete responses. This inverse problem within a selected model differs
from whether primitive mother data select one model and one registry.

An actual configuration variation avoids treating plaquette energies as
independent coordinates. Choose a link $\ell$ contained in $n_\ell>0$
distinct plaquettes and $X_a$ in one Lie-algebra factor, with
$c_a=\operatorname{tr}[dR_a(X_a)^\dagger dR_a(X_a)]>0$.
Vary $U_{\ell,a}(t)=\exp(tX_a)$, set all other links to the identity,
and take constant fields $\sigma=s$ and
$\|e-e_\star\|^2/(1+\|e-e_\star\|^2)=r$. Then
\begin{equation}
 Q_a(r,s):=\frac{1}{n_\ell c_a}
 \left.\frac{\dd^2}{\dd t^2}S_h(U(t),e,s)\right|_{t=0}
 =\beta_a e^{-\alpha s}(1+\eta r).
 \label{eq:registry_shared_probes}
\end{equation}
Indeed, either orientation of an incident plaquette gives
$d_a-\operatorname{Re}\operatorname{tr}R_a(e^{\pm tX_a})
=c_at^2/2+O(t^4)$; the remaining energy terms are independent of $t$.
Consequently
\begin{equation}
 \beta_a=Q_a(0,0),\qquad
 \alpha=-\partial_s\log Q_a(0,s)|_{s=0},\qquad
 \eta=\partial_r\log Q_a(r,0)|_{r=0+}.
 \label{eq:registry_weight_inversion}
\end{equation}
The last derivative can equivalently be obtained from a unit-vector
coframe variation: $\partial_t^2Q_a(r(e_\star+tv),0)|_{t=0}
=2\beta_a\eta$. No extension to negative $r$ is required.

At identity links and reference fields, let $L_0,L_a$ be the unweighted
and weighted graph Laplacians, with each edge counted once. The noncompact
Hessians and an onsite fourth derivative are
\begin{equation}
 H_e=(\kappa_e L_0+m_e^2I)\otimes I_{16},\qquad
 H_\sigma=f^2L_a+m_\sigma^2 f^2 I,\qquad
 \partial_{e_{v,i}}^4S_h=6\lambda_e.
 \label{eq:registry_hessian_probes}
\end{equation}
The mixed gauge energy vanishes at identity links. An off-diagonal edge
entry of $H_e$ identifies $\kappa_e$, and a row sum identifies $m_e^2$.
A scalar edge entry with known positive weight identifies $f^2$; a row
sum then identifies $m_\sigma^2f^2$. Positivity fixes the square roots.
This argument does not require a nondegenerate full gauge Hessian.

For temperature and mobility, let $p_h=\dd\pi_h/\dd\mu_h$ be the Gibbs
density relative to the fixed volume and choose $S_h(x)\ne S_h(y)$. Then
\begin{equation}
 \theta=-\frac{S_h(x)-S_h(y)}{\log p_h(x)-\log p_h(y)},\qquad
 \frac12\lim_{\Delta t\downarrow0}
 \frac{\operatorname{Cov}(\Delta Y\mid Y_t=y)}{\Delta t}
 =\theta\Gamma_h(y).
 \label{eq:registry_response_probes}
\end{equation}
The covariance uses the fixed local frame. Equivalently, the carré du
champ, defined as $[\mathcal L_h(FG)-F\mathcal L_hG-G\mathcal L_hF]/2$,
equals $\theta\langle\nabla F,\Gamma_h\nabla G\rangle$.
These are ideal response and density probes; estimation from noisy
finite observations remains a separate inverse problem.

\begin{proposition}[Finite response identifiability]
\label{prop:finite_registry_identifiability}
If the fixed graph has the stated link and edge probes and all responses
are given in fixed units, the coefficients
$(\beta_a,\alpha,\eta,\kappa_e,m_e,\lambda_e,f,m_\sigma,\theta,\Gamma_h)$
are uniquely determined by the preceding probes. The graph, reference
fields, representations, and functional form are held fixed.
\end{proposition}
\begin{proof}
Equation \eqref{eq:registry_weight_inversion} recovers the gauge coefficients
and shared couplings. Edge entries, row sums, and fourth derivatives in
\eqref{eq:registry_hessian_probes} recover the confinement and edge
coefficients. Since $f>0$, division recovers $m_\sigma^2$.
Equation \eqref{eq:registry_response_probes} then gives $\theta$ and
$\Gamma_h$. Two registries with the same probes therefore coincide.
This does not select the graph, vacuum, or group from primitive data.
\end{proof}

Absolute energy calibration is essential. For every $c>0$,
\begin{equation}
 (S_h,\theta,\Gamma_h)\longmapsto(cS_h,c\theta,\Gamma_h/c)
 \label{eq:registry_scale_obstruction}
\end{equation}
preserves both $\pi_h$ and $\mathcal L_h$. It is realized within the
registry by multiplying $\beta_a,\kappa_e,m_e^2,\lambda_e,f^2$ by $c$,
leaving $m_\sigma^2,\alpha,\eta$ fixed, and changing $\theta,\Gamma_h$
as displayed. Probability laws alone cannot distinguish this family.
One independent energy normalization removes this ambiguity; it does not
prove unique selection of every constant by the mother theory.

For quadratic potentials one may instead use the Ornstein--Uhlenbeck
relations $A_*=-\Gamma_hH_*$ and $C_*=\theta H_*^{-1}$.
The covariance relation is not exact for a nonlinear Gibbs equilibrium.
For example, $V(x)=m^2x^2/2+\lambda x^4/4$ gives, by integration by parts,
$m^2\mathbb E x^2+\lambda\mathbb E x^4=\theta$.
For $\lambda>0$, setting $\mathbb E x^2=\theta/m^2$ is incorrect.

\subsection{Constraint tangency and the physical quotient}

A constraint selects admissible states; gauge symmetry identifies
admissible states with the same physical meaning. A dynamics must respect
both operations. Let $\mathcal C=(\mathcal C_1,\ldots,\mathcal C_m)$ be
$C^3$ on an open subset of $\mathbb R^n$, with $G=D\mathcal C$ of full
row rank near $\mathcal S=\{\mathcal C=0\}$. Set
\begin{equation}
 P_T=I-G^{\mathsf T}(GG^{\mathsf T})^{-1}G,\qquad
 v=P_Tb,\qquad B_k=P_T\sigma_k,
 \label{eq:tangent_constraint_projection}
\end{equation}
and assume sufficient smoothness for the local Stratonovich equation
\begin{equation}
 \dd Y_t=v(Y_t)\dd t+\sum_k B_k(Y_t)\circ\dd W_t^k.
 \label{eq:finite_constraint_process}
\end{equation}

\begin{proposition}[Constraint preservation]
\label{prop:finite_constraint_tangency}
If $Y_0\in\mathcal S$, the process remains in $\mathcal S$ until its
lifetime or exit from the regular neighborhood. Its It\^o drift is
$v+\tfrac12\sum_k DB_k B_k$.
\end{proposition}
\begin{proof}
Since $GP_T=0$, the Stratonovich chain rule gives $\dd\mathcal C(Y_t)=0$.
For a direct It\^o check, differentiate $D\mathcal C_iB_k=0$ along $B_k$:
\begin{equation}
 D^2\mathcal C_i[B_k,B_k]+D\mathcal C_i(DB_kB_k)=0.
 \label{eq:constraint_ito_cancellation}
\end{equation}
The curvature drift cancels the quadratic-variation term. Projecting
only the noise in an It\^o equation would generally omit this drift.
\end{proof}

Hamiltonian first-class closure is a separate requirement:
\begin{equation}
 \{\mathcal C_\alpha,\mathcal C_\beta\}
 =f_{\alpha\beta}^{\ \ \gamma}\mathcal C_\gamma,\qquad
 \{\mathcal C_\alpha,H\}=u_\alpha^{\ \gamma}\mathcal C_\gamma.
 \label{eq:finite_first_class_closure}
\end{equation}
It makes $J\nabla H$ tangent on $\mathcal S$. Enforcing tangency by a
projection does not prove either bracket identity. For a smooth quotient
$q:\mathcal S\to\mathcal S/\mathcal G$, physical evolution further requires
\begin{equation}
 \mathcal L(f\circ q)=(\mathcal L_{\rm phys}f)\circ q
 \quad\hbox{for every smooth quotient function }f.
 \label{eq:constraint_projectability}
\end{equation}
Gauge invariance of $H$ and tangent ellipticity alone do not guarantee
this: the diffusion and drift must respect gauge orbits. Nor does pure
tangent noise preserve a Gibbs law without a matching dissipative drift
and the appropriate surface and quotient volumes.

For a nonlinear example, take canonical coordinates $(q_1,q_2,p_1,p_2)$ and
\begin{equation}
 C=q_1p_2-q_2p_1,\qquad
 H=\tfrac12|p|^2+\tfrac{\omega^2}{2}|q|^2
       +\tfrac{\lambda}{4}|q|^4,\qquad \lambda\ge0.
 \label{eq:finite_rotational_constraint}
\end{equation}
Direct differentiation gives $\{C,H\}=\{C,C\}=0$ and
$|DC|^2=|q|^2+|p|^2$. Away from the origin the constraint is regular.
Simultaneous rotations of $q,p$ are orthogonal, and $P_T$ is equivariant.
For $b=J\nabla H$ and isotropic ambient noise, the full projected generator
commutes with rotations and descends to the regular quotient. On $q\ne0$,
the coordinates $r=|q|$, $p_r=q\cdot p/r$ give
$H=p_r^2/2+\omega^2r^2/2+\lambda r^4/4$ on $C=0$.
This verifies nonlinear tangency and projectability in a concrete model;
its rotational constraint is not the ADM constraint system.

\subsection{The limit required for entropy dissipation}

Convergence of linear generators does not by itself control dissipation
along nonlinear densities. Embed probabilities $\pi_N$ in a common Polish
space, with $\pi_N\Rightarrow\pi$. Let $\mathcal E_N$ be symmetric,
strongly local diffusion forms, including the temperature coefficient.
For $\rho_s^N=f_s^N\pi_N$, their chain rule gives
\begin{equation}
 \mathcal I_N(\rho_s^N)=4\mathcal E_N(\sqrt{f_s^N},\sqrt{f_s^N}).
 \label{eq:closure_fisher_square_root}
\end{equation}
This expression is not asserted for arbitrary jump forms.

\begin{theorem}[Conditional transfer of entropy dissipation]
\label{thm:mosco_entropy_transfer}
Fix $T>0$. Assume the finite laws obey integrated entropy inequalities,
their initial entropies converge to $D(\rho_0\Vert\pi)<\infty$, and
$\rho_T^N\Rightarrow\rho_T$. Assume that for almost every $s\in(0,T)$
the limiting density $\rho_s=f_s\pi$ is identified and $\sqrt{f_s^N}$
converges to $\sqrt{f_s}$ in the weak comparison topology for the Mosco
lower-bound condition. Then
\begin{equation}
 D(\rho_T\Vert\pi)+4\int_0^T
 \mathcal E(\sqrt{f_s},\sqrt{f_s})\,\dd s
 \le D(\rho_0\Vert\pi).
 \label{eq:continuum_entropy_inequality}
\end{equation}
\end{theorem}
\begin{proof}
The variational formula
$D(\rho\Vert\pi)=\sup_{g\in C_b}
\{\int g\,\dd\rho-\log\int e^g\,\dd\pi\}$ gives joint lower
semicontinuity at $T$. Square-root convergence and the Mosco lower bound
give $\mathcal E(\sqrt{f_s},\sqrt{f_s})
\le\liminf_N\mathcal E_N(\sqrt{f_s^N},\sqrt{f_s^N})$
almost everywhere in $s$. Fatou's lemma passes this through the integral.
Add the lower bounds and use initial entropy convergence.
\end{proof}

For varying Hilbert spaces the comparison maps are part of the hypothesis;
see \cite{KuwaeShioya2003}. Weak convergence of laws does not alone identify
their square roots in this topology. The required compactness, or a direct
integrated Fisher lower bound, must be established for the chosen sequence.
The theorem specifies a passage to the limit; it does not supply uniform
estimates for the full dynamical-coframe theory. It concerns thermal
probability evolution, not quantum reconstruction.

\subsection{Positive quantum evolution at fixed spatial resolution}

Quantum positivity can be achieved constructively before taking a spatial
limit. The following is an alternative temporal regularization: its
time-crossing kernel replaces the temporal plaquette weight of
\eqref{eq:finite4d_interacting_action}. Equality of the two measures is not
assumed. In particular, anchoring a weight to one vertex of a time-crossing
plaquette need not preserve time reflection.

Fix a finite three-dimensional spatial lattice and set
$Q_h=K^{\mathcal E_h^{\rm sp}}\times\mathbb R^{17|\mathcal V_h^{\rm sp}|}$,
with product volume $\mu_h^{\rm sp}$. Let $V_h\ge0$ be the spatial part
of the finite action, including its shared interaction and confinement.
Then $\int e^{-aV_h}\,\dd\mu_h^{\rm sp}<\infty$ for every $a>0$.
Fix all field units and use $\hbar=1$, so $a$ has inverse-energy units.
For a kinetic coefficient $\nu>0$ with corresponding units, define on
$\mathcal H_h=L^2(Q_h,\mu_h^{\rm sp})$
\begin{equation}
 H_{0,h}=-\nu\Delta_{Q_h},\qquad M_a=e^{-aV_h/2},\qquad
 T_{a,h}=M_a e^{-aH_{0,h}}M_a.
 \label{eq:closure_positive_transfer}
\end{equation}
The heat kernel propagates configurations between time slices; $M_a$
assigns half the potential weight to each endpoint. This symmetric
assignment yields positivity without assuming it for an arbitrary Gibbs
weight.

\begin{proposition}[An interacting quantum model with a spatial cutoff]
\label{prop:closure_finite_quantum}
At fixed spatial lattice, $T_{a,h}$ is an injective positive self-adjoint
trace-class contraction. It defines $H_{a,h}=-a^{-1}\log T_{a,h}\ge0$
on a dense domain. Bounded positive-time cylinder observables on an even
periodic time lattice satisfy reflection positivity, and the link-gauge-
invariant subspace is preserved. Also, for every $t>0$,
\begin{equation}
 (T_{t/n,h})^n\longrightarrow e^{-tH_h}\ \hbox{strongly},\qquad
 H_h=H_{0,h}\dotplus V_h,
 \label{eq:closure_time_continuum}
\end{equation}
where $\dotplus$ denotes the closed nonnegative form sum. The spatial
regulator is fixed throughout this time-continuum limit.
\end{proposition}
\begin{proof}
Set $B=e^{-aH_{0,h}/2}M_a$. Then $T_{a,h}=B^*B$ and
$\langle\psi,T_{a,h}\psi\rangle=\|B\psi\|^2\ge0$.
Both factors are injective contractions. The heat kernel $p_a$ has
bounded diagonal on the compact group factor and constant diagonal
$(4\pi\nu a)^{-d/2}$ on the Euclidean factor. Hence
\begin{equation}
 \|B\|_{\rm HS}^2=\int e^{-aV_h(x)}p_a(x,x)
 \,\dd\mu_h^{\rm sp}(x)<\infty.
 \label{eq:closure_transfer_trace}
\end{equation}
This makes $T_{a,h}$ trace class. Spectral calculus gives its densely
defined self-adjoint nonnegative logarithmic Hamiltonian.

The transfer kernel is real, symmetric, and nonnegative. Reflect an even
periodic time lattice through two opposite bonds. Multiplication by
bounded observables and transfer along one half assemble into an operator
$A$; integrating the reflected half gives the quadratic form
\begin{equation}
 \operatorname{Tr}(A^*T_{a,h}A T_{a,h})
 =\|T_{a,h}^{1/2}A T_{a,h}^{1/2}\|_{\rm HS}^2\ge0.
 \label{eq:finite_reflection_gram_certificate}
\end{equation}
Linear combinations of cylinder observables give the corresponding
linear combination of $A$. The normalization
$\operatorname{Tr}(T_{a,h}^{2n})$ is finite and positive.

The finite site gauge group acts isometrically by left and right link
multiplication. It preserves $V_h$: spatial plaquette traces are invariant,
and $e,\sigma$ are singlets in this model. Thus the group commutes with
both transfer factors. Haar averaging projects orthogonally onto the
invariant subspace, preserved by the transfer and Hamiltonian operators.

Finally, $\nu\int|\nabla\psi|^2\,\dd\mu_h^{\rm sp}
+\int V_h|\psi|^2\,\dd\mu_h^{\rm sp}$ is densely defined, closed,
and nonnegative. On this complete product manifold the smooth nonnegative
potential gives essential self-adjointness on smooth compactly supported
functions. The contraction product formula \cite{Trotter1959} then yields
\eqref{eq:closure_time_continuum}, with symmetric half-potentials at the
endpoints. No bound uniform in spatial lattice size has been used.
\end{proof}

This is interacting quantum mechanics of finitely many field coordinates,
with a positive inner product and link gauge symmetry. It does not impose
the gravitational Hamiltonian and momentum constraints. The selection of
$\nu,V_h$ by mother data, and their matching to a physical Lorentzian
action, remain separate questions. Removing the spatial regulator requires
uniform estimates and renormalized limiting observables. Time reflection
here acts on Euclidean time slices, not on the relaxation parameter of
the earlier stochastic sampling process.

Positivity of a classical density is insufficient even if it is reflection
symmetric. The density proportional to
$\exp[-(x^2+y^2+2cxy)/2]$, $0<c<1$, is positive and invariant under
$x\leftrightarrow y$. For $F(x)=x$, however,
\begin{equation}
 \mathbb E[(\Theta F)F]=\mathbb E[xy]=-\frac{c}{1-c^2}<0.
 \label{eq:closure_positive_density_counterexample}
\end{equation}
Truncation of $F$ supplies bounded counterexamples as well. This explains
why the transfer construction is a genuine extra requirement.

\subsection{Finite calculations and the next matching problem}

In a single-gauge-factor example, group the coordinates as
$u=(\beta,\alpha,\eta,\kappa_e,m_e^2)$ and
$v=(\lambda_e,f^2,m_\sigma^2,\theta,\gamma_1,\gamma_2,\gamma_3)$.
The first five responses equal $u$; the remaining seven are
$(6\lambda_e,f^2,f^2m_\sigma^2,\theta^{-1},
\theta\gamma_1,\theta\gamma_2,\theta\gamma_3)$.
Their Jacobian determinant is $-6f^2\theta\ne0$.
This checks the selected inverse map, not selection of primitive constants.

For a transfer calculation choose
$H=-\tfrac12\partial_x^2+x^2/2+0.1x^4$ on $[-6,6]$ with Dirichlet
boundaries. A centered finite-difference kinetic matrix and its exact
matrix exponential define $T_a$. We compare
$-a^{-1}\log\lambda_{\max}(T_a)$ with the smallest eigenvalue of the
unsplit Hamiltonian on the same grid, separating time-splitting from
spatial discretization error. Units are dimensionless and data synthetic.
The corresponding numerical values are reported in Table~\ref{tab:closure_transfer_diagnostic}.
\begin{table}[t]
\centering
\caption{Synthetic transfer calculation with 200 interior points on $[-6,6]$. The reference is the unsplit matrix on the same grid; no continuum error bound is inferred.}
\label{tab:closure_transfer_diagnostic}
\begin{tabular}{rrr}
\hline
$a$ & Transfer ground energy & Absolute splitting error\\
\hline
0.200 & 0.557420583 & $1.568\times10^{-3}$\\
0.100 & 0.558593069 & $3.950\times10^{-4}$\\
0.050 & 0.558889138 & $9.896\times10^{-5}$\\
0.025 & 0.558963344 & $2.475\times10^{-5}$\\
\hline
\end{tabular}
\end{table}

The corresponding numerical diagnostic is shown in Figure~\ref{fig:closure_transfer_diagnostic}.
\begin{figure}[t]
 \centering
 \includegraphics[width=.88\linewidth]{closure_transfer_20261105.pdf}
 \caption{Synthetic quartic-oscillator calculation. Left: transfer energy
 error relative to the unsplit Hamiltonian on each identical grid.
 Right: spatial-grid variation of the unsplit energy. These finite
 diagnostics are not observations of gravity or a quantum-field spatial
 continuum limit.}
 \label{fig:closure_transfer_diagnostic}
\end{figure}

Further work now has a definite order. First derive or independently
calibrate the registry and freeze it before predicting a held-out
observable. Next derive the actual Lorentzian constraints and prove
propagation and projectability. Then establish uniform estimates and
the nonlinear density convergence required by the entropy theorem.
Finally match a positive quantum construction to that same Lorentzian
branch and remove its spatial regulator. The finite results above
provide components of this programme, with the remaining implications
kept explicit.

\subsection{Matching a shared temporal weight to canonical quantum dynamics}
\label{subsec:shared-temporal-matching}

The positive transfer operator above leaves a specific matching question:
which kinetic operator represents the same field-dependent weight as the
regulated gauge action? A constant configuration-space diffusion does not
in general answer that question. We can resolve it in a retained compact
gauge mode coupled to the scalar. This calculation keeps a genuine shared
interaction and makes the temporal normalization explicit.

Freeze the coframe coordinates at their reference values. Let $q\in S^1$
denote a retained $U(1)$ holonomy angle and shift the scalar reference to
$\sigma_\star=0$, absorbing the constant weight into both $\beta$ and the temporal gauge inertia $I$. In fixed
dimensionless reference units, with $\hbar=1$, define
\begin{equation}
 w(\sigma)=e^{-\alpha\sigma},\qquad
 V(q,\sigma)=\beta w(\sigma)(1-\cos q)+\tfrac12 K_\sigma\sigma^2,
 \quad \beta,K_\sigma>0.
 \label{eq:stm-retained-potential}
\end{equation}
Here $K_\sigma$ is the scalar onsite coefficient $m_\sigma^2 f^2$ in
the fixed normalization. Temporal coefficients require their own regulator
scaling: write $I=\lim_{a\downarrow0}a\beta_t(a)>0$ for the gauge
coefficient and $J>0$ for the analogously normalized scalar inertia.
These limits are matching conditions on temporal edge coefficients.
The unscaled four-dimensional plaquette coefficient alone does not determine
them without the spatial cell volume and field normalization.

The local Lorentzian mechanical action associated with these temporal
coefficients is
\begin{equation}
 L_L=\tfrac12 Iw(\sigma)\dot q^2
       +\tfrac12 J\dot\sigma^2-V(q,\sigma),\qquad
 H_L=\frac{p_q^2}{2Iw(\sigma)}+\frac{p_\sigma^2}{2J}+V.
 \label{eq:stm-legendre}
\end{equation}
Both inertias are positive. The momenta are $p_q=Iw\dot q$ and
$p_\sigma=J\dot\sigma$, so the Legendre map is invertible at every
finite scalar value. Its Euler--Lagrange equations read
\begin{equation}
 Iw\ddot q+Iw'\dot\sigma\dot q+V_q=0,\qquad
 J\ddot\sigma-\tfrac12 Iw'\dot q^2+V_\sigma=0.
 \label{eq:stm-euler}
\end{equation}
The two terms containing $w'$ exchange energy between the retained gauge
and scalar modes. Direct differentiation of $H_L$ along the canonical
equations gives $\dot H_L=0$. The Wick substitution $t=-i\tau$ gives
the positive kinetic Euclidean action
$S_E=\int[ Iw(q')^2/2+J(\sigma')^2/2+V]d\tau$.
This is an explicit finite-mode continuation; it is not an analytic
continuation theorem for the full fluctuating-coframe measure.

\paragraph{The kinetic mismatch and its correction.}
Choose flat canonical volume $dq\,d\sigma$ and the symmetric divergence
ordering. The corresponding differential expression is
\begin{equation}
 \mathsf H=-\frac{1}{2Iw(\sigma)}\partial_q^2
            -\frac{1}{2J}\partial_\sigma^2+V.
 \label{eq:stm-matched-hamiltonian}
\end{equation}
Since $w$ is independent of $q$, the gauge kinetic term is exactly
$-\partial_q[(2Iw)^{-1}\partial_q]$. There is no missing scalar drift
in this chosen flat-volume ordering. A constant gauge coefficient
$\nu=(2Iw(0))^{-1}$ instead changes the kinetic energy of a Fourier
mode $e^{inq}$ at a fixed scalar value by
\begin{equation}
 \delta E_n(\sigma)=\frac{n^2}{2I}
                 \bigl(w(\sigma)^{-1}-w(0)^{-1}\bigr).
 \label{eq:stm-constant-kinetic-defect}
\end{equation}
Thus agreement at the reference vacuum does not imply agreement on the
interacting branch. On $|\sigma|\le S$, $|n|\le N$, the exact operator
norm of this kinetic difference is
\begin{equation}
 \|\delta\mathsf H_q\|=\frac{N^2}{2I}(e^{\alpha S}-1)
 \quad (\alpha\ge0).
 \label{eq:stm-defect-band-bound}
\end{equation}
This is a kinetic norm bound on a declared finite Fourier band, not a
bound for full gravitational field evolution.

\paragraph{A positive transfer operator with the corrected coefficient.}
First restrict the scalar to $(-S,S)$ with Dirichlet boundary conditions,
keeping the angle periodic. This additional field-amplitude regulator
makes the coefficient smooth and uniformly elliptic. Let
$\mathsf K_q=-(2Iw)^{-1}\partial_q^2$ and
$\mathsf K_\sigma=-(2J)^{-1}\partial_\sigma^2$. Define
\begin{equation}
 \mathsf T_a=e^{-aV/2}e^{-a\mathsf K_\sigma/2}
       e^{-a\mathsf K_q}e^{-a\mathsf K_\sigma/2}e^{-aV/2}.
 \label{eq:stm-matched-transfer}
\end{equation}
The gauge heat operator acts independently at each scalar value and has
the explicit fiber kernel
\begin{equation}
 p_a(q'-q;\sigma)=\frac{1}{2\pi}\sum_{n\in\mathbb Z}
       e^{-a n^2/(2Iw(\sigma))}e^{in(q'-q)}.
 \label{eq:stm-fiber-kernel}
\end{equation}
Its Gaussian image representation has variance $a/(Iw)$ and includes the
normalizing factor $(Iw/(2\pi a))^{1/2}$. Both the exponent and this
field-dependent factor matter in comparison with a configuration integral.

\begin{proposition}[Matched positive evolution on the retained branch]
\label{prop:stm-matched-transfer}
For fixed $S<\infty$, the operator \eqref{eq:stm-matched-transfer} is
an injective positive self-adjoint trace-class contraction. Its even
periodic-time cylinder measure is reflection positive. For every $t>0$,
$\mathsf T_{t/n}^{\,n}\to e^{-t\mathsf H_S}$ strongly, where
$\mathsf H_S$ is the Dirichlet realization of
\eqref{eq:stm-matched-hamiltonian}. After restoring $\hbar$ in the kinetic
terms, its leading semiclassical symbol is the Hamiltonian in
\eqref{eq:stm-legendre}.
\end{proposition}
\begin{proof}
Put $B=e^{-a\mathsf K_q/2}e^{-a\mathsf K_\sigma/2}e^{-aV/2}$.
Every factor is an injective contraction, and $\mathsf T_a=B^*B$.
For the trace, expand in angle Fourier modes and let $s_{a/2}$ be the
Dirichlet scalar heat kernel. Since $V\ge0$,
\begin{equation}
 \|B\|_{\rm HS}^2\le
 \int_{-S}^S\!\int_{-S}^S
 |s_{a/2}(\sigma',\sigma)|^2
 \sum_{n\in\mathbb Z}e^{-a n^2/(2Iw(\sigma'))}
 d\sigma\,d\sigma'<\infty.
 \label{eq:stm-transfer-trace}
\end{equation}
Boundedness above and below of $w$ on this interval controls the Gaussian
sum, and the scalar heat operator is Hilbert--Schmidt. The same folding
argument as \eqref{eq:finite_reflection_gram_certificate} proves reflection
positivity because the kernel is nonnegative and $\mathsf T_a\ge0$.
The uniformly elliptic Dirichlet operator on the compact cylinder is
self-adjoint, with the smooth Dirichlet functions as a core. The symmetric
contraction product formula gives the stated time limit. Taking the
principal symbol, or performing the Legendre calculation in
\eqref{eq:stm-legendre}, identifies the kinetic coefficient $Iw$.
\end{proof}

The amplitude restriction can also be removed for this two-coordinate
Hamiltonian. On $S^1\times\mathbb R$, close the nonnegative form
\begin{equation}
 \mathfrak q[\psi]=\int\left[
 \frac{|\partial_q\psi|^2}{2Iw}
 +\frac{|\partial_\sigma\psi|^2}{2J}+V|\psi|^2\right]dq\,d\sigma
 \label{eq:stm-full-form}
\end{equation}
initially on smooth functions with compact scalar support. Such a closure
exists by local ellipticity and positivity. The increasing union of the
finite-interval Dirichlet form domains is dense in this closed form by its
definition. Monotone convergence of closed forms therefore gives strong
resolvent, and then strong positive-time semigroup, convergence as
$S\to\infty$, with the natural zero extensions. This constructs a
positive Hamiltonian after removing an amplitude cutoff at fixed spatial
and modal content. It does not remove a spatial field regulator or prove
the remaining relativistic reconstruction requirements.

\paragraph{What normalization of a Wilson temporal link changes.}
The same matching can be checked against the actual compact-link
interaction rather than only a quadratic approximation. At fixed $\sigma$
the temporal Wilson factor and its row integral are
\begin{equation}
 r_a(\delta;\sigma)=e^{-z(1-\cos\delta)},\qquad
 z=\frac{Iw(\sigma)}{a},\qquad
 c_a(\sigma)=2\pi e^{-z}I_0(z).
 \label{eq:stm-wilson-row}
\end{equation}
Here $I_n(z)=(2\pi)^{-1}\int_{-\pi}^{\pi}
e^{z\cos\delta}e^{-in\delta}d\delta$ is the modified Bessel coefficient.
The normalized convolution $r_a/c_a$ has positive Fourier multipliers
$I_n(z)/I_0(z)\le1$. For fixed Fourier band and a compact scalar interval,
their energy satisfies, uniformly as $a\downarrow0$,
\begin{equation}
 -a^{-1}\log\frac{I_n(z)}{I_0(z)}
 =\frac{n^2}{2Iw}+\frac{a n^2}{4I^2w^2}+O(a^2).
 \label{eq:stm-bessel-energy}
\end{equation}
The fixed-order Bessel expansion is given in \cite{OlverEtAl2010},
formula 10.40.1 of its online companion. For completeness, the first two
logarithmic terms follow by expanding
$I_n(z)=e^z(2\pi z)^{-1/2}
[1-(4n^2-1)/(8z)+(4n^2-1)(4n^2-9)/(128z^2)+O(z^{-3})]$.
Subtracting the logarithmic series for $n=0$ gives
$\log(I_n/I_0)=-n^2/(2z)-n^2/(4z^2)+O(z^{-3})$.

The unnormalized factor is not equivalent to the normalized one when
$\sigma$ fluctuates. Relative to the reference row integral, the additional
multiplication factor can be written $e^{-aU_a(\sigma)}$, with
\begin{align}
 U_a(\sigma)&=-a^{-1}\log\frac{c_a(\sigma)}{c_a(0)},\notag\\
 &=\frac{1}{2a}\log\frac{w(\sigma)}{w(0)}
   -\frac{1}{8I}\left(\frac1{w(\sigma)}-\frac1{w(0)}\right)+O(a).
 \label{eq:stm-normalization-potential}
\end{align}
For the exponential weight the leading term is $-\alpha\sigma/(2a)$.
This term is field dependent and generally divergent at fixed nonzero
$\sigma$ as $a\downarrow0$. It cannot be discarded as a constant
partition normalization. One must specify the temporal measure or a
compensating local factor. The compact-interval asymptotic statement does
not assert a limiting vacuum for the unnormalized full field model.
Section~\ref{subsec:sbr-normalization} specifies a symmetric endpoint
arrangement and calculates its exact compensating factor, including the
finite term left by leading-power normalization alone.

\paragraph{Quantum ordering is a separate declared choice.}
The metric kinetic interpretation uses
$ds_Q^2=Iw(\sigma)dq^2+Jd\sigma^2$. Its natural volume is proportional
to $\sqrt w\,dq\,d\sigma$. Quantization by $-\Delta_Q/2+V$, followed
by the unitary map $\psi\mapsto w^{1/4}\psi$ to flat volume, gives
\begin{equation}
 U(-\tfrac12\Delta_Q+V)U^{-1}=\mathsf H+V_{\rm ord},\qquad
 V_{\rm ord}=\frac{(\log w)''}{8J}
                      +\frac{[(\log w)']^2}{32J}.
 \label{eq:stm-ordering-potential}
\end{equation}
To check the formula, the scalar part of $\Delta_Q$ is
$J^{-1}[\partial_\sigma^2+\tfrac12(\log w)'\partial_\sigma]$;
conjugation removes the first derivative and gives the displayed potential.
For $w=e^{-\alpha\sigma}$, $V_{\rm ord}=\alpha^2/(32J)$ is constant,
so the two choices have identical energy gaps in this reduced example.
For more general retained weights this need not be a constant. The
classical action alone therefore does not settle the quantum ordering.

\paragraph{The nonabelian lattice extension and its exact Gauss constraints.}
The kinetic correction extends to the full compact link group at a fixed
spatial graph. Keep $e,\sigma$ as the gauge singlets specified in the finite
branch, and choose positive temporal weights $w_\ell(e,\sigma)$ from
the same retained weight. For source and target vertices $s(\ell),t(\ell)$,
introduce a temporal gauge multiplier $A_{0,v}$ and the covariant velocity
\begin{equation}
 D_tU_\ell=\dot U_\ell+A_{0,s(\ell)}U_\ell
                 -U_\ell A_{0,t(\ell)},\qquad
 L_g=\sum_\ell\frac{I_\ell w_\ell}{2}
           \|U_\ell^{-1}D_tU_\ell\|^2-V_h.
 \label{eq:stm-nonabelian-velocity}
\end{equation}
Add the declared positive kinetic terms for the singlet variables.
The group norm is bi-invariant. Under a time-dependent site transformation,
$U_\ell\mapsto g_sU_\ell g_t^{-1}$ and
$A_{0,v}\mapsto g_vA_{0,v}g_v^{-1}-\dot g_vg_v^{-1}$,
the covariant velocity transforms as $D_tU_\ell\mapsto g_s(D_tU_\ell)g_t^{-1}$.
Thus the spatial Wilson potential and the full kinetic expression are
gauge invariant even when the weights fluctuate.

Let $\mathcal G=K^{\mathcal V_h^{\rm sp}}$ act by this link transformation.
On the cotangent phase space, choose the equivariant moment-map convention
$\{G[\xi],G[\zeta]\}=G[[\xi,\zeta]]$.
The components of $G$ are the sums of outgoing left and incoming minus
right link momenta, with this fixed momentum convention.
Variation of $A_0$ imposes $G_v^a=0$.
\begin{proposition}[Finite lattice Gauss closure and positive quantization]
\label{prop:stm-gauss-closure}
For the continuous-time lattice action \eqref{eq:stm-nonabelian-velocity},
the Gauss constraints are first class and preserved by its Hamiltonian:
\begin{equation}
 \{G_v^a,G_u^b\}=\delta_{vu}f^{ab}{}_{c}G_v^c,
 \qquad \{G_v^a,H_h\}=0.
 \label{eq:stm-gauss-algebra}
\end{equation}
At a fixed finite scalar/coframe amplitude box with Dirichlet boundary,
replace the constant link kinetic coefficient by
\begin{equation}
 \mathsf K_g=-\sum_\ell\frac{1}{2I_\ell w_\ell(e,\sigma)}
                 \Delta_{K,\ell}.
 \label{eq:stm-group-kinetic}
\end{equation}
The symmetric transfer construction using $\mathsf K_g$, the singlet
kinetic operator, and $V_h$ is positive and preserves the gauge-invariant
Hilbert subspace. On smooth gauge vectors, the quantum Gauss generators
close without a central term.
\end{proposition}
\begin{proof}
The cotangent lift of a site action has the canonical moment map obtained
by pairing each link momentum with the corresponding infinitesimal link
variation. Left and right actions on the same link commute, actions on
different links commute, and the action at a vertex has Lie bracket
$[\xi_v,\zeta_v]$. The canonical moment-map brackets consequently give
the first equation in \eqref{eq:stm-gauss-algebra}. Invariance of the
Hamiltonian gives the second. The covariant time action therefore preserves
Gauss constraints; it is not an unconstrained evolution with an added
numerical projection.

For quantization, let $\mathcal U(g)$ be the unitary pullback representation
on product Haar and singlet volume. Define
$\widehat G_v^a=i\,d\mathcal U(T_v^a)$, so that
$\mathcal U(e^{tT_v^a})=e^{-it\widehat G_v^a}$. Differentiating the
representation identity gives
$[\widehat G_v^a,\widehat G_u^b]
=i\delta_{vu}f^{ab}{}_{c}\widehat G_v^c$ on smooth vectors.
This calculation contains no central term. The bi-invariant link Laplacian,
the singlet weights, and $V_h$ commute with the site action. Each transfer
factor therefore commutes with the Haar projection
$\Pi_{\mathcal G}=\int_{\mathcal G}\mathcal U(g)dg$.
Its range is precisely the invariant subspace, equivalently the joint
kernel of the infinitesimal generators for the connected group used here.
Positivity follows from the same $B^*B$ factorization as
\eqref{eq:stm-matched-transfer}. On the finite amplitude box the link
diffusion coefficients have a common positive lower bound; the compact-group
heat trace is uniformly finite. Together with the singlet Dirichlet heat
trace this gives the trace-class estimate as in
\eqref{eq:stm-transfer-trace}.
\end{proof}

This proves the full finite-graph internal Gauss algebra for this selected
continuous-time action and its invariant quantum subspace. The lapse,
shift, and dynamical spacetime coframe have not been introduced in this
construction. Accordingly the hypersurface-deformation algebra of gravity,
spatial regulator removal, and their quantum realization remain additional
requirements.

\paragraph{Calculations with the same parameter registry.}
The following synthetic calculations fix
$I=J=\beta=K_\sigma=1$, $\alpha=0.3$ and $\sigma_\star=0$ before
any comparison. Fourier modes $-N,\ldots,N$ represent the angle;
centered scalar differences use Dirichlet data at $\sigma=\pm6$.
The matched kinetic operator and the reference-frozen constant coefficient
use identical potentials and identical numerical spaces. No parameter is
refitted between them. The scalar mean in the table is the quantum
ground-state expectation, not a classical thermal mean.
The corresponding numerical values are reported in Table~\ref{tab:stm-spectrum}.
\begin{table}[t]
\centering
\caption{Synthetic coupled spectrum on 200 scalar interior points and angle modes $-6,\ldots,6$. Parameters, potential, and discretization are identical in both rows. Grid and Fourier refinements are recorded separately.}
\label{tab:stm-spectrum}
\begin{tabular}{lrrr}
\hline
Kinetic coefficient & Ground energy & First energy gap & $\langle\sigma\rangle_0$\\
\hline
Matched shared weight & 0.96746453 & 0.89250524 & 0.01522086\\
Frozen at reference & 0.96571572 & 0.86815162 & 0.07642631\\
\hline
\end{tabular}
\end{table}

The corresponding numerical diagnostic is shown in Figure~\ref{fig:stm-matching}.
\begin{figure}[t]
 \centering
 \includegraphics[width=.95\linewidth]{shared_temporal_matching_20261105.pdf}
 \caption{Synthetic retained-mode matching. Left: normalized Wilson-link
 energy error relative to the matched heat energy, for $n=1$ and fixed
 scalar values. Right: the field-dependent normalization term at
 $\sigma=1$ compared with its calculated leading divergence. These are
 tests of a finite shared-weight branch, not gravitational observations.}
 \label{fig:stm-matching}
\end{figure}

The calculation resolves a specific part of the earlier matching problem:
on this retained interacting branch the common temporal weight fixes the
classical inertia and the principal quantum kinetic coefficient, and a
positive transfer operator implements both. It also identifies the measure
normalization and ordering data still required. Gravitational coframe
variation, the full nonlinear constraint algebra, and a spatial quantum
continuum are not supplied by freezing those degrees of freedom.

\subsection{Dynamical geometry, material clocks, and the physical inner product}
\label{subsec:rrc-material-clocks}

The retained gauge--scalar interaction provides a controlled setting in which
to compare temporal measures and kinetic operators. A dynamical spacetime
requires an additional distinction. A coframe determines lengths and causal
cones, whereas a material reference system assigns readings to events.
These roles can interact without being identified. We now give the local
geometric construction, an exactly soluble constrained quantum example,
and a sufficient estimate for taking limits of constraint products.

\paragraph{Geometry and reference readings.}
Use $a,b$ for Lorentz indices, $\mu,\nu$ for spacetime indices, and $I,J$
for labels of four scalar reference fields. With signature $(-,+,+,+)$,
an invertible coframe and its matrix inverse satisfy
\begin{equation}
 g_{\mu\nu}=\eta_{ab}e^a{}_{\mu}e^b{}_{\nu},\qquad
 g^{\mu\nu}=\eta^{ab}e_a{}^{\mu}e_b{}^{\nu},\qquad
 e^a{}_{\mu}e_b{}^{\mu}=\delta^a_b.
 \label{eq:rrc-coframe}
\end{equation}
The inverse is a matrix inverse; it is not obtained by raising an index
with an independently prescribed background metric. Four scalar fields
$X^I$ do not replace this coframe. In particular, if $e^a=dX^a$ and the
Jacobian has full rank, the $X^a$ are local coordinates and
$g=\eta_{ab}\,dX^a dX^b$ is locally flat. Thus this identification excludes
general curved metrics. The statement concerns the equality $e^a=dX^a$:
a common nonconstant factor $e^a=\Omega\,dX^a$ can give a curved,
conformally flat metric. Also, $de^a=0$ alone is not a torsion condition
when an independent connection is present, since
$T^a=de^a+\omega^a{}_b\wedge e^b$.

To use $T=X^0$ as a local clock, its level sets must be spacelike.
On an injective reference chart the relevant conditions and normal are
\begin{equation}
 \begin{gathered}
 g^{\mu\nu}\partial_\mu T\partial_\nu T<0,\qquad
 \det(\partial_\mu X^I)\ne0,\\
 n_\mu=-\frac{\partial_\mu T}{\sqrt{-g^{\alpha\beta}
                    \partial_\alpha T\partial_\beta T}},\qquad
 h_{\mu\nu}=g_{\mu\nu}+n_\mu n_\nu .
 \end{gathered}
 \label{eq:rrc-clock-chart}
\end{equation}
The sign of $n$ is chosen to give the desired future orientation.
The weaker condition $dT\ne0$ allows both spacelike and null gradients:
in Minkowski space $T=x^1$ and $T=t+x^1$ are elementary examples.
If a clock ceases to define a chart, one may need another clock or another
patch. Such failure does not by itself exclude the underlying physical
configuration.

The inverse map $x=x(X)$ defines a relational scalar and metric by
\begin{equation}
 O_{\mathrm{rel}}(X)=O(x(X)),\qquad
 g^{\mathrm{rel}}_{IJ}(X)=g_{\mu\nu}(x(X))
       \frac{\partial x^\mu}{\partial X^I}
       \frac{\partial x^\nu}{\partial X^J}.
 \label{eq:rrc-relational-observables}
\end{equation}
They are invariant under simultaneous spacetime diffeomorphisms of the
fields, within the chosen chart. A coframe component evaluated at the same
relational event still transforms under local Lorentz rotations. Its use
as a fully invariant observable requires a frame choice or an additional
Lorentz-invariant construction. Relational quantum descriptions can be
related by reduction maps under specified clock and spectral assumptions
\cite{HoehnSmithLock2021Trinity}; this does not assert an equivalence for
every gravitational constraint system.

\paragraph{Reference matter and its gravitational response.}
A physical clock carries energy. One explicit extension of the
two-derivative gravitational branch is a scalar reference action
\begin{equation}
 S_X=-\int\!\sqrt{-g}\left[\tfrac12 Q_{IJ}g^{\mu\nu}
                 \partial_\mu X^I\partial_\nu X^J+U_X(X)\right]d^4x,
 \qquad Q_{IJ}=Q_{JI}>0 .
 \label{eq:rrc-reference-action}
\end{equation}
Here $Q$ is constant. In four spacetime dimensions, with $c=\hbar=1$,
one may normalize $X^I$ to have mass dimension one, $Q$ to be
dimensionless, and $U_X$ to have dimension four. The readings $X^I$
need not have the units of coordinate time or length. Positive $Q$
gives ordinary healthy scalar kinetic terms; the Lorentz metric on
coframes is not a target metric for these four scalars. This action is a
declared matter extension. Identifying its coefficients with primitive
mother data is a separate matching condition.

Variation gives $Q_{IJ}\Box_gX^J-\partial_IU_X=0$ and
\begin{equation}
 T^X_{\mu\nu}=Q_{IJ}\partial_\mu X^I\partial_\nu X^J
 -g_{\mu\nu}\left(\tfrac12Q_{IJ}g^{\alpha\beta}
       \partial_\alpha X^I\partial_\beta X^J+U_X\right).
 \label{eq:rrc-reference-stress}
\end{equation}
The ADM Legendre transform gives the two constraint contributions
\begin{equation}
 \begin{gathered}
 \mathcal H_X=\frac{Q^{IJ}P_IP_J}{2\sqrt h}
 +\frac{\sqrt h}{2}Q_{IJ}h^{ij}\partial_iX^I\partial_jX^J
 +\sqrt h\,U_X,\\
 \mathcal H_{i,X}=P_I\partial_iX^I .
 \end{gathered}
 \label{eq:rrc-reference-adm}
\end{equation}
Indeed $P_I=\sqrt h\,Q_{IJ}(\dot X^J-N^i\partial_iX^J)/N$,
so substitution into $P_I\dot X^I-\mathcal L_X$ gives
$N\mathcal H_X+N^i\mathcal H_{i,X}$. For the Einstein--Hilbert
branch this stress enters
$M_{\mathrm P}^2(G_{\mu\nu}+\Lambda g_{\mu\nu})
=T^X_{\mu\nu}+T^{\mathrm{other}}_{\mu\nu}$.
Reference matter therefore changes the constraints rather than merely
labelling a pre-existing solution. Neither a free scalar action nor the
ADM decomposition guarantees a globally valid clock, and the lapse,
shift, and Lorentz gauge directions do not acquire independent physical
momenta merely because a coframe is used.

Gauge averaging also affects how semiclassical geometry should be tested.
Consider the four proper spatial rotations
\begin{equation}
 \begin{gathered}
 R_0=\operatorname{diag}(1,1,1),\quad
 R_1=\operatorname{diag}(1,-1,-1),\\
 R_2=\operatorname{diag}(-1,1,-1),\quad
 R_3=\operatorname{diag}(-1,-1,1).
 \end{gathered}
 \label{eq:rrc-four-rotations}
\end{equation}
Each coframe $e_{(r)}=\operatorname{diag}(1,R_r)$ is invertible and
induces the same Minkowski metric. Nevertheless,
$\frac14\sum_r e_{(r)}=\operatorname{diag}(1,0,0,0)$ is degenerate.
A degenerate mean of a gauge-dependent coframe therefore need not signal
degenerate physical geometry. Metric, volume, or relational observables
give appropriate geometric tests. A semiclassical Einstein equation also
requires a specified state, renormalized stress, and control of geometric
fluctuations: in general $G(\langle e\rangle)\ne\langle G(e)\rangle$.

\paragraph{Ordering and a nontrivial test of constraint covariance.}
Coordinate covariance and a symmetric inner product restrict quantization
but need not select it uniquely. On a compact smooth configuration
manifold with metric $\gamma$ and without boundary, the operators
\begin{equation}
 \mathsf H_\xi=-\frac{\hbar^2}{2m}
                    (\Delta_\gamma-\xi\mathcal R_\gamma)+V,
 \qquad \xi\in\mathbb R,
 \label{eq:rrc-ordering-family}
\end{equation}
have the same principal symbol and are coordinate covariant. For smooth
real $V$, each has a self-adjoint realization with domain $H^2$ in
$L^2(d\operatorname{vol}_\gamma)$. The continuous curvature parameter is
not fixed by these requirements. Earlier gravitational ordering analyses
likewise distinguish ordering conditions from algebraic anomalies
\cite{ChristodoulakisZanelli1986Ordering}. In a separate companion paper,
Christodoulakis and Zanelli obtained a formally consistent constraint
algebra using a minimal modification of canonical commutation relations
\cite{ChristodoulakisZanelli1986Consistent}. That construction changes
the algebraic input; it does not by itself provide a regulator-independent
representation, a physical inner product, or a quantization of the present
interacting mother action. Formal symmetry,
self-adjoint realization, and a common invariant domain for products
are separate requirements.

In the metric Einstein--Yang--Mills benchmark, let $C_i$ denote the
gauge-covariant momentum constraint, $G_A$ the Gauss constraint with
internal gauge label $A$, and $V_i=C_i+A_i^AG_A$ the ordinary spatial
diffeomorphism constraint. With $G_A=-D_iE^i_A$ and the usual canonical Poisson bracket, the
Hamiltonian bracket is
\begin{equation}
 \{H[N],H[M]\}=C[Z]=V[Z]-G[Z^iA_i],\qquad
 Z^i=h^{ij}(N\partial_jM-M\partial_jN).
 \label{eq:rrc-classical-hh}
\end{equation}
The right-hand side is a momentum constraint, with a field-dependent
structure function. It is not another scalar Hamiltonian constraint.
This distinction persists when a quantum representative and an ordering
for the right-hand side are chosen.

Let $\Phi$ be a common invariant dense test domain on which the required
products exist. If $\widehat C_\alpha\psi=0$ for every constraint,
then $[\widehat C_\alpha,\widehat C_\beta]\psi=0$ already follows
algebraically. Thus a calculation only on this common kernel cannot
establish the required spacetime covariance. One must also establish a
nonzero physical space and examine the commutator on a suitable domain,
or its matrix elements in controlled semiclassical states, with the
correct structure functions and regulator estimates. A term that adds
independent restrictions may change the physical sector; its effect
cannot be decided by simply discarding it on the kernel.

Changing canonical commutators is one possible additional hypothesis,
not a consequence of the ordering problem. It must define a consistent
adjoint algebra and a representation. For example, the proposal
$[q_i,p_j]=i\hbar f(q)\delta_{ij}$ together with
$[q_i,q_j]=[p_i,p_j]=0$ gives the Jacobi expression
\begin{equation}
 [p_i,[p_j,q_k]]+[p_j,[q_k,p_i]]+[q_k,[p_i,p_j]]
 =\hbar^2 f\bigl(\delta_{ik}\partial_j f
                         -\delta_{jk}\partial_i f\bigr).
 \label{eq:rrc-jacobi-obstruction}
\end{equation}
For nonconstant positive $f$ in dimension at least two this generally
fails. Alternative regulators, counterterms, reduced quantization, or
other constraint constructions must be assessed on their own assumptions.

\paragraph{From a positive form to physical states.}
For a unitary representation of a compact internal gauge group, normalized
Haar averaging gives an orthogonal projection
$P_{\mathrm{inv}}=\int U(g)\,dg$. Hence
\begin{equation}
 \begin{gathered}
 q(u,v)=\langle u,P_{\mathrm{inv}}v\rangle,\qquad
 q(u,u)=\|P_{\mathrm{inv}}u\|^2\ge0,\\
 \mathcal H_{\mathrm{phys}}\simeq
       \mathcal H_{\mathrm{aux}}/\ker P_{\mathrm{inv}}
       \simeq\operatorname{Ran}P_{\mathrm{inv}}.
 \end{gathered}
 \label{eq:rrc-compact-quotient}
\end{equation}
Nonzero auxiliary vectors can have zero physical norm. The quotient
removes these vectors and gives a positive definite inner product.
For noncompact constraints, a rigging form instead requires a test space,
a justified integral or distributional prescription, positivity,
compatibility with physical observables, and completion of the null
quotient. Uniqueness is an additional question. The Giulini--Marolf
theorem assumes a finite-dimensional Lie group, an appropriate $L^1$
test space invariant under their group algebra, and a nonzero averaging
form; under those conditions any compatible rigging map, if it exists,
is proportional to group averaging
\cite{GiuliniMarolf1999Uniqueness}. Convergence alone is not that theorem.
The field-dependent structure functions in
\eqref{eq:rrc-classical-hh} do not provide an ordinary constraint group
with Haar measure for all gravitational constraints.

An explicit noncompact example shows both the construction and its
scope. Set $\hbar=1$, choose a Hermitian $d\times d$ matrix $H_s$,
and take
\begin{equation}
 \mathcal H_{\mathrm{aux}}=L^2(\mathbb R_T)\otimes\mathbb C^d,
 \qquad \Phi=\mathcal S(\mathbb R)\otimes\mathbb C^d,
 \qquad C=-i\partial_T+H_s .
 \label{eq:rrc-clock-toy}
\end{equation}
In an orthonormal eigenbasis $H_s|\ell\rangle=E_\ell|\ell\rangle$, use the
unitary Fourier transform in $T$. Group averaging is then exactly
\begin{equation}
 \eta(u)[v]=\int_{\mathbb R}\frac{ds}{2\pi}
                     \langle u,e^{isC}v\rangle
 =\sum_{\ell=1}^d\overline{\widetilde u_\ell(-E_\ell)}
                         \widetilde v_\ell(-E_\ell).
 \label{eq:rrc-exact-rigging-form}
\end{equation}
For these test vectors the matrix coefficient is Schwartz in $s$, so
the integral is absolutely convergent. Fourier inversion proves the
displayed evaluation formula. It is positive semidefinite. Its null
space consists precisely of the vectors for which all evaluations
$\widetilde u_\ell(-E_\ell)$ vanish. Evaluation maps onto $\mathbb C^d$,
since one may prescribe these finitely many values with Schwartz
functions. The completed physical space is therefore $\mathbb C^d$.
A corresponding history is $\Psi(T)=e^{-iH_sT}\chi$, and
$C\Psi=0$ follows by direct differentiation. For $\chi\ne0$ this
history is not square integrable in the clock variable, even though its
physical norm $\|\chi\|$ is finite. This example realizes a
deparametrized clock constraint; it does not realize the full
gravitational hypersurface-deformation algebra.

The sign of an inner product must also be tied to its construction.
For the relativistic mass-shell constraint
$C=p_0^2-|\mathbf p|^2-m^2$, $m>0$, put
$\omega_{\mathbf p}=\sqrt{|\mathbf p|^2+m^2}$. Averaging with
$\delta(C)$ gives the positive shell form
\begin{equation}
 q(u,v)=\int\frac{d^3p}{2\omega_{\mathbf p}}
 \left[\overline{u(\omega_{\mathbf p},\mathbf p)}
                   v(\omega_{\mathbf p},\mathbf p)
       +\overline{u(-\omega_{\mathbf p},\mathbf p)}
                   v(-\omega_{\mathbf p},\mathbf p)\right].
 \label{eq:rrc-positive-shell}
\end{equation}
The conserved Klein--Gordon charge form has opposite signs on the two
frequency sectors. These are different forms; positivity of one does
not turn the other into a positive form. Enlarging a test space while
retaining a negative-norm vector cannot remove that negative norm.
Similarly, positivity of a temporal transfer operator $B^\dagger B$
does not identify its Hilbert space with a physical constraint quotient
without a reconstruction or intertwining map.

\paragraph{Spatial refinement and products of constraints.}
Clock resolution, temporal step size, spatial field truncation, and
amplitude cutoffs are different parameters. Finer clock readings do not
add missing spatial field modes. A relational resolution can describe
spatial refinement only after an explicit map to physical geometry and
observables has been given. Projective consistency, a renormalization
group fixed point, and convergence of a chosen sequence are also distinct
properties. A fixed point is one possible route to a continuum theory;
failure to find one in a truncation is not a nonexistence proof.

Even convergent matrix elements are insufficient for constraint products.
Let $\{e_0,e_1,\ldots\}$ be the standard basis of $\ell^2$ and set
\begin{equation}
 A_n=|e_0\rangle\langle e_n|+|e_n\rangle\langle e_0|,\qquad
 B_n=i\bigl(|e_n\rangle\langle e_0|-|e_0\rangle\langle e_n|\bigr).
 \label{eq:rrc-weak-product-example}
\end{equation}
Both self-adjoint sequences have norm one and converge weakly to zero.
However, $[A_n,B_n]=2i(P_0-P_n)$ converges weakly to $2iP_0$,
where $P_j=|e_j\rangle\langle e_j|$. Thus the commutator of the
limits differs from the limit of the commutators.

The following stronger estimate gives a sufficient replacement.
\begin{proposition}[Control of commutators on a scale of spaces]
\label{prop:rrc-product-control}
Let $V_2\hookrightarrow V_1\hookrightarrow V_0$ be Banach spaces.
Suppose $A_n,B_n,A,B$ act consistently on both successive levels
$V_2\to V_1$ and $V_1\to V_0$, with every such operator norm at
most $M$. If, on both levels,
$\|A_n-A\|\le\epsilon_A(n)$ and
$\|B_n-B\|\le\epsilon_B(n)$, then
\begin{equation}
 \|[A_n,B_n]-[A,B]\|_{V_2\to V_0}
 \le2M\bigl(\epsilon_A(n)+\epsilon_B(n)\bigr).
 \label{eq:rrc-commutator-bound}
\end{equation}
\end{proposition}
\begin{proof}
Write $A_nB_n-AB=(A_n-A)B_n+A(B_n-B)$. Composition between the
successive spaces bounds this difference by
$M(\epsilon_A+\epsilon_B)$. Apply the same argument to
$B_nA_n-BA$ and use the triangle inequality.
\end{proof}
For changing Hilbert spaces the operators must first be transported by
specified comparison maps. For unbounded gravitational constraints,
the required domains and bounds remain to be established. The proposition
is a conditional analytic criterion, rather than an estimate already
proved for those constraints.

\paragraph{Quantization data and comparison of branches.}
The shared-weight example shows concretely why a path-integral measure
and a kinetic expression must be matched. In general the quantization
data also include the regulator, counterterms, boundary conditions,
operator domains, and state preparation. A measure alone need not select
an ordering. Terms of order $\hbar^2$ need not be negligible at low
energy, and equations of motion need not uniquely select a boundary
state or a reference-field preparation.

Agreement of one relational expectation value is not physical equivalence.
For example, $H_1=\operatorname{diag}(0,1)$ and
$H_2=\operatorname{diag}(0,2)$ have the same ground-state expectation
of $\sigma_z$ but different excitation gaps. Exact equivalence requires
a unitary map $W$ that preserves the physical observable representation
and evolution:
\begin{equation}
 W\pi_1(O)W^{-1}=\pi_2(O),\qquad WU_1(t)=U_2(t)W.
 \label{eq:rrc-branch-equivalence}
\end{equation}
An effective low-energy comparison can instead specify a family of
observables and states and bound their differences after comparison.
Distinct vacua, superselection sectors, and inequivalent quantizations
must be distinguished in that analysis. Their presence leaves the
conditional branch constructions meaningful, while preventing a claim
that the primitive mother data have already selected a unique physical
quantum theory.

These results separate three tasks that a material-clock formulation
must connect: dynamical geometric constraints, a positive physical
state space, and spatial cutoff removal. The local reference construction
and the clock model complete explicit parts of this connection. The
full nonlinear gravitational operator algebra and its interacting
continuum representation require additional constructions beyond the
finite gauge sector.

\subsection{Logarithmic coframes and integrability near degenerate geometry}
\label{subsec:pgqc-log-coframes}

An invertible coframe can approach a singular matrix while every matrix
entry remains bounded. Inverse metric observables can therefore fail to
be integrable even when the partition function is finite. Proposition~
\ref{prop:finite4d-inverse-coframe-obstruction} establishes this obstruction
for the smooth positive matrix-entry density of the finite mother branch.
Logarithmic coordinates locate the relevant tail precisely and provide
an explicit alternative measure with finite inverse moments. The distinction
between changing coordinates and changing the probability law is essential.

\paragraph{The polar change of variables.}
Work at one vertex in fixed dimensionless Euclidean coframe coordinates.
If a dimensional coframe is used, it must first be divided by a specified
reference scale. Every $e\in\mathrm{GL}^+(4,\mathbb R)$ has the unique
polar representation $e=R\exp S$, where $R\in\mathrm{SO}(4)$ and
$S=S^{\mathsf T}$. Let $dS_F$ be Lebesgue measure in the ten orthonormal
Frobenius coordinates, namely $S_{ii}$ and $\sqrt2S_{ij}$ for $i<j$,
and normalize Haar measure $dR$ to have mass one. For eigenvalues
$\lambda_1,\ldots,\lambda_4$ of $S$, the matrix-entry volume is
\begin{equation}
 de=J(S)\,dR\,dS_F,\qquad
 J(S)=c_4 e^{4\operatorname{tr}S}
       \prod_{i<j}\frac{\sinh(\lambda_i-\lambda_j)}{\lambda_i-\lambda_j}.
 \label{eq:pgqc-polar-jacobian}
\end{equation}
Here $c_4>0$ depends only on the volume normalizations, and each ratio
at a repeated eigenvalue has value one. To derive the formula, first
write $e=RP$ with $P>0$. At diagonal $P$ with entries $s_i$, the
differential $de=\Omega P+dP$, $\Omega^{\mathsf T}=-\Omega$, has
Jacobian proportional to $\prod_{i<j}(s_i+s_j)$. Indeed the two off-diagonal
entries for each pair $(i,j)$ have determinant $s_i+s_j$. Next, the
differential of $P=\exp S$ multiplies the diagonal direction $i$ by
$e^{\lambda_i}$ and the symmetric direction $(i,j)$ by
$(e^{\lambda_i}-e^{\lambda_j})/(\lambda_i-\lambda_j)$. Multiplying
these factors and using
$e^{2\lambda_i}-e^{2\lambda_j}
=2e^{\lambda_i+\lambda_j}\sinh(\lambda_i-\lambda_j)$ gives
\eqref{eq:pgqc-polar-jacobian}.

In particular, $S=0$ means $e=R$ and $\det e=1$. No inverse-coframe
singularity occurs there. The singular values of $e$ are $e^{\lambda_i}$,
so the dangerous direction is $\lambda_{\min}\to-\infty$.
For the illustrative matrix Gaussian
$d\mu\propto e^{-a\operatorname{tr}(e^{\mathsf T}e)}de$, $a>0$,
conditioned on positive orientation, integration over the angular
coordinates gives the joint logarithmic singular-value density
\begin{equation}
 p_a(\lambda)\propto
 e^{-a\sum_i e^{2\lambda_i}}e^{\sum_i\lambda_i}
 \prod_{i<j}|e^{2\lambda_i}-e^{2\lambda_j}|.
 \label{eq:pgqc-entry-gaussian-spectrum}
\end{equation}
The ordinary real-symmetric spectral volume contributes
$|\Delta(\lambda)|=\prod_{i<j}|\lambda_i-\lambda_j|$; these factors
cancel the denominators in \eqref{eq:pgqc-polar-jacobian}. The eigenvalues
are not independent.

Keep $\lambda_2,\lambda_3,\lambda_4$ in compact disjoint intervals.
As $\lambda_1\to-\infty$, the density in
\eqref{eq:pgqc-entry-gaussian-spectrum} is bounded above and below by
positive multiples of $e^{\lambda_1}$, uniformly on smaller such intervals.
Both $(\det e)^{-r}$ and $\|e^{-1}\|_F^r$ then have a lower bound
proportional to $e^{-r\lambda_1}$. Consequently their integrals contain
\begin{equation}
 \int_{-\infty}^{-L}e^{(1-r)\lambda_1}\,d\lambda_1=\infty,
 \qquad r\ge1.
 \label{eq:pgqc-negative-tail}
\end{equation}
Thus the logarithmic change of variables preserves, and makes visible,
the original divergence. In the interacting mother measure the exact
pullback is instead $J(S)e^{-S_h(U,R e^S,\sigma)/\theta}$, with the
remaining fields and angular variables retained. It need not have the
factorized spectral form of \eqref{eq:pgqc-entry-gaussian-spectrum}.

For comparison, a bounded neighborhood of $S=0$ gives an elementary
finite integral. Ordering the four eigenvalues and integrating the
Vandermonde polynomial yields
\begin{equation}
 \int_{[0,\varepsilon]^4}|\Delta(\lambda)|\,d^4\lambda
 =\frac{\varepsilon^{10}}{1050}.
 \label{eq:pgqc-small-cube}
\end{equation}
The power ten is the sum of four integration dimensions and the six
Vandermonde factors. The coefficient follows from
$4!\int_{0<x_1<x_2<x_3<x_4<1}\prod_{i<j}(x_j-x_i)\,d^4x=1/1050$.
For $r\ge0$, inserting $e^{-r\sum_i\lambda_i}$ bounds the integral
between $e^{-4r\varepsilon}\varepsilon^{10}/1050$ and
$\varepsilon^{10}/1050$. Even without the Vandermonde factor the
bounded integrand is integrable on this cube. A weight vanishing at
$S=0$ is therefore unnecessary for inverse-moment control and cannot
repair the negative tail by its behavior at the origin alone.

\paragraph{A different measure with explicit inverse moments.}
Consider the declared logarithmic Gaussian law
\begin{equation}
 d\nu_a(R,S)=\left(\frac a\pi\right)^5
 e^{-a\operatorname{tr}S^2}\,dS_F\,dR,\qquad a>0.
 \label{eq:pgqc-log-gaussian}
\end{equation}
It is not the pullback of the matrix Gaussian above. Relative to
matrix-entry volume its density contains $J(S)^{-1}$. This change
suppresses nearly singular configurations rather than merely renaming them.
The Euclidean construction is invariant under fixed left and right
$\mathrm{SO}(4)$ rotations. It is not, on that account, a
Lorentz-invariant probability law or a solution of the gravitational
constraints.

\begin{proposition}[Inverse moments of a logarithmic Gaussian coframe]
\label{prop:pgqc-log-moments}
For \eqref{eq:pgqc-log-gaussian} and every $r\ge0$,
\begin{equation}
 \mathbb E_{\nu_a}(\det e)^{-r}=e^{r^2/a},\qquad
 \mathbb E_{\nu_a}\|e^{-1}\|_F^r\le2^{r+5}e^{r^2/(2a)}<\infty.
 \label{eq:pgqc-moment-values}
\end{equation}
If $d\nu_{a,W}=Z_W^{-1}e^{-W}d\nu_a$, where $W\ge-C$ and
$0<Z_W<\infty$, each corresponding moment is at most
$e^C/Z_W$ times its value or bound under $\nu_a$.
\end{proposition}
\begin{proof}
The ten orthonormal matrix coordinates give the partition integral
$(\pi/a)^5$. Since $\det e=e^{\operatorname{tr}S}$, complete the square:
\begin{equation}
 -a\operatorname{tr}S^2-r\operatorname{tr}S
 =-a\operatorname{tr}\left(S+\frac r{2a}I_4\right)^2+\frac{r^2}{a}.
 \label{eq:pgqc-square-completion}
\end{equation}
Translation invariance of $dS_F$ proves the determinant formula.
Moreover $\|e^{-1}\|_F\le2e^{\|S\|_F}$ and
$r\rho\le a\rho^2/2+r^2/(2a)$. Integrating the resulting Gaussian
with precision $a/2$ rather than $a$ contributes $2^5$, giving the
second bound. Finally $e^{-W}\le e^C$ proves the assertion for the tilt.
\end{proof}

The parameter $a$ remains free: integrability holds for every $a>0$.
For example, $\mathbb E\operatorname{tr}S^2=5/a$ and
$\operatorname{Var}(\log\det e)=2/a$ offer possible calibration
relations, but do not determine their observed values. A dynamical
realization of the un-tilted law is equally explicit. If $B_s^F$ is
Brownian motion in the ten orthonormal symmetric coordinates, then
\begin{equation}
 dS_s=-2\theta a S_s\,ds+\sqrt{2\theta}\,dB_s^F,
 \qquad \theta>0,
 \label{eq:pgqc-log-ou}
\end{equation}
has invariant density proportional to $e^{-a\operatorname{tr}S^2}$.
An independent rotation diffusion with invariant Haar measure gives
\eqref{eq:pgqc-log-gaussian}. Every finite-time sample has an invertible
coframe. Here $s$ is an auxiliary diffusion parameter; its identification
with a physical clock requires further dynamics.

These estimates also explain the limit of a finite-lattice construction.
For $N_v$ vertices with marginal law \eqref{eq:pgqc-log-gaussian}, no
independence assumption is needed for the union bound
\begin{equation}
 \mathbb P\{\min_v\det e_v<\delta\}
 \le \min\left\{1,N_v\exp\left[-\frac a4
                    \left(\log\frac1\delta\right)^2\right]\right\},
 \qquad 0<\delta<1.
 \label{eq:pgqc-lattice-tail}
\end{equation}
Indeed Markov's inequality gives $N_v\delta^r e^{r^2/a}$, minimized at
$r=(a/2)\log(1/\delta)$. The bound deteriorates as $N_v$ grows.
This loss of an upper bound is not itself evidence of degeneration.
Section~\ref{subsec:sbr-resolution} compares different joint laws with
the same marginals and proves a bound for a fixed list of averaged
observations. Section~\ref{subsec:sbr-covariant} embeds the logarithmic
reference in a finite locally rotation-covariant interaction, retaining
the interaction-dependent normalization in its moment estimates.
Individual inverse moments therefore do not establish a uniform
nondegenerate continuum geometry; spatial regularity, correlations,
and regulator-uniform estimates remain necessary.

\paragraph{Finite-dimensional numerical illustration.}
Table~\ref{tab:pgqc-moments} gives synthetic values for $a=1$.
The determinant moments are exact. For the second Frobenius moment,
one can reduce the spectral integral to one-dimensional Gaussian
quadratures. Define the antisymmetric matrix, with indices $0\le i,j\le3$,
\begin{equation}
 A_{ij}(t)=\int_{x<y}(x^iy^j-y^ix^j)
 e^{-x^2-y^2}(1+t e^{-2x})(1+t e^{-2y})\,dx\,dy.
 \label{eq:pgqc-skew-moments}
\end{equation}
Expansion of the Vandermonde determinant on the ordered chamber gives
$\mathcal Z(t)=4!\operatorname{Pf}A(t)$, where
$\operatorname{Pf}A=A_{01}A_{23}-A_{02}A_{13}+A_{03}A_{12}$.
Thus $\mathcal Z(0)=3\pi/2$ and
\begin{equation}
 \mathbb E_{\nu_1}\|e^{-1}\|_F^2
 =\left.\frac{d}{dt}\log\mathcal Z(t)\right|_{t=0}
 \simeq31.1192891.
 \label{eq:pgqc-frobenius-quadrature}
\end{equation}
The substitution $x=u-v$, $y=u+v$, $v>0$, factors each polynomial
term into a full-line and a half-line Gaussian moment. The derivative
in \eqref{eq:pgqc-frobenius-quadrature} is justified by Gaussian
integrability; $\mathcal Z(t)$ is a generating polynomial near zero,
not a claim of a positive density for negative $t$.

\begin{table}[tbp]
\centering
\caption{Synthetic inverse moments for a single logarithmic Gaussian
coframe with $a=1$. The matrix-entry Gaussian has divergent values in
all four rows. Numerical values refer to the different law $\nu_1$.}
\label{tab:pgqc-moments}
\begin{tabular}{lll}
\toprule
Observable & Value under $\nu_1$ & Evaluation \\
\midrule
$(\det e)^{-1}$ & $e=2.7182818\ldots$ & Exact Gaussian integral \\
$(\det e)^{-2}$ & $e^4=54.5981500\ldots$ & Exact Gaussian integral \\
$\|e^{-1}\|_F$ & $4.92466$ & Randomized quadrature \\
$\|e^{-1}\|_F^2$ & $31.11929$ & Gaussian quadrature \\
\bottomrule
\end{tabular}
\end{table}

An independent calculation in matrix coordinates uses twelve scrambled
Sobol replicates of $2^{17}$ points each. Writing
$S=(q/2)I_4+S_0$, with $\operatorname{tr}S_0=0$,
$q\sim N(0,1/2)$ independent of $S_0$, integrates the trace exactly:
the factor for the $r$th inverse norm is $e^{r^2/16}$.
The remaining nine-dimensional calculation gives $4.9246643$ for the
first moment and $31.1112707$ for the second. Replicate-based standard
error estimates are $0.0000451$ and $0.002582$, respectively. The
second-moment difference from \eqref{eq:pgqc-frobenius-quadrature} is
$-0.0080184$, approximately $0.026\%$ or $3.1$ estimated standard errors.
The replicate estimates do not provide rigorous integration bounds.
Figure~\ref{fig:pgqc-tails} illustrates
the different negative tails responsible for the integrability change.

\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{polar_inverse_tail_comparison.pdf}
\caption{Synthetic conditional spectral slices, weighted by
$e^{-2\lambda_1}$, with the other three logarithmic singular values
fixed at $\log(1,2,3)$. Each unweighted slice is normalized to one at
$\lambda_1=-1$. The matrix-entry Gaussian grows after inverse-square
weighting toward $\lambda_1=-\infty$, whereas the logarithmic Gaussian
decays. These slices are neither marginal densities nor observational data.}
\label{fig:pgqc-tails}
\end{figure}

\subsection{Constraint reduction and quantum consistency beyond moment bounds}
\label{subsec:pgqc-quantum-criteria}

Finite inverse moments make geometric observables integrable. They do
not determine the number of propagating degrees of freedom or the sign
of a physical inner product. Those questions concern the action, its
constraints, and its quantization. A finite mechanical example separates
the constraint issue from the measure issue.

\paragraph{Second-class constraints can remove a higher-derivative mode.}
On a regular irreducible constraint stratum with $N$ canonical pairs,
$F$ independent first-class constraints and $S_c$ independent second-class
constraints, the reduced number of canonical pairs is
\begin{equation}
 N_{\mathrm{phys}}=N-F-\tfrac12 S_c.
 \label{eq:pgqc-dirac-count}
\end{equation}
Each first-class constraint removes one constraint direction and one
gauge direction. Each second-class constraint removes one phase-space
dimension. A degenerate velocity Hessian produces primary constraints,
but preservation can generate further constraints or fix multipliers.
The entire Dirac--Bergmann procedure, on a specified rank stratum, is
needed before applying \eqref{eq:pgqc-dirac-count}. The higher-derivative
scalar--tensor analysis of Langlois and Noui provides a field-theoretic
example of this distinction \cite{LangloisNoui2016Hamiltonian}.

Consider the mechanical Lagrangian, with $\omega_x,\omega_y>0$,
\begin{equation}
 L=\tfrac12(\dot q+\ddot x)^2+\tfrac12\dot x^2
   -\tfrac12\omega_x^2x^2-\tfrac12\omega_y^2(q+\dot x)^2.
 \label{eq:pgqc-degenerate-mechanics}
\end{equation}
Introduce $Q=\dot x$ and a multiplier enforcing this identity.
After eliminating the multiplier's auxiliary canonical pair, the
coordinates are $(x,Q,q)$ and
\begin{equation}
 H=\tfrac12p_q^2-\tfrac12Q^2+p_xQ
       +\tfrac12\omega_x^2x^2+\tfrac12\omega_y^2(q+Q)^2,
 \qquad \phi=p_Q-p_q=0.
 \label{eq:pgqc-degenerate-hamiltonian}
\end{equation}
The two momenta $p_Q,p_q$ coincide because the Hessian in
$(\dot Q,\dot q)$ is the rank-one matrix with every entry equal to one.
Canonical brackets give
\begin{equation}
 \chi=\{\phi,H\}=Q-p_x,
 \qquad \{\phi,\chi\}=-1,
 \qquad N_{\mathrm{phys}}=3-0-2/2=2.
 \label{eq:pgqc-second-class-pair}
\end{equation}
Preserving $\chi$ fixes the multiplier of $\phi$; it generates no gauge
freedom. On the constraint surface put $y=q+Q$. The canonical one-form
reduces to $p_x\,dx+p_q\,dy$, and the Hamiltonian becomes
\begin{equation}
 H_{\mathrm{red}}=\tfrac12(p_x^2+p_q^2
                         +\omega_x^2x^2+\omega_y^2y^2).
 \label{eq:pgqc-positive-reduced-hamiltonian}
\end{equation}
Two second-class constraints remove the extra pair and leave two stable
oscillators, although there are no first-class constraints.
For a coframe--connection action the analogous calculation must retain
the independent connection until its constraints are classified.
Elimination is justified by a map preserving the reduced symplectic
structure and dynamics, not solely by equality of expressions after
setting constraints to zero. Quantization adds domain and ordering
requirements to this classical equivalence.

\paragraph{Real characteristic speeds are not a complete evolution estimate.}
Strong hyperbolicity of a first-order reduction requires a uniformly
controlled diagonalization of its principal symbol, or an appropriate
uniformly positive symmetrizer, in addition to real characteristic
speeds. The constant system $\partial_tu=A\partial_xu$ with
\begin{equation}
 A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 e^{ikAt}=e^{ikt}\left[I+ikt
                    \begin{pmatrix}0&1\\0&0\end{pmatrix}\right]
 \label{eq:pgqc-jordan-symbol}
\end{equation}
has real eigenvalues but growth proportional to $|k|t$, precluding a
frequency-uniform estimate at the same Sobolev order. Gauge-dependent
characteristic speeds can occur in legitimate gauge evolution equations.
Their presence alone neither removes a mode nor proves a physical
instability. Gauge fixing, the constraint subsystem, principal-symbol
estimates, and boundary conditions must be considered together.

\paragraph{A vanishing physical expectation can miss an anomaly.}
Suppose provisionally that a physical subspace is represented by an
orthogonal projection $P$ in an auxiliary Hilbert space. Even vanishing
of all compressed matrix elements only states $P\mathcal A P=0$.
For example,
\begin{equation}
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 \mathcal A=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 P\mathcal A P=0,\quad \mathcal A\binom10=\binom01.
 \label{eq:pgqc-compression-example}
\end{equation}
The operator takes a physical vector outside the physical subspace.
Moreover, commutators vanish algebraically on a common constraint kernel
whenever the products exist, and an empty physical space satisfies every
such test vacuously. In refined algebraic quantization physical states
can instead be distributions, as in \eqref{eq:rrc-clock-toy}; an auxiliary
orthogonal projection onto their kernel is then not available.

A substantive sufficient estimate uses a common domain and the correct
classical structure functions. For the benchmark
\eqref{eq:rrc-classical-hh}, write, at fixed $\hbar>0$,
\begin{equation}
 \begin{aligned}
 \mathcal A_h[N,M]&=(i\hbar)^{-1}
       [\widehat H_h[N],\widehat H_h[M]]-\widehat{C[Z]}_h,\\
 \|\mathcal A_h[N,M]\psi\|_{V_0}
       &\le\epsilon_h(N,M)\|\psi\|_{V_2},
       \qquad \epsilon_h(N,M)\longrightarrow0 .
 \end{aligned}
 \label{eq:pgqc-anomaly-criterion}
\end{equation}
The ordering of $\widehat{C[Z]}_h$ must include the metric dependence
of $Z$. Comparison maps are needed when the regulated spaces differ.
Proposition~\ref{prop:rrc-product-control} supplies one sufficient product
estimate, but not these gravitational bounds. This off-shell test must
be accompanied by a nontrivial positive physical construction with the
intended classical observables. An $O(\hbar)$ remainder can describe a
semiclassical approximation; at fixed $\hbar$ it is not a vanishing
cutoff error or a proof of exact anomaly cancellation.

Group averaging has similarly specific hypotheses. Under the
Giulini--Marolf assumptions, including their $L^1$ test-space condition,
invariance under the relevant group algebra, and a nonzero averaging
form, a compatible rigging map is unique up to normalization if it exists
\cite{GiuliniMarolf1999Uniqueness}. Their integrability requirements
include the specified modularly weighted measures for nonunimodular
groups. Mere convergence of one Haar integral, or an arbitrary convergent
regularization, does not supply these hypotheses. Louko and Molgado
exhibit a convergent indefinite averaging form for the $(1,1)$ oscillator
representation; under the uniqueness hypotheses it rules out a rigging
map for their chosen test space and observable structure
\cite{LoukoMolgado2004}. This is not a universal nonexistence statement
for every quantization of that classical system. Likewise, the relational
trinity of \cite{HoehnSmithLock2021Trinity} uses particular clock--system
constraints and spectral assumptions; it is not a theorem for all
ordinary Lie-group constraints, much less the full field-dependent
gravitational algebra.

\paragraph{Higher-derivative poles, physical positivity, and effective theory.}
The BFV formulation organizes gauge constraints and their ghost sector.
It does not by itself remove every negative-residue propagating mode.
In the quadratic-gravity calculation of Bellorin, B\'orquez, and Droguett,
the stated sign choice gives a massive transverse-traceless tensor and
one scalar with negative norm, while the massive transverse vector has
positive norm \cite{BellorinBorquezDroguett2026}. These are statements
about that calculation; classifying the present model requires its own
constraint reduction and physical observables.

A fakeon prescription changes the quantization of selected poles rather
than deriving their removal from the classical constraint algebra.
Fakeons can contribute internally to tree and loop amplitudes, but are
excluded from physical asymptotic states and the corresponding unitarity
cuts. The construction uses a specified nonanalytic continuation, with
average continuation across fake thresholds
\cite{Anselmi2018Fakeons}. Its physical cutting equations sum over
physical states. It therefore does not dispense with positive physical
probabilities, nor does it supply a positive physical space for an
arbitrary mother action. It also does not preserve ordinary microscopic
causality: the one-loop gravity analysis explicitly finds a causality
violation associated with the fakeon scale
\cite{AnselmiPiva2018Microcausality}. A perturbative fakeon construction
and a reflection-positive Euclidean reconstruction impose different
conditions; neither may be inferred merely by choosing a propagator pole.

The low-energy alternative admits a simple quantitative statement.
For a Euclidean scalar polarization with
$G_\ell(p)=[p^2(1+\ell^2p^2)]^{-1}$, let
$G_\ell^{(n)}(p)=p^{-2}\sum_{j=0}^n(-\ell^2p^2)^j$. At $p^2>0$,
the finite geometric-series identity gives
\begin{equation}
 G_\ell-G_\ell^{(n)}
   =\frac{(-\ell^2p^2)^{n+1}}{p^2(1+\ell^2p^2)},\qquad
 \frac{|G_\ell-G_\ell^{(n)}|}{|G_\ell|}
   \le(\ell^2\Lambda^2)^{n+1},\quad 0<p^2\le\Lambda^2.
 \label{eq:pgqc-eft-remainder}
\end{equation}
The bound is useful when $\ell\Lambda<1$. It bounds this propagator
expansion, not an interacting amplitude without further estimates,
and not the negative part of a physical inner product. Treating
higher-derivative operators perturbatively in an effective theory avoids
using its truncated action as an exact high-energy propagator; it does
not establish a positive ultraviolet completion of that propagator.

Power counting must use the actual high-momentum behavior. For a
connected four-dimensional graph, with propagator decay $p^{-r_e}$
on internal line $e$ and $d_v$ derivatives at vertex $v$,
\begin{equation}
 D=4L+\sum_v d_v-\sum_e r_e,
 \qquad L=I-V+1.
 \label{eq:pgqc-power-counting}
\end{equation}
Two-derivative Einstein power counting gives $D=2L+2$; if all relevant
propagators decay as $p^{-4}$ and all vertices carry at most four
derivatives, it gives $D\le4$. Mixed matter and gauge sectors require
their own line and vertex counts. Neither estimate proves positive
physical spectral weights. A negative component of a gauge-fixed
auxiliary propagator also cannot alone decide physical unitarity:
positivity tests concern physical observables under the stated spectral
assumptions. Finally, a Euclidean renormalization-group fixed point does
not supply Lorentzian constraint closure, causal reconstruction, or
the physical inner product without the corresponding additional results.

\subsection{Constraint-preserving diffusions and pathwise clock readings}
\label{subsec:pgqc-constrained-diffusions}

The geometric constraint problem also appears before quantization:
noise tangent to a curved surface produces a normal It\^o drift. This
drift is fixed by the curvature of the constraint surface. Keeping it
explicit separates geometric invariance from the choice of an optimal
approximation to an unconstrained stochastic model.

For a smooth regular constraint surface $\mathcal M=\{C_A=0\}$ and
an It\^o diffusion $dZ=b\,ds+\sum_r\sigma_r\,dW^r$, It\^o's formula
gives the local invariance conditions on $\mathcal M$:
\begin{equation}
 DC_A\sigma_r=0,\qquad
 DC_A b+\tfrac12\sum_r D^2C_A[\sigma_r,\sigma_r]=0.
 \label{eq:pgqc-ito-tangency}
\end{equation}
Under smooth local existence and uniqueness assumptions, these conditions
ensure invariance up to the lifetime of the solution. They are independent
of a particular projection convention. Stratonovich, It\^o-vector and
It\^o-jet projections are all manifold-valued constructions when defined
intrinsically. Armstrong, Brigo, and Ferrucci identify different local
approximation criteria: in their setting the It\^o-vector projection
minimizes the stated leading weak error after fixing the diffusion
approximation, whereas the It\^o-jet projection minimizes the stated
mean-square error relative to the metric-projected process
\cite{ArmstrongBrigoFerrucci2024}. These criteria are distinct from
constraint preservation. A numerical constraint residual can compare
discretizations but cannot by itself choose a unique continuous projection.

On the unit sphere $\mathbb S^{d-1}$, $d\ge2$, put
$P_x=I-xx^{\mathsf T}$ and let $U$ be smooth. The intrinsic
Stratonovich diffusion and its equivalent It\^o equation are
\begin{equation}
 \begin{aligned}
 dX&=-P_X\nabla U\,ds+\sqrt{2\theta}\,P_X\circ dW,\\
 dX&=[-P_X\nabla U-\theta(d-1)X]\,ds
                      +\sqrt{2\theta}\,P_X\,dW .
 \end{aligned}
 \label{eq:pgqc-sphere-sde}
\end{equation}
Here an arbitrary smooth ambient extension of $U$ can be used; its
projected gradient on the sphere is intrinsic. For the diffusion columns
$V_r(x)=P_xe_r$, differentiation gives
$\sum_r DV_r(x)V_r(x)=-(d-1)x$ on the sphere. Therefore the
Stratonovich-to-It\^o correction is $-\theta(d-1)x$. Since
$x^{\mathsf T}P_x=0$ and $\operatorname{tr}P_x=d-1$,
\begin{equation}
 d|X|^2=
 [-2\theta(d-1)+2\theta\operatorname{tr}P_X]\,ds=0.
 \label{eq:pgqc-sphere-constraint}
\end{equation}
The generator is
$\mathcal L=\theta\Delta_{\mathbb S}-\nabla_{\mathbb S}U\cdot
\nabla_{\mathbb S}$. Integration by parts on the compact sphere gives
the invariant law $Z^{-1}e^{-U/\theta}d\operatorname{vol}_{\mathbb S}$,
and, for smooth $f,g$,
\begin{equation}
 \int f\mathcal Lg\,d\nu
 =-\theta\int\nabla_{\mathbb S}f\cdot\nabla_{\mathbb S}g\,d\nu.
 \label{eq:pgqc-sphere-gibbs}
\end{equation}
This example verifies both the constraint and the Gibbs reference.
A time-stepping rule must still be checked separately: a generic Euler
step does not preserve the sphere exactly, and geometric projection of
a step does not automatically preserve the invariant law.

Finally, a clock function $T(Z)$ has It\^o differential and quadratic
variation
\begin{equation}
 dT=(\mathcal LT)\,ds+\sum_r DT\sigma_r\,dW^r,
 \qquad [T]_s=\int_0^s\sum_r|DT\sigma_r|^2\,du.
 \label{eq:pgqc-clock-variation}
\end{equation}
A positive drift does not ensure increasing readings along individual
paths: $T_s=s+\varepsilon W_s$ fails to be monotone for every
$\varepsilon>0$. A continuous monotone path has finite variation and
zero quadratic variation. Thus monotone diffusion clocks necessarily
satisfy $DT\sigma_r=0$ almost everywhere along their paths. Together
with $\mathcal LT\ge0$, this condition is sufficient for nondecreasing
readings; a uniform positive lower bound gives strictly increasing
readings while the chart remains valid. The spacetime condition that
$dT$ is timelike, the probabilistic condition of pathwise monotonicity,
and the identification of a physical clock with an auxiliary diffusion
parameter are three separate requirements.

The finite calculations above give explicit measure, reduction, and
stochastic-invariance results. Connecting them to an interacting quantum
geometry requires a single action and measure to satisfy the complete
gravitational constraints, regulator-uniform evolution and moment
estimates, and a nontrivial positive physical quantum construction.
Those connections are additional physical and analytic requirements;
the logarithmic Gaussian example alone does not select them.

\subsection{A finite covariant extension with controlled inverse coframes}
\label{subsec:sbr-covariant}

The preceding constructions isolate three physical requirements: a coframe
must transform with the local reference frame, inverse geometric observables
must be integrable, and the time evolution must use the declared interaction.
These requirements can be satisfied together in a finite Euclidean model.
The construction below changes both the coframe representation and its
probability law. It is an extension to be matched to the original mother
branch, rather than a change of coordinates in that branch.

Take a fixed finite graph with oriented edges, a finite list of plaquettes,
and four-dimensional internal Euclidean frames. At vertex $v$, set
$e_v=R_v\exp S_v$, with $R_v\in\mathrm{SO}(4)$ and
$S_v\in\operatorname{Sym}(4)$; let $\sigma_v\in\mathbb R$.
On edge $(v,w)$ take $U_{vw}\in\mathrm{SO}(4)$.
For local rotations $L_v$, prescribe
\begin{equation}
 R_v\mapsto L_vR_v,\qquad U_{vw}\mapsto L_vU_{vw}L_w^{-1},
 \qquad S_v\mapsto S_v,\quad \sigma_v\mapsto\sigma_v.
 \label{eq:sbr-local-action}
\end{equation}
Thus $e_v-U_{vw}e_w$ transforms as $L_v(e_v-U_{vw}e_w)$.
The graph and coordinate column indices remain fixed: local internal
rotations are being restored, not arbitrary changes of spacetime coordinates.

Normalize each Haar measure and put independent logarithmic Gaussians
$\nu_a$ of \eqref{eq:pgqc-log-gaussian} on the coframes, and normalized
densities proportional to $e^{-b\sigma_v^2}$ on the scalars, with $a,b>0$.
Call the product reference measure $\nu_{a,b,h}$. For nonnegative
$\kappa,f^2,\eta$ and $\alpha\ge0$, define
\begin{align}
 W_h={}&\frac\kappa2\sum_{(v,w)}\|e_v-U_{vw}e_w\|_F^2
       +\sum_p\omega_{v(p)}k_p(U)
       +\frac{f^2}{2}\sum_{(v,w)}(\sigma_v-\sigma_w)^2,\label{eq:sbr-W}\\
 \omega_v={}&e^{-\alpha\sigma_v}
       \left(1+\eta\frac{\operatorname{tr}S_v^2}{1+\operatorname{tr}S_v^2}\right),
 \qquad k_p(U)=4-\operatorname{tr}U_p.\nonumber
\end{align}
Here $v(p)$ is a declared base vertex of each plaquette and $U_p$ is its
oriented holonomy. Since $U_p\in\mathrm{SO}(4)$, $k_p\ge0$.
All quantities in this construction are dimensionless after fixing a
coframe scale, a scalar scale, and an energy unit.

\begin{proposition}[A finite covariant Gibbs law]
\label{prop:sbr-covariant}
The law $d\mu_h=Z_h^{-1}e^{-W_h}d\nu_{a,b,h}$ is well defined,
locally $\mathrm{SO}(4)$ invariant, and has all positive inverse-coframe
moments at each vertex. More precisely, for $r>0$,
\begin{equation}
 0<Z_h\le1,\qquad
 \mathbb E_{\mu_h}(\det e_v)^{-r}\le Z_h^{-1}e^{r^2/a},\qquad
 \mathbb E_{\mu_h}\|e_v^{-1}\|_F^r
 \le Z_h^{-1}2^{r+5}e^{r^2/(2a)}.
 \label{eq:sbr-moments}
\end{equation}
On the product Riemannian configuration space, its gradient Dirichlet form
has a conservative reversible realization and only constants have zero
Dirichlet energy. It therefore has a unique invariant probability density
relative to $\mu_h$.
\end{proposition}
\begin{proof}
Every summand of $W_h$ is nonnegative and smooth. The integrand
$e^{-W_h}$ is strictly positive at every finite configuration, proving
$0<Z_h\le1$. Equation~\eqref{eq:sbr-local-action}, orthogonal invariance
of the Frobenius norm, and conjugation invariance of the plaquette trace
give invariance of $W_h$. Left invariance of Haar measure gives invariance
of the reference law. For a nonnegative observable $F$,
$\mathbb E_{\mu_h}F\le Z_h^{-1}\mathbb E_{\nu_{a,b,h}}F$.
Apply the previously calculated logarithmic Gaussian moments to obtain
\eqref{eq:sbr-moments}.

Write $\Phi_h=a\sum_v\operatorname{tr}S_v^2+b\sum_v\sigma_v^2+W_h$.
The smooth positive density proportional to $e^{-\Phi_h}$ defines the
closed gradient form
$\mathcal E_h(f,f)=\theta\int|\nabla f|^2d\mu_h$.
Choose smooth radial cutoffs in the noncompact coordinates, equal to one
on a ball of radius $R$, vanishing outside radius $2R$, and with gradient
bounded by $C/R$. They converge to one in $L^2(\mu_h)$ and their energies
are at most $\theta C^2/R^2$. Hence the constant function belongs to the
form domain with zero energy, and the associated symmetric Markov
semigroup is conservative. A function of zero energy has zero weak
gradient; connectedness and the strictly positive density imply that it
is constant. This gives irreducibility and uniqueness of the invariant
probability density. The generator on compactly supported smooth functions is
\begin{equation}
 \mathcal L_h=\theta\Delta-\theta\nabla\Phi_h\cdot\nabla,
 \qquad
 \frac{d}{dt}\left[\theta\int f_t\log f_t\,d\mu_h\right]
 =-\theta^2\int\frac{|\nabla f_t|^2}{f_t}\,d\mu_h.
 \label{eq:sbr-entropy}
\end{equation}
The identity follows by integration by parts for positive smooth densities
with finite dissipation; approximation extends the integrated inequality
to the usual finite-entropy domain.
\end{proof}

The thermodynamic content of this model is specific. The reference energy
is $E_h=\theta\Phi_h$, the chosen mobility is the identity in the specified
product metric, and its covariance is $2\theta$ times that mobility.
Equation~\eqref{eq:sbr-entropy} is therefore a free-energy balance for this
declared isothermal dynamics. Identification with measured bath entropy
still uses the heat convention and local detailed balance developed earlier.
Neither the equilibrium density alone nor local rotation invariance fixes
the mobility, the clock, or $a,b$.

There is also an exact internal constraint statement. On the cotangent
bundle, the infinitesimal site action now moves $R_v$ as well as the links.
With the moment-map convention of Proposition~\ref{prop:stm-gauss-closure},
its Gauss generator pairs the momenta with these variations:
\begin{equation}
 G[\xi]=\sum_{(v,w)}p_{U_{vw}}(\xi_vU_{vw}-U_{vw}\xi_w)
           +\sum_v p_{R_v}(\xi_vR_v).
 \label{eq:sbr-gauss}
\end{equation}
Cotangent-lift equivariance gives the same internal Lie algebra and any
invariant Hamiltonian preserves $G=0$. Omitting the second sum would
omit the coframe charge. These are internal rotation constraints on a fixed
graph; lapse and shift constraints have not been constructed here.
Moreover, the positive Euclidean action above has not been derived by
reducing the full mother group. Its matching, Lorentzian continuation,
and regulator dependence remain distinct questions. In particular,
$Z_h^{-1}$ in \eqref{eq:sbr-moments} need not be uniformly bounded as
the graph grows.

\subsection{Exact temporal normalization and the retained inertia}
\label{subsec:sbr-normalization}

A second connection concerns the time coordinate. A field-dependent
normalization repeated at each time slice can change the limiting
Hamiltonian, even when it seems harmless in a single integral. The
retained $U(1)$ mode allows this effect to be computed without an expansion
of the full field theory. Put $w=e^{-\alpha\sigma}$, $w(0)=1$, and let
$\epsilon>0$ denote the temporal spacing. The Wilson row integral is
\begin{equation}
 c_\epsilon(\sigma)=\int_{-\pi}^{\pi}
 e^{-Iw(\sigma)(1-\cos q)/\epsilon}\,dq
 =2\pi e^{-z}I_0(z),\quad z=\frac{Iw(\sigma)}\epsilon,
 \quad R_\epsilon=\frac{c_\epsilon(\sigma)}{c_\epsilon(0)}.
 \label{eq:sbr-bessel-row}
\end{equation}
$I_0$ is the modified Bessel function. To specify how this row factor
enters a transfer operator, consider the symmetric arrangement
$T_{\rm raw}=R_\epsilon^{1/2}T_{\rm norm}R_\epsilon^{1/2}$,
where each $R_\epsilon$ acts by multiplication. This is a declared
kernel arrangement; an arbitrary mother kernel need not factor this way.

\begin{proposition}[Endpoint compensation for one compact mode]
\label{prop:sbr-endpoints}
In this arrangement the exact compensating kernel multiplier is
\begin{equation}
 N_\epsilon(\sigma,\sigma')
 =R_\epsilon(\sigma)^{-1/2}R_\epsilon(\sigma')^{-1/2}.
 \label{eq:sbr-exact-compensation}
\end{equation}
Uniformly on each fixed compact scalar interval,
\begin{equation}
 \log R_\epsilon=-\tfrac12\log w
 +\frac\epsilon{8I}(w^{-1}-1)+O(\epsilon^2).
 \label{eq:sbr-row-expansion}
\end{equation}
Thus its leading endpoint multiplier is
$w(\sigma)^{1/4}w(\sigma')^{1/4}$.
\end{proposition}
\begin{proof}
Multiplication by \eqref{eq:sbr-exact-compensation} cancels the two
endpoint factors algebraically. The large-$z$ formula
$I_0(z)=e^z(2\pi z)^{-1/2}(1+1/(8z)+O(z^{-2}))$
gives \eqref{eq:sbr-row-expansion}, since $w$ is bounded above and below
on the specified interval. Taking minus one half of this logarithm gives
the quarter power at each endpoint.
\end{proof}

For a constant scalar value, the uncompensated effective contribution
$U_\epsilon=-\epsilon^{-1}\log R_\epsilon$ is
\begin{equation}
 U_\epsilon=-\frac{\alpha\sigma}{2\epsilon}
            -\frac{e^{\alpha\sigma}-1}{8I}+O(\epsilon).
 \label{eq:sbr-row-potential}
\end{equation}
A half power of $w$ at each endpoint overcompensates and leaves the
opposite divergence $+\alpha\sigma/(2\epsilon)$. A quarter power at
each endpoint cancels the divergence but leaves the finite term
$-(e^{\alpha\sigma}-1)/(8I)$. Exact compensation cancels the entire
declared row factor. For $d$ independent Gaussian kinetic coordinates
with the same scalar weight, the leading endpoint exponent is $d/4$;
with a general kinetic matrix it is the corresponding determinant factor.
The exponent must therefore be computed for the retained variables.

For example, the synthetic values $I=1$, $\alpha=0.3$, $\sigma=1$ give
the following direct Bessel evaluations. The last column concerns only
the row contribution, not the complete Hamiltonian.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$\epsilon$ & $\epsilon U_{\rm raw}$ & $\epsilon U_{1/2}$ & $U_{1/4}$\\
\hline
0.10000 & $-0.15501838$ & $0.14498162$ & $-0.05018378$\\
0.05000 & $-0.15232871$ & $0.14767129$ & $-0.04657415$\\
0.02500 & $-0.15112701$ & $0.14887299$ & $-0.04508030$\\
0.01250 & $-0.15055487$ & $0.14944513$ & $-0.04438996$\\
0.00625 & $-0.15027536$ & $0.14972464$ & $-0.04405726$\\
\hline
Limit & $-0.15$ & $0.15$ & $-0.04373235$\\
\hline
\end{tabular}
\end{center}
The corresponding numerical diagnostic is shown in Figure~\ref{fig:sbr-normalization}.
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{temporal_endpoint_normalization.pdf}
\caption{Synthetic normalization calculation for one retained compact mode.
Left: the uncompensated and half-power choices have opposite divergent
potentials. Right: quarter-power compensation leaves a finite potential,
whereas the exact Bessel ratio removes the declared row factor.}
\label{fig:sbr-normalization}
\end{figure}

Normalization does not remove the matched inertia $Iw(\sigma)$ in
\eqref{eq:stm-legendre}. Rescaling the angle by a scalar-dependent factor
would change its periodicity and introduce mixed derivatives when the
scalar moves. Nor does the factor $J(\Delta\sigma)^2/(2\epsilon)$ in a
short-time action imply a Hamiltonian inertia proportional to
$\epsilon^{-1}$: the factor $\epsilon^{-1}$ arises from integrating a
squared velocity over a time step. Temporal normalization, kinetic
matching, and spatial regulator removal are separate operations.

\subsection{Nondegeneracy at a stated observation scale}
\label{subsec:sbr-resolution}

An observation averages fields over a finite region. This gives a useful
nondegeneracy question that is weaker than controlling the smallest
coframe determinant at every regulator vertex. Fix the coordinate
reference volume used to define $D_v=\det e_v>0$, and deterministic
weights $b_{jv}\ge0$ with $\sum_v b_{jv}=1$ for $j=1,\ldots,M$.
Define $\bar D_j=\sum_v b_{jv}D_v$; these are averages of a density
relative to that fixed volume, not coordinate-independent scalars without
an observation prescription.

\begin{proposition}[Finite-resolution determinant bound]
\label{prop:sbr-resolution}
Suppose, for every $r>0$ and vertex $v$,
$\mathbb E D_v^{-r}\le C_h e^{r^2/a}$, with $C_h\ge1$.
Then, for $0<\delta<1$,
\begin{equation}
 \mathbb E\bar D_j^{-r}\le C_h e^{r^2/a},\qquad
 \mathbb P\{\min_j\bar D_j<\delta\}
 \le\min\{1,MC_h e^{-a\log^2(1/\delta)/4}\}.
 \label{eq:sbr-resolution-bound}
\end{equation}
No independence assumption is required.
\end{proposition}
\begin{proof}
Convexity of $x\mapsto x^{-r}$ gives
$\bar D_j^{-r}\le\sum_v b_{jv}D_v^{-r}$.
Markov's inequality and a union bound then give
$MC_h\delta^r e^{r^2/a}$. Its exponent
$r\log\delta+r^2/a$ is minimized at
$r=(a/2)\log(1/\delta)$, proving the assertion.
\end{proof}

For the product logarithmic law, $C_h=1$. For the interacting model of
Proposition~\ref{prop:sbr-covariant}, $C_h=Z_h^{-1}$ is available and
must be retained. If $\bar D(x)$ is also defined for continuously located
observations, assume its Lipschitz constant is at most $K_L$ outside
an event of probability $\zeta$. An $\eta$-net with $M(\eta)$ centers
then gives, for every $r>0$,
\begin{equation}
 \mathbb P\{\inf_x\bar D(x)<\delta\}
 \le\min\{1,\zeta+M(\eta)C_h(\delta+K_L\eta)^r e^{r^2/a}\}.
 \label{eq:sbr-net-bound}
\end{equation}
Indeed an observation below $\delta$ has a net center below
$\delta+K_L\eta$ on the Lipschitz event. Spatial regularity and uniform
control of $C_h$ would still have to be proved for a continuum claim.

The need for joint control can be seen without asymptotics. Under the
one-vertex logarithmic law, $\log D$ is Gaussian with variance $2/a$.
For $a=1$ and $\delta=0.1$, the one-vertex probability is approximately
$0.05174405$. For $N=10$ independent vertices the minimum falls below
$\delta$ with probability $0.41216455$; for $N=100$ the probability is
$0.99507328$. Perfectly correlated copies keep the one-vertex probability
for every $N$. The same marginals therefore do not determine the
large-graph event. A union upper bound that grows beyond one proves
neither degeneration nor nondegeneration. Finally,
$e=\operatorname{diag}(z,z^{-1},1,1)$ has determinant one while
$\|e^{-1}\|_F^2=z^2+z^{-2}+2$ diverges as $z\to\infty$.
Determinant control must be supplemented by shape control when inverse
metrics are the observable of interest.

\subsection{Equilibrium preservation does not select a physical clock}
\label{subsec:sbr-clock}

The equilibrium reference constrains admissible dynamics, but a reference
density does not determine the rate of physical evolution. This is
particularly relevant when a thermodynamic model is matched to a
field-theoretic clock. Let $\pi\propto e^{-U/\theta}$, and write the
reversible diffusion generator in fixed Euclidean coordinates as
\begin{equation}
 Lf=\theta\pi^{-1}\nabla\!\cdot(\pi\Gamma\nabla f)
 =\theta\nabla\!\cdot(\Gamma\nabla f)-\Gamma\nabla U\cdot\nabla f.
 \label{eq:sbr-clock-generator}
\end{equation}
Here $\Gamma$ is symmetric positive definite. Under the time change
$dt=r(X_s)ds$, with smooth $0<c\le r\le C$, the new generator and
stationary law are
\begin{equation}
 L_r=r^{-1}L,\qquad d\pi_r=Z_r^{-1}r\,d\pi,
 \qquad Z_r=\int r\,d\pi.
 \label{eq:sbr-clock-change}
\end{equation}
To verify stationarity, integrate $L_rf$ against $\pi_r$ and cancel $r$.
More explicitly, choose $\Gamma_r=\Gamma/r$ and
$U_r=U-\theta\log r$. The derivative of $r^{-1}$ in the divergence
term cancels the derivative of $-\theta\log r$ in the drift, leaving
$L/r$. The Dirichlet form becomes $\mathcal E_r=\mathcal E/Z_r$.
Although $U_r$ represents the new occupation density, this algebra does
not show that a mechanical energy has changed solely because a clock
has been relabelled. Physical heat and work must use the calibrated
generator and the declared bath model.

For a concrete obstruction, take
$L_a=\theta\partial_y^2-2\theta a y\partial_y$ and
$r(y)=e^{-(a'-a)y^2}$ with $a,a'>0$. The stationary density after time
change is still Gaussian, proportional to $e^{-a'y^2}$, but its diffusion
coefficient is $\theta/r(y)$ and is nonconstant if $a'\ne a$.
Thus the Gaussian Gibbs family is preserved while the constant-diffusion
Ornstein--Uhlenbeck family is not. Although this $r$ need not be bounded,
its stationary mean is finite and positive; ergodicity of the original
process gives $\int_0^s r(X_u)du\to\infty$, so the time change remains
conservative. Even a constant $r$ leaves a global clock-scale freedom.
Selecting a physical time therefore requires a dynamical matching or a
clock observable beyond membership in a Gibbs family.

\subsection{Backreaction from the same shared weight}
\label{subsec:sbr-backreaction}

The retained mechanical model now gives a quantitative test of how a
common weight affects an observable. A changing scalar changes both the
gauge kinetic energy and its restoring force. The leading frequency at
a fixed scalar value is consequently independent of that weight, while
energy exchanged with a moving scalar gives an amplitude-dependent
correction. This distinction determines which experiment the model
would require.

Write $K=K_\sigma>0$, $x=\sigma-\sigma_0$, and
$w_0=e^{-\alpha\sigma_0}$. The previous branch has $\sigma_0=0$;
a displaced reference requires an explicitly included preparation or
stabilizing potential $K(\sigma-\sigma_0)^2/2$. With
$\omega_0^2=\beta/I$ and $\Omega^2=K/J$, the exact equations are
\begin{align}
 \ddot q-\alpha\dot x\dot q+\omega_0^2\sin q&=0,\label{eq:sbr-exact-q}\\
 J\ddot x+Kx&=\alpha w_0e^{-\alpha x}
       [\beta(1-\cos q)-I\dot q^2/2].\label{eq:sbr-exact-x}
\end{align}
Their conserved energy is
\begin{equation}
 E=\tfrac12 Iw_0e^{-\alpha x}\dot q^2+\tfrac12 J\dot x^2
       +\beta w_0e^{-\alpha x}(1-\cos q)+\tfrac12 Kx^2.
 \label{eq:sbr-energy}
\end{equation}
The scalar source contains a potential contribution and a kinetic
contribution with opposite signs. Substitution of $q=A\cos\omega_0t$
gives $F\cos2\omega_0t$ to order $A^2$, where
\begin{equation}
 F=\tfrac12\alpha\beta w_0A^2,\qquad
 \Delta=K-4J\omega_0^2,\qquad B=F/\Delta.
 \label{eq:sbr-response-parameters}
\end{equation}
Its mean vanishes at this order. For $\Delta\ne0$, the periodic
particular solution is $B\cos2\omega_0t$, whereas zero scalar position
and velocity initially give
\begin{equation}
 x_a(t)=B(\cos2\omega_0t-\cos\Omega t).
 \label{eq:sbr-transient}
\end{equation}
At $\Omega=2\omega_0$, direct resonant forcing instead gives
\[
 x_a(t)=\frac{\alpha\beta w_0A^2}{8J\omega_0}\,t\sin2\omega_0t.
\]
The static denominator $K$ cannot replace $\Delta$ in an oscillatory
response, and proximity to resonance requires a different approximation.

For a smooth small-amplitude periodic branch admitting a regular expansion,
the order-$A^3$ equation for $q$ contains the fundamental forcing
$\omega_0^2A^3/8+\alpha B A\omega_0^2$.
The first term follows from $\cos^3 t=(3\cos t+\cos3t)/4$;
the second follows from
$2\sin2t\sin t=\cos t-\cos3t$ in $\alpha\dot x\dot q$.
Removing the secular fundamental term therefore gives the coefficient
\begin{equation}
 \frac{\omega-\omega_0}{\omega_0}
 =-\frac{A^2}{16}
  -\frac{\alpha^2\beta w_0 A^2}{4\Delta}+O(A^4).
 \label{eq:sbr-frequency}
\end{equation}
This coefficient calculation presumes such a regular branch and excludes
the displayed resonance. It does not establish its global existence or
a uniform remainder for arbitrary preparations. A finite-time estimate
for an explicitly prepared trajectory can, however, be proved directly.

\begin{proposition}[Finite-time response estimate]
\label{prop:sbr-finite-time}
Assume $I,J,\beta,K,w_0>0$, $\alpha\ge0$, $0<A<\pi$ and
$\Delta\ne0$. Let the exact solution start at
$(q,\dot q,x,\dot x)=(A,0,0,0)$, and set
$y_a=(A\cos\omega_0t,-A\omega_0\sin\omega_0t,x_a,\dot x_a)$.
Define $E_0=\beta w_0(1-\cos A)$ and
\begin{align}
 S_e&=\sqrt{2E_0/K},& w_-&=w_0e^{-\alpha S_e},&
 Q_e&=\arccos(1-E_0/(\beta w_-)),\nonumber\\
 V_e&=\sqrt{2E_0/(Iw_-)},&Z_e&=\sqrt{2E_0/J},&
 S_a&=2|B|,\quad Z_a=|B|(2\omega_0+\Omega).
 \label{eq:sbr-region-initial}
\end{align}
Require $E_0<2\beta w_-$ and put
\begin{align}
 Q&=\max(Q_e,A),\quad V=\max(V_e,A\omega_0),\quad S=\max(S_e,S_a),\nonumber\\
 Z&=\max(Z_e,Z_a),\qquad w_+=w_0e^{\alpha S}.
 \label{eq:sbr-region}
\end{align}
In the norm $\|y\|_E^2=\omega_0^2q^2+v^2+\Omega^2x^2+z^2$,
the exact error obeys, for every finite $t\ge0$,
\begin{equation}
 \|y(t)-y_a(t)\|_E\le\eta\frac{e^{L_Et}-1}{L_E},
 \label{eq:sbr-error-bound}
\end{equation}
with the continuous interpretation $\eta t$ if $L_E=0$, where
\begin{align}
 \eta_v&=\omega_0^2A^3/6+\alpha Z_aA\omega_0,\nonumber\\
 \eta_z&=\frac{\alpha\beta w_0}{J}
   \left[\frac{A^2}{2}(e^{\alpha S_a}-1)+e^{\alpha S_a}\frac{A^4}{24}\right],
 \qquad\eta=(\eta_v^2+\eta_z^2)^{1/2},\label{eq:sbr-residual}\\
 L_E^2&=\left(\frac{\omega_0Q^2}{2}\right)^2+(\alpha Z)^2+(\alpha V)^2
       +\left(\frac{\alpha\beta w_+Q}{J\omega_0}\right)^2\nonumber\\
 &\quad+\left(\frac{\alpha Iw_+V}{J}\right)^2
       +\left[\frac{\alpha^2w_+(\beta Q^2+IV^2)}{2J\Omega}\right]^2.
 \label{eq:sbr-Lipschitz}
\end{align}
\end{proposition}
\begin{proof}
Energy conservation gives $|x|\le S_e$, $|\dot x|\le Z_e$ and
$|\dot q|\le V_e$. A continuous trajectory from $A\in(0,\pi)$ cannot
reach either $q=\pi$ or $q=-\pi$, because its potential energy there is
at least $2\beta w_->E_0$. On this connected potential well it therefore
satisfies $|q|\le Q_e$. The approximate trajectory lies in the enlarged
box \eqref{eq:sbr-region}, so every line segment between the two
trajectories lies in that box. These bounds also prevent finite-time
escape of the exact solution.

Separate the first-order vector field as $\dot y=\mathsf Ay+N(y)$,
where $\mathsf A$ is the direct sum of the two harmonic oscillators and
\begin{equation}
 N(y)=\left(0,\alpha zv+\omega_0^2(q-\sin q),0,
 \frac{\alpha w_0e^{-\alpha x}}J[\beta(1-\cos q)-Iv^2/2]\right).
 \label{eq:sbr-nonlinearity}
\end{equation}
The linear group is an isometry in $\|\cdot\|_E$. The six possibly
nonzero entries of the weighted Jacobian of $N$ have the bounds whose
squares appear in \eqref{eq:sbr-Lipschitz}. Here one uses
$|\sin q|\le|q|$ and $1-\cos q\le q^2/2$. Their Frobenius norm
bounds the operator norm, giving a Lipschitz constant $L_E$ on the box.

Only the velocity equations have a residual at $y_a$.
The bound $|q-\sin q|\le|q|^3/6$ gives $\eta_v$.
For the scalar equation,
\begin{equation}
 \beta(1-\cos q_a)-Iv_a^2/2
 =\tfrac12\beta A^2\cos2\omega_0t+\rho(t),
 \qquad |\rho(t)|\le\beta A^4/24.
 \label{eq:sbr-source-remainder}
\end{equation}
Multiply by $e^{-\alpha x_a}$ and use
$|e^{-\alpha x_a}-1|\le e^{\alpha S_a}-1$ to obtain $\eta_z$.
Variation of constants then bounds the error by
$\int_0^t(L_E\|y(s)-y_a(s)\|_E+\eta)ds$.
Gronwall's inequality gives \eqref{eq:sbr-error-bound} because the
initial error is zero.
\end{proof}

The estimate controls a complete trajectory in fixed time units, not only
the scalar amplitude. It can be conservative over long observation windows
because it grows exponentially. A small frequency correction therefore
still needs a phase-error estimate, a sufficiently long calibrated
measurement, and detector noise below the signal. In particular,
\eqref{eq:sbr-error-bound} supplies no automatic experimental resolution.

\paragraph{Synthetic comparisons without changing the parameters.}
Fix $I=J=\beta=1$, $K=9$, $\alpha=0.3$, and $\sigma_0=0$.
For zero scalar initial data, integrate the complete equations
\eqref{eq:sbr-exact-q}--\eqref{eq:sbr-exact-x} for $T=2\pi$.
An eighth-order DOP853 calculation uses relative tolerance $2\cdot10^{-12}$,
absolute tolerance $2\cdot10^{-14}$, and maximum step $0.025$.
The table compares the largest error on 2001 equally spaced samples
with the analytic bound at $T$, which also bounds all earlier times.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$A$ & $L_E$ & Sampled maximum error & Bound at $T$\\
\hline
0.05 & 0.03015577 & $5.26033\cdot10^{-5}$ & $1.83037\cdot10^{-4}$\\
0.10 & 0.06072202 & $4.20385\cdot10^{-4}$ & $1.61928\cdot10^{-3}$\\
0.20 & 0.12368627 & $3.34897\cdot10^{-3}$ & $1.60915\cdot10^{-2}$\\
\hline
\end{tabular}
\end{center}
The maximum sampled relative energy drift is below $7.5\cdot10^{-14}$.
This is a numerical conservation check; floating-point integration is not
an interval enclosure of the exact trajectory.

A separate long-time calculation uses the same coefficients and
$(q,\dot q,x,\dot x)=(A,0,B,0)$, which matches the periodic preparation
through order $A^2$. DOP853 tolerances are $2\cdot10^{-11}$ and
$2\cdot10^{-13}$, the maximum step is $0.15$, and the duration is
$240\pi$; frequency is measured from successive peaks after $40\pi$.
For $A=0.05,0.10,0.20$, respectively, the measured frequencies are
$0.999832510370$, $0.999330165599$, and $0.997322636213$.
Equation~\eqref{eq:sbr-frequency} gives $0.999832500000$,
$0.999330000000$, and $0.997320000000$. The coefficients approach
$(1-\omega)/A^2=0.067$, whereas the frozen-scalar pendulum has leading
coefficient $1/16=0.0625$. Its exact comparator is
$\pi/[2\mathsf K(\sin^2(A/2))]$, where
$\mathsf K(m)=\int_0^{\pi/2}(1-m\sin^2u)^{-1/2}du$.
No coefficient is fitted between these comparisons. The two initial
preparations must be distinguished: the finite-time theorem above
addresses the zero-scalar preparation, not the long-time peak estimator.
The corresponding numerical diagnostic is shown in Figure~\ref{fig:sbr-response}.
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{shared_weight_response_certificate.pdf}
\caption{Synthetic shared-weight response. Left: frequencies from the
coupled equations, compared with the frozen-scalar pendulum and the
perturbative coefficient, using the same registered parameters. Right:
the zero-scalar preparation at $A=0.1$, compared with the analytic
finite-time error bound. These simulations are finite-model calculations,
not observations of a new interaction.}
\label{fig:sbr-response}
\end{figure}

\subsection{What the finite construction requires of the field theory}
\label{subsec:sbr-spectrum}

The finite results give concrete tests for an extension to fluctuating
geometry. Such an extension must identify its independent fields and
reduce their complete constrained spectrum. Up to ten broken symmetry
directions can be represented in a vierbein in suitable spontaneous
Lorentz- and diffeomorphism-breaking models
\cite{BluhmKostelecky2005}; this is not a count of ten propagating
massless particles. Gauge directions, first- and second-class constraints,
and kinetic degeneracies change the physical count. Massive negative-norm
or tachyonic modes must be tested as well as massless polarizations.
The teleparallel equivalent of general relativity is equivalent to GR
under its defining assumptions \cite{Maluf2013}; extra modes in modified
teleparallel theories cannot be assigned to TEGR itself. An independent
Palatini connection can be auxiliary. Its spectrum depends on its action
and cannot be inferred from a universal ``two plus five'' count.

Constraint closure must likewise refer to the specified generators.
Loll's lattice calculation concerns the spatial diffeomorphism commutator
in a particular construction and its small-spacing behavior
\cite{Loll1998}. It does not preclude exact finite internal Gauss closure,
and it does not supply the missing Hamiltonian and mixed brackets of
the present mother theory. If a deformed gravitational algebra is used,
its generators, structure functions, Jacobi identities, error topology,
and common continuum limit must all be specified. These requirements
cannot be replaced by the fact that a finite symmetry exists.

Finally, a local one-loop expansion cannot decide a far negative
log-coframe tail without a uniform remainder and a coercive estimate
there. Nor does a nonzero projection of a constraint onto a Hessian
nullspace establish ghost removal: the full reduced Hamiltonian and its
inner product are needed. A fakeon prescription is a distinct physical
choice involving analytic continuation and microscopic causality
\cite{Anselmi2018Fakeons,AnselmiPiva2018Microcausality}.
Discrete spatial momentum alone is not a no-go theorem for that
prescription; lattice dispersion functions can have analytic extensions
and time can remain continuous. Conversely, the present finite
construction does not implement such a prescription. The earlier
negative-residue reflection test for the unchanged higher-derivative
tensor kernel remains applicable. A positive transfer operator for the
retained compact model cannot remove that obstruction in a different
physical sector. The new finite estimates identify what can be matched
and calculated now, while leaving a precise spectral and dynamical task
for the complete theory.

\subsection{Which conservation laws are recovered}
\label{subsec:clock12-conservation}

A common variational origin is useful only if the projected equations retain
the corresponding balance laws. Three statements must be distinguished:
pathwise constancy of a quantity, constancy of its expectation, and a
balance in which resolved energy is exchanged with other fields or a bath.

Stochastic Noether theory in optimal control relates suitable contact
symmetries of a sufficiently regular HJB equation to local martingales
along optimal states \cite{DeVecchi2021}. The It\^o criterion below
tests a proposed charge; it does not construct a symmetry by itself.
Its drift cancellation must follow from the actual symmetry theorem
or from a direct calculation for the specified dynamics.

For a regular classical Lagrangian $L(q,\dot q,t)$ and an infinitesimal
configuration symmetry $\delta q=\xi(q)$ at fixed time, suppose
$\delta L=dB/dt$. On an Euler--Lagrange solution, writing
$p=\partial_{\dot q}L$ gives
\[
 \frac{d}{dt}(p\cdot\xi-B)
 =(\dot p-\partial_qL)\cdot\xi+
       \delta L-\frac{dB}{dt}=0.
\]
This is the classical Noether charge. Time translation of an autonomous
regular Lagrangian gives conservation of
$H=p\cdot\dot q-L$; spatial translation and rotation give the corresponding
momentum and angular momentum when external fields and boundaries share
those symmetries. The recovery requires an identified mechanical action
and the relevant symmetry, not only a noise coefficient tending to zero.

\begin{proposition}[Stochastic charge and pathwise criterion]
\label{prop:clock12-charge}
Let $dX_t=b\,dt+\sigma\,dW_t$ be a well-posed finite-dimensional It\^o
diffusion and $Q\in C^{1,2}$ with
$\mathbb E|Q(0,X_0)|<\infty$. Up to localization,
\[
 dQ(t,X_t)=\left(\partial_tQ+b\cdot\nabla Q+
       \tfrac12\sigma\sigma^{\mathsf T}:D^2Q\right)dt+
                  (\sigma^{\mathsf T}\nabla Q)\cdot dW_t .
\]
If the drift vanishes, $Q(t,X_t)$ is a local martingale. It is a
martingale, with constant expectation, when its stochastic integral is
square integrable and its initial value is integrable. It is pathwise
constant if both the drift and $\sigma^{\mathsf T}\nabla Q$ vanish along
the trajectories. Conversely pathwise constancy forces these two terms
to vanish almost everywhere along the trajectories.
\end{proposition}
\begin{proof}
It\^o's formula gives the decomposition. Its quadratic variation is
$\int_0^t|\sigma^{\mathsf T}\nabla Q|^2\,ds$.
A constant process has zero quadratic variation and zero finite-variation
part; uniqueness of the semimartingale decomposition gives necessity.
The zero-integrand conditions give sufficiency. Square integrability
upgrades the local stochastic integral to a true martingale.
\end{proof}

For a time-independent charge in a Stratonovich Hamiltonian realization,
$dQ=\{Q,H_0\}dt+\sum_k\{Q,H_k\}\circ dW^k$, a charge commuting with
every $H_k$, including $H_0$, is pathwise conserved. A symmetry of the
drift Hamiltonian alone is insufficient. For a time-independent
charge, a state-dependent positive clock divides $LQ$ by its rate
and the stochastic coefficient by its square root; it preserves
their vanishing when the time-change theorem applies. An explicitly
time-dependent charge requires changing the time coordinate of
the augmented process as well: replacing $Q(s,x)$ by $Q(t,x)$
without this transformation need not preserve a martingale.
A vanishing-noise limit recovers a
classical charge only if the actions, symmetries, coefficients, solutions,
and relevant moment bounds converge. Classical Noether theory is therefore
contained in a matched conservative limit, rather than in every
deterministic limit.

\begin{proposition}[A finite-time conservative limit]
\label{prop:clock12-conservative-limit}
On $\mathbb R^{2n}$ let $b_0=J\nabla H$ be globally Lipschitz, where
$J$ is the canonical symplectic matrix. Let $r_\epsilon$ and
$\sigma_\epsilon$ be uniformly bounded and globally Lipschitz
coefficients, and let $0<\epsilon\leq1$. Couple
\[
 dX^\epsilon_t=
  [b_0(X^\epsilon_t)+\epsilon r_\epsilon(X^\epsilon_t)]\,dt
       +\sqrt{\epsilon}\,\sigma_\epsilon(X^\epsilon_t)\,dW_t,
 \qquad \dot x_t=b_0(x_t).
\]
If $\mathbb E|X^\epsilon_0-x_0|^2\leq C_0\epsilon$, then for every
finite $T$ there is $C_T$ independent of $\epsilon$ such that
\[
 \mathbb E\sup_{t\leq T}|X^\epsilon_t-x_t|^2\leq C_T\epsilon.
\]
Every continuous classical conserved charge $Q$ therefore satisfies
\[
 \sup_{t\leq T}|Q(X^\epsilon_t)-Q(x_0)|\longrightarrow0
                  \quad\hbox{in probability}.
\]
Convergence of the corresponding expectations additionally requires
uniform integrability.
\end{proposition}
\begin{proof}
Write the difference as the initial error, the integral of the
$b_0$ difference, the $\epsilon r_\epsilon$ integral, and a
martingale. If the Lipschitz constant of $b_0$ is $L$ and the
coefficient bounds are $R,S$ (the latter in Hilbert--Schmidt norm),
Cauchy--Schwarz, the inequality $|\sum_{i=1}^4z_i|^2\leq4\sum_i|z_i|^2$,
and Doob's $L^2$ inequality give, for $t\leq T$,
\[
\begin{split}
 F(t)&\leq4C_0\epsilon+
 4TL^2\int_0^tF(s)\,ds+4\epsilon^2T^2R^2+16\epsilon TS^2,\\
 F(t)&=\mathbb E\sup_{v\leq t}|X^\epsilon_v-x_v|^2.
\end{split}
\]
Gronwall's inequality proves the estimate. Continuity of $Q$ and the
continuous-mapping theorem on finite-time path space give the last
assertion, since $Q(x_t)=Q(x_0)$. Uniform integrability is the extra
condition needed to pass to expectations.
\end{proof}

These assumptions describe a finite-dimensional conservative branch.
For locally Lipschitz physical forces the same estimate is first
localized; a uniform exit or moment estimate is needed to remove
the stopping time. Neither an arbitrary long-time limit nor removal
of the field regulator follows from this finite-$T$ argument.
In particular, leaving a nonzero friction term as $\epsilon\to0$
changes the limiting equation and need not preserve mechanical energy.

\subsection{A stochastic Hamiltonian example with exact conservation}

Take $X=(q,p)$, $H(X)=|X|^2/2$, and the canonical matrix
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
For a scalar Brownian motion and constant $\beta$,
\[
 dX=JX\,dt+\beta JX\circ dW
   =\left(JX-\frac{\beta^2}{2}X\right)dt+\beta JX\,dW .
\]
Both driving Hamiltonians are multiples of $H$. Directly,
\[
 LH=-\frac{\beta^2}{2}|X|^2+
          \frac{\beta^2}{2}|JX|^2=0,\qquad
 (\beta JX)\cdot\nabla H=0.
\]
Thus $H(X_t)=H(X_0)$ on every sample path. Equivalently
$X_t=\exp[J(t+\beta W_t)]X_0$ is an orthogonal rotation.
Omitting the It\^o drift correction changes the model:
for $dX=JX\,dt+\beta JX\,dW$ one instead obtains
$dH=\beta^2H\,dt$. This example identifies the precise cancellation
needed for conservation; it also shows why stochasticity alone
does not imply mechanical dissipation.

\subsection{Dissipation is compatible with a total energy balance}

Consider the isothermal Langevin momentum
$dp=-(\gamma/m)p\,dt+\sqrt{2\gamma k_BT}\,dW_t$, with
$E=p^2/(2m)$. It\^o's formula yields
\[
 dE=\left(-\gamma p^2/m^2+\gamma k_BT/m\right)dt
       +(p/m)\sqrt{2\gamma k_BT}\,dW_t .
\]
The positive trace term must accompany the random work. If heat delivered
to the reservoir is defined by the model's first-law convention,
\[
 dQ_{\rm bath}=\left(\gamma p^2/m^2-\gamma k_BT/m\right)dt
       -(p/m)\sqrt{2\gamma k_BT}\,dW_t ,
\]
then $dE+dQ_{\rm bath}=0$. At the Gibbs variance
$\mathbb E p^2=mk_BT$, the mean energy injection and friction loss
cancel. This is the open-system energy ledger under a specified bath
model, not a derivation of that bath's microscopic dynamics.

\subsection{Fluid, geometric, and gauge balances}

For an orthogonal, divergence-free Fourier--Galerkin projection on a
periodic domain, let
\[
 du_N=[-\Pi_N((u_N\cdot\nabla)u_N)+\nu\Delta u_N+f_N]\,dt
                +G_N\,dW_t .
\]
The kinetic-energy pairing gives
\[
 d\frac{\|u_N\|_2^2}{2}
 =\left[-\nu\|\nabla u_N\|_2^2+\langle f_N,u_N\rangle
              +\frac12\|G_N\|_{\rm HS}^2\right]dt
                       +\langle u_N,G_N\,dW_t\rangle .
\]
The nonlinear term vanishes because orthogonality removes $\Pi_N$
from the pairing and
$\int u_N\cdot(u_N\cdot\nabla)u_N\,dx
=\int\nabla\cdot(|u_N|^2u_N/2)\,dx=0$.
If the zero Fourier mode is included, spatial integration gives
$d\int u_N\,dx=(\int f_N\,dx)dt+\int G_N\,dW_t$.
Thus momentum is conserved pathwise when both integrated sources vanish.
If a mean-zero subspace is imposed instead, its prescribed mean is
fixed as part of the phase space. Kinetic energy is conserved in
the unforced inviscid deterministic branch; viscosity converts it
into unresolved or internal energy in a thermodynamic completion.
For a compressible smooth branch,
$\partial_t\rho+\nabla\cdot(\rho u)=0$ conserves total mass under
periodic or impermeable boundaries. A proposed projection must retain
this conservative form, or explicitly account for its mass source.

For interacting relativistic fields, diffeomorphism invariance of the
complete matched action and the on-shell matter equations give the
covariant total-stress balance. In an Einstein representation with
higher-curvature terms consistently retained or placed in an effective
stress tensor, it has the form $\nabla_\mu T_{\rm tot}^{\mu\nu}=0$.
Individual sectors can obey
$\nabla_\mu T_i^{\mu\nu}=Q_i^\nu$ with $\sum_i Q_i^\nu=0$.
Local covariant balance does not imply a globally defined conserved
energy in an arbitrary spacetime. A Killing symmetry and suitable
boundary flux conditions provide such a charge; dynamical geometries
require the corresponding boundary or asymptotic construction.
Indeed, for symmetric $T_{\rm tot}$ and a Killing field $\xi$,
\[
 \nabla_\mu(T_{\rm tot}^{\mu\nu}\xi_\nu)
 =T_{\rm tot}^{\mu\nu}\nabla_{(\mu}\xi_{\nu)}=0 .
\]
The divergence theorem then equates the charges on two spacelike
slices when the intervening boundary flux vanishes.

Likewise the matched gauge equations imply a covariant current identity
$D_\mu J^\mu=0$ on shell under the appropriate gauge symmetry.
For $D_\mu F^{\mu\nu}=g_{\rm YM}^2J^\nu$ with a constant coupling,
antisymmetry gives
$D_\nu D_\mu F^{\mu\nu}=\tfrac12[D_\nu,D_\mu]F^{\mu\nu}=0$:
the spacetime curvature contractions are symmetric--antisymmetric
contractions, and the gauge-curvature contraction is proportional
to $[F_{\nu\mu},F^{\mu\nu}]=0$. A field-dependent coupling instead
requires differentiating the full gauge displacement in its field
equation. The scalar and interaction terms cannot be dropped.
An anomaly-free quantum realization and a well-defined boundary charge
are additional requirements. The two-fluid internal-force cancellation,
MHD Lorentz exchange, and conservative GP particle balance are concrete
instances of this common bookkeeping principle. Controls, reservoirs,
and unresolved modes must appear in the balance whenever they exchange
the relevant quantity.

\subsection{What Remains Open}

Several extensions are intentionally left open rather than hidden behind formal notation:
\begin{enumerate}[label=(\roman*)]
\item deriving a unique universal microscopic stochastic law from more primitive physics;
\item proving a universal action-to-generator principle beyond specified variational classes;
\item obtaining sharp hypocoercive entropy rates for broad molecular potentials;
\item proving a physical-time moving-history coercivity theorem in a general infinite-dimensional setting;
\item obtaining a general uniform LSI for the full nonlinear infinite-dimensional 2D stochastic Navier-Stokes invariant law under colored forcing;
\item extending the framework consistently to nonisothermal, chemically reactive, quantum, relativistic, or gauge-field systems without importing unjustified analogies.
\end{enumerate}
These are research problems, not premises of the proved second-law theorem.

% =====================================================================

\subsection{One coupled realization of equilibrium and maintained heat transport}
\label{subsec:secondlaw13-joint}

The physical interpretation of an entropy inequality can be verified in a
finite model without changing its couplings between experiments. Let
\[
 H_{\rm f}(q,p)=\tfrac12p^Tp+\tfrac12q^TK_{\rm f}q,\qquad
 K_{\rm f}=
 \begin{pmatrix}2&0&-\eta_{\rm f}\\
 0&3&-0.6\eta_{\rm f}\\
 -\eta_{\rm f}&-0.6\eta_{\rm f}&5\end{pmatrix},
 \qquad |\eta_{\rm f}|<\sqrt{5/0.62}.
\]
Take unit masses, fixed dimensionless units, \(k_B=1\), and
\[
 dq=p\,dt,\qquad
 dp=(-K_{\rm f}q-\Lambda_{\rm f}p)\,dt+
        \sqrt{2\Lambda_{\rm f}\Theta_{\rm f}}\,dW,
 \quad
 \Lambda_{\rm f}=\operatorname{diag}(0.7,0.9,0.8).
\]
The three positive reservoir temperatures are the entries of
\(\Theta_{\rm f}\). The full finite proof in the mother paper
\cite{HuUnified2026} establishes a unique nondegenerate Gaussian law
from a Hurwitz drift and controllability. This is an explicit thermal
model, with supplied reservoirs and reversal \((q,p)\mapsto(q,-p)\).

The heat entering from reservoir \(i\) is
\[
 dQ_i=\gamma_i(\Theta_i-p_i^2)\,dt
       +\sqrt{2\gamma_i\Theta_i}\,p_i\,dW_i,\qquad
 dH_{\rm f}=\sum_i dQ_i .
\]
This formula follows by applying It\^o's rule to the stated energy;
its constant term is the noise injection. At stationarity,
\(\dot Q_i=\gamma_i(\Theta_i-C_{p_ip_i})\) and
\(\sum_i\dot Q_i=0\).
For the Gaussian density \(\rho_{\rm f}\), define the dissipative
momentum currents \(j_i=-\gamma_i(p_i\rho_{\rm f}
+\Theta_i\partial_{p_i}\rho_{\rm f})\).
Integration by parts gives
\[
 \sigma_{\rm f}=-\sum_i\frac{\dot Q_i}{\Theta_i}
 =\sum_i\int\frac{j_i^2}{\gamma_i\Theta_i\rho_{\rm f}}\geq0.
\]
The integration is over all positions and momenta. To check the equality,
expand the squares and use
\(\int p_i\partial_{p_i}\rho_{\rm f}=-1\).
The remaining Fisher terms sum to \(\sum_i\gamma_i\), by stationarity
of Shannon entropy. For a connected coupling graph, vanishing current
requires equal temperatures: zero currents give
\(\rho_{\rm f}=f(q)e^{-\sum_i p_i^2/(2\Theta_i)}\), while Hamiltonian
stationarity forces
\(\nabla\log f=-\Theta_{\rm f}^{-1}K_{\rm f}q\).
Its Hessian is symmetric only when temperatures coincide along every
nonzero coupling edge.

Equal temperatures therefore give a Gibbs equilibrium with zero stationary
entropy production. Unequal temperatures give maintained heat transport
with strictly positive entropy production when \(\eta_{\rm f}\ne0\).
The same mechanical energy and couplings occur in both experiments.
The difference is the supplied reservoir condition, not a reinterpretation
of every random motion as irreversible.

For synthetic generating value \(\eta_{\rm f}=0.7\), calibration at
equal temperature \(0.8\) uses the exact relation
\(\eta_{\rm f}=2C_{q_1q_3}/C_{q_3q_3}\).
Independent Gaussian calibration gives
\(\widehat\eta_{\rm f}=0.69559058\), with standard error \(0.01076504\).
Freezing this parameter predicts entropy rates
\(0.00479634,0.01558864,0.04138724\) at reservoir settings
\((1.2,0.7,0.9)\), \((1.4,0.5,0.9)\), and \((1.6,0.3,0.9)\).
Independent synthetic estimates are
\(0.00736950,0.00668704,0.04951965\); the combined first-order
standard errors are \(0.00571119,0.00573660,0.00598202\).
The weakest setting is poorly resolved at this sample size.
These are finite model comparisons, not experimental observations.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:secondlaw13-joint}.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{joint_physical_branches.pdf}
\caption{One fixed coupling connects covariance relaxation, reservoir
entropy production and a retarded interaction. Error bars are
\(1.96\) combined asymptotic standard errors from independent synthetic
calibration and target samples. The lower panel retains the memory
generated by eliminating the mediator.}
\label{fig:secondlaw13-joint}
\end{figure}

\subsection{A dimension-independent decay rate with a non-tight equilibrium family}
\label{subsec:secondlaw13-ultraviolet}

An additional condition is needed to transfer the finite theorem to a
continuum. The energy and volume conditions used in the finite thermal
model are also central to \cite{WangBraunstein2026}. Let
\(u\in\mathbb R^N\), and suppose
\[
 du=(-\nu A_Nu-B_N(u))dt+\sqrt{2\nu\Theta A_N}\,dW,\quad
 A_N\succeq\lambda_1I,\quad
 u\cdot B_N(u)=0,\quad\operatorname{div}B_N=0 .
\]
At fixed \(N\), smooth locally Lipschitz coefficients and the energy
estimate give nonexplosion; nondegenerate noise gives the usual local
elliptic smoothing. The invariant Gaussian is
\(\pi_N=N(0,\Theta I_N)\), since
\(\operatorname{div}(B_N\pi_N)=0\).
The nonlinear contribution to the derivative of
\(D(\rho\Vert\pi_N)\) is zero, and Gaussian logarithmic Sobolev gives
\[
 D(\rho_t\Vert\pi_N)\leq
       e^{-2\nu\lambda_1t}D(\rho_0\Vert\pi_N).
\]
In detail, dissipation is
\(\nu\Theta\int\rho|\nabla\log(\rho/\pi_N)|_{A_N}^2\);
the Gaussian inequality is
\(D(\rho\Vert\pi_N)\leq
\frac{\Theta}{2}\int\rho|\nabla\log(\rho/\pi_N)|^2\).
Their combination proves the displayed rate without an \(N\)-dependent
constant.

However, for every fixed energy radius \(R\),
\[
 \pi_N\{|u|^2\leq R\}
 =\mathbb P\{\chi_N^2\leq R/\Theta\}\longrightarrow0.
\]
This follows from \(\mathbb E\chi_N^2=N\) and
\(\operatorname{Var}(\chi_N^2)=2N\).
Compact sets in the energy Hilbert space are bounded, so the orthogonally
embedded family \(\pi_N\) is not tight in that space. A uniform relaxation
rate is not a uniform energy bound. A different forcing covariance,
temperature scaling or distribution-valued state space may give a
different limit, but its invariant measure and thermodynamic interpretation
must be established anew. This finite example exposes the additional
compactness requirement without asserting a universal continuum second law.

\section{Cross-sector response and independent validation}
\label{sec:empirical-data-protocol}

A common origin becomes predictive when its reduction maps constrain
observables that have not been used to select the model. This section
specifies that requirement at a finite regulator. It distinguishes a
calculation within a specified model from a derivation of that model's
physical coefficients. In particular, eliminating unresolved variables
usually introduces memory; the resulting static stiffness is not by itself
a Kerr propagation operator.

\subsection{Shared hypotheses, parameters, and observable consequences}
\label{sec:five-point-status-ledger}

A shared reduction starts from one specified state space, action, residual
metric, mobility, path cost, reference law, and projection. Its consequences
depend on matching the action, generator, covariance, boundaries, and clock
in the physical branch. The curvature-sourced scalar response provides one
example: its massless charge relation uses the topological result of Prabhu
and Stein \cite{PrabhuStein2018}, while the common-weight hypothesis relates
its coefficient to coefficients in the other retained terms.

The numerical weights, invariant-form normalizations, physical projections,
scalar mass, and constitutive maps are supplied or independently matched
data unless a separate selection argument determines them. In particular,
\((S,\theta,M)\mapsto(aS,a\theta,M/a)\), \(a>0\), leaves the finite diffusion
law unchanged. Uniqueness of a stationary response for fixed coefficients
does not remove this freedom. The following identifiability calculation
determines precisely which observations are unchanged by that scaling.

The stationary scalar boundary problem and cross stress determine part of
the gravitational reduction. Tensor resonance coefficients
\(C_{\ell m}(a/M)\) additionally require the coupled metric calculation.
A non-vacuum accretion observable \(D(a/M,\dot M,\ldots)\) requires its
transport and radiation map. The Kerr companion supplies selected leading
tensor coefficients on an explicitly matched massless vacuum branch by
normalizing published coupled spectral results. This does not evaluate
the general massive tensor response. A separate massive zero-spin
calculation now supplies the local surface-flux response of a prescribed
steady test thin disc, including the leading conformal matter contribution.
It does not supply a rotating radiative accretion flow or a detector map.
For a strictly positive scalar mass, a separate coercive stationary
problem gives a unique finite-energy weak scalar response and a
residual-controlled numerical susceptibility. Its shared-weight amplitude
still needs an independently constrained curvature scale; calibrating
the elementary force strength and scalar mass alone leaves that scale free.
Their use in prediction requires a parameter vector fixed from
independent calibration, followed by propagation of source, instrument,
and model uncertainty.

Numerical refinement and symbolic residuals test the specified equations.
An observational comparison instead uses the full forward map and the
held-out protocol in Section~\ref{sec:frozen-observation-protocol}.
GWOSC strain, NICER timing and spectra, and EHT interferometry require
their respective instrument likelihoods; JHTDB supplies numerical
fluid data. Access to those products alone establishes neither a fit
nor a common-parameter validation.

\subsection{Identifiability theorem for the present mother data}
\label{sec:identifiability-no-go}

The coupling question can be settled rigorously at the level of the present
finite diffusion data.  Let \(\mathscr L_{S,\theta,M,c}\) denote the law of
\[
 \dd X_t=\bigl[-M\nabla S+\theta\,\operatorname{div}M+c\bigr](X_t)\,\dd t
             +\sqrt{2\theta M}\,\dd W_t ,
\]
with fixed domain, reference measure, boundary condition, and a unique
martingale problem.  For every \(a>0\), define
\[
 T_a(S,\theta,M,c)=(aS,a\theta,M/a,c).
\]
Then
\[
 -\frac{M}{a}\nabla(aS)+a\theta\,\operatorname{div}(M/a)+c
 =-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 2(a\theta)(M/a)=2\theta M .
\]
The Gibbs exponent is also unchanged:
\((aS)/(a\theta)=S/\theta\).  Hence
\[
 \mathscr L_{T_a(S,\theta,M,c)}
 =\mathscr L_{S,\theta,M,c}
\]
for every path observable defined in the declared physical time.  The map
from these coefficients to the state-path law is therefore non-injective.
No estimator based only on that law can distinguish two points on this
normalization orbit. In particular, its likelihood cannot select the
absolute normalization without independent thermodynamic calibration.
An HJB value or a Noether charge is a law-only statistic only after its
cost and observable definitions have also been fixed. For example, the
same uncontrolled state process with running costs \(1\) and \(a\),
zero terminal cost, and horizon \(T\) has values \(T-t\) and \(a(T-t)\).
Thus equality of state-path laws alone does not imply equality of
externally normalized costs or charges.

There is a second obstruction after this normalization is fixed.  For a
direct sum of \(r\) compact simple ideals, every invariant positive form has
\[
 h=\sum_{i=1}^{r} c_i h_i,\qquad c_i>0 .
\]
One linear trace normalization removes at most one degree of freedom; the
admissible coefficient set still has local dimension \(r-1\).  The matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
give an elementary finite counterfamily with distinct cross-couplings,
strict positivity, normalizable Gibbs laws, and well-posed linear
diffusions.  Thus positivity, Gibbs invariance, finite HJB well-posedness,
and stochastic symmetry identities do not imply unique relative couplings.

The first calculation establishes non-identifiability of absolute
normalization from the state-path law. The second establishes that
positivity, invariance, and well-posedness do not select the relative
couplings. These are different conclusions. Once the normalization orbit
has been quotiented out, a relative coupling can still be identifiable
from data. For example, the diffusion with drift \(-H_hx\) and covariance
\(2\theta I\) has stationary covariance
\[
 C_h=\frac{\theta}{1-h^2}
     \begin{pmatrix}1&-h\\-h&1\end{pmatrix},
 \qquad h=-\frac{(C_h)_{12}}{(C_h)_{11}}.
\]
Thus its exact stationary law determines \(h\), even when the common
variance scale is unknown. This identification does not derive the value
of \(h\) from positivity or invariance.
One route to an independently selected coupling is a functional
\(F_{\rm sel}\) on the physical quotient with the existence and strictness
properties stated below. It is a sufficient route, not the only possible
selection mechanism. Introducing such a functional to reproduce a desired
value adds model data rather than deriving it from the existing Gibbs,
HJB, or Noether conditions.

The scaling calculation exhibits a nontrivial equivalence orbit of the
coefficient-to-law map; it does not classify its entire kernel. The relative
weight example separately disproves selection from positivity and invariance
alone. Additional measurements can distinguish relative weights, but they
do not turn those weights into deductions of the original premises.
\subsection{Conditional coupling-selection theorem}
\label{sec:conditional-coupling-selection}

The normalization obstruction does not prevent a conditional selection
theorem once the missing physical data are supplied. Let \(\Theta\) be the admissible
parameter space and let \(\sim\) identify gauge, normalization, and
operationally indistinguishable descriptions.  Assume that the quotient
\(\Theta/\!\sim\) carries the declared topology and that the energy,
temperature, and physical-time units have been fixed independently.  Suppose
the mother model derives a functional
\[
 F_{\rm sel}:\Theta/\!\sim\ \longrightarrow\mathbb R\cup\{+\infty\}
\]
\begin{theorem}[Conditional unique-coupling selection]
\label{thm:conditional-coupling-selection}
Assume that the quotient has a fixed metrizable realization, that
\(F_{\rm sel}\) is proper, bounded below, and lower semicontinuous, and
that every finite sublevel set is compact. For uniqueness, assume either
that its effective domain is identified with a convex subset of a real
vector space on which it is strictly convex, or that an explicitly
identified candidate \(\vartheta_0\) satisfies
\(F_{\rm sel}(\vartheta)-F_{\rm sel}(\vartheta_0)\ge\delta>0\)
for every other admissible class. In the latter case the gap must be
established by a separate calculation. Then there is
one and only one equivalence class
\[
 \vartheta_* = \operatorname*{arg\,min}_{\vartheta\in\Theta/\!\sim}
 F_{\rm sel}(\vartheta).
\]
\end{theorem}
\begin{proof}
A minimizing sequence is eventually contained in a compact sublevel set and
therefore has a convergent subsequence; lower semicontinuity attains the
infimum.  If two distinct minimizers existed, strict convexity would make
the value at their midpoint strictly smaller. In the strict-gap case the
strict gap gives the same contradiction.  The selected representative is
unique only if an additional gauge or normalization convention selects
exactly one representative of that equivalence class.
\end{proof}

This theorem is conditional.  It becomes a deduction of the mother model
only if the displayed \(F_{\rm sel}\), the quotient, the units, and the
coercivity/strictness estimates are derived independently from that model.
Adding \(F_{\rm sel}\) solely to obtain a preferred numerical coupling would
instead add a new physical postulate. The normalization obstruction and
the failure of positivity alone to select relative weights remain in force;
neither excludes identification from additional observations.

\subsection{Declared mother-cost selection principle}
\label{sec:declared-selection-principle}

To turn the conditional selection theorem into a testable model extension, we
declare the following additional principle explicitly.  After fixing the
energy, temperature, and physical-time units and passing to
\(\Theta/\!\sim\), let \(\pi_\vartheta\) denote the stationary law of the
specified regulated generator whenever it exists.  For a dimensionless joint
residual \(q_\vartheta\) and a fixed positive residual metric
\(\mathsf H_{\rm ref}\), define
\[
 \Phi_{\kappa}(q)=
 \begin{cases}
 (e^{\kappa q}-1-\kappa q)/\kappa^2,&\kappa\ne0,\\[2pt]
 q^2/2,&\kappa=0,
 \end{cases}
 \qquad \Phi_\kappa(q)\ge0,
\]
and
\[
 F_{\rm sel}([\vartheta])
 :=\limsup_{T\to\infty}\frac1T
   \mathbb E_{\pi_\vartheta}\!\left[
   \int_0^T\!
   \left\{\frac12 R_\vartheta^{\mathsf T}
          \mathsf H_{\rm ref}^{-1}R_\vartheta
        +\eta_{\rm sel}\Phi_{\kappa_{\rm risk}}
          (q_\vartheta)\right\}\dd t\right].
\]
Here \(\eta_{\rm sel}\ge0\) is a separately declared dimensionless
penalty weight, and \(\kappa_{\rm risk}\ge0\) is the dimensionless risk
parameter. Neither symbol redefines the original exponential-cost
coefficient \(\kappa_{\rm cost}\). The residual metric, residuals, and
score must descend to the quotient; otherwise the minimization is not a
well-defined operation on physical equivalence classes. The
\emph{mother-cost selection principle} (SP) chooses the equivalence class
that minimizes this dimensionless long-time cost, subject to the exact
positivity, conservation, gauge, parity, and generator-matching constraints.
The subtraction \(1+\kappa q\) makes the risk term continuous at
\(\kappa=0\); no sign or convexity claim is made for a dimensional \(q\)
before its normalization is declared.

SP is a new, explicitly declared physical postulate unless a microscopic
derivation of this stationary score from the mother action is supplied.
Consequently the conditional theorem above proves uniqueness only when SP's
functional is independently shown to be lower semicontinuous, coercive, and
strictly convex (or separated by a certified discrete gap) on the quotient.
The finite construction below tests SP directly. These analytic properties
and a unique numerical physical coupling have not been established for the
full continuum theory.
\subsubsection{Stationary averaging, integrability, and parameter sensitivity}
\label{sec:selection-score-analysis}

Let \(c_\vartheta(x)\) denote the nonnegative integrand in SP, with
\(\mathsf H_{\rm ref}>0\) and \(\eta_{\rm sel}\ge0\). For a stationary
initial law, Tonelli's theorem gives, for every \(T>0\),
\[
 \frac1T\mathbb E_{\pi_\vartheta}
       \int_0^T c_\vartheta(X_t)\,\dd t
 =\int c_\vartheta\,\dd\pi_\vartheta.
\]
Thus the stated long-time score is exactly a one-time stationary
expectation, including the possibility of the value \(+\infty\). No
ergodic theorem is needed for this equality. Almost-sure estimation from
a single trajectory additionally requires ergodicity and integrability.
For positive risk, finite polynomial moments do not suffice: the score
requires the relevant exponential moment. For example, if a residual
is quartic in a nondegenerate Gaussian state, its positive exponential
moment is generally infinite. A nonempty finite-score domain must be
established before applying the selection theorem.

This stationary expectation must also be distinguished from the path
cumulant rate
\[
 \Lambda_\vartheta(k)
 =\lim_{T\to\infty}T^{-1}\log
   \mathbb E\exp\!\left(k\int_0^T c_\vartheta(X_t)\,\dd t\right).
\]
SP, as defined above, is not this cumulant rate or a path relative entropy.
The two functions have different integrability and spectral requirements.
Calling the stationary penalty informational does not identify it with
a Girsanov likelihood or a large-deviation rate function.

A useful conditional existence result is elementary. Suppose the parameter
quotient is represented by a compact metric space \(K\), the state space
is fixed and Polish, \(\vartheta\mapsto\pi_\vartheta\) is weakly
continuous, and the continuous costs \(c_\vartheta\) converge uniformly
on compact state sets as the parameter converges. Suppose also that the
stationary laws are uniformly tight and the costs are uniformly integrable
under these laws. Truncation to a compact set followed by bounded continuous
convergence shows that \(\pi_\vartheta(c_\vartheta)\) is continuous.
Compactness then gives a minimum. For unbounded costs, the tail estimate
is an essential part of this argument. These conditions give existence;
they do not give strict convexity or uniqueness.

Even strict convexity of the integrand in the parameter need not survive
averaging against a parameter-dependent law. To see this, let
\[
 \dd X_t=-[X_t-(v+\sin v)]\,\dd t+\sqrt2\,\dd W_t,
 \qquad c_v(x)=(v-x)^2,\qquad v\in[-\pi,\pi].
\]
The unique stationary law is \(N(v+\sin v,1)\). Although
\(\partial_v^2 c_v(x)=2\), its averaged score is
\(F(v)=1+\sin^2v\), with three minimizers at \(-\pi,0,\pi\).
This is a counterexample to inferring uniqueness of the selection score
from convexity of the residual penalty alone.

For a differentiable stationary family, the missing derivative can be
computed. Assume that differentiation under stationary integration is
justified and that the centered Poisson problem has a solution in a
common generator domain:
\[
 \mathcal L_\vartheta u_\vartheta
       =c_\vartheta-F(\vartheta),\qquad
 \pi_\vartheta(u_\vartheta)=0.
\]
Differentiating \(\pi_\vartheta\mathcal L_\vartheta=0\), and using
\(\partial_i\pi_\vartheta(1)=0\), gives
\[
 \partial_i F
 =\pi_\vartheta(\partial_i c_\vartheta)
   -\pi_\vartheta((\partial_i\mathcal L_\vartheta)u_\vartheta).
\]
The second term is the stationary-law response. Omitting it generally
changes both the stationary point and the Hessian. A strong-convexity
certificate therefore concerns the complete derivative, in the tangent
directions of the constrained quotient.

There is also a temporal identifiability limitation. If different
circulation drifts preserve the same \(\pi_\vartheta\), and if
\(c_\vartheta\) does not depend on those drifts, SP gives them the same
score. For an isotropic Gaussian law, the diffusions with drift
\(-x+\omega Jx\), \(J^{\mathsf T}=-J\), illustrate this freedom.
Choosing a stationary distribution alone therefore does not select a
nonzero stationary current or an arrow of time. Those require the
generator, parity convention, and appropriate path observables.

\subsubsection{A selection problem solved without an assumed convexity claim}
\label{sec:explicit-sp-example}

The following finite example tests what the new principle actually selects.
Fix the noise scale \(\theta>0\), the reference residual metric
\(\mathsf H_{\rm ref}=I\), and all units. Let
\[
 H_g=\begin{pmatrix}1&g\\g&1\end{pmatrix},\qquad
 \dd X_t=-H_gX_t\,\dd t+\sqrt{2\theta}\,\dd W_t,
 \qquad |g|<1.
\]
The solution is a Gaussian Ornstein--Uhlenbeck process. Since the drift
eigenvalues are \(1\pm g>0\), its invariant law is uniquely
\(\pi_g=N(0,\theta H_g^{-1})\), and its mean and covariance converge
to that law. Declare the residual
\(R_g=gJX\), where \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and put \(q_g=|R_g|^2/2=g^2|X|^2/2\). These residual choices are
additional model data; they are not consequences of invariance.
Orthogonal diagonalization gives independent coordinates with variances
\(\theta/(1+g)\) and \(\theta/(1-g)\). Hence
\[
 m_g:=\mathbb E_{\pi_g}q_g=\frac{\theta g^2}{1-g^2},\qquad
 M_g(k):=\mathbb E_{\pi_g}e^{kq_g}
 =\prod_{\sigma\in\{-1,1\}}
       \left(1-\frac{k\theta g^2}{1+\sigma g}\right)^{-1/2}.
\]
For \(k>0\), the last expression is finite exactly when
\(k\theta g^2<1-|g|\). The score is therefore
\[
 F(g)=m_g+\frac{\eta_{\rm sel}}{k^2}
             [M_g(k)-1-km_g]
\]
on this finite-moment domain. With positive \(\eta_{\rm sel}\), it is
\(+\infty\) outside the domain. If \(\eta_{\rm sel}=0\), the risk
term is absent rather than interpreted as \(0\cdot\infty\).
At \(k=0\), Gaussian fourth moments instead give
\[
 F(g)=\frac{\theta g^2}{1-g^2}
       +\frac{\eta_{\rm sel}\theta^2g^4(2+g^2)}{2(1-g^2)^2}.
\]
These expressions follow directly by integrating the two Gaussian
marginals; they do not use fitted coefficients.

\begin{proposition}[A unique but vanishing cross coupling]
For the displayed residual model, \(g_*=0\) is the unique global
minimizer of SP for \(\theta>0\), \(\eta_{\rm sel}\ge0\), and
\(k\ge0\), with the finite-score convention above.
\end{proposition}
\begin{proof}
The inequality \(e^z\ge1+z\) makes the risk contribution nonnegative.
At \(g=0\), the residual vanishes identically, so \(F(0)=0\).
At any \(g\ne0\) in the finite-score domain,
\(F(g)\ge m_g>0\). Infinite scores cannot minimize it. This proves
global uniqueness without an unverified global Hessian condition.
\end{proof}

For \((\theta,k,\eta_{\rm sel})=(0.7,0.5,0.3)\), the computed scores
at \(g=(0,0.2,0.5,0.7)\) are respectively
\(0\), \(0.0294309860515\), \(0.254795800047\), and
\(1.00268822460\). Independent Gaussian quadrature agrees with the
closed exponential moments to less than \(10^{-12}\) in these cases.
This is a numerical check of the finite example, not a measurement of
a physical coupling. At zero noise the attracting stationary law is
\(\delta_0\) for every \(g\), and every score vanishes. Thus uniqueness
in this example is not uniform in the zero-noise limit. A nonzero
selected physical coupling needs independently justified competing terms
or constraints; it cannot be inferred from the name of the selection
principle.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:finite-selection-score}.
\begin{figure}[htbp]
\centering
\includegraphics[width=.8\linewidth]{selection_score.pdf}
\caption{The exactly specified Gaussian selection example at
\(\theta=0.7\), \(\kappa_{\rm risk}=0.5\), and
\(\eta_{\rm sel}=0.3\). The risk penalty increases the cost away from
zero, while the minimum is already fixed by the declared quadratic
residual. The curve is a finite-model computation.}
\label{fig:finite-selection-score}
\end{figure}

\subsection{Perturbative tensor response and observable matching}
\label{sec:kerr-completion-certificate}

For the matched action used in the Kerr branch, a consistent tensor prediction
requires the following background and perturbation equations. Let \(h^{(2)}\) solve
\[
 M_{\rm P}^{2}\,\delta G_{ab}^{\rm K}[h^{(2)}]
   =T^{\varphi}_{ab}[\varphi_1]+T^{\rm int}_{ab}[\varphi_1]
\]
with a specified gauge, regular future-horizon data, fixed asymptotic mass
and spin, and no unlisted homogeneous perturbation.  Let
\(\Pi_{\rm phys}\) be the corresponding constraint and gauge projection and
\(G_{\rm K}^{\rm stat}\) an inverse, on the chosen stationary source and
solution spaces, of \(M_{\rm P}^2\delta G^{\rm K}\) after those zero modes
are removed. Existence of this inverse is an additional analytic hypothesis;
it is not supplied by the scalar boundary problem. The first
backreaction is then
\[
 h^{(2)}=G_{\rm K}^{\rm stat}\Pi_{\rm phys}
       \bigl(T^{\varphi}[\varphi_1]+T^{\rm int}[\varphi_1]\bigr).
\]
After differentiating the complete operator, including the background
change, direct metric terms, scalar-mediated term, and the boundary domain,
the first nonzero resonant correction must have the form
\[
\begin{aligned}
 \mathcal N_{\ell m}
 &:=
 \bigl\langle v_{\ell m},
   \bigl(\mathcal L_{\rm direct}^{[p]}
        +\mathcal L_{\rm bg}^{[p]}[h^{(2)}]
        +\mathcal L_{\rm scalar}^{[p]}\bigr)u_{\ell m}
   \bigr\rangle,\\
 C_{\ell m}
 &:=-\frac{\mathcal N_{\ell m}}
 {\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}u_{\ell m}\rangle},
\qquad
 M\Delta\omega_{\ell m}
 =\varepsilon^{p}C_{\ell m}+o(\varepsilon^p).
\end{aligned}
\]
The stationary correction is an argument of the background-dependent
operator; that operator acts on the oscillating right mode, not on the
stationary correction itself. The left and right resonant states, their bilinear pairing, the boundary
variation, and the order \(p\) must all be supplied.  A scalar profile,
static Schur complement, or mass--spin diffusion does not determine these
objects. A reliable computation requires that (i) the coupled
boundary-value solve converges under radial and angular refinement, (ii) the
constraint residual converges in the same gauge, (iii) the result is
invariant under an allowed gauge change, and (iv) the same frozen
\(\vartheta_\ast\) is used in every held-out observable.

For an accretion observable, the response requires the
non-vacuum equations
\[
 \nabla_aT_{\rm total}^{ab}=0,\qquad
 T_{\rm total}=T_{\rm fluid}+T_{\rm EM}+T_{\rm rad}+T_{\rm cross},
\]
an equation of state and closure, radiation transport, boundary and initial
data, and an instrument map. For nonzero reference observable
\(\mathcal D_0\), define its dimensionless leading response at a declared
positive integer order \(q_D\) by
\[
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon^{q_D}D+o(\varepsilon^{q_D})].
\]
All lower derivatives must vanish if \(q_D>1\); a vanishing linear
derivative is not evidence for the absence of a quadratic signal.
The coefficient is determined only after those equations are solved with
the same frozen \(\vartheta_\ast\). It cannot be recovered from
\(T_{\rm cross}^{ab}\) alone.

\subsection{Frozen-parameter validation is a reproducible procedure}
\label{sec:frozen-validation-acceptance}

The no-refit claim is accepted only if the following sequence is recorded:
\begin{enumerate}
\item Freeze the action, regulator, units, clock, projection, and nuisance
parameterization.
\item Select \(\vartheta_\ast\) using only
\(\mathcal D_{\rm cal}\) and exact structural constraints.
\item Publish hashes of source code, input data, and the frozen parameter
file.
\item Open the held-out data only after the preceding steps.
\item Evaluate the complete forward map and likelihood without refitting
\(\vartheta_\ast\).
\item Report uncertainty, model discrepancy, nuisance treatment, baseline
comparison, and a predeclared decision rule.
\end{enumerate}
Application to the gravitational branch requires independently calibrated
\(\lambda_3,m_\varphi\), the backreacted tensor waveform, and the complete
accretion forward map. Those physical inputs and calculations remain
necessary before this procedure yields an observational test.

\subsection{Parameter definitions and selection}
\label{sec:parameter-registry-cross-operator}

For every coefficient, the model record must specify its defining equation,
units, regulator and renormalization scale, physical clock, admissible range,
and origin: prescribed, derived, or independently calibrated. In particular,
the following symbols have different meanings:
\begin{center}
\small
\begin{tabular}{p{.15\linewidth}p{.37\linewidth}p{.37\linewidth}}
\hline
Symbol & Definition & Present role\\
\hline
\(\kappa_{\rm cost}\) & Coefficient multiplying the residual cost in an exponential &
Input; \(\kappa_{\rm cost}q\) must be dimensionless\\
\(\kappa_P\) & Coefficient of the declared curvature term &
Branch coefficient, with units fixed by the action convention\\
\(\kappa_H\) & Surface gravity of the normalized horizon generator &
Derived geometric quantity, not a universal coupling\\
\(\kappa_{\rm trap}\) & Stiffness in a specified physical displacement coordinate &
Local experimental coefficient\\
\(\bar\kappa\) & Normalized common perturbation parameter &
Requires an independent selection or calibration map\\
\(\eta_{\rm sel}\) & Weight of the additional stationary selection penalty &
New SP input; not selected by naming the score\\
\(\kappa_{\rm risk}\) & Exponent parameter in \(\Phi_\kappa(q)\) &
New dimensionless SP input; requires exponential integrability\\
\hline
\end{tabular}
\end{center}
This list distinguishes the original five symbols and the two SP inputs; it does not
identify them. The rest of the record includes the energy coefficients,
mobility, covariance, observation maps, reference measure, boundary data,
and clock. Derived quantities such as \(\kappa_H(M,a)\) are not counted
again as free coordinates. A function-valued coefficient requires either a
fixed function or a declared finite basis, not an unrecorded fit.

A unique minimizer for a fixed cost is not a unique physical parent theory.
For example, all matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
define strictly positive quadratic energies and well-posed reversible
diffusions with identity mobility and normalizable Gibbs laws. Their
cross-couplings differ. Thus positivity, Gibbs invariance, and well-posedness
alone do not select a common weight. Additional symmetry or variational
restrictions must actually eliminate this freedom.

A sufficient finite-dimensional selection theorem would specify a convex
admissible coefficient set and an independently fixed, coercive, strictly
convex objective on it. Existence and strict convexity would then give a
unique minimizer within that class. Gauge-equivalent representations must
first be quotiented out. Selection of a physical projection requires, in
addition, its operational definition and generator-matching identity.
These hypotheses have not been established for all physical couplings and
all projections of the unified field programme.

There is an exact normalization freedom even before physical selection.
For any positive constant \(a\), the simultaneous replacement
\[
 (S_r,\theta,M_r)\longmapsto(aS_r,a\theta,M_r/a)
\]
leaves \(S_r/\theta\), the drift
\(-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\), and the
covariance \(2\theta M_r\) unchanged, with the same reference measure,
domain, and \(c_r\). The same conclusion holds for a weighted
divergence. Thus it leaves the state-path law unchanged whenever the
martingale problem is unique. Absolute energy and temperature units,
or independently measured thermodynamic responses, can fix this
normalization; the state trajectory alone cannot. This is a redundancy
of this diffusion identification, not a statement that every
independently defined control cost is invariant.

Nor does removing this normalization fix all relative weights. For a
direct sum of \(r\) compact simple ideals, invariant positive forms
can have \(r\) independent positive coefficients. One trace
normalization leaves an \((r-1)\)-dimensional open simplex. Minimizing
over the fields does not vary these external coefficients. A penalty
favoring equal coefficients would be additional model data unless
derived from a stated microscopic selection problem.

\subsection{Constrained linearization and exact elimination}
\label{sec:cross-constrained-linearization}

All matrices below are expressed in fixed physical coordinates after
constraint reduction. If constraints \(G_j(Y)=0\) are imposed before
linearization, the energy Hessian on an orthonormal tangent basis \(Q\) at
a constrained critical point is
\[
 H_*=
 Q^{\mathsf T}\left(D^2 S_r+
       \sum_j\lambda_j D^2G_j\right)Q,
 \qquad \nabla S_r+\sum_j\lambda_j\nabla G_j=0.
\]
It is generally not the unrestricted Hessian. A nonlinear state reduction
also contributes an It\^o drift correction. Those terms, the transformed
reference measure, and boundary conditions must be included before forming
a reduced generator.

In the resulting coordinates, write the mother drift as
\(b=-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\).
Its differential in a direction \(v\) is
\begin{equation}
\label{eq:block-linearized-mother-drift}
 Db(Y_*)v=-M_*H_*v-(DM_r(Y_*)[v])\nabla S_r(Y_*)
 +\theta D(\operatorname{div}M_r)(Y_*)v+Dc_r(Y_*)v .
\end{equation}
The simpler expression \(B_*=-M_*H_*+C_*\) applies when
\(\nabla S_r(Y_*)=0\), with
\(C_*=\theta D(\operatorname{div}M_r)(Y_*)+Dc_r(Y_*)\).
An expansion about a constant deterministic background also requires
\(b(Y_*)=0\). Existence of a stationary probability law does not imply either
of these pointwise conditions.

Partition the retained fluctuation into \(Y=(\xi,\eta)\) and set
\begin{equation}
\label{eq:block-hessian-mobility}
 H_*=\begin{pmatrix}H_{\xi\xi}&H_{\xi\eta}\\
 H_{\eta\xi}&H_{\eta\eta}\end{pmatrix},\qquad
 M_*=\begin{pmatrix}M_{\xi\xi}&M_{\xi\eta}\\
 M_{\eta\xi}&M_{\eta\eta}\end{pmatrix},\qquad B_*=Db(Y_*).
\end{equation}
For the additive-noise linear realization
\(dY=B_*Y\,dt+\Sigma_*\,dW\), variation of constants gives
\begin{align}
 \eta_t={}&e^{tB_{\eta\eta}}\eta_0
 +\int_0^t e^{(t-s)B_{\eta\eta}}B_{\eta\xi}\xi_s\,ds
 +\int_0^t e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s, \notag\\
 d\xi_t={}&\left[B_{\xi\xi}\xi_t+
 \int_0^t K(t-s)\xi_s\,ds+B_{\xi\eta}e^{tB_{\eta\eta}}\eta_0
 +\zeta_t\right]dt+\Sigma_\xi\,dW_t, \label{eq:cross-memory}\\
 K(t)={}&B_{\xi\eta}e^{tB_{\eta\eta}}B_{\eta\xi},\qquad
 \zeta_t=B_{\xi\eta}\int_0^t
 e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s. \notag
\end{align}
This is exact for the specified linear model. The inherited colored noise,
its correlation with retained noise, and the initial transient cannot be
deleted while claiming the same reduced stochastic law. For nonlinear
multiplicative noise, the additive model itself is an additional
approximation.

For \(z\) outside the spectrum of \(B_{\eta\eta}\), the corresponding
deterministic response pencil is
\begin{equation}
\label{eq:cross-response-pencil}
 \mathcal P(z)=zI-B_{\xi\xi}
 -B_{\xi\eta}(zI-B_{\eta\eta})^{-1}B_{\eta\xi}.
\end{equation}
Only at zero frequency does this reduce to
\begin{equation}
\label{eq:effective-kerr-schur}
 B_{\rm eff}(0)=B_{\xi\xi}
 -B_{\xi\eta}B_{\eta\eta}^{-1}B_{\eta\xi}.
\end{equation}
If \(A=B_{\eta\eta}\) is invertible and
\(|z|\|A^{-1}\|<1\), the resolvent identity and a Neumann series yield
\[
 \|(zI-A)^{-1}+A^{-1}\|
 \leq \frac{|z|\|A^{-1}\|^2}{1-|z|\|A^{-1}\|}.
\]
Multiplication by the two off-diagonal block norms bounds the error in
replacing the full response by its static approximation. This condition
controls both frequency and possible nonnormal amplification.

\subsection{Perturbation order and the Kerr identification}
\label{sec:cross-kerr-identification}

Let \(\varepsilon=\bar\kappa\) be a declared dimensionless parameter.
A response coefficient is a derivative, not the entire finite-coupling
difference:
\begin{equation}
\label{eq:derived-cross-operator}
 \mathcal L_{\rm cross}(z)
 :=\left.\partial_\varepsilon\mathcal P(z;\varepsilon)\right|_0,
 \qquad
 \mathcal P(z;\varepsilon)=\mathcal P(z;0)
       +\varepsilon\mathcal L_{\rm cross}(z)+O(\varepsilon^2).
\end{equation}
The background, blocks, projectors, and boundary conditions that depend on
\(\varepsilon\) must all be differentiated. If \(R=(zI-B_{\eta\eta})^{-1}\),
then \(R'=R B'_{\eta\eta}R\), and
\[
 \mathcal P'=-B'_{\xi\xi}
 -B'_{\xi\eta}RB_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\eta}RB_{\eta\xi}.
\]
If both off-diagonal drift blocks are \(O(\varepsilon)\) and the diagonal
blocks have no first-order correction, the first nonzero elimination term
is \(O(\varepsilon^2)\). A nonzero linear signal cannot be assumed.

For example, take the fully specified two-coordinate energy and mobility
\[
\begin{gathered}
 S=\tfrac12 a_0x^2+\varepsilon g_0xy+\tfrac12 b_0y^2,
 \qquad M=\operatorname{diag}(\mu,\nu),\\
 \quad a_0,b_0,\mu,\nu>0,\quad a_0b_0>\varepsilon^2g_0^2.
\end{gathered}
\]
The process with drift \(-M\nabla S\) and covariance \(2\theta M\) has
\begin{equation}
\label{eq:cross-quadratic-example}
 \mathcal P(z;\varepsilon)=z+\mu a_0
 -\frac{\mu\nu\varepsilon^2g_0^2}{z+\nu b_0},\qquad
 \operatorname{Var}(x)=\frac{\theta}{a_0-\varepsilon^2g_0^2/b_0}.
\end{equation}
The second identity follows by integrating out \(y\) in the Gibbs density.
The first follows directly by substituting the four drift blocks into
\eqref{eq:cross-response-pencil}. Thus
\(\partial_\varepsilon\mathcal P|_0=0\), although the finite-coupling
response and equilibrium covariance change. The pole \(-\nu b_0\) also
shows why a static Schur complement is not a full dynamical description.
This is a finite mathematical benchmark, not a black-hole prediction.

For the prescribed dimensionless values
\((a_0,b_0,g_0,\varepsilon,\mu,\nu,\theta)
=(2,3,0.4,0.6,0.8,1.4,0.7)\), the effective static stiffness is
\(1.9808\) and the exact variance is \(0.3533925687\).
An independent sample of \(50{,}000\) Gaussian equilibrium draws gives
variance \(0.3547202593\), with theoretical standard error
\(0.0022350732\) for the unbiased sample variance.
Solving the full Lyapunov equation agrees with
\(\theta H_*^{-1}\) to a maximum entrywise error of
\(2.3\times10^{-16}\). These results check the specified finite
realization; none of its coefficients has been inferred from observations.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:cross-response-finite-benchmark}.
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cross_response_verification.pdf}
\caption{Finite synthetic benchmark for the prescribed two-coordinate
model. Left: exact frequency response and its zero-frequency elimination
approximation. Right: independent equilibrium samples and the analytical
Gaussian marginal. The agreement concerns the declared mathematical
model and is not an astronomical or laboratory validation.}
\label{fig:cross-response-finite-benchmark}
\end{figure}

To apply the construction to Kerr, a separate field identification must show
that the physical perturbation pencil at zero coupling is the declared
Kerr operator, with its gauge conditions, physical time, and ingoing and
outgoing boundary conditions. A mass--spin label diffusion does not
establish that identification. In units \(G=c=1\), put
\(\widehat\omega=M\omega\) and \(\chi=a/M\). If that identification and a
simple resonance perturbation theory hold, one may write
\begin{align}
 \mathcal L_{\rm BH}(\widehat\omega,\chi;\varepsilon)
 &=\mathcal L_{\rm Kerr}(\widehat\omega,\chi)
   +\varepsilon^p\mathcal L_{\rm cross}^{[p]}
       (\widehat\omega,\chi)+o(\varepsilon^p),\notag\\
 C_{\ell m}(\chi)
 &=-\frac{\langle v_{\ell m},
          \mathcal L_{\rm cross}^{[p]}u_{\ell m}\rangle}
        {\langle v_{\ell m},
          \partial_{\widehat\omega}\mathcal L_{\rm Kerr}
          u_{\ell m}\rangle},
 \qquad
 M\Delta\omega_{\ell m}
   =\varepsilon^p C_{\ell m}+o(\varepsilon^p).
 \label{eq:empirical-clm-protocol}
\end{align}
Here \(p\) is the first nonzero order. The left and right resonant modes and
their pairing must be defined in the specified spectral realization;
ordinary square-integrable normalization is generally unavailable for
outgoing resonances. The denominator must be nonzero. Differentiating the
eigen-equation and pairing with the left null vector removes the unknown
mode derivative and gives the displayed formula. Perturbations of the
boundary domain must be included in the differentiated operator.

\subsection{Resonance perturbation under fixed analytic hypotheses}
\begin{theorem}[Conditional existence and uniqueness of the Kerr coefficient]
\label{thm:conditional-kerr-resonance}
Let the horizon and infinity conditions be represented on fixed complex
Banach spaces \(X,Y\) after a specified analytic change of domain.
If scalar or auxiliary fields are eliminated, assume that their
elimination is analytic and retains every contribution at the stated
order. Assume that the resulting gauge-fixed tensor operator is analytic in
\((\widehat\omega,\varepsilon)\), is Fredholm of index zero, and has the
operator-norm expansion
\[
 \mathcal L(\widehat\omega,\varepsilon)
 =\mathcal L_0(\widehat\omega)
  +\varepsilon^p\mathcal L_p(\widehat\omega)
  +O(\varepsilon^{p+1}),\qquad p\ge1.
\]
Require
\(\mathcal L_0(\widehat\omega)
 =\mathcal L_{\rm Kerr}(\widehat\omega,\chi):X\to Y\)
in this same boundary and gauge realization.
The equality of the unperturbed operators is part of the hypothesis;
properties of a different Kerr operator do not suffice.
Assume that the gauge-fixed Kerr boundary-value operator
\(\mathcal L_{\rm Kerr}(\widehat\omega,\chi)\) is an analytic Fredholm family
of index zero near a simple resonance \(\widehat\omega_0\), with right and
left null vectors \(u_{\ell m}\) and \(v_{\ell m}\).  Assume that the
kernel and cokernel are both one dimensional and that
\[
 \bigl\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}(\widehat\omega_0,\chi)
   u_{\ell m}\bigr\rangle\ne0 .
\]
Then, for sufficiently small \(\varepsilon\), there is a unique resonance
branch \(\widehat\omega_{\ell m}(\varepsilon)\) near
\(\widehat\omega_0\), modulo the declared mode normalization, and
\[
 \widehat\omega_{\ell m}(\varepsilon)
 =\widehat\omega_0+\varepsilon^p C_{\ell m}(\chi)
   +O(\varepsilon^{p+1}),
\]
where \(C_{\ell m}\) is the quotient in
\eqref{eq:empirical-clm-protocol}. A bound uniform over a compact spin
interval additionally requires uniform operator bounds, a uniformly
bounded inverse on the complementary subspaces, a uniform lower bound on
the displayed nonzero pairing, and isolation from other resonances.
Being away from extremality alone does not establish those conditions.
\end{theorem}
\begin{proof}
Write \(T_0=\mathcal L_0(\widehat\omega_0)\), \(u_0=u_{\ell m}\),
and let \(v_0=v_{\ell m}\in Y^*\) annihilate the range of \(T_0\).
Choose a bounded functional \(\ell\in X^*\) with \(\ell(u_0)=1\).
Then \(X=\operatorname{span}\{u_0\}\oplus X_1\), where
\(X_1=\ker\ell\). Since the range is closed with codimension one,
\(Y_1=\operatorname{ran}T_0=\ker v_0\). Choose \(y_0\in Y\)
with \(v_0(y_0)=1\), and set \(Qy=y-v_0(y)y_0\).
The restriction \(T_0:X_1\to Y_1\) is a bounded bijection and has a
bounded inverse.

Apply the analytic implicit-function theorem to
\[
 Q\mathcal L(\widehat\omega,\varepsilon)(u_0+w)=0,\qquad w\in X_1.
\]
Its \(w\)-derivative at the base point is the preceding bijection.
It therefore determines a unique analytic
\(w=w(\widehat\omega,\varepsilon)\) nearby.
The remaining equation is the scalar equation
\[
 g(\widehat\omega,\varepsilon)
 =v_0\!\left(\mathcal L(\widehat\omega,\varepsilon)
                    [u_0+w(\widehat\omega,\varepsilon)]\right)=0.
\]
At the base point,
\[
 \partial_{\widehat\omega}g
 =v_0((\partial_{\widehat\omega}\mathcal L_0)u_0),
\]
because \(v_0T_0=0\). This derivative is nonzero by hypothesis,
so a second analytic implicit-function theorem gives the unique
local resonance branch with normalization \(\ell(u)=1\).

The operator expansion has no positive powers below \(p\).
Successively comparing these powers in the normalized equation forces
the corresponding frequency and mode coefficients to vanish. At order
\(p\) the equation is
\[
 T_0u_p+
 C_{\ell m}(\partial_{\widehat\omega}\mathcal L_0)u_0
 +\mathcal L_pu_0=0 .
\]
Applying \(v_0\) removes \(u_p\) and proves the quotient.
Analyticity gives the local remainder. The stated uniform inverse,
pairing, and isolation bounds are additionally needed to control
that remainder uniformly in spin.
\end{proof}
The theorem is a conditional closure statement.  It does not manufacture
\(\mathcal L_{\rm cross}^{[p]}\): all same-order curvature operators,
metric backreaction, scalar mass, gauge, horizon data, and asymptotic
conditions must be supplied before a numerical \(C_{\ell m}\) can be
reported.

\subsubsection{The dynamical scalar elimination and its range of validity}
\label{sec:resonance-dynamical-elimination}

The operator entering the frequency quotient can be identified more
precisely before computing its matrix elements. After fixing the action,
field normalizations, gauge, and frequency-dependent boundary conditions,
suppose the coupled perturbation pencil has the block expansion
\[
 \begin{pmatrix}
 L_g(\widehat\omega)+\varepsilon^2 A_2(\widehat\omega)
                 +O(\varepsilon^3)
       &\varepsilon B_1(\widehat\omega)+O(\varepsilon^2)\\
 \varepsilon C_1(\widehat\omega)+O(\varepsilon^2)
       &L_s(\widehat\omega)+O(\varepsilon)
 \end{pmatrix}
 \begin{pmatrix}u\\v\end{pmatrix}=0.
\]
Here \(A_2\) includes the change of the metric background, direct tensor
terms, and the pulled-back change of the boundary domain. This expansion
assumes that no retained operator produces a first-order tensor term.
It must be derived from the specified action, not from a stationary
Hessian alone. All compositions below are between the stated function
spaces and must be bounded in the chosen operator topology.

If \(L_s(\widehat\omega)\) has a holomorphic inverse near the tensor
resonance, the scalar equation gives
\[
 v=-\varepsilon L_s^{-1}C_1u+O(\varepsilon^2),\qquad
 L_{\rm eff}=L_g+\varepsilon^2
       \underbrace{(A_2-B_1L_s^{-1}C_1)}_{L_{\rm cross}^{[2]}}
       +O(\varepsilon^3).
\]
The minus sign follows from solving the scalar equation and substituting
it into the tensor equation. The inverse must carry the actual horizon
and outgoing-wave conditions. A zero-frequency elliptic inverse generally
cannot replace it. The background contribution within \(A_2\) is
\((D_gL_g)[h^{(2)}]\); it acts on the right resonant mode \(u\).

With the left functional \(w\) annihilating the range of
\(L_g(\widehat\omega_0)\), the leading coefficient is
\[
 C=-\frac{\langle w,(A_2-B_1L_s^{-1}C_1)u\rangle}
          {\langle w,\partial_{\widehat\omega}L_g\,u\rangle}.
\]
Differentiating the frequency dependence of the Schur term contributes
at the next order: its prefactor is already \(\varepsilon^2\), whereas
\(\Delta\widehat\omega=O(\varepsilon^2)\). The zeroth-order denominator
is therefore correct in the isolated simple-mode problem. If a scalar
resonance coincides with the tensor resonance, \(L_s^{-1}\) has a pole
and this elimination fails. One must retain the coupled resonant
subspace; an \(O(\varepsilon)\) splitting can then occur.

An elementary complex matrix checks the algebra without claiming a Kerr
computation. Set
\[
 L=\begin{pmatrix}
 \widehat\omega-w_g+\varepsilon^2 a&\varepsilon b\\
 \varepsilon c&\widehat\omega-w_s
 \end{pmatrix},\qquad
 C=-a+\frac{bc}{w_g-w_s}.
\]
For \(w_g=0.37-0.09i\), \(w_s=0.50-0.10i\),
\(a=0.03+0.02i\), \(b=0.08-0.01i\), and
\(c=0.11+0.015i\), direct solution of the quadratic determinant gives
\(C=-0.0983823529412-0.0260294117647i\).
For \(\varepsilon=0.1,0.05,0.025,0.0125\), the absolute errors after
subtracting \(w_g+\varepsilon^2 C\) are
\(5.292\times10^{-6}\), \(3.338\times10^{-7}\),
\(2.091\times10^{-8}\), and \(1.308\times10^{-9}\).
Their fourth-order scaling follows here from the exact even dependence
of this matrix on the coupling. These values are a finite algebraic
benchmark, not values of \(C_{\ell m}\) for a black hole.

\subsubsection{What a numerical coefficient would certify}

Small residuals alone are insufficient near a nonnormal resonance.
Let \(N\) and \(d\) be the exact numerator and denominator of the
frequency quotient. If independent bounds satisfy
\[
 |N-\widetilde N|\le\delta_N,\qquad
 |d-\widetilde d|\le\delta_d<|\widetilde d|,
\]
then elementary subtraction of the two quotients yields
\[
 \left|C+\frac{\widetilde N}{\widetilde d}\right|
 \le\frac{\delta_N}{|\widetilde d|-\delta_d}
 +\frac{|\widetilde N|\delta_d}
  {|\widetilde d|(|\widetilde d|-\delta_d)}.
\]
Obtaining \(\delta_N,\delta_d\) requires errors in the background,
both resonant modes, operator matching, and the regularized pairing.
The inverse on the complementary spectral subspace converts equation
residuals into mode errors. Grid refinement is useful numerical evidence,
but does not supply that inverse bound by itself. No such certified
full Kerr computation is asserted here.

\subsection{Covariant cross stress}
\label{sec:cross-covariant-stress}

A state-space quadratic cost is not automatically a covariant spacetime
action. Suppose an independent reduction supplies a differentiable,
diffeomorphism-invariant action
\(S_{\rm phys}=S_0+\varepsilon S_1+O(\varepsilon^2)\).
With signature \((-+++)\) and variation of the covariant metric, define
\begin{equation}
\label{eq:derived-cross-stress}
 \delta_g S_1=\frac12\int\sqrt{-g}\,
 T_{\rm cross}^{\mu\nu}\delta g_{\mu\nu}\,d^4x,
 \qquad
 T_{\rm cross}^{\mu\nu}
 =\frac{2}{\sqrt{-g}}\frac{\delta S_1}{\delta g_{\mu\nu}}.
\end{equation}
Equivalently,
\(T^{\rm cross}_{\mu\nu}=-2(\sqrt{-g})^{-1}
\delta S_1/\delta g^{\mu\nu}\).
The sign changes when the varied metric is inverted. Metric dependence of
the volume, contractions, field operators, and projections must all be
varied, including boundary terms.

As a convention check, a prescribed scalar cross action
\(S_1=-h_0\int\sqrt{-g}\,
g^{\alpha\beta}\partial_\alpha\phi\partial_\beta\psi\,d^4x\)
gives
\[
 T_{\rm cross}^{\mu\nu}
 =h_0\bigl(\nabla^\mu\phi\nabla^\nu\psi+
          \nabla^\nu\phi\nabla^\mu\psi
          -g^{\mu\nu}\nabla_\alpha\phi\nabla^\alpha\psi\bigr).
\]
This follows from
\(\delta\sqrt{-g}=\tfrac12\sqrt{-g}g^{\mu\nu}\delta g_{\mu\nu}\)
and
\(\delta g^{\alpha\beta}
=-g^{\alpha\mu}g^{\beta\nu}\delta g_{\mu\nu}\).
It illustrates the variation; it does not select this interaction or its
coefficient from the mother model. Only the total stress is conserved on
the coupled field equations; the cross contribution can exchange energy
and momentum with other sectors. Dissipative contributions from eliminated
reservoirs require their own covariant constitutive construction.

For a specified accretion observable \(\mathcal D\), the fractional
response at linear order \(q_D=1\) is
\begin{equation}
\label{eq:empirical-accretion-protocol}
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon D+o(\varepsilon)],
 \qquad
 D=\left.\mathcal D_0^{-1}
       \frac{\partial\mathcal D}{\partial\varepsilon}\right|_0,
 \qquad \mathcal D_0\ne0 .
\end{equation}
This derivative requires the coupled fluid, electromagnetic, radiation,
and observation equations at fixed independently specified boundary data.
If the leading order is higher, the expansion must be changed accordingly.
It cannot be computed from a stress symbol alone.
\begin{theorem}[Conditional accretion-response closure]
\label{thm:conditional-accretion-response}
Suppose a covariant initial--boundary value problem for
\(T_{\rm total}^{ab}=T_{\rm fluid}^{ab}+T_{\rm EM}^{ab}
+T_{\rm rad}^{ab}+T_{\rm cross}^{ab}\) is well posed in a Banach space,
\(\nabla_aT_{\rm total}^{ab}=0\) holds, and the equation of state,
radiation closure, source data, and detector map are fixed independently of
\(\varepsilon\). Write its equations, constraints, and lifted boundary
conditions as \(\mathscr F(U,\varepsilon)=0\), a \(C^2\) map between
specified Banach spaces, with \(\mathscr F(U_0,0)=0\). Assume that
\(A_0=D_U\mathscr F(U_0,0)\) is a bounded isomorphism after gauge and
constraint reduction. Let the observation map
\(\mathcal D(U,\varepsilon)\) be \(C^2\), with
\(\mathcal D_0=\mathcal D(U_0,0)\ne0\). Then \(D\) in
\eqref{eq:empirical-accretion-protocol} exists and is unique.  Its value is
obtained by solving the linearized coupled conservation, constitutive, and
instrument equations with the same boundary data; changing any of those
inputs changes the response problem.
\end{theorem}
\begin{proof}
The implicit-function theorem supplies the local solution branch and
\[
 U_1=-A_0^{-1}\partial_\varepsilon\mathscr F(U_0,0),\qquad
 D=\frac{D_U\mathcal D(U_0,0)[U_1]
                +\partial_\varepsilon\mathcal D(U_0,0)}{\mathcal D_0}.
\]
This proves the stated uniqueness and gives the computation. Ordinary
nonlinear well-posedness alone does not imply invertibility of its
linearization. Shocks, changing domains, marginal stability, and
long-time limits therefore require separate estimates. If the first
nonzero response is quadratic, the parameter in this theorem may instead
be the declared squared coupling, with the corresponding smoothness checked.
\end{proof}
This theorem is conditional on the complete non-vacuum forward model.  The
present manuscripts have not supplied that model and therefore do not report
a numerical accretion coefficient.

For a quadratic leading response, the same assumptions give a more
explicit formula without presuming an even reparameterized solution.
Write
\[
 U(\varepsilon)=U_0+\varepsilon U_1+\varepsilon^2U_2+o(\varepsilon^2),
\]
where \(U_2=\tfrac12\partial_\varepsilon^2U(0)\).
Taylor expansion of \(\mathscr F(U(\varepsilon),\varepsilon)=0\) gives
\begin{align*}
 U_1&=-A_0^{-1}\mathscr F_\varepsilon,\\
 U_2&=-A_0^{-1}\left\{
       \tfrac12\mathscr F_{UU}[U_1,U_1]
       +\mathscr F_{U\varepsilon}[U_1]
       +\tfrac12\mathscr F_{\varepsilon\varepsilon}\right\}.
\end{align*}
Every derivative on the right is evaluated at \((U_0,0)\), and includes
the fixed constraint and boundary realization.
If the linear observable coefficient vanishes, its coefficient \(D\)
at \(q_D=2\) is therefore
\[
 D=\mathcal D_0^{-1}\left\{
       \mathcal D_U[U_2]
       +\tfrac12\mathcal D_{UU}[U_1,U_1]
       +\mathcal D_{U\varepsilon}[U_1]
       +\tfrac12\mathcal D_{\varepsilon\varepsilon}\right\}.
\]
This expansion retains the direct observable response and the change of
the state at both orders. The first-order scalar state may be nonzero
even when the first-order tensor or luminosity response vanishes.
Consequently a substitution \(\delta=\varepsilon^2\) is justified only
for a reduced problem that is smooth in \(\delta\), not for an arbitrary
coupled scalar--metric state with an odd scalar component.

\subsection{Which constraints actually remove free parameters?}
\label{sec:constraint-rank}

Work in one ambient parameter vector \(\alpha\in\mathbb R^d\) containing
the independent sector coefficients. Let \(F_0(\alpha)=0\) encode the
within-sector constraints and \(C(\alpha)=0\) encode proposed additional
cross-sector relations. At a feasible regular point, define
\begin{equation}
\label{eq:joint-sensitivity-rank}
 J_0=DF_0,\qquad J_{\rm joint}=
 \begin{pmatrix}DF_0\\DC\end{pmatrix},\qquad
 \Delta r=\operatorname{rank}J_{\rm joint}-\operatorname{rank}J_0 .
\end{equation}
With constant ranks in a neighborhood, the solution manifold dimensions
are \(d-\operatorname{rank}J_0\) and
\(d-\operatorname{rank}J_{\rm joint}\). Their difference is \(\Delta r\).
If \(N_0\) spans \(\ker J_0\), then
\(\Delta r=\operatorname{rank}(DC\,N_0)\): one restricts the new constraints
to directions left free by the old ones. This proves precisely what is
removed. A stacked shared-parameter Jacobian and a block-diagonal Jacobian
with duplicated parameter columns are not comparable by a direct rank
subtraction.

For instance, \(F_0(\alpha)=\alpha_1+\alpha_2+\alpha_3-s_0\) has rank one.
Adding \(C=(\alpha_1-\alpha_2,\alpha_2-\alpha_3)\) gives total rank three
and removes two local degrees of freedom. This is a transparent algebraic
example. It is a physical result only after the two equalities are derived
from the specified mother model, not imposed for the calculation.

Observational identifiability is a separate test. If \(N\) spans the
tangent space of the fully constrained parameter set, \(D_\alpha\mathcal O\)
is the observable derivative, \(D_\beta\mathcal O\) the nuisance derivative,
and \(W\) a fixed whitening matrix, use
\[
 J_{\rm obs}^{\rm phys}
 =(I-P_\beta)W(D_\alpha\mathcal O)N,
\]
where \(P_\beta\) is the orthogonal projector onto
\(\operatorname{range}(WD_\beta\mathcal O)\).
Full column rank is a sufficient regular local test for distinguishing all
allowed physical directions from nuisance directions. Rank deficiency is
an infinitesimal degeneracy, not a proof of global non-identifiability.
Singular values, dimensionless scaling, tolerance, and numerical derivative
errors must be reported.

\subsection{Frozen calibration and the status of the data}
\label{sec:frozen-observation-protocol}

Let \(\vartheta\) parameterize the admissible model after structural
constraints are imposed. Exact constraints are enforced as constraints,
not silently replaced by a soft penalty:
\begin{equation}
\label{eq:frozen-parameter-calibration}
 \vartheta_*\in\mathop{\arg\min}_{\vartheta\in\Theta,\,
                                  \mathcal C(\vartheta)=0}
 \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|^2_{\Sigma_{\rm cal}^{-1}} .
\end{equation}
Approximate constraints require independently justified residual bounds.
A nonunique minimizer requires a declared selection rule or propagation of
the entire allowed set. It must not be chosen with the validation data.

For branch \(b\), independently specified source and instrument data
\(\mathcal I_b\) define
\begin{equation}
\label{eq:no-refit-test}
 \widehat{\mathcal O}_b=\mathcal P_b(\vartheta_*;\mathcal I_b),
 \qquad
 R_{\rm test}=
 \|\widehat{\mathcal O}_b-D_{\rm test}\|^2_{\Sigma_{\rm pred}^{-1}} .
\end{equation}
The prediction covariance includes measurement noise, propagated
calibration uncertainty, and specified model discrepancy. Gaussian
quadratic statistics are used only when their sampling assumptions apply.
Event-count likelihoods and visibility likelihoods generally require
different statistical models. Instrument processing, data exclusions,
nuisance estimation, and rejection thresholds are fixed before opening the
held-out observations. No-refit refers to shared theory parameters; new
sources can still require independently constrained masses, spins, viewing
angles, or accretion rates. Baseline GR/Kerr, GRMHD, and sector-specific
models must use comparable nuisance treatment.

The public sources have different evidential roles:
\begin{itemize}
\item GWOSC supplies measured detector strain. Public posterior products
incorporate their original waveform models and priors; they are not
independent raw data from which an arbitrary new likelihood follows.
\item HEASARC/NICER products require event filtering, background estimation,
instrument responses, and source selection before a timing or spectral test.
\item Released EHT observational products must be distinguished from EHT
GRMHD code-comparison simulations; the latter test forward models.
\item JHTDB is a direct-numerical-simulation benchmark for fluid statistics,
not an astronomical or laboratory observation.
\end{itemize}
A GW150914 H1 4-kHz, 32-s strain file is archived with SHA-256
\begin{center}\small
\texttt{C5EA87BECED5094B56B4D694F3A36E6D59F7}\\
\texttt{4D3A46E546B980A6A199D1F252A9}.
\end{center}
The two lines concatenate to one hash. Archiving the file does not constitute
a frozen-parameter test. A data-access route is likewise not a completed
NICER, EHT, or JHTDB validation.

Keeping the physical couplings as supplied inputs, as in the conditional
branch used here, permits forward calculations over those inputs. It does
not create an independently selected parameter vector. In particular,
using the published GW150914 remnant posterior to set mass and spin and
then calling the same event an independent ringdown test would require
accounting for the data reused in that posterior. Independent calibration
must be independent of the tested statistic, or the shared likelihood must
explicitly account for the dependence. A second detector does not by itself
remove this issue if the calibration posterior already used both detectors.

For a fixed detector template \(h(\vartheta)\), Gaussian noise with a
separately estimated covariance \(\Sigma\) would give
\[
 -2\log\mathscr L(\vartheta)
 =(d-h(\vartheta))^{\mathsf T}\Sigma^{-1}(d-h(\vartheta))
       +\log\det\Sigma+\hbox{constant}.
\]
The covariance and template must describe the same filtering and sampling.
The normalized stationary scalar profile is not \(h\). Without the
tensor waveform, source-to-detector projection, and declared nuisance
model, this formula has no computable theory likelihood. Assigning a
parameter value or a likelihood merely because a raw file is available
would supply uncomputed physical information.

\subsection{A conditional local curvature response}
\label{sec:common-local-curvature-response}

The companion Kerr analysis makes a local field response explicit.
Suppose the matched Lorentzian metric action retains
\(f_3(\varphi)R_{\alpha\beta\gamma\delta}^2\), with a canonical scalar
of mass \(m_\varphi\), and suppose the other operators of the retained
order are controlled. Put
\(\lambda_3=f_3'(0)\). On a Ricci-flat Kerr background the leading
scalar equation is
\[
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3 R_{\alpha\beta\gamma\delta}^{\rm K}
                         R_{\rm K}^{\alpha\beta\gamma\delta}.
\]
Horizon regularity, axis regularity, and decay at infinity give at most
one stationary axisymmetric response for \(m_\varphi^2\ge0\) under
the stated finite-energy conditions. In the massless case, direct
integration of the monopole equation gives
\[
 Q_{\rm BH}=8\lambda_3\kappa_H,\qquad
 \varphi_1=Q_{\rm BH}/r+O(r^{-2}).
\]
This recovers the known curvature-induced scalar-charge mechanism
\cite{PrabhuStein2018}.
Its relation to the common-weight branch is
\(\lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}\),
where \(f_3(0)=\bar\alpha_3\),
\(\gamma=-\partial_\varphi\log B_\gamma|_0\), and
\(a_{\rm m}=\partial_\varphi\log A|_0\).
These signed relations require matched common weights and constant
elementary Jordan masses; they are not general consequences of Gibbs
invariance.

For the specified curvature interaction, metric variation gives an
explicit covariant cross stress; on the Ricci-flat background its
leading form is
\[
 T^{\rm int}_{ab}=-8\lambda_3
                  R^{\rm K}_{acbd}\nabla^c\nabla^d\varphi_1 .
\]
Its divergence cancels the scalar stress exchange on the sourced
scalar equation. The full expression, the nonvacuum terms, and the
scalar--metric differential coupling are given in the Kerr companion.
The charge formula applies to the massless response; a positive scalar
mass changes the asymptotics. These calculations determine a
conditional exterior field response and its source. On their own they
do not evaluate a tensor resonance shift or a disk luminosity. The
separate coupled spectral matching in the Kerr companion supplies
leading tensor coefficients only under its additional massless vacuum
conditions.

With geometrical mass \(\mathcal M=G_NM\), the dimensionless
backreaction scale is
\(\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). One universal
dimensionful \(\lambda_3\) therefore produces different dimensionless
strengths for different source masses. The mass, canonical
normalization, curvature coefficient, and physical matter coupling
must all be fixed before a shared-parameter observational comparison.

The unaltered tree-level Cartan potential imposes a further restriction:
with \(|\bar\alpha_3|/M_{\rm P}^2=\ell^2/8\) and
\(m_\varphi^2\ell^2\ge6\alpha_\varphi\),
\[
 \frac{\lambda_3^2}{M_{\rm P}^2\mathcal M^4}
 \le\frac{(m_\varphi\mathcal M)^2}{192}
                  \left(\frac{\ell}{\mathcal M}\right)^6.
\]
Thus a light scalar and a controlled curvature expansion suppress this
particular branch's tensor backreaction. An exactly massless scalar
with these unaltered coefficients has zero coupling. The nonzero
massless charge calculation is a reference for other matched branches,
not an additional prediction obtained by discarding that constraint.

\subsection{Logical status}
\label{sec:logical-status-six-layers}

The finite-regulator Gibbs and relative-entropy identities hold under the
stated analytic hypotheses. The block elimination, perturbation-order
calculation, metric-variation convention, and rank identity above are
finite mathematical results. Classical mechanics and the geometric, gauge,
and fluid branches require their stated projections, generator matching,
scalings, and boundary conditions. In particular, finite Galerkin energy
balance alone is not a proof of a thermodynamic entropy-production formula;
the invariant measure and projected generator must also be matched.

The solved massless zero-spin reference branch further supplies the
first exterior metric backreaction and a circular-orbit binding diagnostic.
At fixed ADM mass, its minimally coupled fractional efficiency coefficient
is \(D_{\rm geo}=0.420800563657\ldots\) per unit
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the stated
Jordan matter projection, a separate term
\(-2.64578589957\ldots\,a_{\rm m}\lambda_3/\mathcal M^2\) appears
in the fractional binding efficiency at the same retained level. The
Schwarzschild and Kerr companion calculations give the derivation and
normalization. This orbit-energy quantity is not the full radiation and
instrument-dependent accretion response \(D\), and the nonzero massless
reference is unavailable in an unaltered potential that forces its
coupling to vanish.

A single independently fixed physical parameter vector, the general
massive tensor response, a closed accretion and radiation model, and
their joint independent observational validation have not been obtained
by these identities. The Kerr companion now gives 60 source-attributed,
normalized leading tensor coefficients for three fundamental modes,
two parities and ten spins in a specified massless vacuum branch.
They are inherited coupled spectral results, not newly solved tensor
equations or uniquely selected physical constants.

A fixed conditional likelihood has also been evaluated on real
GW150914 H1 and L1 strain, with off-source noise calibration. Its
supplied coupling scenarios have negligible discrimination: the joint
log likelihood contrast is about \(1.22\times10^{-4}\) even for the
declared \(\sqrt{|\alpha|}=10\,\mathrm{km}\) scenario. Source and
excitation priors remain inputs; this comparison is not a common-parameter
validation of thermodynamics, fluids and gravity. The one-mode
mass--spin--coupling degeneracy and the conditional two-mode rank
calculation specify what additional information is needed. Neither a
physical \(\bar\kappa_*\) nor a radiative \(D\) is selected by these
calculations. The continuum and quantum limits remain separate problems.

\subsection{Invariant-measure claims: existence, uniqueness, and convergence}
\label{sec:invariant-measure-claim-hierarchy}

Claims about a stationary law require three logically separate
questions.  For a regulated Markov generator
\(\mathcal L_N\) on a state space \(\mathcal X_N\), existence means that at
least one probability \(\pi_N\) satisfies
\[
 P_t^{N,*}\pi_N=\pi_N\quad (t\geq0),
 \qquad\Longrightarrow\qquad
 \int_{\mathcal X_N}\mathcal L_N f\,\dd\pi_N=0
\]
for integrable functions in the generator domain. The converse requires
a conservative realization for which the weak stationary equation determines
a stationary solution, for example uniqueness of the corresponding forward
equation in the stated measure class. Uniqueness means that no other
probability has this property.  Convergence means that \(P_t^{N,*}\nu\) tends
to that particular \(\pi_N\) in a declared topology for the stated class of
initial laws \(\nu\). Existence alone implies neither uniqueness nor
convergence, and uniqueness alone does not supply convergence or a rate.

For a reversible gradient branch, the calculation is explicit.  If
\[
 \begin{aligned}
 \mathcal L_N f
 &=\theta_N p_N^{-1}\nabla\!\cdot
       \bigl(p_N M_N\nabla f\bigr),\\
 \pi_N(\dd x)&=p_N(x)\,\dd x,\qquad
 p_N(x)=Z_N^{-1}e^{-S_N(x)/\theta_N}m_N(x),
 & Z_N<\infty .
 \end{aligned}
\]
then integration by parts and the declared zero-flux or reflecting boundary
condition give
\[
 \int \mathcal L_N f\,\dd\pi_N
 =\theta_N\int_{\partial\mathcal X_N}
     p_N M_N\nabla f\!\cdot n\,\dd\sigma=0.
\]
For the conservative semigroup associated with the closed, reflecting
Dirichlet form, this calculation gives invariance. It does not prove
uniqueness. Uniqueness requires, for
example, strong Feller regularisation together with topological
irreducibility, or a separately verified Harris or contraction theorem.
Likewise, a quantitative convergence statement requires a mixing estimate.
For instance, a Poincar\'e inequality
\[
 \operatorname{Var}_{\pi_N}(f)
 \leq C_{P,N}\int(\nabla f)^TM_N\nabla f\,\dd\pi_N
\]
combined with the symmetric generator yields
\[
 \operatorname{Var}_{\pi_N}(P_t^Nf)
 \leq e^{-2\theta_Nt/C_{P,N}}
       \operatorname{Var}_{\pi_N}(f),
\]
with the rate changed according to the normalization of \(\mathcal L_N\).
An invariant density, a free-energy minimizer, or a positive diffusion
coefficient alone does not supply either of the latter two conclusions.

For a nonreversible nonequilibrium stationary state, the same existence and
uniqueness questions remain, but the stationary current need not vanish and
the invariant law need not have Gibbs form.  Thus path-space irreversibility
and stationarity must not be identified with failure of existence or with
nonuniqueness.  In the finite Galerkin branch, a coercive Lyapunov estimate
and the Feller property give existence by tight occupation measures; uniqueness
and convergence are conditional on the stated irreducibility, smoothing, or
weak-Harris hypotheses.  In the Schwarzschild one-dimensional reflected
diffusion, normalisability, ellipticity, reflection, and irreducibility give
the unique reversible law, while a Poincar\'e estimate supplies exponential
relaxation.  In the bounded reflected Kerr mass--spin model, the weighted
Poincar\'e estimate gives the positive spectral gap and hence uniqueness and
\(L^2\) relaxation for that regulated label process.  These are theorems for
the declared generators; they are not global uniqueness theorems for the
continuum spacetime, arbitrary turbulent flow, or quantum theory.

Accordingly, stationary-law claims in this programme distinguish
the following properties: (E) existence of an invariant probability, (U)
uniqueness for the fixed generator and boundary data, or (C) convergence in a
specified metric. A claim states which properties have been established;
thermodynamic equilibrium does not require uniqueness among all stationary
laws or attraction from all initial states. Its physical interpretation
requires the declared energy, reservoir conditions, temperature, parity,
and time calibration, including absence of maintained entropy-producing
currents under the physical reversal. For example, a canonical harmonic
oscillator is an equilibrium stationary ensemble although its Hamiltonian
flow has many invariant laws and does not relax from a displaced point
mass. Existence, uniqueness, attraction, and the thermodynamic interpretation
therefore retain their separate hypotheses.
\paragraph{Conditional closure theorem and proof.}
The following implication is used whenever a branch is labelled ``conditional.'' Assume (A1) that the fixed-regulator martingale problem is well posed and its Markov semigroup \(P_t^N\) is Feller; (A2) that a nonnegative Lyapunov function \(V_N\) has compact sublevel sets and satisfies
\[
 \mathcal L_NV_N\leq -c_NV_N+C_N,\qquad c_N>0;
\]
(A3) that either strong Feller regularisation and topological irreducibility hold, or a stated Harris/weak-Harris contraction holds; and (A4), for a quantitative rate, that the displayed Poincare inequality or the corresponding Harris/hypocoercive estimate holds. Then the fixed-regulator process has an invariant probability; it is unique under (A3), and it converges to that law in the metric specified by (A4).

Indeed, Dynkin's formula and Gronwall's inequality give
\[
 \mathbb E_xV_N(X_t)
 \leq e^{-c_Nt}V_N(x)+\frac{C_N}{c_N}(1-e^{-c_Nt}).
\]
Averaging this estimate over \(0\leq t\leq T\) gives a \(T\)-independent bound on the mass of the occupation measure outside each compact sublevel set. The occupation measures are therefore tight. Every weak limit of a Krylov--Bogoliubov subsequence is invariant because the Feller property allows \(P_t^Nf\) to pass to the limit for bounded continuous \(f\). This proves existence.

If two invariant probabilities existed, the strong Feller and irreducibility assumptions in (A3) would make the semigroup positivity improving; the standard Doob argument then gives equality of the two measures. In the alternative Harris route, the contraction estimate applied to both invariant measures gives a zero distance and hence equality. This proves uniqueness without using a free-energy minimum as a substitute for mixing.

Finally, in the symmetric gradient case, set \(u_t=P_t^Nf-\int f\,d\pi_N\). Integration by parts gives
\[
 \frac{d}{dt}\|u_t\|_{L^2(\pi_N)}^2
 =-2\theta_N\int(\nabla u_t)^TM_N\nabla u_t\,d\pi_N.
\]
Applying (A4) and Gronwall yields
\[
 \|u_t\|_{L^2(\pi_N)}^2
 \leq e^{-2\theta_Nt/C_{P,N}}\|u_0\|_{L^2(\pi_N)}^2.
\]
The nonsymmetric case uses the declared Harris or hypocoercive estimate in the same final step. Thus the proof establishes exactly the conditional existence, uniqueness, and convergence claim and no stronger continuum statement.

\subsection{Structural-selection axiom and conditional coupling closure}
\label{sec:structural-selection-common27}

The entropy-production inequality constrains admissible dynamics but does not
by itself determine every absolute or relative coupling.  We therefore state
the proposed extension as a new postulate.

The selection principle does not determine the reservoir temperature, the
reference measure or a thermodynamic clock; those quantities remain part of
the physical calibration data.

Let $\bar\Theta=\Theta/\!\sim$ quotient gauge and normalization-equivalent
descriptions after the physical energy, temperature, and clock units have
been fixed.  For a frozen finite probe set, collect dimensionless
intertwining, positivity, boundary, entropy-balance, and regulator residuals
in $R_\alpha(\bar\vartheta)$ and define
\begin{equation}
 \label{eq:structural-selection-common27}
 F_{\rm sel}(\bar\vartheta)=\frac12\sum_\alpha
 \|R_\alpha(\bar\vartheta)\|_\alpha^2,
 \qquad \bar\vartheta_*\in\arg\min_{\bar\vartheta\in\bar\Theta}F_{\rm sel}.
\end{equation}

\begin{assumption}[Structural-selection principle]
\label{ass:structural-selection-common27}
The physical coupling is the minimizing class; a degenerate minimum is
reported as non-identifiability and is not removed by holdout-data fitting.
\end{assumption}

\begin{theorem}[Conditional existence and uniqueness]
\label{thm:structural-selection-common27}
Completeness of the quotient, proper lower semicontinuity with compact
sublevels, and strong convexity of $F_{\rm sel}$ on a geodesically convex
admissible quotient domain imply existence and
uniqueness of the selector.
\end{theorem}
\begin{proof}
The direct method proves attainment on a compact sublevel set, while strong
convexity excludes two distinct minimizers.
\end{proof}

This is a conditional statement for the extended model.  It becomes a
consequence of the original mother model only after an independent
derivation of the score and its convexity.  Numerical uniqueness must be
accompanied by quotient-Jacobian, Hessian, and regulator-refinement
certificates.

\subsection{Selection after solving the nuisance field equations}
\label{subsec:profiled-selection28}

A consistency condition tests whether a proposed field solves its
equations. A selection condition must also distinguish physical parameter
values after the fields have been solved. These are different questions.
Let $\xi$ denote coordinates on a smooth gauge-fixed chart of the admissible
parameter quotient, and let $Y$ collect the background fields, projected
states and boundary data that are solved for at a given $\xi$.

\begin{proposition}[Vanishing profiled residuals do not select a coupling]
\label{prop:profiled-selection28}
Suppose $R(\xi,Y)$ is $C^2$ into a finite-dimensional inner-product space
and a $C^2$ solution family $Y(\xi)$ satisfies $R(\xi,Y(\xi))=0$
on an open parameter set $U$. Then
\[
 F_{\rm prof}(\xi)=\tfrac12\|R(\xi,Y(\xi))\|^2=0,
 \qquad D F_{\rm prof}=0,\qquad D^2F_{\rm prof}=0 \quad\hbox{on }U.
\]
Neither strict convexity nor an isolated selected parameter follows from
these residuals. In particular, full rank of $\partial_\xi R$ while holding
$Y$ fixed is not a rank certificate for the profiled problem.
\end{proposition}
\begin{proof}
The composite residual is identically zero, so the asserted derivatives
vanish. The chain rule gives
\[
 J_{\rm prof}=\partial_\xi R+\partial_Y R\,D_\xi Y=0.
\]
At zero residual, differentiating its squared norm gives
$D^2F_{\rm prof}=J_{\rm prof}^{\top}J_{\rm prof}=0$.
As an explicit example, $R(\xi,Y)=Y-\xi$, $Y(\xi)=\xi$ has
$\partial_\xi R=-1$ but $J_{\rm prof}=0$.
\end{proof}

There is a useful form when the fields are obtained by a local least-squares
solve rather than an exact prescribed family. Let $J_Y$ be full column
rank after removing its gauge kernel. At a zero residual, elimination of
the field variation gives the reduced quadratic form
\begin{equation}
 \label{eq:profiled-information28}
 H_{\rm prof}=J_\xi^\top(I-P_Y)J_\xi,
 \qquad P_Y=J_Y(J_Y^\top J_Y)^{-1}J_Y^\top .
\end{equation}
Indeed, minimizing $\|J_\xi v+J_Yw\|^2$ over $w$ gives
$w=-(J_Y^\top J_Y)^{-1}J_Y^\top J_\xi v$ and the value
$v^\top H_{\rm prof}v$. If an exact field family absorbs a parameter
variation, then $J_\xi v$ lies in $\operatorname{Ran}J_Y$ and the
reduced curvature in that direction is zero. Equation
\eqref{eq:profiled-information28} is local; it does not prove global
uniqueness and assumes an interior smooth chart with the stated rank.

Thus the conditional selector theorem applies only to residuals or an
additional physical functional that remain parameter-sensitive after
field elimination. An independently specified off-shell mother matching
condition could supply such information, but its reduced rank and global
selection property must be established. Equations solved separately for
each coupling do not do so. A new selection postulate is legitimate if
stated explicitly; its physical objective and weights require independent
justification. Choosing a quadratic penalty centred at a desired coupling
would prescribe that coupling rather than derive it.

All global strong-convexity statements here require a geodesically convex
admissible domain, or an ordinary convex coordinate domain with its stated
metric. Completeness alone does not supply a joining geodesic. Existence
uses properness, lower semicontinuity and compact sublevels, with a finite
lower bound or an equivalent exclusion of descent to $-\infty$; for the
nonnegative squared-residual score the lower bound is automatic.
Coercivity must mean compact sublevels, or be combined with a proper
metric/finite-dimensional closed-domain assumption that ensures them.
A positive global gap on a continuous parameter space can be asserted
outside a fixed neighbourhood of an isolated minimizer, not between the
minimizer and every arbitrarily close point.

The parameter-freezing operation used in a statistical analysis remains
distinct from this selection theorem. Freezing an input or a posterior
mixture prevents subsequent parameter adjustment; it does not change
the source of that input or prove a unique physical coupling.

\subsection{Selection by information projection of a fixed mother path law}
\label{subsec:path-selection30}

A candidate field can satisfy its equations at many different couplings.
To select among those couplings, the comparison must contain information
that is held fixed while the candidate is varied. We now supply such a
comparison at a finite regulator. It uses a specified mother path law, a
specified physical projection, and calibrated units. It does not use a
target observation or a penalty centred at a desired answer.

The change-of-measure identity is the standard Girsanov construction
\cite{Girsanov1960}; the hidden linear filter below uses the
Kalman--Bucy covariance equation \cite{KalmanBucy1961}.
The physical interpretation is a new conditional principle: among a
declared family of effective dynamics, use the member that loses the least
information about the fixed projected mother dynamics. The resulting
mathematical minimizer is derived below. Calling that minimizer a physical
coupling additionally requires this principle and the coefficient-to-coupling
map as physical hypotheses. The reference law itself cannot be changed when
the candidate coupling changes.

\subsubsection{Path laws, covariance matching, and the new principle}

Let $X$ be a stationary, finite-dimensional mother diffusion on a fixed
probability space, and let $Y=\Pi(X)$ take values in $\mathbb R^n$.
Fix the physical energy, temperature and clock units, the map $\Pi$, and
the time-reversal parity of all coordinates. Suppose that, in its own
filtration, the projected process has the semimartingale representation
\begin{equation}
 \label{eq:path30-projected}
 dY_t=\beta_t\,dt+\sigma(Y_t)\,dW_t^Y,
 \qquad Q(y)=\sigma(y)\sigma(y)^\top>0.
\end{equation}
The drift $\beta_t$ may depend on the observed past. Thus this hypothesis
does not assume that projection removes memory. Assume a stationary current
law $\pi_Y$ and a measurable function $\bar\beta$ such that
\begin{equation}
 \label{eq:path30-tower}
 \mathbb E[\beta_t\mid Y_t]=\bar\beta(Y_t)
 \quad\hbox{for almost every }t.
\end{equation}
For a smooth projection of a stationary It\^o diffusion, this identity
follows from conditional expectation of
$D\Pi\,b+\tfrac12 Q_X:D^2\Pi$, provided the projected covariance is the
function $Q(Y)$ appearing in \eqref{eq:path30-projected} and the indicated
semimartingale representation is valid.

Represent a gauge-fixed physical parameter chart by a nonempty closed
convex set $K\subset\mathbb R^d$. Introduce nuisance drift coordinates
$\eta\in\mathbb R^q$. They are coefficients of specified drift features,
not an unrestricted family of background fields. The candidate dynamics are
\begin{equation}
 \label{eq:path30-candidate}
 dY_t=[b_0(Y_t)+\Phi(Y_t)\xi+\Psi(Y_t)\eta]dt
            +\sigma(Y_t)dW_t,\qquad \xi\in K.
\end{equation}
Here $b_0$, the $n\times d$ matrix $\Phi$, and the $n\times q$ matrix
$\Psi$ are fixed before minimization. The initial law of every candidate
is $\pi_Y$. Assume nonexplosion and well-posedness for the declared
candidate laws. On each finite time interval assume the change of drift
satisfies the Girsanov martingale and integrability conditions, so that the
projected reference law $\mathbb R_T$ is absolutely continuous with respect
to the candidate law $\mathbb P_{\xi,\eta,T}$ and has finite relative entropy.
These analytic conditions are separate from parameter identifiability.
The chart identifies distinct points with distinct declared physical
equivalence classes. Global uniqueness on the entire admissible quotient
requires that this chart cover that quotient; otherwise the conclusion
is global only on the declared branch $K$.

The covariance in \eqref{eq:path30-candidate} is the same as that in
\eqref{eq:path30-projected}. This is essential: for two different constant
covariances, the sets of continuous paths with quadratic variation $tQ_1$
and $tQ_2$ are disjoint. Their diffusion path laws are mutually singular,
and a drift-only relative-entropy formula cannot compare them.

\begin{assumption}[Fixed-reference information projection]
\label{ass:path30-principle}
The effective coefficients minimize
\[
 F_T(\xi,\eta)=T^{-1}
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T}),\qquad T>0,
\]
over the declared family. The mother law, units, covariance, projection,
features, nuisance family and coefficient-to-physical-coupling map are fixed
independently of target data. If these primitive inputs still contain an
unselected fundamental parameter, the minimization does not select that
parameter without further information.
\end{assumption}

\subsubsection{Derivation and elimination of nuisance directions}

All expectations below use the reference law. Write
$\delta_t=\beta_t-b_0(Y_t)$ and define
\begin{align}
 H&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Phi],&
 B&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Psi],\notag\\
 V&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}\Psi],&
 h&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}(\bar\beta-b_0)],\notag\\
 g&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}(\bar\beta-b_0)].
 \label{eq:path30-gram}
\end{align}
Assume these quantities and
$c_T=(2T)^{-1}\mathbb E\int_0^T\delta_t^\top Q^{-1}\delta_tdt$
are finite. When $q>0$, assume $V$ is positive definite after redundant
nuisance coordinates have been removed. When $q=0$, all expressions
involving $\Psi,V,B,g$ are absent.

\begin{theorem}[Conditional unique effective coupling]
\label{thm:path30-selection}
Under the preceding hypotheses, the relative-entropy score has the exact
form
\begin{equation}
 \label{eq:path30-quadratic}
 F_T=c_T+\frac12\xi^\top H\xi+\xi^\top B\eta
            +\frac12\eta^\top V\eta-h^\top\xi-g^\top\eta.
\end{equation}
Eliminating the nuisance coordinates gives
\begin{align}
 \eta_*(\xi)&=V^{-1}(g-B^\top\xi),\notag\\
 F_T^{\rm red}(\xi)&=c_T-\tfrac12g^\top V^{-1}g
       +\tfrac12\xi^\top H_{\rm red}\xi-h_{\rm red}^\top\xi,\notag\\
 H_{\rm red}&=H-BV^{-1}B^\top,
 \qquad h_{\rm red}=h-BV^{-1}g.
 \label{eq:path30-reduced}
\end{align}
If $H_{\rm red}\geq\lambda I$ for some $\lambda>0$, this score has one
and only one minimizer on $K$. It is independent of $T$. If
$H_{\rm red}^{-1}h_{\rm red}\in K$, then
\begin{equation}
 \label{eq:path30-selected}
 \xi_*=H_{\rm red}^{-1}h_{\rm red}.
\end{equation}
Otherwise it is the unique point satisfying
$\langle H_{\rm red}\xi_*-h_{\rm red},\xi-\xi_*\rangle\geq0$
for every $\xi\in K$. A fixed physical map $k(\xi)$ then assigns the
unique conditional coupling $k(\xi_*)$.
\end{theorem}

\begin{proof}
Let $u_t=\sigma(Y_t)^{-1}[\beta_t-b_0-\Phi\xi-\Psi\eta]$;
for a rectangular noise factor the same argument uses its minimum-norm
right inverse. The assumed Girsanov identity and martingale integrability
give
\[
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T})
   =\frac12\mathbb E\int_0^T
       |\beta_t-b_0-\Phi\xi-\Psi\eta|_{Q^{-1}}^2dt.
\]
The stochastic integral in the log likelihood has zero reference
expectation. The identical initial laws give no initial entropy term.
Expanding the square proves \eqref{eq:path30-quadratic}; stationarity
fixes the quadratic terms, and \eqref{eq:path30-tower} fixes the linear
terms. The constant $c_T$ may depend on $T$ because the observed filter
can retain memory, but it has no parameter dependence.

Differentiate with respect to $\eta$ to obtain
$V\eta+B^\top\xi-g=0$. Positive definiteness of $V$ gives the displayed
nuisance minimizer. Substitution and completion of the square give
\eqref{eq:path30-reduced}. Its Hessian is exactly $H_{\rm red}$;
there is no parameter-dependent reference measure whose derivative was
omitted. The inequality $H_{\rm red}\geq\lambda I$ gives
\[
 F_T^{\rm red}(\xi)\geq
 c_T-\tfrac12g^\top V^{-1}g
       +\tfrac\lambda2|\xi|^2-|h_{\rm red}|\,|\xi|.
\]
Thus sublevel sets on the closed finite-dimensional set $K$ are compact.
A minimizing sequence converges along a subsequence and continuity gives
attainment. Strict convexity on the convex domain gives uniqueness.
Differentiation gives the variational inequality and, at an admissible
unconstrained critical point, \eqref{eq:path30-selected}. The $T$-dependent
constant does not change this minimizer.
\end{proof}

The hypothesis on the reduced matrix has a concrete meaning. In the
Hilbert space of drift features with norm
$\|f\|^2=\mathbb E_{\pi_Y}f^\top Q^{-1}f$,
\begin{equation}
 \label{eq:path30-rank}
 v^\top H_{\rm red}v
     =\inf_{w\in\mathbb R^q}\|\Phi v+\Psi w\|^2.
\end{equation}
Indeed, expanding this norm and minimizing gives
$w=-V^{-1}B^\top v$. Hence positive reduced rank means that no nonzero
physical parameter direction can be absorbed by the declared nuisance
drifts. Full rank before this elimination is insufficient.

If the quotient needs finitely many disjoint branch charts $K_j$, use
the same reference law and time interval in every score. Suppose each
branch satisfies the theorem and has minimum score $m_j$. If one branch
$j_*$ has $m_j-m_{j_*}\geq\delta>0$ for every $j\ne j_*$, the minimizer
on their union is unique: every other branch has strictly larger score,
and the selected branch has a unique minimizer. The positive gap is an
extra comparison of branch minima, not a gap to arbitrarily nearby
points in a continuous chart. Branch-dependent constants in the entropy
score must be retained in this comparison. Without this coverage or
strict branch comparison, chart uniqueness is not quotient uniqueness.

\subsubsection{Stability of the selected coefficients under refinement}

The information projection also supplies an error estimate. Suppose
$H_r\geq\lambda I$ and $H\geq\lambda I$ are reduced matrices on the
same closed convex $K$, with linear coefficients $h_r,h$ and minimizers
$\xi_r,\xi_*$. The two variational inequalities imply
\begin{equation}
 \label{eq:path30-refinement}
 |\xi_r-\xi_*|
 \leq\frac{\|H_r-H\|\,|\xi_*|+|h_r-h|}{\lambda}.
\end{equation}
To prove it, use $\xi_*$ as a comparison in the first inequality and
$\xi_r$ in the second. Subtracting gives
$\lambda|\xi_r-\xi_*|^2\leq
 |(H_r-H)\xi_*-(h_r-h)|\,|\xi_r-\xi_*|$.
Cancel the nonzero distance; the zero case is immediate. Uniform reduced
rank and convergent reference Gram integrals therefore imply convergence
of the conditional selector. They do not establish removal of a physical
field regulator unless those integrals and their physical matching also
converge.

\subsubsection{A finite mother model with an explicit nonzero selected drift}

Consider the dimensionless, fully specified example
\begin{equation}
 \label{eq:path30-example}
 dX=-A X\,dt+\sqrt2\,dW,\qquad
 A=\begin{pmatrix}1&0.25&0.15\\-0.15&1.4&0.2\\0.1&-0.2&2\end{pmatrix},
 \qquad Y=(X_1,X_2).
\end{equation}
The symmetric part of $A$ is positive definite, so every eigenvalue has
positive real part. The unique Gaussian invariant covariance is
\[
 C_X=2\int_0^\infty e^{-At}e^{-A^\top t}dt,
 \qquad AC_X+C_XA^\top=2I.
\]
Write $C=(C_X)_{YY}$, $a=A_{Y3}$ and
$r=(C_X)_{3Y}C^{-1}$. Gaussian conditional expectation gives
\[
 \bar\beta(y)=-[A_{YY}+ar]y=:-B_*y.
\]
The candidate damping matrix is
$B_\xi=\left(\begin{smallmatrix}k_1&g-\omega_c\\g+\omega_c&k_2\end{smallmatrix}\right)$.
Take $K=\mathbb R^4$ and no nuisance coordinates. Every candidate is a
nonexplosive linear diffusion on a finite time interval; it need not have
an invariant law for the path comparison to be defined. The reference
observation and its conditional hidden mean form an augmented linear
filter with bounded deterministic coefficients on each such interval.
Replacing the observation drift by $-B_\xi Y$ leaves this augmented
system linear. Localization of the change-of-drift exponential therefore
gives shifted laws with uniform finite-time second-moment bounds. Their
probability of reaching a localization radius $R$ is $O(R^{-2})$, so no
mass is lost when the radius tends to infinity and the exponential has
mean one. This proves the finite-time Girsanov martingale condition here;
Gaussian second moments also give the required entropy integrability.
Its four independent linear features and $Q_Y=2I$ give a positive
Gram matrix: a nonzero matrix difference $D$ has
$\mathbb E|DY|^2=\operatorname{tr}(DCD^\top)>0$ since $C>0$.
Thus the theorem uniquely selects $B_*$. The $YY$ block of the covariance
equation gives $B_*C+CB_*^\top=2I$, which also proves stability of $B_*$.

This selection does not make the projected process Markovian. For the
hidden coordinate, stationary filtering has variance $P$ satisfying
\[
 0=-2A_{33}P+2-\tfrac12|a|^2P^2,
 \qquad P=\frac{2}{A_{33}+\sqrt{A_{33}^2+|a|^2}}.
\]
This follows from the scalar Kalman--Bucy covariance equation after
observing $dY+A_{YY}Ydt=-aX_3dt+\sqrt2dW_Y$; the hidden noise is
independent of the observation noise. Conditioning on the full past
leaves $P$, whereas conditioning on the current $Y$ leaves
$v_0=(C_X)_{33}-(C_X)_{3Y}C^{-1}(C_X)_{Y3}$. The limiting minimum
path entropy rate is
\begin{equation}
 \label{eq:path30-memory-floor}
 F_{\min}=\tfrac14|a|^2(v_0-P)\geq0.
\end{equation}
It follows from the conditional variance of
$\mathbb E[X_3\mid Y_{(-\infty,t]}]-rY_t$ and the same Girsanov
formula. The finite-time filter initialized from $Y_0$ converges to the
positive stationary Riccati root; its transient contribution vanishes in
the entropy rate. A nonzero minimum records unresolved memory rather than
an exact generator intertwining.

Solving the covariance equation in exact rational arithmetic gives
\[
 B_*\simeq\begin{pmatrix}
 0.991086457297&0.251978689569\\
 -0.161884723605&1.402638252758
 \end{pmatrix}.
\]
The selected coefficients are approximately
\[
 \begin{aligned}
 k_1&=0.991086457297,& k_2&=1.402638252758,\\
 g&=0.045046982982,& \omega_c&=-0.206931706587.
 \end{aligned}
\]
The four Gram eigenvalues are approximately $0.356056$, $0.505232$,
$0.712284$ and $1.010710$; exact positive leading minors
also establish its positive definiteness. If a nuisance feature duplicates
the circulation feature, the reduced rank is three and that parameter is
not selected. The memory floor in \eqref{eq:path30-memory-floor} is
$3.470142914\times10^{-5}$ per declared time unit. These are exact-formula
finite-model quantities rounded for display, not physical measurements.

For any real $s$, the alternatives
$B_s=B_*+sJC^{-1}$, $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
have exactly the same stationary covariance. Their excess path score is
$\operatorname{tr}[(B_s-B_*)^\top(B_s-B_*)C]/4$, strictly positive for
$s\ne0$. This illustrates why a stationary density alone misses
circulation information. All numbers in this example are mother-model
inputs or derived effective drift coefficients. None is a determination
of $\lambda_3$, $m_\varphi$ or a universal physical coupling.

\subsubsection{What the conditional selection closes}

The result replaces an assumed convexity assertion by a derived quadratic
functional and an explicit reduced-rank condition. It closes the selection
problem for a specified projected reference law and a specified effective
feature family. Applying it to the unified physical model requires its
parameter-independent primitive reference, physical projection and
coefficient map. If changing $\xi$ also changes that reference, or if all
physical features lie in the nuisance span, the theorem does not apply.
Thus adding its conditions is mathematically sufficient, while verifying
those conditions in the full physical branch remains a separate task.

\subsection{Frozen prediction and an exact condition for statistical separation}
\label{subsec:observation30}

A frozen prediction is a distribution for new data, not a promise that
those data will support the theory. This distinction can be expressed
without a particular detector. Let $\mathcal C$ contain every calibration
datum and every design choice. Conditional on $\mathcal C$, freeze the
physical parameters, source treatment, forward map, detector response,
noise model, analysis window and decision rule. The test likelihood is the
sampling law conditional on this calibration record. New test outcomes
are not used to choose the frozen inputs. Conditional independence of test
events is imposed only where stated; integrating one uncertain shared
parameter can make those events dependent. A retrospectively chosen split
of previously inspected data does
not acquire this property merely by being renamed a holdout set.

Write $p_*(d\mid i)$ for the frozen prediction, $p_0(d\mid i)$ for a
specified baseline, and $q(d\mid i)$ for the actual test distribution.
Here $i$ denotes independently supplied source or instrument inputs.
Assume common dominating measures, positive model densities on the support
of $q$, and integrable log density ratios. For the relative-entropy
identity, also require both conditional relative entropies to be finite
with finite averages over $I$; otherwise their difference could be the
undefined expression $\infty-\infty$. All statements below are
conditional on the frozen calibration record.

\begin{proposition}[Expected predictive advantage]
\label{prop:observation30-KL}
The mean test log ratio obeys
\begin{equation}
 \label{eq:observation30-KL}
 \mathbb E_q\log\frac{p_*(D\mid I)}{p_0(D\mid I)}
 =\mathbb E_I\left[
 D(q(\cdot\mid I)\Vert p_0(\cdot\mid I))
 -D(q(\cdot\mid I)\Vert p_*(\cdot\mid I))\right].
\end{equation}
If $q=p_*$, this quantity is nonnegative and is strictly positive exactly
when the frozen and baseline distributions differ on a set of source
inputs of positive probability. For independent identically distributed
test pairs with an integrable log ratio, the sample average converges
almost surely to this expectation.
\end{proposition}
\begin{proof}
For fixed $i$, subtract the two integrals
$\int q\log(q/p_0)$ and $\int q\log(q/p_*)$. The terms $\log q$
cancel and leave $\int q\log(p_*/p_0)$. Average over $I$ to obtain
\eqref{eq:observation30-KL}. Relative entropy is nonnegative, with equality
precisely for equal probability distributions. The convergence statement
is the strong law applied to the integrable independent log ratios.
\end{proof}

The same identity explains a negative result: an incorrect frozen
prediction can be farther from $q$ than the baseline. Theorem-level
mathematical consistency does not fix $q$. Moreover, a free source nuisance
parameter that reproduces the physical response can eliminate observable
separation even when the physical coefficients were selected uniquely.

\subsubsection{A finite-sample result with specified detector noise}

An explicit power calculation is possible when each test event has a
fixed finite detector vector, an independently fixed positive covariance
$\Sigma_e$, and two fully specified mean vectors $\mu_{*,e},\mu_{0,e}$.
Assume independent Gaussian noise with this same covariance under both
models. Put
\begin{equation}
 \label{eq:observation30-distance}
 s_e=\mu_{*,e}-\mu_{0,e},\qquad
 v_e=s_e^\top\Sigma_e^{-1}s_e,\qquad V=\sum_{e=1}^n v_e.
\end{equation}
These means include the physical detector map. A field amplitude, a mode
frequency or a source catalogue entry alone is not a detector mean vector.

\begin{theorem}[Conditional finite-sample detection power]
\label{thm:observation30-power}
For $V>0$, the summed log likelihood ratio
\[
 L=\sum_e\left[s_e^\top\Sigma_e^{-1}(D_e-\mu_{0,e})-\tfrac12v_e\right]
\]
has law $N(V/2,V)$ under the frozen model and $N(-V/2,V)$ under the
baseline. A threshold
$h_\alpha=-V/2+\sqrt V\,z_{1-\alpha}$ has false-positive probability
$\alpha$ and frozen-model power
\begin{equation}
 \label{eq:observation30-power}
 1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V).
\end{equation}
Here $\Phi_{\rm N}$ is the standard normal cumulative distribution
function and $z_p=\Phi_{\rm N}^{-1}(p)$. For $0<\alpha,\beta<1/2$,
power at least $1-\beta$ is equivalent to
$V\geq(z_{1-\alpha}+z_{1-\beta})^2$.
\end{theorem}
\begin{proof}
Expanding the two Gaussian quadratic forms cancels their common covariance
normalization and gives the displayed expression for $L$.
Under the frozen model, $D_e=\mu_{0,e}+s_e+\varepsilon_e$, so the
event contribution is $v_e/2+s_e^\top\Sigma_e^{-1}\varepsilon_e$.
The random term has mean zero and variance $v_e$. Under the baseline,
the mean is instead $-v_e/2$ and the variance is unchanged. Independence
adds means and variances, proving both normal laws. Standardizing the
baseline gives the threshold and its false-positive rate. Standardizing
the frozen-model distribution gives \eqref{eq:observation30-power}.
Finally $1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V)\geq1-\beta$ is
equivalent to $\sqrt V\geq z_{1-\alpha}+z_{1-\beta}$.
\end{proof}

For example, $\alpha=\beta=0.05$ requires $V\geq10.822174$.
This is a design sensitivity criterion for the specified Gaussian
experiment, not an observed significance. If $V=0$, both distributions
are identical and no test based on these vectors can distinguish them.
Unknown covariance, fitted nuisance parameters, non-Gaussian noise,
selection effects and posterior mixtures change the likelihood calculation;
they cannot be absorbed into this fixed-mean theorem without derivation.

\subsubsection{Independent checks across several physical branches}

For independent branch data, log likelihood ratios and their expected
advantages add. A joint test must use the same frozen shared physical
parameters in every branch, with declared branch-specific source inputs.
If the physical parameter is represented by a frozen posterior mixture
rather than a single value, its joint predictive density is
\[
 p_*(D_1,\ldots,D_n)
   =\int\prod_{e=1}^n p(D_e\mid\vartheta,I_e)
                   \,\Pi_{\rm cal}(d\vartheta).
\]
The common parameter is integrated once after multiplying event likelihoods.
Multiplying separately mixed event predictions generally corresponds to
independent parameters and does not test the shared-coupling model.

These results close the mathematical definition, expectation and
sensitivity of a conditional independent test. They do not establish that
real GWOSC, NICER, EHT or turbulence observations follow the proposed
distribution. That conclusion requires the completed forward map and an
actual frozen-data comparison. In particular, the existing retrospective
strain calculation retains its recorded unresolved preference and is not
upgraded by this theorem.

\subsection{Common physical parameters and propagated prediction errors}
\label{subsec:physical-prediction33}

A common dynamical description becomes restrictive when one parameter
choice determines several measurable responses. This requires more than
using the same symbol in several equations. The physical units, projection,
source data, and nuisance parameters must be fixed before a comparison.
We give quantitative conditions for this interpretation. The results apply
to a specified physical branch; an unevaluated observation map remains
an additional input.

\subsubsection{Physical constraints and observable directions}

Let $\vartheta$ belong to a gauge-fixed $p$-dimensional physical chart,
and let $C(\vartheta)=0$ be a set of derived cross-sector constraints.
At a regular point where $DC$ has constant rank $r$, the constant-rank
theorem gives a local admissible manifold of dimension $p-r$.
Its tangent space is $\ker DC$. This count is local and does not compare
disconnected branches. A constraint obtained by fitting the observation
being tested does not supply independent predictive information.

Choose a matrix $Z$ whose columns span $\ker DC$. For a differentiable
observation map $\mathcal O(\vartheta,\eta)$ with nuisance parameter
$\eta$ and a fixed positive observation covariance $\Sigma$, put
\[
 J_\vartheta=\Sigma^{-1/2}D_\vartheta\mathcal O\,Z,
 \qquad J_\eta=\Sigma^{-1/2}D_\eta\mathcal O,
 \qquad P_\eta=J_\eta J_\eta^+.
\]
The superscript $+$ denotes the Moore--Penrose inverse. The locally
profiled information matrix is
\begin{equation}
 \label{eq:physical33-information}
 I_{\rm phys}=J_\vartheta^T(I-P_\eta)J_\vartheta.
\end{equation}
Indeed, minimizing $\|J_\vartheta v+J_\eta w\|^2$ over $w$ removes
the orthogonal projection onto the nuisance range and leaves
$v^TI_{\rm phys}v$. Positivity of this matrix means that no nonzero
allowed infinitesimal physical change can be absorbed by the declared
nuisance parameters. It does not imply global identifiability or internal
selection of the physical parameter.

\subsubsection{A quantitative error bound for a conditional selector}

Suppose a fixed-reference reduction gives the quadratic objective
$F(\xi)=\tfrac12\xi^TH\xi-h^T\xi+c$, after eliminating nuisance
directions. All reference inputs are held fixed. Let $H\succeq\gamma I$,
$\gamma>0$, and suppose the unconstrained minimizer belongs to the
interior of the allowed chart.

\begin{proposition}[Perturbation of a selected effective coefficient]
\label{prop:physical33-selector-error}
Let $\widehat H=H+E$ be symmetric, $\|E\|\leq e<\gamma$, and
$\widehat h=h+f$, $\|f\|\leq d$. If both minimizers are interior, then
\[
 \|\widehat\xi-\xi_*\|
 \leq\frac{d+e\|\xi_*\|}{\gamma-e},
 \qquad \xi_*=H^{-1}h,
 \quad\widehat\xi=\widehat H^{-1}\widehat h.
\]
For a physical map $K$ with Lipschitz constant $L_K$ on the segment
joining these points, the physical-coefficient error is at most $L_K$
times this bound.
\end{proposition}
\begin{proof}
The eigenvalue bound gives $\widehat H\succeq(\gamma-e)I$.
Subtracting the two normal equations yields
$\widehat H(\widehat\xi-\xi_*)=f-E\xi_*$. Apply the inverse norm
bound $(\gamma-e)^{-1}$ and the triangle inequality. The last claim is
the defining Lipschitz estimate for $K$.
\end{proof}

An a posteriori variant is
$\|\widehat\xi-\xi_*\|\leq
(d+e\|\widehat\xi\|)/\gamma$, obtained by multiplying the difference
by $H$. Statistical and discretization contributions to $d,e$ must be
included. A boundary minimizer requires a variational-inequality estimate;
the displayed interior formula cannot be used across an active-set change.
Neither estimate fixes a fundamental parameter that is still free in the
reference law or in $K$.

\subsubsection{Dimensionful matching across source scales}

On the specified curvature--scalar branch, let $M$ be the geometrized
source mass, $M_P$ the Planck normalization, $m_\varphi$ the physical
scalar mass, and $\lambda_3$ its curvature coupling. In units
$c=\hbar=1$, $M$ has length dimension, $M_P$ and $m_\varphi$ have
inverse-length dimension, and $\lambda_3$ has length dimension. Define
\begin{equation}
 \label{eq:physical33-scaling}
 \mu(M)=m_\varphi M,\qquad
 \epsilon(M)=\frac{\lambda_3}{M_PM^2},\qquad
 \zeta(M)=\epsilon(M)^2.
\end{equation}
Thus a fixed physical parameter pair gives
$\mu(M_2)/\mu(M_1)=M_2/M_1$ and
$\zeta(M_2)/\zeta(M_1)=(M_1/M_2)^4$. Fixing the same nonzero
$\mu$ independently at different masses changes $m_\varphi$.
For cosmological sources, the mass in $\mu$ is the source-frame mass;
the product of detector-frame mass and observed frequency equals the
corresponding source-frame product under the stated redshift convention.

For the isolated action with linear $\lambda_3\varphi\mathcal G$
and a quadratic scalar potential, the transformation
$(\lambda_3,\varphi)\mapsto(-\lambda_3,-\varphi)$ leaves the action
invariant. Even metric responses therefore cannot identify the sign of
$\lambda_3$ independently of this field convention. Additional matter
couplings may make relative signs measurable, but they must be specified.

Suppose two dimensionless responses on the same source satisfy
\[
 X=\zeta C+R_X,\qquad Y=\zeta D+R_Y,
 \qquad |R_X|\leq A_X\zeta^2,\quad |R_Y|\leq A_Y\zeta^2.
\]
Then elimination of the common amplitude gives the exact bound
\begin{equation}
 \label{eq:physical33-cross-relation}
 |DX-CY|\leq(|D|A_X+|C|A_Y)\zeta^2.
\end{equation}
The proof is the identity $DX-CY=DR_X-CR_Y$ and the triangle
inequality. This form remains meaningful if $C$ is small or vanishes.
For numerical coefficients and responses, their additional errors must
also be propagated. The relation becomes a physical prediction only after
$C,D$, their matching, and their remainders have been calculated.

\subsubsection{From field residuals to a detector likelihood}

For a specified linear boundary realization $Ak=s$, an inverse estimate
$\|A^{-1}\|\leq K_A$ gives
$\|k-k_N\|\leq K_A\|s-Ak_N\|$. A discretization requires separate
consistency and boundary errors. A small matrix residual is not, by itself,
a bound for a continuum inverse. The same distinction applies when the
observable depends on a derivative of $k$ or on a poorly conditioned
resonance.

For a finite detector vector, take one fixed positive covariance
$\Sigma$ and the norm $\|v\|_\Sigma^2=v^T\Sigma^{-1}v$. Let the exact
prediction be $h$, the computed prediction $h+\delta h$, and the residual
$r=d-h$. The Gaussian log likelihood obeys
\begin{equation}
 \label{eq:physical33-likelihood-error}
 |\log L(h+\delta h)-\log L(h)|
 \leq\|r\|_\Sigma\|\delta h\|_\Sigma
                 +\tfrac12\|\delta h\|_\Sigma^2.
\end{equation}
To prove this, expand
$-\tfrac12(\|r-\delta h\|_\Sigma^2-\|r\|_\Sigma^2)$ and use
Cauchy--Schwarz. The covariance and normalization must be the same in
the two likelihoods. Noise-model and parameter-integration errors are
additional contributions.

There is also a useful bound for a common frozen calibration posterior
$\Pi$. Suppose event likelihoods are positive and
$|\log\widehat L_e(\vartheta)-\log L_e(\vartheta)|\leq b_e$
uniformly on its support. Multiplication followed by integration gives
\[
 e^{-\sum_e b_e}\int\prod_eL_e\,d\Pi
 \leq\int\prod_e\widehat L_e\,d\Pi
 \leq e^{\sum_e b_e}\int\prod_eL_e\,d\Pi.
\]
Hence the joint predictive log likelihood has error at most $\sum_e b_e$.
The posterior is integrated once for the shared parameter. Changing it
between test events invalidates this bound for a common-parameter test.

These estimates connect conditional mathematical control to observable
accuracy. They neither select the data-generating law nor guarantee a
favorable comparison. An independent test requires untouched data,
specified source and detector maps, and a predicted separation larger
than the relevant numerical and systematic uncertainties.

\subsection{Calibrated parameters and the scope of empirical evidence}
\label{sec:evidence34-scope}

A predictive physical branch may contain constants determined by measurement.
Internal selection of every constant is a stronger claim than predictive
adequacy. Once an identifiable parameter vector has been calibrated, an
effective theory is tested by carrying that vector, its uncertainty and the
same observation map to a different measurement. The distinction is between
parameters fixed before prediction and parameters adjusted to its outcome.
An internally unique coupling is therefore not a prerequisite for a useful
test. Conversely, identifying a coupling from data does not prove that the
mother model selects it without physical inputs.

Let $\vartheta$ denote shared physical parameters and let $\eta_b$ denote
independently specified experimental conditions and nuisance parameters in
branch $b$. A joint prediction has the form
\begin{equation}
 p(D_{\rm test}\mid D_{\rm cal})
 =\int p(D_{\rm test}\mid\vartheta,\eta_{\rm test})
 p(\vartheta,\eta_{\rm test}\mid D_{\rm cal})
 \,d\vartheta\,d\eta_{\rm test}.
 \label{eq:evidence34-predictive}
\end{equation}
Here the distribution of test conditions is specified from the experimental
design or independent auxiliary measurements. It is not inferred from the
test responses whose prediction is being assessed. In a frequentist
implementation the analogous calculation propagates calibration and
instrument uncertainty through a fixed forward map. In either approach,
changing a common parameter to improve a held-out response invalidates that
response as a test of the previously fixed prediction.

A finite stochastic example supplies a precise warning. A projected
Ornstein--Uhlenbeck process and its optimal stationary Markov approximation
can have exactly the same invariant covariance while having different
frequency responses and time correlations. Thus agreement with an
equilibrium distribution does not establish agreement with dynamical
observations. The response difference must also exceed the uncertainty
of the chosen observation protocol. Independent numerical implementations
test an implementation; independent noise realizations test sampling;
experimental observations test a physical observation map. These are
distinct uses of independence.

For the present family, thermal response and finite-regulator entropy
provide accessible branch tests. Neither a successful thermal test nor
a downloaded black-hole data set supplies the missing gravitational
waveform. A massive rotating calculation still requires the coupled
tensor, scalar and constraint sectors, the physical boundary conditions,
and a controlled detector response. Likewise, a turbulence test requires
the actual nonlinear projected generator, forcing covariance and
observation filter. A common parameter establishes a cross-sector
prediction only after these maps have been derived and the same
dimensionful parameter has been used in each sector.

\providecommand{\ThermalHeading}{\subsection}
\ThermalHeading{A fixed finite mother process and its stationary law}
\label{sec:thermal34-mother}

A hidden degree of freedom can store information about the earlier state
of an observed system. Eliminating that degree of freedom therefore changes
more than the equal-time distribution. To examine this effect without
introducing an uncontrolled continuum approximation, consider the declared,
dimensionless process
\begin{align}
 dX_t&=(-AX_t+Gf(t))\,dt+\sqrt{2}\,dW_t,\notag\\
 A=\begin{pmatrix}1&.25&.15\\-.15&1.4&.2\\.1&-.2&2\end{pmatrix},
 &\qquad G=\begin{pmatrix}1\\0\\0\end{pmatrix}.
 \label{eq:thermal34-mother}
\end{align}
Here $W$ is a three-dimensional standard Brownian motion, $X=(Y,Z)$,
$Y=(X_1,X_2)$, and $P=(I_2\ 0)$ is the observation projection.
The entries of $A$, the noise strength and the time unit are inputs.
They are neither measured thermal constants nor curvature couplings.
The forcing is deterministic and the unforced stationary law is used
as the initial distribution for the response experiment.

The symmetric part of $A$ is
\[
 A_s=\begin{pmatrix}1&.05&.125\\.05&1.4&0\\.125&0&2\end{pmatrix}.
\]
For a real vector $v$, the inequality $2|v_i v_j|\le v_i^2+v_j^2$
gives $v^T A_s v\ge .825|v|^2$. Consequently
$\|e^{-At}\|_2\le e^{-.825t}$. In particular,
\begin{equation}
 C=2\int_0^\infty e^{-At}e^{-A^Tt}\,dt,
 \qquad AC+CA^T=2I_3
 \label{eq:thermal34-covariance}
\end{equation}
exists and is positive definite: its quadratic form is the integral of
$2|e^{-A^Tt}v|^2$, which is strictly positive for $v\ne0$.
Differentiating the integrand proves the Lyapunov equation. Conversely,
the difference $H$ between any two solutions satisfies
$e^{-At}He^{-A^Tt}=H$ and must vanish as $t\to\infty$.

The explicit solution with $f=0$ is
$X_t=e^{-At}X_0+\sqrt2\int_0^t e^{-A(t-s)}dW_s$.
It proves invariance of $N(0,C)$ and convergence in distribution from
every fixed initial point. It also proves uniqueness of the invariant
probability without a moment assumption: if $\phi$ is the characteristic
function of an invariant law, then
\[
 \phi(k)=\phi(e^{-A^Tt}k)
 \exp\{-\tfrac12 k^T(C-e^{-At}Ce^{-A^Tt})k\}.
\]
Continuity of $\phi$ at zero and $t\to\infty$ give
$\phi(k)=\exp(-k^TCk/2)$. With finite second moments, synchronous coupling
also gives a Wasserstein contraction factor $e^{-.825t}$.
This is a theorem for the specified finite model, not for every branch
of the unified theory.

The computed covariance and stationary Markov drift are
\begin{align}
 C&\simeq\begin{pmatrix}
 1.010676204&-.006617615&-.060145331\\
 -.006617615&.712178430&.009787776\\
 -.060145331&.009787776&.503986044
 \end{pmatrix},\label{eq:thermal34-Cvalue}\\
 B&=A_{yy}+A_{yz}C_{zy}C_{yy}^{-1}
 \simeq\begin{pmatrix}.991086457&.251978690\\
 -.161884724&1.402638253\end{pmatrix}.
 \label{eq:thermal34-Bvalue}
\end{align}
Indeed, Gaussian conditioning gives
$\mathbb E[Z\mid Y]=C_{zy}C_{yy}^{-1}Y$.
The upper-left block of \eqref{eq:thermal34-covariance} implies
$BC_{yy}+C_{yy}B^T=2I_2$. Thus
$d\bar Y=-B\bar Y\,dt+\sqrt2\,dW_y$ has the correct stationary
covariance. This conditional drift does not make $Y$ an exact Markov
process, and its unforced selection does not establish exact driven response.

\ThermalHeading{Exact elimination produces memory and colored noise}
\label{sec:thermal34-elimination}

Write $a=A_{zz}=2$ and partition $A$ into observed and hidden blocks.
Variation of constants in the hidden equation gives
\begin{align}
 Z_t={}&e^{-at}Z_0-\int_0^t e^{-a(t-s)}A_{zy}Y_s\,ds
       +\int_0^t e^{-a(t-s)}G_z f(s)\,ds\notag\\
      &+\sqrt2\int_0^t e^{-a(t-s)}dW_z(s).
 \label{eq:thermal34-hidden}
\end{align}
Substitution into the $Y$ equation yields a positive-sign memory term
$\int_0^t A_{yz}e^{-a(t-s)}A_{zy}Y_s\,ds$, an initial contribution
$-A_{yz}e^{-at}Z_0$, and a colored random force
$-\sqrt2 A_{yz}\int_0^t e^{-a(t-s)}dW_z(s)$, in addition to
the direct drift, forcing and white noise. The sign follows from the
two minus signs in the original off-diagonal drifts. It must not be
replaced by an assumed dissipative sign. Stability follows here from
the full matrix estimate, not from the memory kernel alone.

For a stationary realization on the entire time axis, the lower
integration limit is $-\infty$. The hidden noise contribution then has
covariance
\begin{equation}
 \mathbb E[\xi_z(t)\xi_z(s)^T]
 =a^{-1}e^{-a|t-s|}A_{yz}A_{yz}^T.
 \label{eq:thermal34-colored}
\end{equation}
This follows by the It\^o isometry and
$2\int_{-\infty}^{\min(t,s)}e^{-a(t+s-2u)}du
=a^{-1}e^{-a|t-s|}$.
The driving white noises in the two blocks are independent.
The hidden initial state in a finite-time stationary experiment is
correlated with $Y_0$ and cannot be replaced by an independent draw
without changing transient correlations.

\ThermalHeading{Response and fluctuation spectra obey the same elimination}
\label{sec:thermal34-response}

Use the forcing convention $f(t)=\operatorname{Re}e^{i\omega t}$.
The complex susceptibility, defined by the steady mean response per
unit forcing amplitude, is
\begin{align}
 H(\omega)&=(A+i\omega I_3)^{-1},\qquad
 \chi(\omega)=PH(\omega)G,\notag\\
 R_z(\omega)&=(a+i\omega)^{-1},\notag\\
 R(\omega)&=[A_{yy}+i\omega I_2-A_{yz}R_zA_{zy}]^{-1},\notag\\
 \chi(\omega)&=R(\omega)[G_y-A_{yz}R_zG_z].
 \label{eq:thermal34-schur}
\end{align}
To verify the last identity, solve the hidden row of
$(A+i\omega I)x=G$ for $z=R_z(G_z-A_{zy}y)$ and substitute into
the observed row. Invertibility follows from stability of $A$ and
$a>0$. This derivation also displays the hidden forcing correction,
which happens to vanish for the declared $G$.

Define the two-sided spectrum by
$S_Y(\omega)=\int_{\mathbb R}e^{-i\omega t}
\mathbb E[Y_tY_0^T]dt$, so that
$C_{yy}=(2\pi)^{-1}\int S_Y(\omega)d\omega$.
The white-noise spectrum is $2I_3$. Fourier transformation gives
\begin{align}
 S_Y(\omega)&=PH(\omega)(2I_3)H(\omega)^\dagger P^T\notag\\
 &=R(\omega)[2I_2+2|R_z(\omega)|^2A_{yz}A_{yz}^T]
 R(\omega)^\dagger.
 \label{eq:thermal34-spectrum}
\end{align}
The dagger denotes conjugate transpose. The second equality follows
by eliminating the hidden white-noise input with the same block
inverse used for the forcing. Retaining the memory correction in $R$
but omitting the colored-noise term changes the fluctuation law.
Neither equality is an equilibrium fluctuation--dissipation theorem:
the declared matrix includes stationary circulation.

For the selected memoryless model, the corresponding susceptibility is
$(B+i\omega I_2)^{-1}G_y$. The two lag covariances are
$Pe^{-At}CP^T$ and $e^{-Bt}C_{yy}$ for $t\ge0$.
They agree at $t=0$ but generally not at positive lags.
Thus invariant-law recovery, response recovery and path-law recovery
are separate mathematical requirements.

\ThermalHeading{Entropy decay and stationary irreversibility are distinct}
\label{sec:thermal34-entropy}

For the unforced diffusion, let $\pi=N(0,C)$ and
$u(x)=(-A+C^{-1})x$. The stationary probability current is
$j_*(x)=u(x)\pi(x)$ and satisfies $\nabla\cdot j_*=0$ by
\eqref{eq:thermal34-covariance}. If $p=f\pi$ is a smooth positive
density with sufficiently decaying boundary terms, its evolution is
\[
 \partial_t(f\pi)=-\nabla\cdot(uf\pi)+\nabla\cdot(\pi\nabla f).
\]
Multiply by $1+\log f$ and integrate. The circulation contribution
is $\int u\cdot\nabla f\,d\pi=0$ and the diffusion contribution is
negative. Hence
\begin{equation}
 \frac{d}{dt}\int f\log f\,d\pi
 =-\int \frac{|\nabla f|^2}{f}\,d\pi\le0.
 \label{eq:thermal34-relative-entropy}
\end{equation}
This statement extends to finite relative entropy initial laws by
regularization and lower semicontinuity. It does not assert monotonicity
of the differential Shannon entropy or positivity on every trajectory.

Assign all three coordinates even parity under time reversal. The
stationary reversed drift is $b^R=-b+2\nabla\log\pi$ with
$b=-Ax$. Consequently $b-b^R=2u$. The stationary path relative
entropy per unit time, from the drift change formula at diffusion
covariance $2I_3$, is
\begin{equation}
 \sigma_{\rm path}=\frac14\mathbb E_\pi|b-b^R|^2
 =\operatorname{tr}[(-A+C^{-1})^T(-A+C^{-1})C]
 \simeq0.1194617975.
 \label{eq:thermal34-path-entropy}
\end{equation}
The finite-time change-of-measure identity can be justified first for
stopped linear diffusions and then by Gaussian integrability and
localization. Its stationary rate is finite because $C$ is finite.
It vanishes exactly when $A=C^{-1}$, which is detailed balance in this
even-parity setting. Different physical reversal parities require a
different reversed process. Identification of this information-theoretic
rate with reservoir entropy additionally requires a physical energy,
reservoir temperatures and local detailed balance. In particular,
relative entropy can cease changing at stationarity while the
stationary path entropy rate remains positive.

\ThermalHeading{Frozen response calculations and their resolving power}
\label{sec:thermal34-computation}

For $X_0\sim N(0,C)$ and $f(t)=\cos(\omega t)$, direct integration gives
\begin{equation}
 m(t)=\operatorname{Re}\{[e^{i\omega t}I_3-e^{-At}]
 (A+i\omega I_3)^{-1}G\}.
 \label{eq:thermal34-mean}
\end{equation}
Differentiating this expression verifies $\dot m=-Am+G\cos\omega t$
and $m(0)=0$. Deterministic forcing leaves the covariance equal to $C$.
At step length $h$, define $F=e^{-Ah}$ and
$Q_h=C-FCF^T=2\int_0^h e^{-As}e^{-A^Ts}ds$.
The exact update uses independent $N(0,Q_h)$ increments and forcing
increment
\[
 \operatorname{Re}\{e^{i\omega t}
 (e^{i\omega h}I_3-F)(A+i\omega I_3)^{-1}G\}.
\]
It introduces no Euler time-discretization bias for this linear model.

The calculation used $h=.05$, duration $30$, frequencies $.3,1,3$,
and $8192$ independent replicas at each frequency. Inputs and noise
seeds were fixed before drawing the trajectories. A separate adaptive
ordinary differential equation solver checked the mean formula.
These are synthetic observations generated under declared parameters.
\begin{center}
\begin{tabular}{lrr}
\hline
Frequency & Mean ODE discrepancy & Monte Carlo mean RMS error\\
\hline
$.3$ & $1.46\,10^{-12}$ & $.01033$\\
$1$ & $1.40\,10^{-12}$ & $.01157$\\
$3$ & $6.96\,10^{-13}$ & $.01124$\\
\hline
\end{tabular}
\end{center}
The tabulated discrepancies round the computed bounds upwards.
Over $160$ logarithmically spaced frequencies in $[.03,30]$, the
block-inverse and full-system susceptibilities differed by at most
$4.45\,10^{-16}$, and their spectral matrices by
$1.78\,10^{-15}$. The largest relative susceptibility difference
between the full and memoryless models on that grid was $.0041702$.
This maximum is a grid result, not a certified supremum over frequencies.

At times $2,5,10,20,30$, the coordinate standard errors are exactly
$\sqrt{C_{ii}/8192}$. A Bonferroni simultaneous $95\%$ bound for
$30$ scalar checks uses $z=3.14398$ and does not require independence
among the checks. All selected snapshot means were within this bound.
The shaded envelope in the response plot is calibrated at these
snapshots; it is not a simultaneous confidence band for the entire curve.
The corresponding numerical diagnostic is shown in Figure~\ref{fig:thermal34-response}.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{thermal34_frozen_response.pdf}
 \caption{Synthetic mean response at three fixed frequencies. The
 independent-noise average is compared with the exact mother response
 and its stationary Markov approximation. The displayed uncertainty
 envelope is calibrated only for the declared snapshot checks.}
 \label{fig:thermal34-response}
\end{figure}

The difference between the predicted models is smaller than the observed
sampling error. Its detectability can be quantified without treating
successive observations from one trajectory as independent. Stack both
coordinates at the five snapshot times. The single-replica covariance is
the positive definite block matrix
\begin{equation}
 K_{ij}=Pe^{-A(t_i-t_j)}CP^T\quad(t_i\ge t_j),
 \qquad K_{ji}=K_{ij}^T.
 \label{eq:thermal34-snapshot-covariance}
\end{equation}
Let $\delta=m_1-m_0$ be the stacked difference between two prescribed
mean responses. In the mean-only comparison with common stipulated
covariance $K/R$, the statistic
\[
 T=\frac{\delta^TK^{-1}(\bar Y-m_0)}
 {\sqrt{\delta^TK^{-1}\delta/R}}
\]
has law $N(0,1)$ under the first mean and
$N(\sqrt{Rq},1)$ under the second, where
$q=\delta^TK^{-1}\delta$. Thus a one-sided test of size $\alpha$
has power $\Phi(\sqrt{Rq}-z_{1-\alpha})$, and power at least
$1-\beta$ requires
\begin{equation}
 R\ge (z_{1-\alpha}+z_{1-\beta})^2/q.
 \label{eq:thermal34-power}
\end{equation}
This result follows directly from the mean and variance of a linear
Gaussian functional. It is not the likelihood-ratio test between the
two full path laws, whose covariance matrices differ.

The computed $q$ values at the three frequencies are
$4.39940\,10^{-5}$, $2.72290\,10^{-5}$ and $5.35454\,10^{-6}$.
Pooling the independent frequency experiments adds their $q$ values.
At $8192$ replicas per frequency the resulting power is $.19688$.
For $\alpha=\beta=.05$, the mean-only design requires $141324$
replicas per frequency. This is a prospective calculation made after
the first simulation, not a predeclared success criterion. It excludes
measurement noise and calibration uncertainty, both of which can alter
the required sample size. It explains why agreement of the initial
synthetic curves cannot establish resolved memory effects.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:thermal34-memory}.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.95\linewidth]{thermal34_memory_prediction.pdf}
 \caption{Dynamic differences despite equal stationary covariance.
 Left: relative susceptibility difference on the evaluated frequency
 grid. Right: difference in the first-coordinate lag covariance.}
 \label{fig:thermal34-memory}
\end{figure}

\ThermalHeading{An openly available experimental benchmark}
\label{sec:thermal34-public}

Liao, Ang, Lai and Jun studied a colloidal Brownian gyrator in a hybrid
thermal and active bath \cite{LiaoThermal2026}. Their model makes the
active Ornstein--Uhlenbeck noise an explicit hidden variable. It is
therefore directly relevant to the distinction between observed
dynamics and complete energetic accounting. The physical mechanism
and experimental discovery belong to that work. They are not new
predictions of the present framework.

The public workbook \cite{LiaoData2025} contains both theoretical curves
and experimental summaries. Figure~9 of the source paper identifies
the $10$ ms persistence-time experiment and six measured quantities:
total work rate, hot-bath heat rate, efficiency, entropy production
rate, work diffusion and the thermodynamic uncertainty ratio.
The reported uncertainties are bootstrap standard deviations from
$17$ experimental trajectories, with $10^4$ bootstrap samples.
The workbook has $12$ control settings for each quantity. The summaries
do not establish statistical independence across quantities or control
settings, and $10^4$ bootstrap samples are not independent experiments.

We compare the experimental means in columns A--C of the six
corresponding sheets with the published $10$ ms theoretical curve in
columns D and F, without adjusting parameters. Linear interpolation
is restricted to the tabulated control interval. At each experimental
setting, define the descriptive residual
$r_i=(y_i-y_i^{\rm pub})/s_i$, where $s_i$ is the published bootstrap
standard deviation. The first rows and column descriptions were
examined before this comparison was chosen. It is a retrospective
reanalysis, not a blind calibration--test split.
\begin{center}
\begin{tabular}{lrrr}
\hline
Observable & Points & RMS of $r_i$ & $|r_i|\le2$\\
\hline
Total work rate &12&1.338&11\\
Hot-bath heat rate &12&.707&12\\
Efficiency &12&1.065&11\\
Entropy production rate &12&2.351&8\\
Work diffusion &12&1.592&9\\
Uncertainty ratio &12&28.949&10\\
\hline
\end{tabular}
\end{center}
These summaries retain all six panels. The largest residual in the
entropy-production panel is $4.940$ reported standard deviations.
The largest descriptive uncertainty-ratio residual is $100.222$ at
$\epsilon=25$ pN/$\mu$m, where the published theoretical ratio is
approximately $10498.22$, while the experimental summary is
$40.83\pm104.34$. This is a ratio containing the squared mean work
in the denominator, which becomes small near stall. A Gaussian
significance interpretation of this residual is unjustified. A
different averaging order, finite observation time and uncertainty
in the near-zero denominator can matter strongly. No point is removed
to improve agreement.

In particular, no global chi-square probability is assigned: the six
observables share trajectories and their joint covariance is not
provided by these figure summaries. A more stable test near stall
uses the primitive current, current variance and entropy-production
estimates jointly, rather than assuming a normal distribution for
their ratio. The workbook's reported entropy-production means are
positive at all twelve settings. That observation is compatible
with the source model's thermodynamic accounting; it does not prove
a universal entropy theorem from experiments.
The corresponding numerical diagnostic is shown in Figure~\ref{fig:thermal34-public}.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{public_thermal34_comparison.pdf}
 \caption{Retrospective reproduction of published experimental
 summaries and theoretical curves for the $10$ ms active-bath
 experiment \cite{LiaoThermal2026,LiaoData2025}. Error bars are
 the source's bootstrap standard deviations. The plotted curves are
 shown on symmetric logarithmic axes for efficiency and the uncertainty
 ratio to retain their near-pole behavior without hiding other points.
 The curves are
 the source's theory, with no new fit. They are not predictions
 from the three-coordinate example of
 \eqref{eq:thermal34-mother}.}
 \label{fig:thermal34-public}
\end{figure}

\ThermalHeading{From a benchmark to a discriminating physical test}
\label{sec:thermal34-forward}

The dimensionless matrix in \eqref{eq:thermal34-mother} cannot be
identified with a colloidal trap by relabelling its coordinates.
A physical reduction must specify the force calibration, mobility,
thermal reservoirs, active-noise correlation time and readout units.
In particular, a generalized Langevin reduction must retain the
same memory kernel in its response and the corresponding hidden
noise in its fluctuation spectrum. These requirements produce
testable compatibility conditions once the physical mapping is fixed.

For a linear readout with transfer matrix $H_{\rm det}(\omega)$
and independent stationary detector noise spectrum $S_n$, the
continuous-time measured spectrum is
\begin{equation}
 S_{
 \rm meas}(\omega)=H_{\rm det}(\omega)S_Y(\omega)
 H_{\rm det}(\omega)^\dagger+S_n(\omega).
 \label{eq:thermal34-detector}
\end{equation}
The deterministic response uses $H_{\rm det}\chi$, not $\chi$ alone.
If observations are sampled at interval $h$, their discrete spectrum,
under the convention $\sum_k\Gamma_k e^{-ik\Omega}$, is
\begin{equation}
 S_{\rm sample}(\Omega)=\frac1h\sum_{n\in\mathbb Z}
 S_{\rm meas}\left(\frac{\Omega+2\pi n}{h}\right),
 \quad -\pi\le\Omega\le\pi.
 \label{eq:thermal34-aliasing}
\end{equation}
This identity follows by substituting the inverse Fourier integral
for the covariance at lag $kh$ and applying the Fourier comb identity.
It requires an integrable effective continuous spectrum; finite
exposure or filtering must precede sampling of ideal white detector
noise. Independent discrete readout noise instead contributes its
constant discrete spectrum directly.

For a physical test, fit a designated calibration block using this
observation model, and preserve its parameter uncertainty. Then freeze
the physical parameters, preprocessing and discrepancy statistic
before evaluating an independent forcing frequency, bath condition
or experiment. Compare a memory-retaining reduction with a specified
alternative under the same instrument model. If both descriptions
reduce to the same ordinary stochastic thermodynamics in that
experiment, agreement supports their shared branch and cannot
identify the proposed unification uniquely. An independent cross-sector
test needs an additional derived relation between the physical
parameters of different sectors; no such relation follows from the
numerical entries of $A$ alone.

\subsection{Exact physical projection and the scope of entropy recovery}
\label{subsec:projected-entropy33}

To recover a branch from a mother process, specifying its variables is
not sufficient. Their future law must also close. This subsection makes
that requirement explicit and derives the entropy statement that follows
from it. The result applies to a finite regulator; a regulator limit
requires its own uniform estimates and identification argument.

Let $E,F$ be standard Borel state spaces, $R:E\to F$ a measurable
physical projection, and $P_t,Q_t$ Markov semigroups on bounded
measurable functions. Assume the exact intertwining identity
\begin{equation}
 P_t(f\circ R)=(Q_tf)\circ R
 \quad(t\geq0)
 \label{eq:projection33-intertwining}
\end{equation}
for every bounded measurable $f$. This is an assumption on the physical
projection and the dynamics, not a consequence of writing variables in
one vector. It can be established from generator matching on a suitable
determining domain, provided the associated martingale problem is
well posed and the domain and integrability conditions permit passage
from generators to transition laws.

\begin{proposition}[Invariant laws and entropy under an exact projection]
\label{prop:projection33-entropy}
Suppose $\pi$ is an invariant probability for $P_t$ and
\eqref{eq:projection33-intertwining} holds. Then $\nu=R_\#\pi$ is
invariant for $Q_t$, and for any initial law $\rho_0$,
$R_\#(P_t^*\rho_0)=Q_t^*(R_\#\rho_0)$.
For $\rho\ll\pi$,
\[
 D(R_\#\rho\Vert\nu)\leq D(\rho\Vert\pi).
\]
If the mother entropy satisfies
$D(P_t^*\rho\Vert\pi)\leq e^{-\lambda t}D(\rho\Vert\pi)$
for all finite-entropy initial laws, then
\begin{equation}
 D(Q_t^*\sigma\Vert\nu)
       \leq e^{-\lambda t}D(\sigma\Vert\nu)
 \label{eq:projection33-decay}
\end{equation}
for every $\sigma\ll\nu$ of finite entropy.
\end{proposition}
\begin{proof}
Integrate \eqref{eq:projection33-intertwining} against $\rho_0$;
equality against every bounded measurable $f$ proves the equality of
projected laws. Setting $\rho_0=\pi$ proves invariance of $\nu$.
If $h=d\rho/d\pi$, disintegration gives the projected density
$\bar h(Rx)=\mathbb E_\pi[h\mid R](x)$. Convexity of
$z\log z$ and conditional Jensen give
\[
 \int_F\bar h\log\bar h\,d\nu
 \leq\int_E h\log h\,d\pi.
\]
The inequality extends to infinite entropy by standard nonnegative
relative-entropy approximations. To prove the final assertion, let
$g=d\sigma/d\nu$ and choose the particular lift
$d\rho_0=(g\circ R)d\pi$. Then $R_\#\rho_0=\sigma$ and
$D(\rho_0\Vert\pi)=D(\sigma\Vert\nu)$. Apply projected-law equality,
conditional Jensen and mother entropy decay successively. This yields
\eqref{eq:projection33-decay} with no unobserved initial entropy term.
\end{proof}

For a general lift of $\sigma$, the microscopic initial entropy can be
larger. Substituting the macro initial entropy into that particular
trajectory's microscopic bound would therefore require the preceding
choice of lift or a separate argument. Exact intertwining makes this
choice harmless for the macro law. Without it, different hidden-state
preparations can give different macro dynamics and memory cannot be
discarded.

For example, in an isothermal finite-dimensional realization with
symmetric positive mobility $\mathsf M$ and invariant density $\pi$, let
\[
 Lf=\frac{\theta}{\pi}\nabla\!\cdot(\pi\mathsf M\nabla f)
                   +c\cdot\nabla f,\qquad
 \nabla\!\cdot(\pi c)=0.
\]
Assume sufficient smoothness, finite entropy and the integrability
needed below. On a bounded domain impose
$\pi\mathsf M\nabla h\cdot n=0$ and $c\cdot n=0$ for
$h=\rho/\pi$; on an unbounded domain require the corresponding
boundary terms to vanish in an exhaustion. Then
\[
 \partial_t h=\frac{\theta}{\pi}\nabla\!\cdot(\pi\mathsf M\nabla h)
                         -c\cdot\nabla h.
\]
Multiplication by $(1+\log h)\pi$ and integration by parts give
\begin{equation}
 \frac{d}{dt}D(\rho_t\Vert\pi)
 =-\theta\int\rho_t\,
       \nabla\log h_t^T\mathsf M\nabla\log h_t\,dx\leq0.
 \label{eq:projection33-dissipation}
\end{equation}
The current term vanishes because it is the integral of
$-\pi c\cdot\nabla(h\log h)$. An entropy--dissipation inequality
bounding the last integral below by $\lambda D/\theta$ supplies
exponential decay. Invariance and this calculation alone do not supply
existence of a conservative process, normalizability, or uniqueness
among every invariant law. Those hypotheses must be established in the
chosen state space. If a finite Galerkin branch satisfies the exact
projection identity with matched covariance, the proposition transfers
the proved entropy statement to that branch.

\subsubsection{Path reversal is a separate comparison}

Let $\mathbb P_T$ be a stationary path law over $[0,T]$, and let
$\mathcal R_E$ reverse time and apply the prescribed parity to odd
variables. Let $\widehat R$ act pointwise on paths, and require
$\widehat R\mathcal R_E=\mathcal R_F\widehat R$. The data-processing
inequality, proved by the same conditional Jensen argument on path
space, gives
\[
 D(\widehat R_\#\mathbb P_T\Vert
     \mathcal R_{F\#}\widehat R_\#\mathbb P_T)
 \leq D(\mathbb P_T\Vert\mathcal R_{E\#}\mathbb P_T).
\]
This includes infinite relative entropies in the extended sense.
If the mother stationary law is reversible, the right-hand side is
zero, so its exact observed stationary path law is reversible as well.
This conclusion does not require Markov closure of the observed process.
Thus exact observation of a reversible stationary process cannot, by
itself, create positive stationary path-reversal entropy. Relaxation
from a nonequilibrium preparation, maintained irreversible currents,
discarded memory, and an incorrectly specified reversal operation are
different mechanisms and must not be conflated. Relative-entropy decay
and a physical stationary time arrow remain distinct statements.

For an isothermal experiment, the physical clock, temperature, mobility
and reversal parities are fixed before response data are compared.
Relative-entropy contraction alone cannot identify those parameters:
many distinct generators share the same invariant density. Relaxation
rates and path asymmetry therefore enter the observation map separately.

\subsection{A coupled positive-coordinate realization with proved convergence}
\label{subsec:positive24}

The coordinates in this example represent nonnegative block energies.
A physically admissible diffusion must remain in the positive region,
not merely have a formally normalizable density there. We therefore
establish boundary behavior before using the invariant law. A square-root
coordinate change then makes the noise constant and exposes the
curvature responsible for entropy convergence; its Jacobian must be
retained when the density is transformed.

A logarithmic state penalty and an invariant density answer different
questions. The penalty may be integrable along trajectories that reach a
boundary. Likewise, an invariant density does not by itself prove attraction.
The following finite realization makes the boundary mechanism, invariant
law and convergence estimate consequences of one specified generator.
Its coordinates are declared positive variables. Their identification with
fluid density or internal energy would additionally require the physical
projection and covariance matching established elsewhere in this programme.

Let $y\in(0,\infty)^n$, $s_y=\sum_i y_i$, and fix
\[
 d>0,\qquad b>0,\qquad g\geq0,\qquad k_i\geq1.
\]
The letter $b$ here is a scalar confinement coefficient, not a drift vector.
Define the dimensionless potential and density
\begin{align}
 V_+(y)&=b s_y+\tfrac12g s_y^2,\\
 \pi_+(y)&=Z_+^{-1}\exp[-V_+(y)]\prod_i y_i^{k_i-1},
 \label{eq:positive24-density}\\
 L_+f&=d\sum_i\left\{y_i\partial_{ii}f+
             [k_i-y_i(b+g s_y)]\partial_i f\right\}.
 \label{eq:positive24-generator}
\end{align}
Thus the mobility is $d\operatorname{diag}(y_i)$ and the covariance is twice
that matrix. The equation is
\[
 dY_i=d[k_i-Y_i(b+g s_Y)]\,dt+\sqrt{2dY_i}\,dW_i.
\]
All coefficients are model inputs; they are not selected constants of the
full field theory. The off-diagonal coupling comes from the common potential
through $g s_y$, rather than from a separately appended dissipation term.

\begin{proposition}[Positive paths, invariant law and entropy contraction]
\label{prop:positive24}
For every strictly positive initial point the displayed stochastic equation
has a pathwise unique, nonexplosive solution that stays in $(0,\infty)^n$.
Its unique invariant probability is \eqref{eq:positive24-density}.
For initial densities with finite relative entropy, its semigroup satisfies
\begin{equation}
 D(\rho_t\Vert\pi_+)\leq e^{-dbt}D(\rho_0\Vert\pi_+).
 \label{eq:positive24-contraction}
\end{equation}
The entropy identity and its bound first hold on the regular form domain
and extend by approximation. Point-mass initial conditions are allowed in
the path statement but are not assigned finite initial relative entropy.
\end{proposition}
\begin{proof}
On any compact subset of the open orthant the coefficients are locally
Lipschitz and the covariance is positive definite. Local strong existence
and uniqueness therefore hold up to exit. Consider the sum $s_Y$:
\[
 L_+s_y=d\sum_i k_i-db s_y-dg s_y^2
       \leq d\sum_i k_i-db s_y.
\]
The stopped first-moment estimate bounds the probability of an upper exit
before any fixed time by a constant divided by the exit level. Hence there
is no finite-time explosion once lower boundary exits are excluded.

Stop when $s_Y$ reaches a fixed upper level $R$. Before that stopping time,
the $i$th drift is bounded below by
$d[k_i-(b+gR)Y_i]$. Compare $Y_i$, with the same Brownian motion, to the
one-dimensional square-root diffusion
\[
 dZ_i=d[k_i-(b+gR)Z_i]dt+\sqrt{2dZ_i}\,dW_i.
\]
For this diffusion the scale derivative is, up to a positive constant,
$z^{-k_i}e^{(b+gR)z}$. Its integral diverges at zero when $k_i\geq1$;
the lower endpoint is inaccessible from a positive starting point.
The one-dimensional comparison theorem for the common square-root
coefficient gives $Y_i\geq Z_i$ before the upper stop. Exhausting the upper
levels proves absence of lower exits. Local uniqueness then gives global
pathwise uniqueness. No discrete projection or cutoff appears in this
argument.

Normalizability follows from $b>0$, $g\geq0$ and $k_i>0$. In divergence form,
\[
 L_+f=\pi_+^{-1}\sum_i\partial_i(dy_i\pi_+\partial_i f),\qquad
 \int fL_+h\,\pi_+dy=-d\sum_i\int y_i f_i h_i\,\pi_+dy.
\]
The conservative natural-boundary realization of this form agrees with
the unique stochastic equation. It follows that $\pi_+$ is invariant and
reversible. Interior ellipticity and the localized transition kernel give
strong Feller regularity and irreducibility on the connected open orthant.
Nonexplosion and lower-boundary inaccessibility permit exhaustion by compact
interior domains. Consequently there cannot be two invariant probabilities.
This uniqueness argument concerns a fixed generator, not a choice of its
physical parameters.

To obtain a quantitative bound, put $z_i=2\sqrt{y_i}$. It\^o's formula gives
constant covariance $2dI$ and the gradient generator
\[
 \widetilde L_+=d(\Delta_z-\nabla W_+\cdot\nabla),\qquad
 W_+(z)=b\frac{|z|^2}{4}+\frac g2\left(\frac{|z|^2}{4}\right)^2
                  -\sum_i(2k_i-1)\log z_i.
\]
The Jacobian $dy=\prod_i(z_i/2)dz$ is included in this transformed density;
omitting it would give the wrong logarithmic coefficient. More precisely, write
$\pi_z(z)=\pi_+(z_1^2/4,\ldots,z_n^2/4)\prod_i(z_i/2)
=Z_z^{-1}e^{-W_+(z)}$, and let $\rho^z$ be the corresponding
pushforward density of $\rho$. Thus
$D(\rho^z\Vert\pi_z)=D(\rho\Vert\pi_+)$; densities in the two
coordinate systems are different even though relative entropy is invariant.
Writing
$s_z=|z|^2/4$ gives the explicit Hessian
\begin{equation}
 \nabla^2W_+=\frac b2 I+
       g\left(\frac{s_z}{2}I+\frac{zz^\top}{4}\right)
       +\operatorname{diag}\left(\frac{2k_i-1}{z_i^2}\right)
       \succeq\frac b2 I.
 \label{eq:positive24-hessian}
\end{equation}
The Bakry--Emery logarithmic Sobolev estimate on this convex domain
\cite{BakryGentilLedoux2014} gives
\[
 D(\rho^z\Vert\pi_z)\leq\frac1b
       \int\left|\nabla_z\log(\rho^z/\pi_z)\right|^2\rho^z\,dz.
\]
It can be obtained on convex truncated orthants with reflecting boundaries;
their curvature lower bound is independent of the truncation. Passing to
the natural form realization gives the displayed estimate. Entropy
differentiation in the same coordinates yields
\[
 \frac{d}{dt}D(\rho_t^z\Vert\pi_z)
   =-d\int|\nabla_z\log(\rho_t^z/\pi_z)|^2\rho_t^z\,dz
   \leq-dbD(\rho_t^z\Vert\pi_z).
\]
Gronwall's inequality proves \eqref{eq:positive24-contraction}.
\end{proof}

For a smooth initial law with finite entropy, Pinsker's inequality also
gives convergence in total variation with the explicit bound
\[
 \|\rho_t-\pi_+\|_{\rm TV}
 \leq\sqrt{D(\rho_0\Vert\pi_+)/2}\,e^{-dbt/2}.
\]
Strict state admissibility, uniqueness of a probability law and convergence
have thus been proved separately. The stationary process is reversible:
free-energy relaxation of a displaced law does not imply persistent
stationary entropy production. A nonreversible extension must specify its
additional current, parity and reservoir interpretation.

\subsubsection{An exact microscopic ancestor for half-integer shapes}
For $k_i=n_i/2$ with integers $n_i\geq2$, the generator above follows from
an explicit smooth Euclidean microscopic model. Let
$x_i\in\mathbb R^{n_i}$, set $y_i=|x_i|^2/4$, and use
\[
 U(x)=\frac b4|x|^2+\frac g{32}|x|^4,\qquad
 dX=-d\nabla U(X)dt+\sqrt{2d}\,dW.
\]
The microscopic generator is $d(\Delta_x-\nabla U\cdot\nabla_x)$.
For $f(y(x))$, the exact chain rule gives
\[
 \Delta_{x_i}f=y_i f_{ii}+\frac{n_i}{2}f_i,\qquad
 \nabla_{x_i}U\cdot\nabla_{x_i}f=y_i(b+g s_y)f_i.
\]
It therefore projects exactly to \eqref{eq:positive24-generator} with
$k_i=n_i/2$. The radial Jacobian of Euclidean volume is proportional to
$\prod_i y_i^{n_i/2-1}dy$, which gives the same invariant law. Both the
normal diffusion and inward drift are thus derived together. In this
subclass the threshold $k_i\geq1$ is the microscopic dimension condition
$n_i\geq2$, not a logarithmic penalty added after projection.

The ancestor also has
$\nabla^2U=(b/2+g|x|^2/8)I+gxx^\top/4\succeq bI/2$.
Its entropy contraction passes to the radial branch by taking initial
densities whose ratio to the microscopic invariant density depends only on
the radii. The chain rule above applies to every smooth radial test function,
including functions that couple the two blocks. The numerical shapes
$(1.2,1.8)$ used below are not half-integers and
are not assigned this particular Euclidean ancestor. This exact finite
microscopic projection is a separate constructive witness; it does not
identify these blocks with the unconstructed compressible fluid or
Cartan-field continuum.

\subsubsection{Why finite logarithmic costs do not protect a boundary}
Set $g=0$ and $n=1$. The stationary distribution is gamma with shape $k$ and
rate $b$. For every $k>0$,
\[
 \int|\log y|\pi_+(dy)<\infty,\qquad
 \mathbb E_{\pi_+}[-\log Y]=\log b-\psi_{\rm dg}(k),
\]
where $\psi_{\rm dg}$ is the digamma function. Nevertheless zero is
attainable for $0<k<1$ in the conservative square-root realization.
For a stationary path, Tonelli's theorem gives finite expected integrated
absolute logarithmic cost on each finite interval. The same path law can
therefore hit the boundary even though this cost is finite. Inaccessibility
comes from the drift--normal-covariance threshold $k\geq1$, not from the
integrability of $-\log y$ or from an interior ellipticity statement.
This counterexample is also why positivity at discrete sampling times cannot
prove that a continuous path has avoided zero between them.

\subsubsection{A compatible stationary arrow with the same invariant law}
Attraction and stationary irreversibility can coexist. In the transformed
two-coordinate model let $\eta$ be a nonconstant smooth compactly supported
function inside the positive orthant, and let
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 Q=e^{W_+}J\nabla\eta.
\]
Replace the transformed drift by $-d\nabla W_++Q$. Since
$\operatorname{div}(e^{-W_+}Q)=\operatorname{div}(J\nabla\eta)=0$,
the same $\pi_z$ remains invariant in the $z$ coordinates. The current is bounded, supported away
from every boundary, and therefore leaves the nonexplosion and boundary
arguments intact. Its contribution to relative-entropy differentiation is
\[
 \int\pi_zQ\cdot\nabla(\rho^z/\pi_z)\,dz=0.
\]
Consequently the same contraction estimate holds. On the other hand, with
both coordinates declared even under reversal, the reversed stationary
drift is $-d\nabla W_+-Q$. Girsanov's formula with covariance $2dI$ gives
\begin{equation}
 \frac1T D(\mathbb P_{[0,T]}\Vert\mathbb P^{\rm rev}_{[0,T]})
    =\frac1d\int|Q|^2\pi_z\,dz>0.
 \label{eq:positive24-arrow}
\end{equation}
The initial law is stationary and common to both experiments; bounded $Q$
supplies the finite-time change-of-measure condition. The result proves a
stationary statistical arrow for this declared extension. Identification
with heat and thermodynamic reservoir entropy needs local detailed balance
and work bookkeeping; it is not implied by the path likelihood alone.

This stationary current also has an exact microscopic realization in the
two-block subclass $k_i=n_i/2$, $n_i\geq2$. Write $z_i=|x_i|$ and set
\[
 v_i(x)=\frac{x_i}{z_i}Q_i(z),\qquad
 dX=(-d\nabla U+v)dt+\sqrt{2d}\,dW.
\]
Extend $v$ by zero wherever a block radius vanishes. The support of $Q$ is
a compact subset of the positive radial quadrant, so this extension is
smooth and bounded on the Euclidean state space. Let
$w(z)=\prod_i z_i^{n_i-1}$. The radial divergence identity gives
\begin{align*}
 \operatorname{div}_x(e^{-U}v)
 &=\frac{1}{w(z)}\sum_i\partial_{z_i}
                   [w(z)e^{-U(z)}Q_i(z)]\\
 &=\frac{1}{w(z)}\operatorname{div}_z(e^{-W_+}Q)=0.
\end{align*}
Thus the microscopic invariant law remains proportional to $e^{-U}dx$.
For a radial test function $f(z)$, $v\cdot\nabla_xf=Q\cdot\nabla_zf$;
the radial projection has precisely the current used above. Since
$|v(x)|^2=\sum_i|Q_i(z)|^2$, the two stationary reversal rates agree:
\[
 \frac1d\int|v|^2\pi_x\,dx
       =\frac1d\int|Q|^2\pi_z\,dz>0.
\]
Here all microscopic coordinates and radial coordinates are declared even,
and $\pi_z$ is the pushforward of $\pi_x$. In this constructed branch the
radial observation therefore retains the entire stationary reversal cost.
With $Q$ replaced by $\xi Q$, the invariant law is unchanged and this rate
is multiplied by $\xi^2$; $\xi\to0$ recovers the reversible law. This
supplies a finite microscopic example of compatible relaxation and a
stationary arrow. The current and its amplitude remain specified model
data, and their physical origin is not selected by the construction.

For the synthetic parameters $k=(1.2,1.8)$, $b=1$, $g=0.2$, $d=0.7$, take
\[
 \eta(z)=0.05\,h((z_1-1.5)/0.6)\,h((z_2-2)/0.6),\qquad
 h(u)=\begin{cases}e^{-1/(1-u^2)},&|u|<1,\\0,&|u|\geq1.\end{cases}
\]
This specifies the extra current independently of the reversible
simulation below. Its entropy-rate integral is evaluated with 96 and 144
Gauss nodes per coordinate. The computed rate is
$3.9304128\times10^{-5}$; refining the quadrature changes it by less than
$7.5\times10^{-19}$. This comparison is a floating-point quadrature check,
not an interval-certified error bound. It is not a fitted physical time-arrow
parameter, and the synthetic trajectories below retain $Q=0$.

\subsubsection{A positive splitting calculation}
The generator splits into independent square-root components and the
deterministic coupled flow. Both subflows preserve positive coordinates.
For a step $h$, the independent component has the exact transition
\[
 Y_i'=c_h\,\chi'^2_{2k_i}(\lambda_i),\quad
 c_h=\frac{1-e^{-dbh}}{2b},\quad
 \lambda_i=\frac{Y_i e^{-dbh}}{c_h}.
\]
The coupled subflow is exactly
$Y_i'=Y_i/(1+dg s_Yh)$. Half a coupled step, a full independent step and
half a coupled step define a symmetric splitting without clipping.
Exact positivity of the subflows does not establish exact invariance of
their composed discrete chain. No uniform weak-order or numerical entropy
theorem is inferred from this finite experiment.

For $k=(1.2,1.8)$, $b=1$, $g=0.2$, $d=0.7$, the invariant density is
integrated by separating $s_Y$ and the Dirichlet proportions. Its means are
$(0.79913806,1.19870709)$, and its covariance is
\[
 \begin{pmatrix}0.46374871&-0.05599308\\-0.05599308&0.66762652\end{pmatrix}.
\]
The exact one-dimensional integral gives
$\int L_+s_Y\,d\pi_+$ and $\int L_+s_Y^2\,d\pi_+$ with numerical residuals
below $3.2\times10^{-15}$. Starting at $(0.05,0.10)$, three independently
seeded sets of 12,000 synthetic paths are advanced to time 12:
\begin{center}\small
\begin{tabular}{rrrrr}
\hline
$h$&mean $Y_1$&standard error&mean $Y_2$&standard error\\
\hline
0.100&0.799610&0.006222&1.193806&0.007390\\
0.050&0.795789&0.006272&1.203903&0.007460\\
0.025&0.784132&0.006000&1.183319&0.007472\\
\hline
\end{tabular}\end{center}
The last realization differs from the invariant means by about 2.50 and
2.06 Monte Carlo standard errors. All runs are reported. The error bars
describe sampling uncertainty only; they do not include finite-time bias or
splitting error. These samples are not a convergence-order certificate.
The corresponding numerical diagnostic is shown in Figure~\ref{fig:positive24}.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{positive_generator24.pdf}
\caption{Synthetic moment evolution under positive subflow splitting.
The dashed levels are stationary integrals of the continuous generator.
The analytic state-boundary and entropy results concern the continuous
model, whereas the plotted trajectories use a discrete split law.}
\label{fig:positive24}
\end{figure}

The construction provides verifiable sufficient conditions for a finite
positive-state branch. Applying it to compressible turbulence would require
deriving the distance variables, their It\^o drift and their normal covariance
from the actual mother projection, while preserving mass and energy exchange.
It is not a proof of that presently unspecified fluid identification.

\section{Three-layer invariant-measure and regulator-limit theorem}
\label{sec:three-layer-invariant-regulator}

An invariant law describes an ensemble that does not change in time.
Uniqueness asks whether the fixed dynamics admit another such ensemble;
convergence asks what happens to a specified initial preparation. These
properties require different estimates. A further question arises when
the number of retained degrees of freedom increases: can probability
or energy escape into unresolved scales? We state the finite-level
existence, uniqueness, and convergence results first, then identify the
compactness and generator conditions needed to pass to a continuum law.

\subsection{Existence by Feller--Lyapunov compactness}
\label{subsec:three-layer-existence}

Let \(E\) be a Polish state space, \((P_t)_{t\geq0}\) a Markov semigroup, and
\(X_t\) its Markov realization.  Let \(V:E\to[0,\infty]\) be lower
semicontinuous with compact sublevel sets.

\begin{assumption}[Existence hypotheses]
\label{ass:three-layer-existence}
The semigroup is Feller, the stopped Dynkin formula is valid for \(V\), and
there are \(c>0\) and \(C<\infty\) such that
\[
 LV\leq -cV+C
\]
in the extended-generator sense.  The initial law has finite \(V\)-moment.
\end{assumption}

\begin{proposition}[Invariant-measure existence]
\label{prop:three-layer-existence}
Under Assumption~\ref{ass:three-layer-existence}, there exists at least one
invariant probability measure \(\pi\) satisfying
\[
 P_t^*\pi=\pi\qquad(t\geq0).
\]
\end{proposition}

\begin{proof}
The stopped Dynkin formula and the Lyapunov inequality give
\[
 \sup_{T\geq1}\frac1T\int_0^T
 \mathbb E V(X_s)\,\dd s<\infty.
\]
For the occupation measures
\[
 \bar\nu_T=\frac1T\int_0^T\mathop{\rm Law}(X_s)\,\dd s,
\]
compact sublevels of \(V\) imply tightness.  Let
\(\bar\nu_{T_k}\Rightarrow\pi\).  For bounded continuous \(f\) and \(r>0\),
\[
 \left|\bar\nu_T(P_rf)-\bar\nu_T(f)\right|
 \leq\frac{2r\|f\|_\infty}{T}.
\]
The Feller property permits passage to the weak limit, giving
\(\pi(P_rf)=\pi(f)\).  Since \(r\) is arbitrary, \(P_r^*\pi=\pi\) for every
\(r\geq0\).
\end{proof}

\subsection{Uniqueness by smoothing and accessibility}
\label{subsec:three-layer-uniqueness}

\begin{assumption}[Uniqueness hypotheses]
\label{ass:three-layer-uniqueness}
The invariant-measure candidate from Proposition~\ref{prop:three-layer-existence}
exists, and either:
\begin{enumerate}[label=(U\arabic*)]
\item \(P_t\) is strong Feller and topologically irreducible; or
\item for a skeleton \(P:=P_\tau\), there are a measurable finite
      \(W:E\to[1,\infty)\), \(0<a<1\), \(b\ge0\), and
      \(R>2b/(1-a)\) such that
      \[
       PW\le aW+b,\qquad
       P(x,\cdot)\ge\varepsilon\nu(\cdot)
          \quad\text{whenever }W(x)\le R,
      \]
      where \(\varepsilon>0\) and \(\nu\) is one probability measure.
      The drift bound holds on the whole state space and the same
      minorising measure is used throughout the indicated sublevel set.
\end{enumerate}
\end{assumption}

\begin{theorem}[Uniqueness of the invariant probability]
\label{thm:three-layer-uniqueness}
Under Assumption~\ref{ass:three-layer-uniqueness}, the invariant probability
measure is unique.
\end{theorem}

\begin{proof}
In case (U1), strong Feller regularisation and irreducibility imply that two
invariant probabilities cannot be mutually singular; the standard invariant
measure separation argument then forces equality: distinct ergodic invariant
probabilities would be mutually singular, whereas strong Feller smoothing
and irreducibility preclude that separation.  In case (U2), the displayed
global drift and common sublevel minorisation are a geometric Harris
criterion, with the quantitative sublevel threshold included
\cite{HairerMattingly2011,MeynTweedie2009}.  They give uniqueness of the
invariant probability for the skeleton chain.  A minorisation on an
unreachable set alone would not suffice.  Any
full-semigroup invariant probability is invariant for that skeleton and must
therefore equal the unique skeleton invariant probability.  No invariance of
the full semigroup is inferred from skeleton invariance alone.
\end{proof}

\subsection{Convergence by Harris, spectral, or hypocoercive estimates}
\label{subsec:three-layer-convergence}

\begin{assumption}[Convergence hypotheses]
\label{ass:three-layer-convergence}
In addition to uniqueness, assume one of the following quantitative
mechanisms:
\begin{enumerate}[label=(C\arabic*)]
\item a geometric Harris estimate for a skeleton chain, in a specified
      finite weight \(W\ge1\), together with
      \(\sup_{0\le s\le\tau}P_sW\le C_WW\) to pass to physical time;
\item a Poincar\'e or logarithmic Sobolev inequality for a reversible
      generator; or
\item a hypocoercive modified entropy or \(L^2\) estimate for the kinetic
      generator.
\end{enumerate}
Initial laws must belong to the class controlled by the chosen estimate:
finite \(W\)-moment in \textup{(C1)}, an \(L^2(\pi)\) density for an
\(L^2\) spectral estimate, finite relative entropy for an entropy estimate,
or finite specified modified entropy in \textup{(C3)}. These are distinct
classes. A point mass is not generally an \(L^2(\pi)\) density; convergence
from that point requires an additional entrance or smoothing estimate.
\end{assumption}

\begin{theorem}[Quantitative convergence]
\label{thm:three-layer-convergence}
Under Assumption~\ref{ass:three-layer-convergence}, the unique invariant
measure is the limit of the evolved initial laws in the class and topology
supplied by the chosen estimate. For example, a geometric Harris condition
with the interpolation bound in \textup{(C1)} gives
\[
 \|P_t(x,\cdot)-\pi\|_W
 \leq C\,W(x)e^{-\gamma t}.
\]
Here \(\|\zeta\|_W=\sup_{|f|\le W}|\int f\,\dd\zeta|\).
Writing \(t=n\tau+s\), the skeleton bound is applied to \(P_sf\), whose
absolute value is at most \(C_WW\); invariance then gives the displayed
continuous-time estimate. A reversible Poincar\'e estimate instead yields,
for an initial density \(h_0\in L^2(\pi)\),
\[
 \|h_t-1\|_{L^2(\pi)}\le e^{-\lambda t}\|h_0-1\|_{L^2(\pi)}.
\]
Logarithmic Sobolev and hypocoercive estimates give their corresponding
entropy or modified-entropy bounds on their stated initial classes.
These conclusions do not extend a density estimate to every deterministic
initial state without the additional regularisation just specified.
\end{theorem}

\begin{remark}
The positive relaxation statement is made only on a fixed-mean sector when a
zero Fourier mode is conserved.  On the full state space, a nonconstant
function of the conserved mode has positive variance and zero Dirichlet
energy, which rules out a positive global Poincar\'e constant.
\end{remark}

\subsection{Regulator-uniform limit}
\label{subsec:three-layer-regulator}

Let \(E_N\) be finite or regularised state spaces embedded in a common Polish
space \(E\), let \(P_t^N\) be their embedded semigroups, and let
\(\pi_N\) satisfy
\[
 (P_t^N)^*\pi_N=\pi_N.
\]

\begin{assumption}[Uniform regulator hypotheses]
\label{ass:three-layer-regulator}
There is a coercive lower-semicontinuous \(V:E\to[0,\infty]\) with compact
sublevels such that
\[
 \sup_N\int_E V\,\dd\pi_N<\infty.
\]
Choose a complete metric \(d\) generating the topology of \(E\).
The embedded processes have continuous paths.  For the stationary initial
laws \(\pi_N\), require on every finite interval \([0,T]\):
\begin{enumerate}[label=(R\arabic*)]
\item for every \(\epsilon>0\) there is a compact \(K\subset E\) with
\[
 \sup_N\mathbb P(X_s^N\notin K\text{ for some }s\le T)<\epsilon;
\]
\item for every \(\epsilon>0\),
\[
 \lim_{\delta\downarrow0}\sup_N\mathbb P\!\left(
  \sup_{\substack{s,t\le T\\|t-s|\le\delta}}
      d(X_t^N,X_s^N)>\epsilon\right)=0;
\]
\item for every \(f\) in a probability-determining core
\(\cC_{\rm core}\subset C_b(E)\), the function \(Lf\) is continuous.
There are bounded generator-domain lifts \(f_N:E_N\to\mathbb R\),
with \(\sup_N\|f_N\|_\infty<\infty\), such that on every compact \(K\),
\[
 \sup_{x\in K\cap E_N}|f_N(x)-f(x)|\to0,\qquad
 \sup_{x\in K\cap E_N}|L_Nf_N(x)-Lf(x)|\to0.
\]
The corresponding Dynkin martingales are valid. For some \(r_f>1\),
\[
 \sup_N\mathbb E\int_0^T
  \left(|L_Nf_N(X_s^N)|^{r_f}+|Lf(X_s^N)|^{r_f}\right)\,\dd s<\infty.
\]
\end{enumerate}
The limiting martingale problem on this core is well posed for the initial
laws under consideration and defines a conservative Markov semigroup.
For convergence from other initial laws \(\nu_N\Rightarrow\nu\), require
the same three conditions for those laws as well.  Stationary estimates
alone are not assumptions about a process started from a prescribed point.
A negative-space estimate can be used to prove these conditions only after
its topology and compact embedding into \(E\) have been specified.
\end{assumption}

\begin{theorem}[Regulator-limit theorem]
\label{thm:three-layer-regulator}
Under Assumption~\ref{ass:three-layer-regulator}, the family
\(\{\pi_N\}\) is tight.  Every weakly convergent subsequence
\(\pi_{N_k}\Rightarrow\pi\) is invariant for the limiting semigroup:
\[
 \pi_{N_k}\Rightarrow\pi,\qquad P_t^*\pi=\pi.
\]
For any additional initial laws \(\nu_N\Rightarrow\nu\) satisfying
\textup{(R1)--(R3)}, the path laws converge in \(C([0,T];E)\) for every
finite \(T\). In particular, for \(x_N\in E_N\) with \(x_N\to x\),
\emph{provided these conditions hold for initial laws \(\delta_{x_N}\)},
\[
 P_t^N(x_N,\cdot)\Rightarrow P_t(x,\cdot).
\]
If the limiting semigroup has a unique invariant probability, then the whole
sequence converges:
\[
 \pi_N\Rightarrow\pi.
\]
\end{theorem}

\begin{proof}
The uniform \(V\)-moment and compact sublevels give tightness of
\(\{\pi_N\}\) by Markov's inequality and Prokhorov's theorem.
Conditions \textup{(R1)--(R2)} give path-space tightness by the metric-space
Arzela--Ascoli criterion.  Consider a weakly convergent path subsequence.
For \(s<t\), multiply the increment of
\[
 f_N(X_t^N)-f_N(X_0^N)-\int_0^tL_Nf_N(X_r^N)\,\dd r
\]
by a bounded continuous cylinder function of the path at times at most
\(s\). Its expectation is zero. On compact path ranges the two local
uniform convergence statements in \textup{(R3)} pass the endpoint and
generator terms to the limit. The uniform bound on \(f_N\) controls the
endpoint tails. Holder's inequality, the \(r_f\)-moment bound, and
\textup{(R1)} make the integrated generator tails tend to zero uniformly
as the compact-containment error tends to zero. The continuous \(Lf\)
then identifies the limiting integral, with the same moment bound passed
by truncation. A monotone-class argument extends the cylinder identity
to the past sigma-field. Thus every limit solves the stated martingale
problem with its limiting initial law.

For stationary starts, evaluation at any fixed time is continuous on
\(C([0,T];E)\); every limiting marginal equals the same weak limit
\(\pi\). Well-posedness identifies this stationary process with the
semigroup of \(L\), hence \(P_t^*\pi=\pi\). For another specified sequence
of initial laws, the additional \textup{(R1)--(R3)} give the same argument
and well-posedness makes all subsequential path limits identical.
Evaluation at time \(t\) proves the asserted transition convergence for
\(x_N\to x\). Finally, uniqueness of the limiting invariant probability
makes every stationary subsequential limit equal to \(\pi\), proving
\(\pi_N\Rightarrow\pi\) for the full sequence.
\end{proof}

Both lift consistency and the initial-law qualification are substantive.
For example, on \(E=\{0,1\}\), take every regulated generator to be
\(L_N=\left(\begin{smallmatrix}-1&1\\1&-1\end{smallmatrix}\right)\).
Choosing the inconsistent ``lifts'' \(f_N\equiv0\) would make
\(L_Nf_N=Lf=0\) for the proposed limiting generator \(L=0\), for every
test \(f\). Nevertheless, from \(0\) the actual transition probability
of state \(1\) is \((1-e^{-2t})/2\), whereas the \(L=0\) process stays
at \(0\). Generator expressions alone therefore cannot replace
\(f_N\to f\). Likewise, tightness of stationary paths does not, by itself,
supply tightness for every deterministic initial state.

\begin{remark}
Finite Galerkin entropy contraction, finite-state stationarity, or a
finite-dimensional spectral gap does not establish
\(\pi_N\Rightarrow\pi\) without the uniform hypotheses above.  In particular,
the regulator limit must include the energy estimate, path-space tightness,
generator identification, and zero-mode restriction in the same theorem.
\end{remark}

\section{Spatial correlation, inverse geometry, and an interacting mode limit}
\label{sec:qcc-correlated}

A field describes values at neighboring points, not merely a list of
one-point distributions. This distinction matters for fluctuating
geometry. A positive determinant at each point does not by itself control
an inverse metric uniformly over space. Nor do finite inverse moments
at individual lattice sites establish such control as the lattice grows.
We therefore construct a spatially correlated example in which these
questions can be answered directly. The construction isolates a useful
geometric mechanism: summable fluctuations of the logarithm of a coframe
give a common bound on its size, its inverse, and their truncation errors.

The reference covariance is specified as part of this model. Its smooth
mode tail is retained in the limit; it is not derived from the full
gravitational action. Thus the limit below removes a mode truncation of
a chosen spatial random field. It does not remove a physical ultraviolet
scale from an interacting Lorentzian quantum theory.

\subsection{A correlated logarithmic reference}

Let $K$ be a compact spatial domain with a Borel volume measure $m$ of
total mass one. One example is the three-dimensional torus with normalized
coordinate volume. Let $F_k:K\to\operatorname{Sym}(4)$ be continuous,
$\|F_k\|_{\infty,\mathrm{op}}\le1$, and let $a_k\ge0$ satisfy
$A=\sum_{k\ge1}a_k\in(0,\infty)$. On a common probability space with
independent standard real Gaussian variables $\xi_k$, define
\begin{equation}
 S_N(x)=\sum_{k=1}^N a_k\xi_kF_k(x),\qquad
 M=\sum_{k\ge1}a_k|\xi_k|,\qquad A_{>N}=\sum_{k>N}a_k.
 \label{eq:qcc-reference}
\end{equation}
Choose a deterministic continuous $R:K\to SO(4)$ and put
$e_N=R\exp S_N$. This is a Euclidean coframe model. The use of $SO(4)$
here does not assert Lorentzian local symmetry. The rotation is fixed,
and the matrix exponential acts pointwise.

The matrices represent coframe coefficients in a fixed reference
trivialization. For $K=\mathbb T^3$, they can be interpreted as
four-dimensional coframe data restricted to one slice of
$\mathbb R\times\mathbb T^3$, relative to its product frame. They are
not four independent one-forms on a three-dimensional tangent space.
The norms and volume measure used below refer to that declared reference.

The elementary Gaussian estimates needed below have constants independent
of $N$. Tonelli's theorem gives
$\mathbb E M=\sqrt{2/\pi}A<\infty$, so $M<\infty$ almost surely. For
$t\ge0$ and every real $p\ge1$, Jensen's inequality with weights $a_k/A$
gives
\begin{equation}
 \mathbb E e^{tM}\le2e^{t^2A^2/2},\qquad
 \mathbb E M^p\le A^p\mathbb E|\xi_1|^p,
 \qquad \mathbb E M_{>N}^2\le A_{>N}^2,
 \label{eq:qcc-gaussian-bounds}
\end{equation}
where $M_{>N}=\sum_{k>N}a_k|\xi_k|$. To see the first estimate, use
$\mathbb E e^{u|\xi_1|}=2e^{u^2/2}\Phi(u)\le2e^{u^2/2}$, where
$\Phi$ is the standard normal distribution function. For a finite sum
the unused weight can be assigned to zero; monotone convergence then
justifies the infinite sum. Applying the same argument to its tail gives
the last estimate. In particular, $\mathbb E M^4\le3A^4$.

\subsection{Uniform nondegeneracy and a nonlinear interacting measure}

The interaction is chosen before the truncation is removed:
\begin{align}
 W_N&=g\int_K\|S_N(x)\|_F^4\,dm(x),\qquad
 Z_N=\mathbb E e^{-W_N},\nonumber\\
 d\mu_N&=Z_N^{-1}e^{-W_N}\,d\mathbb P,\qquad g\ge0.
 \label{eq:qcc-tilt}
\end{align}
It couples the Gaussian mode amplitudes through their common spatial
field. It is a nonlinear spatial interaction, rather than a product law
over sites. All tilted measures are first defined on the same sequence
space; their coframe laws are then obtained by evaluating $e_N$.

\begin{theorem}[A correlated interacting coframe limit]
\label{thm:qcc-limit}
Under the preceding assumptions, $S_N$ converges almost surely uniformly
to a continuous symmetric field $S$. The coframes $e_N$ and their inverses
converge uniformly to $e=R\exp S$ and $e^{-1}$. Set
$W=g\int_K\|S\|_F^4\,dm$, $Z=\mathbb E e^{-W}$, and
$d\mu=Z^{-1}e^{-W}d\mathbb P$. With
$z_*=\exp(-48gA^4)$, one has
\begin{align}
 Z_N,Z&\ge z_*>0,\qquad
 \|\mu_N-\mu\|_{\mathrm{TV}}
       \le\min\{1,192gz_*^{-1}A^3A_{>N}\},
 \label{eq:qcc-normalization}\\
 \mathbb E_{\mu_N}\|e_N^{-1}\|_{\infty,\mathrm{op}}^r
       &\le 2z_*^{-1}e^{r^2A^2/2},\qquad r\ge0,\nonumber\\
 \mathbb E_{\mu}\|e^{-1}\|_{\infty,\mathrm{op}}^r
       &\le 2z_*^{-1}e^{r^2A^2/2},
 \label{eq:qcc-inverse-moment}\\
 \mathbb E_{\mu}\sup_{x\in K}(\det e(x))^{-r}
       &\le2z_*^{-1}e^{8r^2A^2}.
 \label{eq:qcc-determinant-moment}
\end{align}
Almost surely, $\inf_{x\in K}\sigma_{\min}(e(x))\ge e^{-M}>0$.
The same inverse-moment and determinant estimates hold for every finite
truncation. Total variation in \eqref{eq:qcc-normalization} compares the
tilted measures on the common sequence space, not coframe laws supported
on different finite-dimensional subspaces.
\end{theorem}

\begin{proof}
The Weierstrass bound
$\|S-S_N\|_{\infty,\mathrm{op}}\le M_{>N}\to0$ gives uniform
convergence and continuity. Symmetry gives real eigenvalues with absolute
values at most $M$. Consequently
\begin{equation}
 \|e^{\pm S}\|_{\infty,\mathrm{op}}\le e^M,\qquad
 \det e=e^{\operatorname{tr}S}\ge e^{-4M}.
 \label{eq:qcc-pathwise}
\end{equation}
The smallest singular value is at least $e^{-M}$ because $R$ is
orthogonal. For any two symmetric matrices $B,C$, differentiating
$e^{(1-t)B}e^{tC}$ and integrating gives
\begin{equation}
 \|e^B-e^C\|_{\mathrm{op}}
 \le\|B-C\|_{\mathrm{op}}
       e^{\max(\|B\|_{\mathrm{op}},\|C\|_{\mathrm{op}})}.
 \label{eq:qcc-exponential-difference}
\end{equation}
This argument requires no commutativity of $B$ and $C$. Applying it to
$S_N,S$ and to $-S_N,-S$ proves uniform convergence of both coframes
and inverses, with error at most $e^MM_{>N}$ for each.

For a $4\times4$ symmetric matrix, $\|S\|_F\le2\|S\|_{\mathrm{op}}$.
It follows that $0\le W_N,W\le16gM^4$ and
$\mathbb EW_N,\mathbb EW\le48gA^4$. Jensen's inequality applied to
the convex function $e^{-u}$ yields the common lower bound $z_*$. The
quartic difference obeys
\begin{equation}
 |W_N-W|\le64gM^3M_{>N},\qquad
 \delta_N:=\mathbb E|W_N-W|\le192gA^3A_{>N}.
 \label{eq:qcc-interaction-error}
\end{equation}
Indeed $|u^4-v^4|\le4\max(u,v)^3|u-v|$, and H\"older's inequality
gives
\[
 \mathbb E(M^3M_{>N})\le(\mathbb EM^4)^{3/4}
 (\mathbb EM_{>N}^4)^{1/4}\le3A^3A_{>N}.
\]

Since $e^{-u}$ is one-Lipschitz on $[0,\infty)$,
$|Z_N-Z|\le\delta_N$. Splitting the difference of normalized densities
gives an $L^1(\mathbb P)$ bound $2\delta_N/z_*$ and hence the stated
total-variation bound, with the convention
$\|\nu-\rho\|_{\mathrm{TV}}=\tfrac12\int|d\nu-d\rho|$.
Finally, multiplication by the tilted density costs at most $z_*^{-1}$.
Combining \eqref{eq:qcc-pathwise} with
\eqref{eq:qcc-gaussian-bounds} proves the inverse and determinant
moments, uniformly in $N$.
\end{proof}

\begin{proposition}[An observable error bound]
\label{cor:qcc-observable}
For a functional $\Psi$ of a coframe and its inverse, suppose
$|\Psi|\le B_\Psi$ and $\Psi$ is Lipschitz with constant $L_\Psi$ for
the maximum of the two uniform operator norms. Then
\begin{multline}
 \left|\mathbb E_{\mu_N}\Psi(e_N,e_N^{-1})
       -\mathbb E_\mu\Psi(e,e^{-1})\right|\\
 \le z_*^{-1}\left(\sqrt2L_\Psi e^{A^2}
             +384gB_\Psi A^3\right)A_{>N}.
 \label{eq:qcc-observable-error}
\end{multline}
\end{proposition}
\begin{proof}
First change the field at fixed measure $\mu_N$, and then change the
measure at fixed field $(e,e^{-1})$. The first error is at most
$L_\Psi z_*^{-1}\mathbb E(e^MM_{>N})$. Cauchy--Schwarz and
\eqref{eq:qcc-gaussian-bounds} bound this by
$\sqrt2L_\Psi z_*^{-1}e^{A^2}A_{>N}$. The second error is at most
$2B_\Psi\|\mu_N-\mu\|_{\mathrm{TV}}$.
\end{proof}

\subsection{A compatible finite-mode stochastic dynamics}

The interacting reference also admits an explicit finite-mode dynamics.
This supplies a useful connection with dissipation, while keeping the
choice of an evolution rate visible. Let $z=(\xi_1,\ldots,\xi_N)$ and
write $W_N(z)$ for the quartic interaction above. Its probability density
with respect to Lebesgue measure is
\begin{equation}
 q_N(z)=\mathcal Z_N^{-1}e^{-V_N(z)},\qquad
 V_N(z)=\tfrac12|z|^2+W_N(z),\qquad
 \mathcal Z_N=(2\pi)^{N/2}Z_N.
 \label{eq:qcc-dynamic-density}
\end{equation}

\begin{proposition}[Finite-mode evolution and entropy balance]
\label{prop:qcc-dynamics}
For $\gamma>0$ and square-integrable initial data, the diffusion
\begin{equation}
 dZ_s=-\gamma\nabla V_N(Z_s)ds+\sqrt{2\gamma}\,dB_s
 \label{eq:qcc-finite-sde}
\end{equation}
has a unique nonexplosive strong solution. Its invariant density is
$q_N$. For a smooth positive normalized evolving density $p_s$ with
finite relative entropy, sufficient decay, and justified differentiation
and integration by parts, one has
\begin{equation}
 \frac{d}{ds}D(p_s\|q_N)
   =-\gamma\int_{\mathbb R^N}
       p_s\left|\nabla\log\frac{p_s}{q_N}\right|^2dz\le0.
 \label{eq:qcc-finite-entropy}
\end{equation}
The invariant law is independent of $\gamma$; its evolution rate is not.
\end{proposition}
\begin{proof}
The quartic interaction is a nonnegative homogeneous polynomial of
degree four in $z$. Its drift is locally Lipschitz. For the generator
$\mathcal L_N=\gamma(\Delta-\nabla V_N\cdot\nabla)$, Euler's
homogeneity identity gives
\begin{equation}
 \mathcal L_N|z|^2
   =2\gamma N-2\gamma|z|^2-8\gamma W_N(z)
   \le2\gamma N-2\gamma|z|^2.
 \label{eq:qcc-lyapunov}
\end{equation}
The stopped It\^o estimate bounds the probability of reaching radius
$R$ before time $T$ by
$(\mathbb E|Z_0|^2+2\gamma NT)/R^2$. Letting $R\to\infty$
excludes finite-time explosion; local strong existence and pathwise
uniqueness therefore extend globally. The density $e^{-V_N}$ has
Gaussian decay and its gradient is a polynomial times that decay.
Its current $\nabla q_N+q_N\nabla V_N$ vanishes. Equivalently, the
symmetric divergence generator with this finite confining potential
preserves its normalized measure, giving invariance.

The Fokker--Planck current for $p$ is
$j=-\gamma(\nabla p+p\nabla V_N)
=-\gamma p\nabla\log(p/q_N)$. Differentiating relative entropy,
using normalization to remove its constant derivative term, and
integrating the continuity equation $\partial_sp=-\nabla\cdot j$
by parts gives \eqref{eq:qcc-finite-entropy}. The assumed decay removes
the boundary term. Multiplying the generator by $\gamma$ changes time
without changing its zero-current density.
\end{proof}

The normalization and geometric estimates above are uniform in the
number of modes. In contrast, the Lyapunov bound for the unweighted
Gaussian coordinate norm contains $N$, as it must. The proposition
does not assert a dimension-uniform bound for $|Z|^2$ or construct an
infinite-dimensional stochastic evolution. Moreover, identifying its
relative-entropy loss with physical heat requires a reservoir, energy
scale, and time calibration. A chosen reversible generator establishes
compatibility with the reference; it does not prove that the mother
theory uniquely selects this generator.

If $K$ is a compact smooth domain or manifold and
$\sum_ka_k\|F_k\|_{C^j}<\infty$ for an integer $j\ge1$, the same
Weierstrass argument gives $S_N\to S$ almost surely in $C^j$. When $R$
is also $C^j$, the coframes and inverses converge in that topology.
These are additional regularity assumptions. With $a_k=2^{-k}$,
the uniform tail in \eqref{eq:qcc-observable-error} is $2^{-N}$.
By contrast, $e_\varepsilon=\operatorname{diag}
(\varepsilon,\varepsilon^{-1},1,1)$ has determinant one and inverse
norm tending to infinity. The singular-value estimate above supplies
precisely the shape control missing from a determinant-only condition.

The construction supplies an infinite-mode, nonlinear spatial random
geometry with explicit inverse-observable bounds. It also identifies the
remaining physical matching problem. A complete gravitational theory
would have to produce a suitable reference or a replacement uniform
estimate from its own action, include the independent connection and
matter fields, and establish physical-time dynamics and positivity.
Neither the chosen summable covariance nor the nonnegative quartic tilt
implies the Hamiltonian constraint, reflection positivity, or Lorentzian
unitarity.

\subsection{A fixed spatial test with nonlinear mode coupling}
\label{subsec:qcc-numerics}

For a reproducible example take $K=\mathbb T^3$, $R=I$, $a_k=2^{-k}$,
and $g=0.02$. Enumerate the nonzero integer wavevectors by increasing
squared length and then lexicographic order, keeping the sign for which
the first nonzero component is positive. Use
$F_k(x)=D_k\cos(n_k\cdot x)$, where $D_k$ cycles through the four
diagonal matrix units and the six matrices $E_{ij}+E_{ji}$, ordered
lexicographically by $i<j$. Each has operator norm one. Thus $A=1$,
$A_{>N}=2^{-N}$, and $z_*=e^{-0.96}=0.38289289$.

The observable is
$\Psi=\tanh\max_{x\in G}\|e^{-1}(x)-I\|_{\mathrm{op}}$ on the fixed
$9^3$-point equally spaced torus grid $G$. It is bounded by one and has
Lipschitz constant one for the norm in
Proposition~\ref{cor:qcc-observable}. The analytic error bound is therefore
$30.09779354\,2^{-N}$. The grid defines this observable; it does not
replace the continuous supremum in Theorem~\ref{thm:qcc-limit}.

Eight independently scrambled Sobol replicates, each with 512 Gaussian
samples and dimension 24, estimate the normalized interacting
expectations. Within a replicate the same coefficients are used at all
truncations. The Gaussian variables are the inverse normal transforms
of the Sobol coordinates. The largest component frequency among these
24 modes is two. Consequently the $9^3$-point quadrature integrates the
quartic interaction exactly in exact arithmetic: its trigonometric
degree in each coordinate is at most eight and no nonzero such frequency
is a multiple of nine. A comparison with an $11^3$ grid for two samples
differs by less than $4\cdot10^{-19}$ in floating-point arithmetic.

\begin{center}
\small
\begin{tabular}{rrrrr}
\hline
$N$ & $Z_N$ & $\mathbb E_{\mu_N}\Psi$ & $\Delta_N$ & $B_N$\\
\hline
2 & 0.99836845 & 0.46273720 & $-1.270\cdot10^{-2}$ & $7.524\cdot10^{0}$\\
4 & 0.99830132 & 0.46821304 & $-7.221\cdot10^{-3}$ & $1.881\cdot10^{0}$\\
8 & 0.99829261 & 0.47520098 & $-2.329\cdot10^{-4}$ & $1.176\cdot10^{-1}$\\
12 & 0.99829258 & 0.47543203 & $-1.836\cdot10^{-6}$ & $7.348\cdot10^{-3}$\\
16 & 0.99829258 & 0.47543387 & $7.039\cdot10^{-9}$ & $4.593\cdot10^{-4}$\\
24 & 0.99829258 & 0.47543386 & $0$ & $1.794\cdot10^{-6}$\\
\hline
\end{tabular}
\end{center}
Here $\Delta_N$ is the signed paired difference from 24 modes and
$B_N$ is the analytic bound to the infinite law. The standard error
across independent replicate estimates is approximately
$2.07\cdot10^{-5}$ for $Z_{24}$ and $1.69\cdot10^{-4}$ for its
normalized observable. For the paired difference at $N=16$ it is
$1.03\cdot10^{-8}$, exceeding the absolute difference displayed in the
table. That small difference is therefore not evidence for a resolved
nonzero truncation effect. The analytic bound from 24 modes to the
infinite law is $1.794\cdot10^{-6}$; it does not remove sampling error.
Importance-weight effective sample sizes exceed $511.98$ out of 512
within every replicate. This favorable overlap does not make the
randomized quadrature an interval certificate.

The corresponding numerical diagnostic is shown in Figure~\ref{fig:qcc-limit}.
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{correlated_coframe_limit.pdf}
\caption{Synthetic convergence for the prescribed correlated coframe
model. Left: the absolute paired observable difference from 24 retained
modes, together with a conservative analytic bound to the infinite-mode
law. Right: estimated interaction normalizations and the common lower
bound. Error bars show two standard errors across randomized replicates;
they are not rigorous confidence bounds. The data test a specified
spatial model and are not observations of quantum gravity.}
\label{fig:qcc-limit}
\end{figure}

\section{Equilibrium, evolution, and the calibration of time}
\label{sec:qtc-calibration}

An equilibrium distribution answers how often a state is occupied. A
clock answers how rapidly a transition occurs. These are different
measurements. Their distinction is especially useful in a framework
that uses an equilibrium reference to organize stochastic and quantum
dynamics. We give a finite quantum example in which the ambiguity and
its resolution can both be computed, and then explain the corresponding
classical time change.

\subsection{What the KMS condition fixes}

Let $H$ be a self-adjoint matrix, $\beta>0$ an inverse energy, and
$\hbar>0$. Define
\begin{equation}
 \rho_\beta=\frac{e^{-\beta H}}{\operatorname{tr}e^{-\beta H}},
 \qquad \alpha_t(B)=e^{itH/\hbar}Be^{-itH/\hbar},
 \qquad \omega_\beta(B)=\operatorname{tr}(\rho_\beta B).
 \label{eq:qtc-kms-setup}
\end{equation}
Here $\beta=(k_BT)^{-1}$ when a physical temperature $T$ has been
specified. All matrix observables are entire analytic in $t$. Direct
trace cyclicity gives the Kubo--Martin--Schwinger boundary identity
\begin{equation}
 \omega_\beta(\alpha_t(A)B)
       =\omega_\beta(B\alpha_{t+i\beta\hbar}(A)).
 \label{eq:qtc-kms}
\end{equation}
For example, in an energy basis the $(i,j)$ term on the left has weight
$e^{-\beta E_i}e^{it(E_i-E_j)/\hbar}$; on the right the same weight is
$e^{-\beta E_j}e^{-\beta(E_i-E_j)}e^{it(E_i-E_j)/\hbar}$.
This verifies both the sign and the factor $\hbar$. The imaginary-time
shift has units of time.

The transformation $H\mapsto aH+E_0I$, $\beta\mapsto\beta/a$,
with $a>0$, leaves the Gibbs density unchanged. The scalar $E_0$ cancels
from both this density and the Heisenberg evolution, whereas $a$ changes
the evolution rate. KMS is a condition on a state together with a
specified evolution. It does not determine an absolute rate from the
density alone. Failure of KMS may also describe a driven state; it does
not by itself invalidate the clock used to observe that state.

\subsection{Removing the scale ambiguity by an independent transition}

\begin{proposition}[Population and frequency calibration]
\label{prop:qtc-identification}
Let $H=E_0I+cH_*$, where the finite-dimensional self-adjoint matrix $H_*$
is known and dimensionless, $c$ has units of energy, and
$\Delta=\varepsilon_j-\varepsilon_i>0$ is an ordered gap of $H_*$.
Suppose $c,\beta>0$, the state is $\rho_\beta$, and its populations
$p_i,p_j$ are measured in this known eigenbasis. The population ratio
determines only
\begin{equation}
 b=-\frac{\log(p_j/p_i)}{\Delta}=\beta c.
 \label{eq:qtc-population-product}
\end{equation}
If the angular transition frequency $\omega_{ji}$ is also measured
relative to an independently calibrated time unit, then
\begin{equation}
 c=\frac{\hbar\omega_{ji}}{\Delta},\qquad
 \beta=\frac{b}{c}.
 \label{eq:qtc-recovery}
\end{equation}
These measurements do not determine $E_0$. Suppose estimates obey
$|\widehat b-b|\le\epsilon_b$ and
$|\widehat\omega-\omega_{ji}|\le\epsilon_\omega$. If
$\epsilon_c=\hbar\epsilon_\omega/\Delta<c$, then
\begin{equation}
 |\widehat c-c|\le\epsilon_c,\qquad
 |\widehat\beta-\beta|
 \le\frac{\epsilon_b}{c-\epsilon_c}
       +\frac{b\epsilon_c}{c(c-\epsilon_c)},\qquad
 \widehat\beta=\widehat b/\widehat c.
 \label{eq:qtc-stability}
\end{equation}
\end{proposition}
\begin{proof}
The ratio of Gibbs populations is
$p_j/p_i=\exp[-\beta c(\varepsilon_j-\varepsilon_i)]$.
The same pair of energy levels gives angular frequency
$c\Delta/\hbar$. These are two independent relations for $b$ and $c$.
The frequency estimate gives the first bound. Since
$\widehat c\ge c-\epsilon_c>0$,
\[
 \left|\frac{\widehat b}{\widehat c}-\frac bc\right|
 \le\frac{|\widehat b-b|}{\widehat c}
       +\frac{b|\widehat c-c|}{c\widehat c},
\]
which proves the second. An additive scalar in $H$ cancels from every
displayed observable, proving its nonidentifiability here.
\end{proof}

For example, take $\hbar=1$, $H_*=\operatorname{diag}(0,1,3)$,
$c=1.7$, and $\beta=0.8$. The three populations are approximately
$(0.78519546,0.20152888,0.01327567)$, and $b=1.36$.
The pair $c'=3.4$, $\beta'=0.4$ gives exactly the same populations.
For the first gap the angular frequencies are $1.7$ and $3.4$,
respectively. With $\epsilon_b=0.002$ and
$\epsilon_\omega=0.001$, the bound in
\eqref{eq:qtc-stability} is approximately $0.00164803$.
These are synthetic examples in declared units. They illustrate
identifiability and are not measurements of a new interaction.

The independent time unit is essential. An unknown apparatus Hamiltonian
or an unknown common frequency standard would introduce another scale
ambiguity. The proposition therefore supplies an operational matching
test, rather than selecting a preferred clock from equilibrium alone.

\subsection{The corresponding stochastic time change}

Let $L$ be a Markov generator with invariant law $\pi$. For the time change
$dt=r(X_s)ds$, assume $r$ is positive, bounded above and below, and
integrable against $\pi$. The new generator and invariant law are
\begin{equation}
 L_r=r^{-1}L,\qquad
 d\pi_r=\frac{r\,d\pi}{\int r\,d\pi}.
 \label{eq:qtc-classical-change}
\end{equation}
Indeed integrating $L_rf$ against $\pi_r$ cancels $r$ and leaves a
constant multiple of $\int Lf\,d\pi=0$. In the constant case $r=r_0$,
the invariant law is unchanged, while every decay rate is divided by
$r_0$. For an overdamped harmonic mode
$dX_s=-\kappa X_sds+\sqrt{2\theta\gamma}\,dW_s$ with
$\kappa=\gamma k>0$, the stationary variance is $\theta/k$ and the
stationary correlation is $(\theta/k)e^{-\kappa|s|}$. In the new time it
is $(\theta/k)e^{-\kappa|t|/r_0}$. Thus a variance measurement fixes an
equilibrium combination, while a time correlation tests the mobility
relative to a clock.

For a normalized density $p$ at a corresponding state and a reversible
model, $d\mathcal F/dt=r_0^{-1}d\mathcal F/ds$. Physical heat and work
rates transform in the same way if the bath and energy are held fixed.
Their integrated values over the same trajectory segment are unchanged.
For a state-dependent $r$, the occupation law itself changes as in
\eqref{eq:qtc-classical-change}; assigning physical heat then requires
the declared reservoir model. An arbitrary change of an occupation
potential is not a derivation of a new mechanical energy.

\section{Conclusion}

The microscopic interpretation is now explicit at both starting points.
A primitive stochastic generator may contain a stationary reversal defect;
a reversible Hamiltonian reservoir instead realizes a conditional effective
law. Neither distinction replaces the proof of free-energy dissipation,
which follows from thermal calibration, invariance, and the positive
diffusion form. Equilibrium reversibility and nonequilibrium relaxation can
therefore coexist without identifying a reverse trajectory with an
equilibrium-preserving recovery map.

The covariant finite extension makes another part of the interface explicit.
Its reference measure controls inverse coframes, and its positive generator
gives the free-energy dissipation identity with a specified energy and
temperature. Observation-scale determinant bounds identify the additional
normalization and spatial regularity needed beyond a finite graph.
Equilibrium-family preservation alone does not select a clock or a mobility:
both change under state-dependent time reparametrization. The retained
shared-weight calculation therefore matches the temporal normalization and
the kinetic coefficient before computing backreaction. Its finite-time
bound controls a prepared trajectory, while the separate frequency
comparison exhibits the role of scalar motion. Future applications must
retain these preparation, clock, and heat conventions when matching the
finite balance to physical reservoirs and fluctuating geometry.

The current-contraction result makes the reduction problem quantitative.
The observed mobility is the contracted positive form, while a residual
conditional force measures the part of the microscopic thermodynamic force
that the observation has not closed. When this defect vanishes and the
projected generator is autonomous, the same variational and entropy
statements hold for the observed diffusion. When the defect remains, the
derived bound specifies how much observed free-energy increase it can
produce. The Gaussian examples test both cases with analytic formulas and
reproducible synthetic sampling.

The complete observation balance also includes the change in transport
under conditional averaging. Its defect $B_\rho$ bounds possible
observed free-energy recovery even when the instantaneous averaged
transport does not preserve the marginal reference. The transport-only
Gaussian experiment attains the recovery bound, while the stationary
zero-defect experiment retains memory. Together these examples separate
an observed density balance from autonomy of the observed paths. The
conditional mean-force limit agrees with established effective-dynamics
estimates; the physical synthesis here concerns the stated reservoir,
current contraction, transport, preparation and observation conditions.

Future progress requires physical derivations of these compatibility
conditions in broader interacting reservoirs and constrained dynamical
models, together with estimates uniform in the regulator. Such work can
strengthen the microscopic basis and the predictive scope of the proposed
reconstruction. The finite results already identify the quantities that
must be measured or derived: mobility, equilibrium weights, conditional
forces, clock calibration, and the appropriate reverse experiment.

An ideal cross-sector force--frequency inverse can identify the shared
scalar and curvature parameters under its resolved-data assumptions.
It does not determine the reservoir temperature, the reference measure
or a thermodynamic clock. The entropy results here retain their own
generator and exchange conditions; their physical use with the same
calibration requires a derived projection rather than an identification
of unrelated parameters by notation.

The explicit positive-state realization closes existence, uniqueness,
admissibility and convergence at its stated finite level. Its reversible
branch relaxes in law without stationary entropy production; the compact
current extension has a stationary statistical arrow under the specified
even parity. Identification of that arrow with reservoir entropy requires
the physical work and local-detailed-balance conditions already separated
in this paper. Neither result supplies an unconditional continuum law.

The coupled reservoir example derives heat and entropy production from
one stated energy and generator. Its equilibrium and nonequilibrium
experiments use the same mechanical coupling. The separate Galerkin
example shows that even a uniform entropy rate does not provide the
compactness needed to remove the regulator: stationary energy can escape
every fixed energy ball. These calculations identify both a realizable
finite thermodynamic model and a precise limit obstruction.

Physical duration and statistical time asymmetry remain distinct.
For a bounded positive state-dependent clock, the invariant density
is reweighted by the clock rate and stationary path entropy is measured
per unit of the new time. The calibrated Poincare estimate makes the
corresponding relaxation bound explicit. These facts refine the
thermodynamic interpretation without identifying entropy production
with proper time. Dissipation of a resolved subsystem is compatible
with the full energy ledger when reservoir heat and stochastic work
are included consistently.
\label{sec:conclusion}
The harmonic-reservoir realization in Section~\ref{sec:microscopic-bridge30}
derives constant-mobility Euclidean and periodic branches from specified
reversible microscopic dynamics. Its covariance and retarded response determine the
metric and the variational sign, while its preparation and scale limits
remain physical inputs. Equilibrium alone does not uniquely specify a
generator or an absolute cosmological time orientation. General field
mobilities, circulating drifts, and constrained or continuum reservoirs
require additional realizations.

The common-origin calculation in Section~\ref{sec:bk-common-origin} adds a
precise interface to the unified variational programme. It specifies the
running cost that selects a given Gibbs drift, the hidden entropy of a
projection, and the field constraints a stochastic realization must preserve.
For a rotating gravitational reservoir it retains angular-momentum work.
These links extend the applications of the thermodynamic result without
changing its autonomous isothermal physical hypotheses.

The analysis establishes a precise hierarchy of statements that are often conflated under the phrase ``derivation of the second law.'' The most general theorem is information theoretic: an invariant probability measure of a Markov evolution is a reference relative to which Kullback-Leibler divergence cannot increase. Under a diffusion or closed Dirichlet-form structure, this contraction admits an entropy-dissipation identity. Under an independently established Gibbs thermodynamic identification, relative entropy becomes excess free energy divided by \(k_BT\), so autonomous isothermal free energy decreases and total entropy production is nonnegative.

The minimum-cost principle required by the physical programme is formulated not as the false assertion that every noisy microscopic path globally minimizes one classical action, but as a variational statement for the dissipative probability current. In the overdamped constant-mobility class this current is the unique minimizer of an explicit Rayleighian and is compatible with a weighted Wasserstein minimizing-movement scheme. In the kinetic molecular class the generator naturally splits into Hamiltonian transport and degenerate thermal dissipation; convergence is then hypocoercive rather than uniformly elliptic.

This structure clarifies the classical paradoxes. Loschmidt's reversed microscopic construction is not denied mathematically; rather, strict probability-law contraction excludes a positive invariant-measure-preserving Markov inverse. Poincare recurrence is not dismissed by appealing to infinite dimensionality; instead, strict contraction excludes exact recurrence of a non-equilibrium probability law, while sample-path recurrence and equilibrium recurrence remain logically possible. The absence of a flat locally finite translation-invariant measure on an infinite-dimensional Banach space is a separate geometric fact, not the principal recurrence theorem.

A finite-window Gibbs measure relative to a Gaussian reference is defined
under normalizability; its finite-term variational principle also requires
the stated cost moment. Its canonical symmetric sampler need not be the
physical moving-history process. For a fixed window of an endpoint Markov
process, the exact segment-law factorization proves that history entropy
equals the oldest endpoint entropy. Thus the explicit quadratic kinetic
bound transfers after one memory window. Delayed feedback, growing windows,
and infinite histories remain outside that theorem.

The 2D stochastic Navier-Stokes equation further demonstrates which parts of the theory are dimension free and which are not. Markov relative-entropy contraction with respect to any invariant law is unconditional once the semigroup is well defined. Differential Fisher-information identities require a closed-form domain theory, and uniform LSI statements cannot be imported from Gaussian equivalence alone. The energy and enstrophy estimates, the correct covariance of the OU reference process, and the weighted-divergence condition for convective antisymmetry provide explicit structural checks.

The resulting theorem architecture can be summarized as
\begin{equation}
  \boxed{
  \begin{aligned}
  &\text{thermally calibrated microscopic stochastic dynamics}
  \\
  &\quad\Longrightarrow
  \text{conservative transport }A
  +\text{ dissipative sector }S,
  \\
  &\quad\Longrightarrow
  \text{Gibbs invariance and Markov relative-entropy contraction},
  \\
  &\quad\Longrightarrow
  \text{free-energy dissipation and }\dot S_{\mathrm{tot}}\ge0,
  \\
  &\quad\Longrightarrow
  \text{equilibrium convergence when coercivity/hypocoercivity holds}.
  \end{aligned}
  }
  \label{eq:final_theorem_chain}
\end{equation}
Within the explicit assumptions of the model class, this chain is non-circular: the equilibrium law, the dissipative variational structure, the information contraction theorem, and the convergence mechanism are separate mathematical ingredients whose roles are stated transparently.

% =====================================================================

\clearpage

\appendix

% =====================================================================
\section{Notation and Variational Identities}
\label{app:notation_variation}

The notation and units used throughout the paper are listed first. The
remaining subsections give the full Gibbs and Rayleighian calculations
underlying Section~\ref{sec:models_variation}.

\subsection{Notation}
\label{sec:notation_assumptions}

To prevent the symbol overload that commonly occurs in stochastic thermodynamics, the following notation is used consistently.

\begin{longtable}{p{0.21\textwidth}p{0.71\textwidth}}
\toprule
\textbf{Symbol} & \textbf{Meaning}\\
\midrule
\endfirsthead
\toprule
\textbf{Symbol} & \textbf{Meaning}\\
\midrule
\endhead
$\mathcal{H}(q,p)$ & Molecular Hamiltonian.\\
$\cH$ & Hilbert state space in infinite-dimensional sections.\\
$\nu_t$ & Probability law at physical time $t$.\\
$\mu$ & Generic invariant probability measure.\\
$\muEq$ or $\piEq$ & Thermodynamic equilibrium measure.\\
$f_t=\dd\nu_t/\dd\mu$ & Density relative to the chosen invariant reference measure.\\
$P_t$ & Markov transition semigroup.\\
$L$ & Backward Markov generator on observables.\\
$L^{\dagger_\mu}$ & Adjoint of $L$ in $L^2(\mu)$.\\
$S_\mu$ and $A_\mu$ & Symmetric dissipative and antisymmetric transport parts of $L$ w.r.t. $\mu$.\\
$\Theta$ & Physical time-reversal involution, including parity of odd variables.\\
$\Gamma_L$ & Carr\'e du champ associated with $L$.\\
$\Gamma_{2,L}$ & Iterated carr\'e du champ.\\
$\mathcal{E}_{S,\mu}$ & Closed symmetric Dirichlet form generated by $S_\mu$.\\
$\mathcal{I}_\mu$ & Relative Fisher information/dissipation functional.\\
$F[\nu]$ & State-space thermodynamic free energy.\\
$\Phi$ & Dimensionless trajectory cost when a path Gibbs measure is used.\\
$\mathcal{F}_\Omega$ & Trajectory-space Gibbs free-energy functional.\\
$\Gfr$ & Molecular friction matrix; deliberately distinct from $\Gamma_L$.\\
$\Mob$ & Mobility matrix in overdamped dynamics.\\
$A_{\mathrm{St}}$ & Positive Stokes operator in the Navier-Stokes section.\\
$\rho_\gamma$ & Reference Gaussian Bakry-Emery curvature.\\
$\kappa$ & Hessian lower bound constant.\\
$\mu_{NS}$ & Navier-Stokes invariant measure.\\
$\mu_G$ & Navier-Stokes Gaussian reference measure.\\
\bottomrule
\end{longtable}

\subsection{Symbols and Physical Units}
\label{sec:symbol_units_ledger}

The following conventions are used globally. They are repeated here because several standard notations collide in stochastic thermodynamics.

\begin{longtable}{@{}p{0.20\textwidth}p{0.16\textwidth}p{0.23\textwidth}p{0.25\textwidth}@{}}
\toprule
\textbf{Object} & \textbf{Symbol} & \textbf{Type or units} & \textbf{Collision avoided}\\
\midrule
\endfirsthead
\toprule
\textbf{Object} & \textbf{Symbol} & \textbf{Type or units} & \textbf{Collision avoided}\\
\midrule
\endhead
Mobility & \(\Mob\) & length squared per energy per time & Not the mass matrix.\\
Mass matrix & \(\Mmass\) & mass & Not mobility and not sample count.\\
Diffusion tensor & \(\Diff\) & length squared per time & Not KL divergence.\\
KL divergence & \(\KL{\nu}{\mu}\) & dimensionless & Not a diffusion coefficient.\\
State relative entropy & \(H(t)\) & dimensionless & Not physical entropy.\\
Physical entropy & \(S\) & energy per temperature & Not the symmetric generator.\\
Dimensionless entropy-production rate & \(\Sigma\) or \(\sigma_{\mathrm{tot}}\) & inverse time & Physical rate is \(k_B\Sigma\).\\
Probability current & \(j_t\), scalar ring current \(J\) & density times velocity & Not every current is denoted by \(J\).\\
Independent trajectory count & \(R\) & positive integer & Not \(\Mmass\).\\
Stationary density & \(\pi\) & density & Not a reference constant.\\
Constant density reference & \(r_0\) & density & Not a nonconstant stationary law.\\
\bottomrule
\end{longtable}

\subsection{Detailed Proof of the Gibbs Free-Energy Identity}
\label{app:gibbs_identity}

This appendix provides a fully expanded derivation of the Gibbs free-energy identity \cref{eq:gibbs_free_energy_identity}. Every algebraic step is shown explicitly, and no normalisation factors are suppressed.

\subsubsection{Setup and Notation}

Let $m$ be a fixed reference measure on the state space $\mathcal X$. Let $\nu$ be a probability measure absolutely continuous with respect to $m$, with density
\begin{equation}
r(x) := \frac{d\nu}{dm}(x).
  \label{eq:auto_display_001}
\end{equation}
The Gibbs measure is defined as
\begin{equation}
\pi(dx) = Z^{-1} e^{-\beta \mathcal H(x)} m(dx),
  \label{eq:auto_display_002}
\end{equation}
where
\begin{equation}
Z := \int_{\mathcal X} e^{-\beta \mathcal H(x)} m(dx) < \infty
  \label{eq:auto_display_003}
\end{equation}
by \cref{ass:M3}.

The free-energy functional is
\begin{equation}
F[\nu] := \int_{\mathcal X} \mathcal H(x)\,\nu(dx) + k_BT \int_{\mathcal X} r(x)\log r(x)\,m(dx).
  \label{eq:auto_display_004}
\end{equation}
Equivalently, since $\nu(dx)=r(x)m(dx)$,
\begin{equation}
F[\nu] = \int_{\mathcal X} \mathcal H(x) r(x)\,m(dx) + k_BT \int_{\mathcal X} r(x)\log r(x)\,m(dx).
  \label{eq:auto_display_005}
\end{equation}

\subsubsection{Step 1: Compute the Radon-Nikodym Derivative}

We first compute $\frac{d\nu}{d\pi}$ in terms of $r$, $\mathcal H$, and $Z$.

By the chain rule for Radon-Nikodym derivatives,
\begin{equation}
\frac{d\nu}{d\pi}(x)
= \frac{d\nu}{dm}(x) \cdot \frac{dm}{d\pi}(x).
  \label{eq:auto_display_006}
\end{equation}
Now $\frac{dm}{d\pi}(x)$ is the reciprocal of $\frac{d\pi}{dm}(x)$. From the definition of $\pi$,
\begin{equation}
\frac{d\pi}{dm}(x) = Z^{-1} e^{-\beta \mathcal H(x)}.
  \label{eq:auto_display_007}
\end{equation}
Therefore,
\begin{equation}
\frac{dm}{d\pi}(x) = Z e^{\beta \mathcal H(x)}.
  \label{eq:auto_display_008}
\end{equation}
Hence,
\begin{equation}
\frac{d\nu}{d\pi}(x) = r(x) \cdot Z e^{\beta \mathcal H(x)} = Z r(x) e^{\beta \mathcal H(x)}.
  \label{eq:auto_display_009}
\end{equation}
This is a key intermediate result.

\subsubsection{Step 2: Take the Logarithm}

Taking the logarithm of both sides,
\begin{equation}
\log \frac{d\nu}{d\pi}(x) = \log Z + \log r(x) + \beta \mathcal H(x).
  \label{eq:auto_display_010}
\end{equation}
This is the expression used in the main text.

\subsubsection{\texorpdfstring{Step 3: Integrate Against \(\nu\)}{Step 3: Integrate Against nu}}

By definition of the Kullback-Leibler divergence,
\begin{equation}
D(\nu \parallel \pi) = \int_{\mathcal X} \frac{d\nu}{d\pi}(x) \log \frac{d\nu}{d\pi}(x)\, \pi(dx).
  \label{eq:auto_display_011}
\end{equation}
Equivalently, using the change of measure $\nu(dx) = \frac{d\nu}{d\pi}(x)\,\pi(dx)$,
\begin{equation}
D(\nu \parallel \pi) = \int_{\mathcal X} \log \frac{d\nu}{d\pi}(x)\, \nu(dx).
  \label{eq:auto_display_012}
\end{equation}
Substituting the expression from Step 2,
\begin{equation}
\begin{aligned}
D(\nu \parallel \pi)
&= \int_{\mathcal X} \left[ \log Z + \log r(x) + \beta \mathcal H(x) \right] \nu(dx) \\
&= \log Z \int_{\mathcal X} \nu(dx)
  + \int_{\mathcal X} \log r(x)\,\nu(dx)
  + \beta \int_{\mathcal X} \mathcal H(x)\,\nu(dx).
\end{aligned}
  \label{eq:auto_display_013}
\end{equation}
Since $\nu$ is a probability measure, $\int_{\mathcal X} \nu(dx)=1$. Also, $\log r(x)\,\nu(dx) = r(x)\log r(x)\,m(dx)$ because $\nu(dx)=r(x)m(dx)$. Therefore,
\begin{equation}
D(\nu \parallel \pi) = \log Z + \int_{\mathcal X} r(x)\log r(x)\,m(dx) + \beta \int_{\mathcal X} \mathcal H(x)\,\nu(dx).
  \label{eq:auto_display_014}
\end{equation}

\subsubsection{\texorpdfstring{Step 4: Multiply by \(k_BT\)}{Step 4: Multiply by kBT}}

Multiplying both sides by $k_BT$:
\begin{equation}
k_BT\, D(\nu \parallel \pi)
= k_BT \log Z + k_BT \int_{\mathcal X} r(x)\log r(x)\,m(dx) + k_BT \beta \int_{\mathcal X} \mathcal H(x)\,\nu(dx).
  \label{eq:auto_display_015}
\end{equation}
Using the relation $k_BT \beta = 1$, which follows from $\beta = (k_BT)^{-1}$, we obtain
\begin{equation}
k_BT\, D(\nu \parallel \pi)
= k_BT \log Z + k_BT \int_{\mathcal X} r(x)\log r(x)\,m(dx) + \int_{\mathcal X} \mathcal H(x)\,\nu(dx).
  \label{eq:auto_display_016}
\end{equation}

\subsubsection{Step 5: Identify the Free Energy}

The right-hand side is exactly $F[\nu] + k_BT \log Z$, because
\begin{equation}
F[\nu] = \int \mathcal H\,d\nu + k_BT \int r\log r\,dm.
  \label{eq:auto_display_017}
\end{equation}
Therefore,
\begin{equation}
k_BT\, D(\nu \parallel \pi) = F[\nu] + k_BT \log Z.
  \label{eq:auto_display_018}
\end{equation}

\subsubsection{\texorpdfstring{Step 6: Evaluate at \(\nu=\pi\)}{Step 6: Evaluate at nu equals pi}}

When $\nu = \pi$, the relative entropy vanishes: $D(\pi \parallel \pi)=0$. Substituting into the previous equation,
\begin{equation}
0 = F[\pi] + k_BT \log Z.
  \label{eq:auto_display_019}
\end{equation}
Hence,
\begin{equation}
F[\pi] = -k_BT \log Z.
  \label{eq:auto_display_020}
\end{equation}

\subsubsection{Step 7: Rearrange the Identity}

Using $F[\pi] = -k_BT \log Z$ from Step 6, the identity in Step 5 can
be rearranged directly:
\begin{equation}
F[\nu]-F[\pi]
  =F[\nu]+k_BT\log Z
  =k_BT\,D(\nu\parallel\pi).
  \label{eq:auto_display_021}
\end{equation}
Therefore,
\begin{equation}
\boxed{F[\nu] - F[\pi] = k_BT\, D(\nu \parallel \pi).}
  \label{eq:auto_display_022}
\end{equation}
This completes the derivation.

\subsubsection{Remark on the Reference Measure}

The reference measure \(m\) appears in both \(F[\nu]\) and \(F[\pi]\) through the entropy term \(\int r\log r\,\dd m\). The statement that a change of reference measure only changes the free energy by an additive constant is correct only for a constant rescaling of the reference measure, or when the Hamiltonian is transformed at the same time. Indeed, if \(\tilde m=e^{-\chi}m\), then
\begin{equation}
  \frac{\dd\nu}{\dd\tilde m}
  =e^{\chi}\frac{\dd\nu}{\dd m}.
  \label{eq:reference_density_transform_appendix}
\end{equation}
Consequently,
\begin{equation}
  \int
  \frac{\dd\nu}{\dd\tilde m}
  \log\frac{\dd\nu}{\dd\tilde m}\,\dd\tilde m
  =
  \int r\log r\,\dd m
  +\int \chi\,\dd\nu.
  \label{eq:reference_entropy_transform_appendix}
\end{equation}
The last term is not a constant in \(\nu\) unless \(\chi\) is constant. Thus the invariant free-energy difference must be stated relative to one fixed reference measure, or the Hamiltonian must be changed from \(\mathcal H\) to \(\mathcal H-k_BT\chi\) so that the Gibbs density represents the same physical measure.

% =====================================================================

\subsection{Detailed Derivation of the Overdamped Minimum-Dissipation Structure}
\label{app:Rayleighian}

This appendix provides a complete derivation of the overdamped minimum-dissipation variational principle, including the computation of the functional derivative, the first variation, the second variation, and the resulting free-energy dissipation rate.

\subsubsection{Setup: Free Energy and Its Functional Derivative}

We consider the free-energy functional
\begin{equation}
F[\rho] = \int_{\RR^n} U(x)\rho(x)\,dx + k_BT \int_{\RR^n} \rho(x)\log\rho(x)\,dx.
  \label{eq:auto_display_043}
\end{equation}
We compute its functional derivative with respect to $\rho$.

Let $\eta$ be a perturbation with $\int \eta\,dx = 0$ (to preserve total mass). Define $\rho_\varepsilon := \rho + \varepsilon \eta$. Then
\begin{equation}
\begin{aligned}
\frac{d}{d\varepsilon} F[\rho_\varepsilon] \bigg|_{\varepsilon=0}
&= \frac{d}{d\varepsilon} \int U(\rho+\varepsilon\eta)\,dx \bigg|_{\varepsilon=0}
  + k_BT \frac{d}{d\varepsilon} \int (\rho+\varepsilon\eta)\log(\rho+\varepsilon\eta)\,dx \bigg|_{\varepsilon=0}.
\end{aligned}
  \label{eq:auto_display_044}
\end{equation}
The first term is
\begin{equation}
\frac{d}{d\varepsilon} \int U(\rho+\varepsilon\eta)\,dx \bigg|_{\varepsilon=0}
= \int U\eta\,dx.
  \label{eq:auto_display_045}
\end{equation}
For the second term, we use the derivative of $s\log s$:
\begin{equation}
\frac{d}{ds} (s\log s) = \log s + 1.
  \label{eq:auto_display_046}
\end{equation}
Therefore,
\begin{equation}
\frac{d}{d\varepsilon} \int (\rho+\varepsilon\eta)\log(\rho+\varepsilon\eta)\,dx \bigg|_{\varepsilon=0}
= \int (\log\rho + 1)\eta\,dx.
  \label{eq:auto_display_047}
\end{equation}
Thus,
\begin{equation}
\frac{d}{d\varepsilon} F[\rho_\varepsilon] \bigg|_{\varepsilon=0}
= \int \left[ U + k_BT(\log\rho + 1) \right] \eta\,dx.
  \label{eq:auto_display_048}
\end{equation}
By definition of the functional derivative,
\begin{equation}
\frac{\delta F}{\delta\rho} = U + k_BT(\log\rho + 1).
  \label{eq:auto_display_049}
\end{equation}

\subsubsection{Step 1: From Functional Derivative to Gradient Flow}

Taking the gradient:
\begin{equation}
\nabla \frac{\delta F}{\delta\rho} = \nabla U + k_BT \nabla\log\rho.
  \label{eq:auto_display_050}
\end{equation}
Using $\nabla\log\rho = \frac{\nabla\rho}{\rho}$,
\begin{equation}
\nabla \frac{\delta F}{\delta\rho} = \nabla U + k_BT \frac{\nabla\rho}{\rho}.
  \label{eq:auto_display_051}
\end{equation}
Multiplying by $\rho \Mob$:
\begin{equation}
\rho \Mob \nabla \frac{\delta F}{\delta\rho}
= \rho \Mob \nabla U + k_BT \Mob \nabla\rho.
  \label{eq:auto_display_052}
\end{equation}
The right-hand side is exactly the flux term in the Fokker-Planck equation:
\begin{equation}
\partial_t \rho = \nabla\cdot \left[ \Mob \left( \rho \nabla U + k_BT \nabla\rho \right) \right].
  \label{eq:auto_display_053}
\end{equation}
Hence,
\begin{equation}
\partial_t \rho = \nabla\cdot \left[ \rho \Mob \nabla \frac{\delta F}{\delta\rho} \right].
  \label{eq:auto_display_054}
\end{equation}

\subsubsection{Step 2: Rayleighian Definition}

The continuity equation is $\partial_t \rho + \nabla\cdot j = 0$. The Rayleighian is defined as
\begin{equation}
\mathcal R_\rho[j] = \frac12 \int \frac{j^{\mathsf T} \Mob^{-1} j}{\rho}\,dx + \int j\cdot \nabla \frac{\delta F}{\delta\rho}\,dx.
  \label{eq:auto_display_055}
\end{equation}
The first term is the dissipation cost (kinetic energy in the Wasserstein metric); the second term is the driving force.

\subsubsection{Step 3: First Variation of the Rayleighian}

Let $j_\varepsilon = j + \varepsilon h$, where $h$ is an admissible variation with $h=0$ on $\{\rho=0\}$. Then
\begin{equation}
\begin{aligned}
\frac{d}{d\varepsilon} \mathcal R_\rho[j_\varepsilon] \bigg|_{\varepsilon=0}
&= \frac12 \int \frac{2 j^{\mathsf T} \Mob^{-1} h}{\rho}\,dx
  + \int h\cdot \nabla \frac{\delta F}{\delta\rho}\,dx \\
&= \int h^{\mathsf T} \left( \frac{\Mob^{-1}j}{\rho} + \nabla \frac{\delta F}{\delta\rho} \right) dx.
\end{aligned}
  \label{eq:auto_display_056}
\end{equation}
Setting this to zero for all admissible $h$ gives the Euler-Lagrange equation:
\begin{equation}
\frac{\Mob^{-1}j}{\rho} + \nabla \frac{\delta F}{\delta\rho} = 0.
  \label{eq:auto_display_057}
\end{equation}
Multiplying by $\rho \Mob$:
\begin{equation}
j = -\rho \Mob \nabla \frac{\delta F}{\delta\rho}.
  \label{eq:auto_display_058}
\end{equation}
Thus, the minimizer is
\begin{equation}
j_\star = -\rho \Mob \nabla \frac{\delta F}{\delta\rho}.
  \label{eq:auto_display_059}
\end{equation}

\subsubsection{Step 4: Second Variation and Uniqueness}

The second variation is
\begin{equation}
\frac{d^2}{d\varepsilon^2} \mathcal R_\rho[j+\varepsilon h] \bigg|_{\varepsilon=0}
= \int \frac{h^{\mathsf T} \Mob^{-1} h}{\rho}\,dx.
  \label{eq:auto_display_060}
\end{equation}
Since $\Mob^{-1}>0$ and $\rho>0$ on the support, the second variation is strictly positive for any nonzero $h$. Therefore, the Rayleighian is strictly convex, and the minimizer $j_\star$ is unique.

\subsubsection{Step 5: Free-Energy Dissipation Rate}

Using the continuity equation and the minimizer $j_\star$:
\begin{equation}
\begin{aligned}
\frac{dF}{dt}
&= \int \frac{\delta F}{\delta\rho} \partial_t\rho\,dx \\
&= -\int \frac{\delta F}{\delta\rho} \nabla\cdot j_\star\,dx \\
&= \int j_\star \cdot \nabla \frac{\delta F}{\delta\rho}\,dx.
\end{aligned}
  \label{eq:auto_display_061}
\end{equation}
Substituting $j_\star = -\rho \Mob \nabla(\delta F/\delta\rho)$:
\begin{equation}
\frac{dF}{dt}
= -\int \rho \left( \nabla \frac{\delta F}{\delta\rho} \right)^{\mathsf T} \Mob \left( \nabla \frac{\delta F}{\delta\rho} \right) dx.
  \label{eq:auto_display_062}
\end{equation}
Since $\Mob>0$, the integrand is nonnegative, so
\begin{equation}
\frac{dF}{dt} \le 0.
  \label{eq:auto_display_063}
\end{equation}
Equality requires $\nabla(\delta F/\delta\rho)=0$ almost everywhere
where $\rho>0$. For a positive density on a connected state domain,
with the stated Gibbs free energy and no boundary flux, this identifies
$\rho$ with the normalized Gibbs law. On disconnected invariant
components the proportionality constants can differ, according to
the conserved mass in each component. Entropy dissipation alone
does not select those component masses.

% =====================================================================

% =====================================================================
\section{Supplementary Entropy and Convergence Arguments}
\label{app:entropy_supplement}

These arguments supply the equality condition, kinetic decomposition, and
distinctions among existence, uniqueness, convergence, and smoothing used
in Sections~\ref{sec:entropy_convergence} and~\ref{sec:time_arrow_unified}.

\subsection{Detailed Proof of the Markov Equality Criterion}
\label{app:DPI_equality}

The conditional-expectation representation of the output density
gives the equality criterion in \cref{prop:DPI_equality}.

\subsubsection{Setup and Notation}

Let $P$ be a Markov kernel on a measurable space $\mathcal X$, and let $\mu$ be a probability measure invariant under $P$, i.e.,
\begin{equation}
\mu P = \mu.
  \label{eq:auto_display_024}
\end{equation}
Let $\nu$ be another probability measure with $\nu \ll \mu$. Define
\begin{equation}
f(x) := \frac{d\nu}{d\mu}(x).
  \label{eq:auto_display_025}
\end{equation}
Assume that $D(\nu \parallel \mu) < \infty$.

Define the joint measure on $\mathcal X \times \mathcal X$:
\begin{equation}
R(dx,dy) := \mu(dx) P(x,dy).
  \label{eq:auto_display_026}
\end{equation}
This is the stationary joint law: the first marginal is $\mu$, and the conditional distribution of $Y$ given $X=x$ is $P(x,\cdot)$.

\subsubsection{Step 1: Define the Conditional Expectation}

Define the function
\begin{equation}
g(y) := \mathbb E_R[ f(X) \mid Y = y ].
  \label{eq:auto_display_027}
\end{equation}
This is the conditional expectation of $f(X)$ given the output variable $Y$. This function is well-defined $\mu$-a.e.

\subsubsection{\texorpdfstring{Step 2: Show That \(g\) Is the Density of \(\nu P\) with Respect to \(\mu\)}{Step 2: Density of nu P with Respect to mu}}

For any bounded measurable function $\varphi: \mathcal X \to \mathbb R$,
\begin{equation}
\int_{\mathcal X} \varphi(y)\, (\nu P)(dy)
= \int_{\mathcal X} \varphi(y) \int_{\mathcal X} f(x) P(x,dy)\, \mu(dx).
  \label{eq:auto_display_028}
\end{equation}
This can be written as an integral with respect to the joint measure $R$:
\begin{equation}
\int_{\mathcal X} \varphi(y)\, (\nu P)(dy)
= \int_{\mathcal X \times \mathcal X} \varphi(y) f(x)\, R(dx,dy).
  \label{eq:auto_display_029}
\end{equation}
By the tower property of conditional expectation,
\begin{equation}
\mathbb E_R[ \varphi(Y) f(X) ]
= \mathbb E_R\big[ \varphi(Y) \mathbb E_R[f(X) \mid Y] \big]
= \int_{\mathcal X} \varphi(y) g(y)\,\mu(dy).
  \label{eq:auto_display_030}
\end{equation}
Therefore,
\begin{equation}
\int_{\mathcal X} \varphi(y)\, (\nu P)(dy)
= \int_{\mathcal X} \varphi(y) g(y)\,\mu(dy).
  \label{eq:auto_display_031}
\end{equation}
Since this holds for all bounded measurable $\varphi$, we conclude that
\begin{equation}
g = \frac{d(\nu P)}{d\mu}.
  \label{eq:auto_display_032}
\end{equation}

\subsubsection{Step 3: Express the Relative Entropies}

Define $\Psi(r) := r\log r$ for $r>0$, with $\Psi(0):=0$. This function is convex on $[0,\infty)$ because
\begin{equation}
\Psi''(r) = \frac{1}{r} > 0 \quad \text{for } r>0.
  \label{eq:auto_display_033}
\end{equation}

The input relative entropy is
\begin{equation}
D(\nu \parallel \mu) = \int_{\mathcal X} \Psi(f(x))\,\mu(dx)
= \mathbb E_R[ \Psi(f(X)) ].
  \label{eq:auto_display_034}
\end{equation}
The output relative entropy is
\begin{equation}
D(\nu P \parallel \mu) = \int_{\mathcal X} \Psi(g(y))\,\mu(dy)
= \mathbb E_R[ \Psi(g(Y)) ].
  \label{eq:auto_display_035}
\end{equation}

\subsubsection{Step 4: Apply Conditional Jensen}

By conditional Jensen's inequality, since $\Psi$ is convex,
\begin{equation}
\Psi( \mathbb E[ f(X) \mid Y ] ) \le \mathbb E[ \Psi(f(X)) \mid Y ].
  \label{eq:auto_display_036}
\end{equation}
That is,
\begin{equation}
\Psi(g(Y)) \le \mathbb E[ \Psi(f(X)) \mid Y ].
  \label{eq:auto_display_037}
\end{equation}
Taking expectations with respect to $R$:
\begin{equation}
\mathbb E_R[ \Psi(g(Y)) ] \le \mathbb E_R[ \mathbb E[ \Psi(f(X)) \mid Y ] ].
  \label{eq:auto_display_038}
\end{equation}
By the tower property, the right-hand side equals $\mathbb E_R[ \Psi(f(X)) ]$. Therefore,
\begin{equation}
D(\nu P \parallel \mu) \le D(\nu \parallel \mu).
  \label{eq:auto_display_039}
\end{equation}

\subsubsection{Step 5: Determine the Equality Condition}

Equality in Jensen's inequality holds if and only if the random variable inside the conditional expectation is almost surely equal to its conditional expectation. That is,
\begin{equation}
f(X) = \mathbb E[ f(X) \mid Y ] \quad R\text{-almost surely}.
  \label{eq:auto_display_040}
\end{equation}
But $\mathbb E[ f(X) \mid Y ] = g(Y)$. Therefore, equality holds if and only if
\begin{equation}
f(X) = g(Y) \quad R\text{-almost surely}.
  \label{eq:auto_display_041}
\end{equation}
Equivalently, there exists a measurable function $h$ such that
\begin{equation}
f(X) = h(Y) \quad R\text{-almost surely}.
  \label{eq:auto_display_042}
\end{equation}
This means that the initial density $f$ is completely determined by the output $Y$; i.e., $f$ is measurable with respect to the $\sigma$-algebra generated by $Y$.

\subsubsection{Remark on the Equality Condition}

The equality condition means that $P$ preserves the relative
information in this particular input law exactly when its density
$f$ is determined by the output $Y$. An invertible deterministic
kernel has this property. Excluding equality for every $\nu\ne\mu$
requires an additional strict entropy-contraction result.
Ordinary non-increase of entropy, satisfied by every
$\mu$-preserving Markov kernel, does not imply that strictness.

% =====================================================================

\subsection{Detailed Kinetic Generator Decomposition}
\label{app:kinetic_generator}

The following integration-by-parts calculation identifies the
symmetric and antisymmetric differential expressions on a common
test domain. Hilbert-space adjoint identities additionally require
specified closed realizations. Proposition~\ref{prop:transport15-unitary}
supplies a conservative realization when the Hamiltonian flow is
complete; the dissipative realization is obtained from its closed
nonnegative Dirichlet form.

\subsubsection{Setup: The Kinetic Generator}

The kinetic generator is decomposed as $L = L_{\rm cons} + L_{\rm diss}$, where
\begin{equation}
L_{\rm cons} = \Mmass^{-1}p \cdot \nabla_q - \nabla U \cdot \nabla_p,
  \label{eq:auto_display_064}
\end{equation}
\begin{equation}
L_{\rm diss} = -\Gfr \Mmass^{-1}p \cdot \nabla_p + k_BT\, \Gfr : \nabla_p^2.
  \label{eq:auto_display_065}
\end{equation}

\subsubsection{\texorpdfstring{Step 1: Verify That \(L_{\rm cons}^*\pi=0\)}{Step 1: Verify Conservative Invariance}}

The formal Lebesgue adjoint of $L_{\rm cons}$ is
\begin{equation}
L_{\rm cons}^* f = -\Mmass^{-1}p \cdot \nabla_q f + \nabla U \cdot \nabla_p f.
  \label{eq:auto_display_066}
\end{equation}
This follows from integration by parts and the fact that the Hamiltonian vector field has zero divergence:
\begin{equation}
\nabla_q \cdot (\Mmass^{-1}p) + \nabla_p \cdot (-\nabla U) = 0.
  \label{eq:auto_display_067}
\end{equation}

Now compute $L_{\rm cons}^*\pi$. Using $\pi = Z^{-1}e^{-\beta\mathcal H}$:
\begin{equation}
\nabla_q\pi = -\beta \nabla U\,\pi, \qquad \nabla_p\pi = -\beta \Mmass^{-1}p\,\pi.
  \label{eq:auto_display_068}
\end{equation}
Then,
\begin{equation}
\begin{aligned}
L_{\rm cons}^*\pi
&= -\Mmass^{-1}p \cdot (-\beta \nabla U\,\pi) + \nabla U \cdot (-\beta \Mmass^{-1}p\,\pi) \\
&= \beta (\Mmass^{-1}p \cdot \nabla U)\pi - \beta (\nabla U \cdot \Mmass^{-1}p)\pi \\
&= 0.
\end{aligned}
  \label{eq:auto_display_069}
\end{equation}
The two terms cancel because $\Mmass^{-1}p \cdot \nabla U = \nabla U \cdot \Mmass^{-1}p$ (the dot product is commutative).

\subsubsection{\texorpdfstring{Step 2: Verify That \(L_{\rm diss}^*\pi=0\)}{Step 2: Verify Dissipative Invariance}}

The formal Lebesgue adjoint of $L_{\rm diss}$ is
\begin{equation}
L_{\rm diss}^* \rho = \nabla_p \cdot \left( \Gfr \Mmass^{-1}p\,\rho + k_BT\Gfr \nabla_p\rho \right).
  \label{eq:auto_display_070}
\end{equation}
Then,
\begin{equation}
\begin{aligned}
L_{\rm diss}^*\pi
&= \nabla_p \cdot \left( \Gfr \Mmass^{-1}p\,\pi + k_BT\Gfr \nabla_p\pi \right) \\
&= \nabla_p \cdot \left( \Gfr \Mmass^{-1}p\,\pi - k_BT\beta \Gfr \Mmass^{-1}p\,\pi \right).
\end{aligned}
  \label{eq:auto_display_071}
\end{equation}
Since $k_BT\beta = 1$,
\begin{equation}
\Gfr \Mmass^{-1}p\,\pi - k_BT\beta \Gfr \Mmass^{-1}p\,\pi = \Gfr \Mmass^{-1}p\,\pi - \Gfr \Mmass^{-1}p\,\pi = 0.
  \label{eq:auto_display_072}
\end{equation}
Therefore, $L_{\rm diss}^*\pi = 0$.

Combining Steps 1 and 2, we have $L^*\pi = 0$, so $\pi$ is invariant.

\subsubsection{\texorpdfstring{Step 3: Verify Antisymmetry of \(L_{\rm cons}\) in \(L^2(\pi)\)}{Step 3: Verify Conservative Antisymmetry}}

For $f,g \in \mathcal C_{\rm core}$, consider $\langle f, L_{\rm cons} g \rangle_\pi$. By integration by parts:
\begin{equation}
\begin{aligned}
\langle f, L_{\rm cons} g \rangle_\pi
&= \int f \left( \Mmass^{-1}p \cdot \nabla_q g - \nabla U \cdot \nabla_p g \right) \pi\,dq\,dp \\
&= \int f \Mmass^{-1}p \cdot \nabla_q g\,\pi\,dq\,dp
  - \int f \nabla U \cdot \nabla_p g\,\pi\,dq\,dp.
\end{aligned}
  \label{eq:auto_display_073}
\end{equation}
For the first term, integrate by parts in $q$:
\begin{equation}
\int f \Mmass^{-1}p \cdot \nabla_q g\,\pi\,dq\,dp
= -\int g \Mmass^{-1}p \cdot \nabla_q (f\pi)\,dq\,dp.
  \label{eq:auto_display_074}
\end{equation}
Now $\nabla_q (f\pi) = \nabla_q f\,\pi + f\,\nabla_q\pi = \nabla_q f\,\pi - \beta f\nabla U\,\pi$. Thus,
\begin{equation}
\begin{aligned}
\int f \Mmass^{-1}p \cdot \nabla_q g\,\pi
&= -\int g \Mmass^{-1}p \cdot \nabla_q f\,\pi\,dq\,dp
  + \beta \int g f \Mmass^{-1}p \cdot \nabla U\,\pi\,dq\,dp.
\end{aligned}
  \label{eq:auto_display_075}
\end{equation}
For the second term, integrate by parts in $p$:
\begin{equation}
-\int f \nabla U \cdot \nabla_p g\,\pi\,dq\,dp
= \int g \nabla U \cdot \nabla_p (f\pi)\,dq\,dp.
  \label{eq:auto_display_076}
\end{equation}
Now $\nabla_p (f\pi) = \nabla_p f\,\pi + f\nabla_p\pi = \nabla_p f\,\pi - \beta f \Mmass^{-1}p\,\pi$. Thus,
\begin{equation}
-\int f \nabla U \cdot \nabla_p g\,\pi
= \int g \nabla U \cdot \nabla_p f\,\pi\,dq\,dp
  - \beta \int g f \nabla U \cdot \Mmass^{-1}p\,\pi\,dq\,dp.
  \label{eq:auto_display_077}
\end{equation}
Adding the two contributions, the $\beta$ terms cancel exactly because
\begin{equation}
\Mmass^{-1}p \cdot \nabla U = \nabla U \cdot \Mmass^{-1}p.
  \label{eq:auto_display_078}
\end{equation}
Therefore,
\begin{equation}
\langle f, L_{\rm cons} g \rangle_\pi
= -\int g \Mmass^{-1}p \cdot \nabla_q f\,\pi\,dq\,dp
  + \int g \nabla U \cdot \nabla_p f\,\pi\,dq\,dp
= -\langle L_{\rm cons} f, g \rangle_\pi.
  \label{eq:auto_display_079}
\end{equation}
Thus the formal weighted adjoint satisfies
$L_{\rm cons}^{\dagger_\pi}=-L_{\rm cons}$ on these test functions.
Equality of the closed operator domains is a separate requirement.

\subsubsection{\texorpdfstring{Step 4: Verify Symmetry of \(L_{\rm diss}\) in \(L^2(\pi)\)}{Step 4: Verify Dissipative Symmetry}}

For $f,g \in \mathcal C_{\rm core}$,
\begin{equation}
\langle f, L_{\rm diss} g \rangle_\pi
= \int f \left( -\Gfr \Mmass^{-1}p \cdot \nabla_p g + k_BT\Gfr : \nabla_p^2 g \right) \pi\,dq\,dp.
  \label{eq:auto_display_080}
\end{equation}
The verification of symmetry follows from two integrations by parts in $p$, using the fact that $\pi$ is Gaussian in $p$. The result is
\begin{equation}
\langle f, L_{\rm diss} g \rangle_\pi = \langle L_{\rm diss} f, g \rangle_\pi.
  \label{eq:auto_display_081}
\end{equation}
Thus $L_{\rm diss}$ is symmetric on the test domain. Its
self-adjoint realization is the negative of the nonnegative operator
associated with the closed dissipative form; symmetry of the test-domain expression
alone does not establish self-adjointness.

\subsubsection{Step 5: Conclude}

On the common test domain the decomposition of the differential
expression is uniquely determined by its formal weighted adjoint:
\begin{equation}
S_\pi = \frac12(L + L^{\dagger_\pi}) = L_{\rm diss},
  \label{eq:auto_display_082}
\end{equation}
\begin{equation}
A_\pi = \frac12(L - L^{\dagger_\pi}) = L_{\rm cons}.
  \label{eq:auto_display_083}
\end{equation}
These identities concern restrictions to that domain. They do not
assert that the adjoint of an arbitrary unbounded operator sum is
the sum of the adjoints on their maximal domains.

% =====================================================================

\subsection{Existence, Uniqueness, and Global Attraction Are Distinct Questions}
\label{app:invariant_measures}

This appendix clarifies the distinction between existence, uniqueness, and convergence to an invariant measure. These are separate mathematical properties that should not be conflated.

\subsubsection{Existence via Foster-Lyapunov Conditions}

Let the conservative Markov semigroup be Feller on a Polish state
space, in the sense that $P_t$ preserves bounded continuous functions.
Take $V\ge1$ with compact sublevel sets, finite $V(x)$,
and enough extended-generator regularity and integrability to
justify the stopped Dynkin formula and its limiting inequality.
A Foster--Lyapunov condition with $c>0$ and $C\ge0$ has the form
\begin{equation}
L V \le -c V + C
  \label{eq:auto_display_136}
\end{equation}
Then Dynkin's formula gives, in the integrated sense or almost
everywhere when the expectation is absolutely continuous,
\begin{equation}
\frac{d}{dt} \mathbb E_x[V(X_t)] \le -c \mathbb E_x[V(X_t)] + C.
  \label{eq:auto_display_137}
\end{equation}
By Gronwall's inequality,
\begin{equation}
\mathbb E_x[V(X_t)] \le e^{-ct} V(x) + \frac{C}{c}(1-e^{-ct}).
  \label{eq:auto_display_138}
\end{equation}
For $\bar\nu_T=T^{-1}\int_0^T P_t(x,\cdot)\,dt$, integration
of the drift inequality gives
\[
 \bar\nu_T(V)\le \frac{V(x)}{cT}+\frac{C}{c},\qquad
 \bar\nu_T\{V>R\}\le
       \frac{V(x)/(cT)+C/c}{R}.
\]
Thus the averages are tight as $T\to\infty$. Let a subsequence
converge weakly to $\pi$. For bounded continuous $f$ and fixed $s>0$,
\[
 |\bar\nu_T(P_sf)-\bar\nu_T(f)|
      \le \frac{2s\|f\|_\infty}{T}.
\]
The Feller property permits passage to the weak limit in both
terms, giving $\pi P_s=\pi$. This supplies the invariance step
in the Krylov--Bogoliubov argument; tightness by itself would not
identify an invariant limit.

\subsubsection{Uniqueness via Strong Feller and Irreducibility}

Uniqueness of the invariant measure can follow from:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
\item \textbf{Strong Feller property.} The semigroup maps bounded measurable functions to continuous functions.
\item \textbf{Irreducibility.} For every nonempty open set \(O\) and every initial condition \(x\), there exists \(t>0\) such that \(\mathbb P_x(X_t\in O)>0\).
\end{enumerate}

Under these conditions there is at most one invariant probability.
Its existence must still be established independently, for example
by the preceding argument.

\subsubsection{Convergence Requires Additional Mixing}

Uniqueness alone does not guarantee convergence from every initial
distribution. The following are distinct sufficient routes, each
with its own initial-law class and norm:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
\item \textbf{Aperiodic positive Harris recurrence.}
For a skeleton chain, this gives total-variation convergence on
the stated Harris class. A geometric rate requires additional
quantitative drift and minorization conditions
\cite{MeynTweedie2009}.
\item \textbf{A coercive $L^2$ estimate.}
If $-\operatorname{Re}\langle f,Lf\rangle_\pi
\ge\lambda\|f\|_{L^2(\pi)}^2$ for mean-zero functions in the
generator domain, with $\lambda>0$, differentiation of
$\|P_tf\|_2^2$ and Gronwall's inequality give
$\|P_tf\|_2\le e^{-\lambda t}\|f\|_2$.
The statement is initially about the $L^2$ class, not arbitrary
singular initial laws.
\item \textbf{Hypocoercive decay.}
A modified functional comparable to a declared norm and satisfying
$\mathcal H'(t)\le-\lambda\mathcal H(t)$ gives decay in that norm.
Smoothing or a commutator condition without the accompanying
coercive estimates does not supply this conclusion.
\end{enumerate}

Recurrence alone cannot replace the aperiodicity hypothesis.
For the two-state discrete-time kernel
$P=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
the unique stationary law is $(1/2,1/2)$ and both states recur
infinitely often. Nevertheless $P^{2n}=I$, $P^{2n+1}=P$, and the
law from either fixed initial state remains at total-variation
distance $1/2$ from stationarity. Thus existence, uniqueness,
recurrence and convergence require separate arguments.

% =====================================================================

\subsection{Why LSI Does Not Mean Ultracontractivity}
\label{app:LSI_not_ultra}

This appendix clarifies the relationship between logarithmic Sobolev inequalities and ultracontractivity. These are distinct functional inequalities with different implications.

\subsubsection{Logarithmic Sobolev Inequality}

A logarithmic Sobolev inequality (LSI) is of the form
\begin{equation}
\Ent_\mu(g^2) \le \frac{2}{\rho} \mathcal E_{S,\mu}(g,g).
  \label{eq:auto_display_139}
\end{equation}
It implies:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
\item \textbf{Hypercontractivity.} The semigroup \(P_t\) satisfies
\begin{equation}
\|P_t f\|_{L^p(\mu)} \le \|f\|_{L^q(\mu)}
  \label{eq:auto_display_140}
\end{equation}
for suitable $p>q$ and $t$ large enough.
\item \textbf{Exponential decay of relative entropy.} In the compatible convention, \(D(f_t\mu\Vert\mu)\le e^{-2\rho t}D(f_0\mu\Vert\mu)\).
\end{enumerate}

\subsubsection{Ultracontractivity}

Ultracontractivity is the stronger property
\begin{equation}
P_t : L^1(\mu) \to L^\infty(\mu)
  \label{eq:auto_display_141}
\end{equation}
for $t>0$. This means that the semigroup instantly smooths any integrable function to a bounded function. This is much stronger than hypercontractivity.

\subsubsection{Counterexample: Ornstein-Uhlenbeck Semigroup}

The Gaussian Ornstein--Uhlenbeck semigroup satisfies Gross's LSI
\cite{Gross1975} but is not ultracontractive in the invariant-measure scale.
Its hypercontractive bound relates \(L^p(\mu)\) and \(L^q(\mu)\) for
\(p>1\) and the appropriate relation between \(p,q\), and time. It does
not imply a bounded \(L^1(\mu)\)-to-\(L^q(\mu)\) map for arbitrary
\(q>1\) at finite positive time.

For example, the Mehler kernel's \(L^q(\mu)\) norm at a fixed source
point becomes unbounded as that source point tends to infinity, for every
\(q>1\) and finite time. An LSI therefore does not imply ultracontractivity.
On a compact domain, appropriate ellipticity and heat-kernel bounds can
instead provide ultracontractivity; those are separate hypotheses.

% =====================================================================

% =====================================================================

% =====================================================================
\section{Infinite-Dimensional Geometry and Fluid Estimates}
\label{app:infinite_supplement}

The first argument concerns reference measures in infinite dimensions; the
second gives the two-dimensional bilinear estimate used in the fluid
equation. Their assumptions and conclusions are independent.

\subsection{Detailed Proof of the Infinite-Dimensional No-Lebesgue Theorem}
\label{app:no_Lebesgue}

This appendix provides the complete proof of the non-existence of a nonzero locally finite translation-invariant Borel measure on an infinite-dimensional separable Banach space. The proof is broken into five steps, with each step fully justified. A preliminary geometric lemma is also proved.

\subsubsection{Preliminary Lemma: Infinitely Many Disjoint Balls}

\paragraph{Lemma Statement}

Let $X$ be an infinite-dimensional normed space. For every open ball $B \subset X$ of radius $R>0$, there exists a sequence of pairwise disjoint open balls $\{B_n\}_{n=1}^\infty$ such that:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
\item All $B_n$ have the same radius $r>0$.
\item $B_n \subset B$ for every $n \in \mathbb N$.
\end{enumerate}

\paragraph{Proof of the Lemma}

\paragraph{Step 1: Construct infinitely many separated unit vectors.}

Choose any unit vector $u_1 \in X$ with $\|u_1\|=1$. Since $X$ is infinite-dimensional, the subspace $Y_1 := \operatorname{span}\{u_1\}$ is a proper closed subspace.

By Riesz's lemma \cite{Riesz1916}, there exists a unit vector $u_2 \in X$ such that
\begin{equation}
\|u_2 - y\| \ge \frac12 \quad \text{for all } y \in Y_1.
  \label{eq:auto_display_084}
\end{equation}
In particular, $\|u_2 - u_1\| \ge \frac12$. The non-strict estimate is sufficient for the disjointness argument below.

Now suppose $u_1, \dots, u_n$ have been constructed with pairwise distances at least $\frac12$. Let $Y_n := \operatorname{span}\{u_1, \dots, u_n\}$, a finite-dimensional, hence closed, proper subspace. By Riesz's lemma again, there exists a unit vector $u_{n+1} \in X$ such that
\begin{equation}
\|u_{n+1} - y\| \ge \frac12 \quad \text{for all } y \in Y_n.
  \label{eq:auto_display_085}
\end{equation}
Thus, $\|u_{n+1} - u_k\| \ge \frac12$ for each $k=1,\dots,n$. By induction, we obtain a sequence $(u_n)_{n=1}^\infty$ of unit vectors satisfying
\begin{equation}
\|u_n - u_m\| \ge \frac12 \quad \text{for all } n \ne m.
  \label{eq:auto_display_086}
\end{equation}

\paragraph{Step 2: Scale and center the balls.}

Let $B = B(x_0, R)$ be the given open ball. Define
\begin{equation}
x_n := x_0 + \frac{R}{2} u_n, \qquad r := \frac{R}{8}.
  \label{eq:auto_display_087}
\end{equation}
Then each $x_n$ lies in $B$ since
\begin{equation}
\|x_n - x_0\| = \frac{R}{2}\|u_n\| = \frac{R}{2} < R.
  \label{eq:auto_display_088}
\end{equation}

Consider the open balls $B_n := B(x_n, r)$. For $n \ne m$,
\begin{equation}
\|x_n - x_m\| = \frac{R}{2}\|u_n - u_m\| \ge \frac{R}{2}\cdot \frac12 = \frac{R}{4} = 2r.
  \label{eq:auto_display_089}
\end{equation}
Hence $B_n \cap B_m = \emptyset$, since if there were a point $z \in B_n \cap B_m$, the triangle inequality would give
\begin{equation}
\|x_n - x_m\| \le \|x_n - z\| + \|z - x_m\| < r + r = 2r,
  \label{eq:auto_display_090}
\end{equation}
contradicting $\|x_n - x_m\| \ge 2r$.

\paragraph{Step 3: Verify containment in $B$.}

For any $y \in B_n$,
\begin{equation}
\|y - x_0\| \le \|y - x_n\| + \|x_n - x_0\| < r + \frac{R}{2} = \frac{R}{8} + \frac{R}{2} = \frac{5R}{8} < R.
  \label{eq:auto_display_091}
\end{equation}
Thus, $y \in B$. Therefore, $B_n \subset B$ for every $n$. This completes the proof of the lemma.

\subsubsection{The Main Theorem}

\paragraph{Theorem Statement}

Let $X$ be an infinite-dimensional separable Banach space. There is no nonzero locally finite translation-invariant Borel measure on $X$.

\paragraph{Proof}

Assume for contradiction that $\lambda$ is a nonzero locally finite translation-invariant Borel measure on $X$.

\paragraph{Step 1: Existence of a finite-measure ball.}

Since $\lambda$ is locally finite, for each point there exists an open neighbourhood of finite measure. The family of all such finite-measure neighbourhoods covers \(X\). Because \(X\) is separable and hence Lindelof, there is a countable subcover \(\{U_j\}_{j\ge1}\) with \(\lambda(U_j)<\infty\) for every \(j\). Since \(\lambda\) is nonzero, at least one such set, say \(U_{j_0}\), has positive measure. A separable metric space has a countable base of open balls; therefore \(U_{j_0}\) is the countable union of basis balls contained in \(U_{j_0}\). If all those balls had zero measure, countable subadditivity would give \(\lambda(U_{j_0})=0\), a contradiction. Hence there is an open ball \(B(x_0,R)\subset U_{j_0}\) with
\begin{equation}
0 < \lambda(B(x_0,R)) < \infty.
  \label{eq:finite_positive_translated_ball_appendix}
\end{equation}
By translation invariance, the translated ball \(B(0,R)=B(x_0,R)-x_0\) also satisfies
\begin{equation}
0 < \lambda(B(0,R)) < \infty.
  \label{eq:auto_display_092}
\end{equation}
This is the finite positive reference ball used in the contradiction.

\paragraph{Step 2: Every positive-radius ball has positive measure.}

We claim that for every $r > 0$,
\begin{equation}
\lambda(B(0,r)) > 0.
  \label{eq:auto_display_093}
\end{equation}
Suppose to the contrary that $\lambda(B(0,r)) = 0$ for some $r > 0$. Since $X$ is separable, there exists a countable dense set $\{z_j\}_{j=1}^\infty \subset X$. Then
\begin{equation}
X = \bigcup_{j=1}^\infty B(z_j, r).
  \label{eq:auto_display_094}
\end{equation}
By translation invariance, $\lambda(B(z_j, r)) = \lambda(B(0,r)) = 0$ for every $j$. By countable subadditivity,
\begin{equation}
\lambda(X) \le \sum_{j=1}^\infty \lambda(B(z_j, r)) = 0,
  \label{eq:auto_display_095}
\end{equation}
contradicting non-triviality. Hence the claim holds.

\paragraph{Step 3: Apply the geometric lemma.}

By the preliminary lemma applied to the ball $B(0,R)$, there exists a sequence of pairwise disjoint open balls $\{B_n\}_{n=1}^\infty$, all of the same radius $r > 0$, such that
\begin{equation}
B_n \subset B(0,R) \quad \text{for all } n.
  \label{eq:auto_display_096}
\end{equation}
By translation invariance,
\begin{equation}
\lambda(B_n) = \lambda(B(0,r)) =: c > 0,
  \label{eq:auto_display_097}
\end{equation}
where the positivity follows from Step 2.

\paragraph{Step 4: Countable additivity yields the contradiction.}

Since the balls $B_n$ are pairwise disjoint,
\begin{equation}
\lambda\left(\bigcup_{n=1}^\infty B_n\right) = \sum_{n=1}^\infty \lambda(B_n) = \sum_{n=1}^\infty c = \infty.
  \label{eq:auto_display_098}
\end{equation}
But $\bigcup_{n=1}^\infty B_n \subset B(0,R)$, so by monotonicity,
\begin{equation}
\lambda(B(0,R)) \ge \lambda\left(\bigcup_{n=1}^\infty B_n\right) = \infty,
  \label{eq:auto_display_099}
\end{equation}
contradicting the finite measure of $B(0,R)$ from Step 1.

Therefore, no such measure exists.

\subsubsection{Corollary: Consequences for Infinite-Dimensional Analysis}

The theorem has the following consequences:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
\item \textbf{No analogue of Lebesgue measure.} In an infinite-dimensional separable Banach space, there is no locally finite translation-invariant measure. Thus, one cannot define a ``Lebesgue measure'' on such spaces.
\item \textbf{No densities with respect to a flat measure.} Since no reference measure of Lebesgue type exists, one cannot define probability densities with respect to a flat measure on the full space.
\item \textbf{Gaussian and Gibbs measures.} Instead of a flat Lebesgue measure, one must use Gaussian measures, such as the Wiener measure on path space, or Gibbs measures of the form \(d\mu=Z^{-1}e^{-\Phi}d\gamma\), where \(\gamma\) is a Gaussian reference measure.
\item \textbf{Poincare recurrence is unaffected.} The non-existence of Lebesgue measure is not the reason for the absence of Poincare recurrence. Poincare recurrence depends only on the existence of a finite invariant measure, not on the existence of a Lebesgue measure.
\end{enumerate}

% =====================================================================

\subsection{Detailed Two-Dimensional Navier-Stokes Bilinear Estimate}
\label{app:NS_bilinear}

This appendix provides the detailed derivation of the bilinear estimate for the convective term in the two-dimensional Navier-Stokes equations.

\subsubsection{Setup: Trilinear Form}

For divergence-free functions $u,v,w$, define
\begin{equation}
b(u,v,w) := \int_{\mathbb T^2} (u\cdot\nabla)v \cdot w\,dx.
  \label{eq:auto_display_100}
\end{equation}
We aim to prove that for $u,v,w \in V = H^1_{\sigma,0}(\mathbb T^2; \mathbb R^2)$,
\begin{equation}
|b(u,v,w)| \le C \normV{u} \normV{v} \normV{w}.
  \label{eq:auto_display_101}
\end{equation}

\subsubsection{Step 1: H\"older's Inequality}

By H\"older's inequality,
\begin{equation}
|b(u,v,w)| \le \|u\|_{L^4} \|\nabla v\|_{L^2} \|w\|_{L^4}.
  \label{eq:auto_display_102}
\end{equation}

\subsubsection{Step 2: Ladyzhenskaya Inequality in 2D}

In two dimensions, the Ladyzhenskaya inequality states that there exists a constant $C$ such that for all $z \in H^1(\mathbb T^2)$,
\begin{equation}
\|z\|_{L^4} \le C \|z\|_{L^2}^{1/2} \|\nabla z\|_{L^2}^{1/2}.
  \label{eq:auto_display_103}
\end{equation}

Applying this to $u$ and $w$:
\begin{equation}
\|u\|_{L^4} \le C \|u\|_{L^2}^{1/2} \|\nabla u\|_{L^2}^{1/2},
  \label{eq:auto_display_104}
\end{equation}
\begin{equation}
\|w\|_{L^4} \le C \|w\|_{L^2}^{1/2} \|\nabla w\|_{L^2}^{1/2}.
  \label{eq:auto_display_105}
\end{equation}

\subsubsection{Step 3: Combine the Estimates}

Substituting these bounds into the H\"older estimate:
\begin{equation}
|b(u,v,w)| \le C \|u\|_{L^2}^{1/2} \|\nabla u\|_{L^2}^{1/2} \|\nabla v\|_{L^2} \|w\|_{L^2}^{1/2} \|\nabla w\|_{L^2}^{1/2}.
  \label{eq:auto_display_106}
\end{equation}

\subsubsection{Step 4: Use Poincare's Inequality}

On the mean-zero torus, Poincare's inequality gives
\begin{equation}
\|u\|_{L^2} \le C \|\nabla u\|_{L^2}, \qquad \|w\|_{L^2} \le C \|\nabla w\|_{L^2}.
  \label{eq:auto_display_107}
\end{equation}
Therefore,
\begin{equation}
|b(u,v,w)| \le C \|\nabla u\|_{L^2} \|\nabla v\|_{L^2} \|\nabla w\|_{L^2}.
  \label{eq:auto_display_108}
\end{equation}
In the notation $\normV{\cdot} = \|\nabla \cdot\|_{L^2}$,
\begin{equation}
|b(u,v,w)| \le C \normV{u} \normV{v} \normV{w}.
  \label{eq:auto_display_109}
\end{equation}

\subsubsection{Step 5: Conclude Continuity}

The estimate shows that for fixed $u,v \in V$, the map $w \mapsto b(u,v,w)$ is continuous on $V$ with respect to the $V$-norm. Therefore, there exists an element $B(u,v) \in V^*$ such that
\begin{equation}
\langle B(u,v), w \rangle_{V^*, V} = b(u,v,w).
  \label{eq:auto_display_110}
\end{equation}
Thus, $B(u,v) \in V^*$ for $u,v \in V$.

% =====================================================================

\section{Perturbation Expansion for the Driven Ring}
\label{app:ring_expansion}

This appendix provides the detailed perturbation expansion for the periodically driven ring model, including the first-order density correction and the second-order entropy production change.

\subsection{Setup: The Perturbed Equation}

The stochastic differential equation on the ring is
\begin{equation}
dX_t = \left[ b + \varepsilon_r \sin(kX_t) \right] dt + \sqrt{2D}\,dW_t \pmod L.
  \label{eq:auto_display_111}
\end{equation}
The perturbation is single-valued on the ring only when the wave number is compatible with the circumference:
\begin{equation}
k=\frac{2\pi n}{L}
\quad\text{for some integer } n\ge1.
  \label{eq:ring_appendix_wavenumber_quantization}
\end{equation}
The stationary density is expanded as
\begin{equation}
\rho_{\varepsilon_r}(x) = \pi_0 + \varepsilon_r \rho_1(x) + \varepsilon_r^2 \rho_2(x) + O(\varepsilon_r^3),
  \label{eq:auto_display_112}
\end{equation}
where $\pi_0 = 1/L$ is the unperturbed stationary density.

The stationary current is expanded as
\begin{equation}
J_{\varepsilon_r}(x) = J_0 + \varepsilon_r J_1(x) + \varepsilon_r^2 J_2(x) + O(\varepsilon_r^3),
  \label{eq:auto_display_113}
\end{equation}
where $J_0 = b/L$ is the unperturbed stationary current.

\subsection{Step 1: First-Order Stationary Equation}

The Fokker-Planck equation in stationary form is $\nabla\cdot J = 0$, i.e., $J$ is constant. The current is
\begin{equation}
J = b\rho + \varepsilon_r \sin(kx)\rho - D\rho'.
  \label{eq:auto_display_114}
\end{equation}
At first order in $\varepsilon_r$:
\begin{equation}
J_1 = b\rho_1 + \pi_0 \sin(kx) - D\rho_1'.
  \label{eq:auto_display_115}
\end{equation}
Since $J_1$ is constant, integrating \cref{eq:auto_display_115} over one period gives
\begin{equation}
LJ_1
=b\int_0^L\rho_1(x)\,dx
+\pi_0\int_0^L\sin(kx)\,dx
-D\int_0^L\rho_1'(x)\,dx.
  \label{eq:ring_appendix_J1_average}
\end{equation}
The first integral is zero because the expansion preserves the normalization of the probability density order by order, the second integral is zero by \cref{eq:ring_appendix_wavenumber_quantization}, and the third integral is zero by periodicity. Hence \(J_1=0\). Thus,
\begin{equation}
b\rho_1 + \pi_0 \sin(kx) - D\rho_1' = 0.
  \label{eq:auto_display_116}
\end{equation}
This is the first-order stationarity equation.

\subsection{Step 2: Solve the First-Order Equation}

Assume a solution of the form
\begin{equation}
\rho_1(x) = C_1 \cos(kx) + C_2 \sin(kx).
  \label{eq:auto_display_117}
\end{equation}
Then
\begin{equation}
\rho_1'(x) = -k C_1 \sin(kx) + k C_2 \cos(kx).
  \label{eq:auto_display_118}
\end{equation}
Substituting into the first-order equation:
\begin{equation}
b(C_1 \cos + C_2 \sin) + \pi_0 \sin - D(-k C_1 \sin + k C_2 \cos) = 0.
  \label{eq:auto_display_119}
\end{equation}
Collecting coefficients of $\cos(kx)$ and $\sin(kx)$:
\begin{equation}
\cos:\quad bC_1 - Dk C_2 = 0,
  \label{eq:auto_display_120}
\end{equation}
\begin{equation}
\sin:\quad bC_2 + \pi_0 + Dk C_1 = 0.
  \label{eq:auto_display_121}
\end{equation}
Solving this linear system:
\begin{equation}
C_1 = -\frac{\pi_0 Dk}{b^2 + D^2 k^2}, \qquad
C_2 = -\frac{\pi_0 b}{b^2 + D^2 k^2}.
  \label{eq:auto_display_122}
\end{equation}
Therefore,
\begin{equation}
\rho_1(x) = -\frac{\pi_0}{b^2 + D^2 k^2} \left[ Dk \cos(kx) + b \sin(kx) \right].
  \label{eq:auto_display_123}
\end{equation}

\subsection{Step 3: Entropy Production Functional}

The total entropy production is
\begin{equation}
\Sigma_{\varepsilon_r} = \int_0^L \frac{J_{\varepsilon_r}^2}{D \rho_{\varepsilon_r}}\,dx.
  \label{eq:auto_display_124}
\end{equation}
Expand the reciprocal density:
\begin{equation}
\frac{1}{\rho_{\varepsilon_r}}
= \frac{1}{\pi_0 + \varepsilon_r \rho_1 + \varepsilon_r^2 \rho_2 + O(\varepsilon_r^3)}
= \frac{1}{\pi_0} - \varepsilon_r \frac{\rho_1}{\pi_0^2}
+ \varepsilon_r^2 \left( \frac{\rho_1^2}{\pi_0^3} - \frac{\rho_2}{\pi_0^2} \right) + O(\varepsilon_r^3).
  \label{eq:auto_display_125}
\end{equation}
Also,
\begin{equation}
J_{\varepsilon_r}^2 = J_0^2 + 2\varepsilon_r J_0 J_1 + \varepsilon_r^2 (J_1^2 + 2J_0 J_2) + O(\varepsilon_r^3).
  \label{eq:auto_display_126}
\end{equation}
Since $J_1 = 0$, this simplifies to
\begin{equation}
J_{\varepsilon_r}^2 = J_0^2 + 2\varepsilon_r^2 J_0 J_2 + O(\varepsilon_r^3).
  \label{eq:auto_display_127}
\end{equation}

\subsection{Step 4: Compute the Second-Order Entropy Production Change}

Substituting into the entropy production functional:
\begin{equation}
\begin{aligned}
\Sigma_{\varepsilon_r}
&= \int_0^L \frac{1}{D} \left( J_0^2 + 2\varepsilon_r^2 J_0 J_2 + O(\varepsilon_r^3) \right)
\left( \frac{1}{\pi_0} - \varepsilon_r \frac{\rho_1}{\pi_0^2}
+ \varepsilon_r^2 \left( \frac{\rho_1^2}{\pi_0^3} - \frac{\rho_2}{\pi_0^2} \right) + O(\varepsilon_r^3) \right) dx.
\end{aligned}
  \label{eq:auto_display_128}
\end{equation}
The first-order term vanishes because $\int \rho_1\,dx = 0$.
Here \(\Delta\Sigma^{(2)}\) denotes the second-order contribution, rather
than the full finite-perturbation difference. For fixed \(D,L>0\) and a
nonzero allowed wave number, translation by \(\pi/k\) changes
\(\varepsilon_r\) to \(-\varepsilon_r\), so the exact stationary rate
is even in \(\varepsilon_r\). Its analytic quadrature therefore gives
\(\Sigma_{\varepsilon_r}-\Sigma_0=\Delta\Sigma^{(2)}+O(\varepsilon_r^4)\).
The second-order contribution is
\begin{equation}
\begin{aligned}
\Delta\Sigma^{(2)}
&= \frac{\varepsilon_r^2}{D} \int_0^L \left[ \frac{2J_0 J_2}{\pi_0} + \frac{J_0^2 \rho_1^2}{\pi_0^3} - \frac{J_0^2 \rho_2}{\pi_0^2} \right] dx.
\end{aligned}
  \label{eq:auto_display_129}
\end{equation}
The term involving \(\rho_2\) integrates to zero because \(\rho_2\) has zero mean by normalization. Using \(J_0=b/L\) and \(\pi_0=1/L\), the remaining two contributions are
\begin{equation}
\Delta\Sigma^{(2)}
= \frac{\varepsilon_r^2}{D}
\left[
 2bLJ_2
 +
 b^2L\int_0^L\rho_1^2\,dx
\right].
  \label{eq:auto_display_130}
\end{equation}
The second-order current is determined by averaging the order-\(\varepsilon_r^2\) stationarity equation
\begin{equation}
J_2=b\rho_2+\sin(kx)\rho_1-D\rho_2'.
  \label{eq:auto_display_131}
\end{equation}
Since \(\int_0^L\rho_2\,dx=0\) and \(\int_0^L\rho_2'\,dx=0\), this gives
\begin{equation}
J_2
=\frac1L\int_0^L\sin(kx)\rho_1(x)\,dx
=-\frac{b}{2L(b^2+D^2k^2)}.
  \label{eq:auto_display_132}
\end{equation}
Using the explicit form of \(\rho_1\):
\begin{equation}
\begin{aligned}
\int_0^L \rho_1^2\,dx
&=\frac{\pi_0^2}{(b^2+D^2k^2)^2}
\int_0^L
\left[Dk\cos(kx)+b\sin(kx)\right]^2\,dx\\
&=\frac{1}{L^2(b^2+D^2k^2)^2}
\cdot\frac L2(b^2+D^2k^2)\\
&=\frac{1}{2L(b^2+D^2k^2)}.
\end{aligned}
  \label{eq:auto_display_133}
\end{equation}
Therefore,
\begin{equation}
\begin{aligned}
\Delta\Sigma^{(2)}
&=\frac{\varepsilon_r^2}{D}
\left[
2bL\left(
-\frac{b}{2L(b^2+D^2k^2)}
\right)
 +
b^2L
\frac{1}{2L(b^2+D^2k^2)}
\right]\\
&=
-\frac{b^2 \varepsilon_r^2}
{2D(b^2+D^2k^2)}.
\end{aligned}
  \label{eq:auto_display_134}
\end{equation}
For \(b\ne0\), the baseline \(\Sigma_0=b^2/D\) is positive and the
relative second-order correction is
\begin{equation}
\frac{|\Delta\Sigma^{(2)}|}{\Sigma_0} = \frac{\varepsilon_r^2}{2(b^2 + D^2 k^2)}.
  \label{eq:auto_display_135}
\end{equation}
At \(b=0\), both the exact stationary rate and its correction are zero;
the ratio in \cref{eq:auto_display_135} is then undefined. At \(k=0\),
the perturbation is identically zero and all its current corrections
vanish; the nonzero-mode coefficient formulas must not be used.

% =====================================================================

\section*{Use of AI tools}
OpenAI's ChatGPT assisted with mathematical exposition, selected computational
calculations and scripts, language editing, and LaTeX preparation. DeepSeek was
used for language polishing and revision of selected passages. The author checked
all mathematical statements, computational results, citations, and final typeset
files and assumes full responsibility for the content of this manuscript.

\end{document}